\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor,booktabs,fancyhdr}
\definecolor{ink}{HTML}{153652}
\definecolor{teal}{HTML}{00695F}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdfauthor={Wang Mite},pdftitle={Integer polynomial parametrizations of sums of cubes equal to zero},pdfsubject={Number theory. Preprint, version 3, 17 December 2026}]{hyperref}
\hypersetup{bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
 pdfkeywords={Diophantine equations, sums of cubes, polynomial parametrizations, integral points, zero sums, secant maps}}
\newcommand{\guideblock}[1]{\par\addvspace{5pt}{\color{ink}\sffamily\bfseries #1\par}\nobreak}
\newcommand{\guideitem}[2]{\noindent\makebox[2.2em][r]{\ref{#1}\hspace{.8em}}\hyperref[#1]{#2}\nobreak\hspace{.8em}\dotfill\hspace{.8em}\pageref{#1}\par}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem*{rem}{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\cX}{\mathcal X}

\newcommand{\Nm}{\operatorname{N}}

\newcommand{\F}{\mathbb F}

\newcommand{\id}{\operatorname{id}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\sffamily\color{teal}\textbf{NUMBER THEORY}\qquad PREPRINT\quad VERSION 3\quad $\cdot$\quad 17 DECEMBER 2026}\\[12pt]
{\LARGE\bfseries\color{ink}Integer polynomial parametrizations of \\[4pt]sums of cubes equal to zero\par}
\vspace{10pt}
{\large Wang Mite}
\end{center}
\begin{abstract}
For every fixed $n\ge5$ we prove that the ordered integer solutions of $x_1^3+\cdots+x_n^3=0$ form a finite union of images of integer polynomial maps on unrestricted integer inputs. For five cubes a single nine-parameter map reaches every rational direction. Two secant moves with different pairings enforce a local norm criterion. A simultaneous divisibility theorem of Bogdan Grechuk then recovers the exact integer scale. The reductions in Section~\ref{vthree} give 75 fixed maps for five cubes, and lower the explicit input counts for six and seven cubes to $619$ and $311$, respectively. For fixed $n\ge8$ the bit length of a recovery certificate is at most linear in the bit length of the target.
\end{abstract}

\section{Main result and scope}\label{mainsec}
Write $C_n(X)=\sum_{i=1}^n X_i^3$ and $\cX_n=\{C_n=0\}$. A \emph{polynomial cover} of a set of integral points is a finite family of polynomial maps with integer coefficients whose images on all integer inputs have union equal to that set.

\paragraph{Five cubes (new in version 2).}
Theorem~\ref{fiveexact} on page~\pageref{fiveexact} gives a polynomial cover of $\cX_5(\Z)$. Each map can have Zariski dense image. Formula \eqref{fiveF} gives directions with nine inputs. For exact values, \eqref{fivelift} uses a finite list from \cite[Theorem~6.1]{gre}. Corollary~\ref{fivecomputed} computes a specialization without enumerating this list.

\begin{thm}[Explicit covers for six or more cubes]\label{maincover}
For every fixed $n\ge6$ there is a computable finite index set $\Lambda_n$ and an explicit family of tuples $F_\lambda\in\Z[t_1,\ldots,t_{r_\lambda}]^n$ satisfying
\[
 C_n(F_\lambda)=0\ \text{identically},\qquad
 \cX_n(\Z)=\bigcup_{\lambda\in\Lambda_n}F_\lambda(\Z^{r_\lambda}).
\]
For $n=6$ and $n=7$ one may take $r_\lambda=619$ and $311$, respectively, using the reductions in Section~\ref{vthree}. The baseline counts are $937$ and $411$. Every target has a terminating recovery procedure.
\end{thm}
\begin{proof}
For $n\ge8$ use Theorem~\ref{eight}. For $n=6$ use Theorem~\ref{six48}, and for $n=7$ use Theorem~\ref{seven51}. In each case the index records all finite choices, including coordinate order and fixed residue classes. Pad shorter maps with unused inputs if necessary. Enumerating the finitely many maps on boxes of increasing radius therefore recovers a preimage of every integral zero.
\end{proof}

\noindent\textbf{Evaluation and recovery.}
A direction may give only a large multiple of a primitive point. An exact cover must attain that point itself and all its multiples. Once a map is fixed, evaluation requires no search, rejection test or division by a variable value. Zero is included. No minimality is claimed.

\clearpage
\subsection*{How the proof is organized}
A secant followed by its reverse can return $D^3P$ with $D$ depending on $P$. An exact cover must return $P$ itself. The following table lists the proofs by dimension.

\begin{center}\small
\begin{tabular}{@{}llp{.50\linewidth}r@{}}\toprule
Variables & Result & Construction and recovery & Page\\\midrule
$n\ge8$ & Theorem~\ref{eight} & Four pairs and cancellation of secant factors & \pageref{eight}\\
 & Theorem~\ref{heightbound43} & Size of a recovery certificate & \pageref{heightbound43}\\
$n=6$ & Theorem~\ref{six48} & Sextic, split primes and elliptic curves & \pageref{six48}\\
$n=7$ & Theorem~\ref{seven51} & Row content and two determinants & \pageref{seven51}\\
$n=5$ & Theorem~\ref{fiveexact} & Norms, crossed pairs and simultaneous division & \pageref{fiveexact}\\\bottomrule
\end{tabular}
\end{center}

\noindent For fixed $n\ge8$ the certificate in Theorem~\ref{heightbound43} has bit length $O_n(\log(2+\max_i |P_i|))$. The stated search bound is polynomial in height and can be exponential in input bit length. For $n=6,7$ no running-time estimate is given.

\paragraph{Directions.}
A \emph{direction cover} consists of finitely many integer polynomial maps on the cone attaining a nonzero integral multiple of each nonzero integral point. Equivalently one may first cover all rational projective points and then include a free scalar to clear proportionality denominators.
\begin{thm}\label{direction}
For every fixed $n\ge6$, the cone $\cX_n$ has a direction cover.
\end{thm}
Sections~\ref{scale}--\ref{dirend} prove Theorem~\ref{direction} directly.

\paragraph{A second construction in higher dimensions.}
\begin{thm}\label{directthm}
For each fixed $n\ge12$, equations \eqref{raw} and \eqref{final} of Section~\ref{direct}, together with the zero and opposite-pair maps, give a polynomial cover of $\cX_n(\Z)$. The finite index set is computable from $n$, and every target has a terminating inverse procedure.
\end{thm}
Section~\ref{short} treats $n=10,11$. Sections~\ref{graphsec}--\ref{allmods42} study smaller families and obstructions to recovery. The local calculation in Theorem~\ref{oneJ} supplies input for the seven-variable proof and the primitive approximation theorem.

\phantomsection\label{prioruse}\paragraph{Prior results and proof dependencies.}
The simultaneous divisibility theorem \cite[Theorem~6.1]{gre} gives the scale step for five cubes and a second existence proof for $n\ge6$ via Proposition~\ref{upgrade}. The explicit six- and seven-cube constructions adapt finite free algebras and ideal correction from the same work, using prime splitting in six variables and two determinants in seven.

\paragraph{Four cubes and rational parametrizations.}
The integral construction in \cite[\S\S1--5]{wang} answers the four-cube question in \cite[Example~11]{vas}, as recorded in \cite[\S8.11]{survey}. For rational points up to scale see \cite{elk}, for rationality of even-dimensional Fermat cubics over $\Q$ see \cite[Theorem~1.1]{mass}, and for tangent and secant methods see \cite[pp.~2--4, 7--8]{kol}.

\clearpage
\pdfbookmark[1]{Guide to the sections}{guide}
\begingroup
\noindent{\Large\color{ink}\bfseries Guide to the sections}\hfill {\small\color{ink}Page}\par
\vspace{2pt}
\fontsize{10.15}{13.05}\selectfont\parindent=0pt
\guideblock{I\quad Directions and recovery of the scale}
\guideitem{mainsec}{Main result, scope and proof routes}
\guideitem{scale}{Simultaneous divisibility and the even case}
\guideitem{moves}{Tangent maps and reversible secants}
\guideitem{local}{Permutations at the different places}
\guideitem{avoid}{Avoiding simultaneous prime divisors}
\guideitem{seven}{Two norm conditions in seven variables}
\guideitem{dirend}{Finiteness and the limit of the tangent argument}
\guideblock{II\quad Exact formulas in eight or more variables}
\guideitem{direct}{A direct formula for twelve or more variables}
\guideitem{short}{Ten and eleven variables}
\guideitem{limit}{Limits of a paired tangent}
\guideitem{lift}{Lifting residue classes}
\guideitem{cancel}{Cancellation of secant multipliers for $n\ge8$}
\guideblock{III\quad Local images and inverse procedures}
\guideitem{graphsec}{One paired secant}
\guideitem{shortsec}{Short formulas and one-step recovery}
\guideitem{normal}{Bounded cost and unrestricted weights}
\guideitem{slice}{Specializing the eighth coordinate to zero}
\guideitem{productsec}{A short local map and primitive approximation}
\guideitem{noinv}{An obstruction to recovery by rational functions}
\guideitem{remove}{Removing two variable factors}
\guideitem{pairgcd}{The gcd of the pair sums}
\guideitem{tower}{An injective family and its inverse}
\guideitem{ratiosec}{Local images and integral directions}
\guideblock{IV\quad Obstructions, counts and complexity}
\guideitem{fromfour}{From four cubes to six entries}
\guideitem{geom41}{A necessary surface in six variables}
\guideitem{threeweights}{Three prescribed weights}
\guideitem{allmods42}{A fixed order and every modulus}
\guideitem{one43}{Number of maps in the four-pair construction}
\guideitem{gap43}{Lattice reduction and unbounded weights}
\guideitem{height43}{Size of an inverse certificate}
\guideblock{V\quad Exact formulas in six and seven variables}
\guideitem{six44}{Reduction to a ternary sextic}
\guideitem{seven44}{Unbounded tangent multipliers}
\guideitem{moving45}{Moving the single entry}
\guideitem{norm46}{Prime values on a surface and ideal correction}
\guideitem{gram46}{An odd single entry}
\guideitem{rows47}{Removal of the primitive-row hypothesis}
\guideitem{full48}{The six-variable cover}
\guideitem{bounded49}{Seven variables with bounded row content}
\guideitem{marked50}{Beyond isotropic pairings}
\guideitem{all51}{The seven-variable cover}
\guideblock{VI\quad Five cubes}
\guideitem{fivecover}{Directions, a norm criterion and exact integer values}
\smallskip
\hyperref[localcert]{Local certificate}\enspace\pageref{localcert}\qquad
\hyperref[status]{Verification and acknowledgements}\enspace\pageref{status}\qquad
\hyperref[bib]{References}\enspace\pageref{bib}
\endgroup
\clearpage
\section{Recovering the scale and treating even numbers of terms}\label{scale}

We use \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=15}{Theorem~6.1}]{gre} with exponent one and nonzero target modulus. The essential point is to divide every coordinate by the \emph{same} modulus at the same input. For fixed $G_1,\ldots,G_b\in\Z[t]$, with $t$ a tuple, there are finitely many integer polynomial tuples $(d,T,Q_1,\ldots,Q_b)$ in unrestricted parameters satisfying
\begin{equation}\label{div}
 G_i(T)=dQ_i \qquad(1\le i\le b)
\end{equation}
identically, whose projections to $(d,T)$ attain each $(d_*,t_*)$ with $d_*\ne 0$ and $d_*\mid G_i(t_*)$ for every $i$. All the quotients at such a target are forced.

\begin{prop}\label{upgrade}
Under \eqref{div}, a direction cover of the common zero set of any finite list of homogeneous integer forms of positive degree gives a polynomial cover of its integral points.
\end{prop}
\begin{proof}
For each direction map $G$, apply \eqref{div} to its coordinates together. Discard maps for which $d$ is the zero polynomial. Each defining form $H$ gives the polynomial identity
\[
 0=H(G(T))=d^{\deg H}H(Q).
\]
Cancellation in an integral domain gives $H(Q)=0$, including at inputs where the value of $d$ is zero. If $G(t_*)=cP$ for a nonzero integer $c$, specify $d_*=c$ and $T=t_*$. The resulting $Q$ is exactly $P$. Add a constant zero map.
\end{proof}

\paragraph{Application to the cone.}
Apply Proposition~\ref{upgrade} to the maps in Theorem~\ref{direction}. This proves the equality in Theorem~\ref{maincover} for $n\ge6$ without giving the stated parameter counts. The even case below applies \eqref{div} directly to just two polynomials.

\subsection{The even case via a common rotation}
Write $X=(x_i,y_i)_{i=1}^m$ and put
\[
 N_i=x_i^2-x_iy_i+y_i^2,\quad A=\sum_i x_iN_i,\quad B=\sum_i y_iN_i,
 \qquad H=A-2B,\quad F=A+B=C_{2m}(X).
\]
For two scalars $U,V$ let
\[
 L_{U,V}(X)_i=(Ux_i+Vy_i,\ (U+V)y_i-Vx_i).
\]
On each pair the norm is multiplied by $U^2+UV+V^2$, and the pair sum becomes $U(x_i+y_i)-V(x_i-2y_i)$. Thus
\begin{equation}\label{rotate}
 C_{2m}(L_{U,V}(X))=(U^2+UV+V^2)(UF-VH).
\end{equation}
In particular the quartic map
\begin{equation}\label{R}
 R(X)=L_{H,F}(X)
\end{equation}
always lands on $\cX_{2m}$. On a zero sum it gives $3AX$. For any nonzero target, arrange one unequal pair. If $A=0$, swapping that pair changes $A$ by $(y_i-x_i)N_i\ne 0$. Inverting the permutation gives a direction cover. Two matchings, the two alternating matchings of a cycle, suffice if one allows at most one internal swap. Indeed equality on all their edges would make the target constant.

For an exact cover one may also apply \eqref{div} just to $H,F$, writing $H=dU$, $F=dV$. Use $L_{U,V}$ directly. At the target take $d_*=3A$, giving $U=1,V=0$. Here $d(UF-VH)=0$ identically, and again we discard substitutions with $d$ identically zero. For example, $(-8,2,2,4,6,6)$ has $A=-432$ in the indicated order, so $d_*=-1296$.

\begin{rem}
Imposing $M=0$ on the output of a product map imposes an equation on its inputs. For example, $yz=u^2-2t^2-1$ has a finite cover, whereas on $y=0$ the Pell equation has infinitely many solutions and every polynomial family in $(u,t)$ is constant \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=4}{\S1.2, p.~4}]{gre}. For $C_n(X)=MN$ the existence of a product cover follows from \cite[Corollary~1.2]{gre}. Prescribing $M=N=0$ at one input does not make the cubic sum vanish identically.
\end{rem}

\section{Tangent maps and reversible secants}\label{moves}

Write $n=2m+1$ and use adjacent pairs followed by a singleton. Let $s_i(X)=X_{2i-1}+X_{2i}$ and $u_i(X)=X_{2i-1}-X_{2i}$. Put
\[
 B(P,A)=\sum_j P_j^2 A_j,\qquad q_P(b)=\sum_{i=1}^m s_i(P)b_i^2 .
\]
Hereafter $B$ with two arguments denotes this polarized expression. A point is in \emph{general position} if its entries are nonzero and pairwise distinct up to sign.

\begin{lem}\label{tangent}
A target $P\in\cX_n(\Q)$ is covered in direction if some pairing and some rational $b$ satisfy
\begin{equation}\label{iso}
 q_P(b)=0,\qquad \sum_i s_i(P)u_i(P)b_i\ne 0 .
\end{equation}
For $P$ in general position it suffices that $q_P$ be isotropic over $\Q$.
\end{lem}
\begin{proof}
Take as free integers $b_i$, the entries above the diagonal of a skew-symmetric matrix $K$, and $x_1,\dots,x_m,e$. Form
\[
 r=(b_i^2)_i,\quad s=Kr,\quad X=(x_1,s_1-x_1,\ldots,x_m,s_m-x_m,e),
 \quad V=(b_1,-b_1,\ldots,b_m,-b_m,0).
\]
Then $C_n(V)=B(V,X)=0$. Expansion gives the polynomial map
\begin{equation}\label{tanmap}
 G=3B(X,V)X-C_n(X)V,\qquad C_n(G)=0 .
\end{equation}
For the inverse take an integral representative of $P$ and a primitive integral $b$. Since $r$ is primitive, choose $w\in\Z^m$ with $w^tr=1$. For $s=s(P)$ take $K=sw^t-ws^t$. Then $Kr=s$, and $G$ is a nonzero multiple of $P$.

In general position $q_P$ is nonsingular and the linear functional in \eqref{iso} is nonzero. An isotropic nonsingular form has isotropic vectors spanning its space. Indeed, split off a hyperbolic plane with isotropic basis $e_1,e_2$. For each $v$ in the orthogonal complement one can choose $t$ so that $v+e_1+te_2$ is isotropic.
\end{proof}

For $A,P$ on the cone set
\begin{equation}\label{sec}
 D=B(A,P),\qquad h=B(P,A),\qquad T_A(P)=DP-hA .
\end{equation}
Direct expansion gives
\begin{equation}\label{inv}
 C_n(T_A(P))=0,\quad B(A,T_A(P))=D^2,\quad
 B(T_A(P),A)=-D^2h,\quad T_A(T_A(P))=D^3P .
\end{equation}
We use $D\ne0$ on the inverse side only. The map $T$ is homogeneous of degree two separately in the center and in the point. Thus rational centers and intermediate points can be scaled independently. If a target is moved in a bounded number of steps to a direction covered by \eqref{tanmap}, applying the same centers in reverse order to \eqref{tanmap} recovers the starting direction.

\paragraph{Allowed centers.}
Fix any one slot equal to zero. On the other $2m$ slots use $R$ in \eqref{R} with fresh parameters. This fixed formula is projectively dense in the even cone over any characteristic-zero field: on $F=0$ it returns $3AX$, and $A$ is nonzero, for example at $(1,-1,0,\ldots,0)$. The projective Fermat hypersurface is smooth and geometrically integral for $2m\ge4$. Over each of $\R$ and $\Q_p$ every nonzero point is a projective limit of these outputs. Indeed the nonvanishing locus of $A$ is locally dense by smoothness and the implicit function theorem: a polynomial that vanishes on a local open set vanishes on the irreducible variety. This argument works for any fixed pairing of the free slots. For a prescribed rational center, allowing different pairings and swaps also gives exact direction coverage as in Section~\ref{scale}.

\begin{lem}\label{prep}
For $n\ge 7$ odd, a target with no zero entries can be moved into general position in one step \eqref{sec} with $D\ne0$.
\end{lem}
\begin{proof}
Let the last slot of $A$ be zero. For each coordinate or sum or difference of two coordinates, denoted by $\lambda$, we must avoid
\[
 \lambda(P)D-h\lambda(A)=0.
\]
If $\lambda(P)\ne0$, this is a nonzero quadratic since $D$ has rank $2m$ and the product of linear forms has rank at most two. If $\lambda(P)=0$, both linear factors are nonzero on the coordinate space. None of these quadratics, or $D$, vanishes identically on the irreducible cubic. Projective density of $R$ and infinitude of $\Q$ give the assertion.
\end{proof}

A target with a zero entry is handled by inserting a zero into an even direction map. In general position we can always arrange two pair sums of opposite signs. When each sign occurs at least twice use two same-sign pairs. Otherwise the sole entry of its sign has greater absolute value than each other entry, so pair it with any other entry. All pair sums are nonzero. If $m\ge5$, the indefinite rational form $q_P$ is isotropic by Meyer's theorem \cite[p.~81]{meyer}. Lemma~\ref{tangent} proves Theorem~\ref{direction} for odd $n\ge11$.

\section{Permutations at the different places}\label{local}

We now take $n=7$ or $9$, so $m=3$ or $4$. We will need one rational point with local conditions at many places. The permutations used to obtain the local conditions need not agree.

\begin{lem}\label{loc}
After at most three further reversible steps we may suppose that $P$ is in general position and that at each finite place some pairing makes $q_P$ isotropic locally.
\end{lem}
\begin{proof}
Start with a primitive integral representative. The number of odd entries is even and at least two. If there are at least four, put $(1,-1)$ in one odd-even pair and another $(1,-1)$ in an odd-odd pair of a center $A$, with zeros elsewhere. Both $D,h$ are odd. Thus $T_A$ flips just those four parities and the number of odds drops by two. Fix a zero slot of this center and approximate its direction $2$-adically with $R$. We may keep general position and $D\ne0$: the forbidden polynomial equalities are proper by the proof of Lemma~\ref{prep} and cannot exhaust an open set of parameters. Choose rational parameters there. Primitive parity is unchanged under sufficiently close projective approximation. Repeating leaves two odds after at most three steps.

Their sum is zero modulo $8$ by the cube equation. Among the remaining at least five evens, if two sum to zero modulo $8$, pair those two separately with the odds. Otherwise residues $0$ and $4$ occur at most once each and $2,6$ cannot both occur. Four equal residues $2$ or $6$ sum to zero. If there are fewer than four of the frequent residue, we have $0,4$ and three copies of $2$ or of $6$; take $0,4$ and two copies. In both four-entry cases pair two evens with the odds and the remaining two together. The selected pair sums total zero modulo $8$ and include an odd coefficient. Put all selected variables equal to one except at one odd coefficient, and put unselected variables equal to zero. The missing square must be a unit congruent to $1$ modulo $8$, as desired.

At an odd prime $p$, at least two entries are units. If exactly two are units, say $u,v$, then $(-u/v)^3=1$ in $\F_p$. Thus $-u/v$ is a square in $\F_p^\times$. Pair each with a nonunit and lift the resulting binary zero. With at least three units and at least three nonunits, make three unit-nonunit pairs. With two nonunits make two such pairs and choose a unit sum among at least three remaining units. With one nonunit make one such pair and choose two unit sums among at least five remaining units. With none, choose three unit sums successively. These choices work since three units in odd characteristic cannot all be pairwise opposite. A diagonal ternary form with unit coefficients has a nontrivial zero modulo $p$: set the third coordinate to one and intersect two sets of size $(p+1)/2$. It lifts by Hensel's lemma \cite[Lemma~9.15]{cft48}.
\end{proof}

\subsection{One parameter space for all permutations}

Use $n-1$ successive passes through the adjacent transpositions $(1,2),\ldots,(n-1,n)$, each position permitting either a swap or the identity. This realizes every permutation by the usual left-to-right bubble sort applied to a suitable labeling. Realize each position by one secant \eqref{sec}. Fix its zero slot away from the two relevant entries and use $R$ on the remaining slots. A sparse center with entries $1,-1$ performs the swap up to the nonzero pair sum. To stay put, pair the free slots and take opposite entries $(b_i,-b_i)$ on them. We require
\[
 \sum_i(P_{r_i}^2-P_{t_i}^2)b_i=0,\qquad
 \sum_i(P_{r_i}+P_{t_i}) b_i^2\ne0.
\]
The second form has rank $m$, so its zero set cannot contain the hyperplane of dimension $m-1>m/2$ in the first condition. Thus there is a rational center. Intermediate points stay in general position for these exact choices.

Append a final step with last slot zero and $R$ using the standard pairs. It too can approximate the identity. In each completion the entire list can approximate any desired permutation, with all $D\ne0$, by the local density of $R$. The following conditions are open there. We impose general position, reversibility, signs at the real place and, when needed, isotropy for diagonal forms with nonzero coefficients. For the last assertion, sufficiently small perturbations preserve the square class of every coefficient. All these local choices use identical polynomial expressions with different parameter values.

\section{Avoiding simultaneous prime divisors}\label{avoid}

For nine variables we seek four pair sums with at least three units outside a finite set. For seven, write $(a,b,c)=(s_1,s_2,s_3)$ and $z=X_7$. We will use
\begin{equation}\label{J}
 J=a^3+b^3+c^3+4z^3,\qquad
 -J/3=a u_1^2+b u_2^2+c u_3^2
\end{equation}
on the cone. The use of $J$ is specific to seven variables.

\begin{lem}\label{gcd}
In the parameter space of the preceding subsection remove the polynomial gcd of the coordinates just \emph{before} the final step. Apply the final step to this reduced vector, denoting its output by $Y$. Then the $s_i(Y)$ are pairwise relatively prime in the rational polynomial ring. For $n=7$ each is also relatively prime to $J(Y)$.
\end{lem}
\begin{proof}
Write the reduced vector as $P=P(t)$, and let the last center be $A=(R(x),0)$ with independent parameters $x$. Write $p_i=s_i(P)$, $W_i=s_i(A)$ and
\[
 f_i=s_i(Y)=p_iD-hW_i,\qquad Y_n=P_nD .
\]
The reduced $P$ is generically in general position, since the earlier steps can approximate the identity. The reduction preserves homogeneity, and the removed factor is nonzero wherever the unreduced vector is nonzero.

\smallskip
\noindent\emph{Factors depending only on $t$.}
Reduce modulo any irreducible polynomial in $t$ and pass to the fraction field. The reduced $P$ is still nonzero. Its first $2m$ entries cannot all vanish by the cube equation. If $f_i$ vanished identically, density of $R$ would force the quadratic $p_iD-hW_i$ to vanish on the entire even cone, hence on the ambient space by degree. Coefficients of mixed terms of $hW_i$ involving a slot outside pair $i$ force all those entries among the first $2m$ to vanish. For the remaining pair $(r,s)$ of $P$, coefficients within that pair force $rs=0$ and $r^2+s^2=0$. This is impossible. Thus no $f_i$ has such a factor.

\smallskip
\noindent\emph{The free center on the cubic.}
Work over an algebraic closure of $\Q(t)$ and regard the first $2m$ entries of $A$ as free on $\cX_{2m}$, of dimension $2m-1$. We show that $f_i=f_j=0$ for $i\ne j$, or $f_i=J(Y)=0$ in seven variables, defines a set of dimension at most $2m-3$. Where $h=0$ we need $D=0$. Every hyperplane section of this even cone is geometrically integral. Indeed the singular points of the projective section satisfy $(A_k^2)_k$ proportional to the hyperplane normal, giving only finitely many possibilities. Two positive-degree components of a hypersurface in $\PP^{2m-2}$ would meet in dimension at least $2m-4$, and a repeated component would also contradict finiteness. The restriction of $D$ to $h=0$ has rank at least $2m-2$, so it cannot vanish on that cubic section. This proves the bound there.

Where $h\ne0$ and $f_i=0$, substitute $D=hW_i/p_i$. For $f_j=0$ the additional equation is
\[
 p_j W_i-p_i W_j=0.
\]
For $J(Y)=0$ in seven variables it is
\begin{equation}\label{WC}
 \sum_{j\ne i}(p_j W_i-p_i W_j)^3+4(P_n W_i)^3=0 .
\end{equation}
In \eqref{WC} the three linear forms $p_jW_i-p_iW_j$ ($j\ne i$) and $P_nW_i$ are independent. Thus the equation defines a cone over a smooth plane cubic. In either case $W$ lies on an irreducible hypersurface of dimension $m-1$ whose general point has all entries nonzero and is not proportional to $(p_j)_j$.

For fixed $W$ write $v_j=A_{2j-1}-A_{2j}$. The even cone equation is
\[
 \sum_j W_j^3+3\sum_j W_j v_j^2=0.
\]
For general $W$ on the indicated hypersurface this is an irreducible quadratic in $v$ by rank $m\ge3$. The degree-two part in $v$ of $f_i$ is $(p_i/4)\sum_j p_j v_j^2$, not proportional to the preceding one. The common fiber has dimension at most $m-2$. Over any exceptional nonzero $W$ the cone equation alone gives dimension at most $m-1$, and over $W=0$ the bound is $m$. All give total dimension at most $2m-3$.

\smallskip
\noindent\emph{Pullback through the quartic map.}
It remains to check that substituting $A=(R(x),0)$ creates no divisorial common zeros. For each input pair $(x_j,y_j)$ of $R$ put
\[
 Z_j=\tfrac12(x_j+y_j+\sqrt{-3}(x_j-y_j)),\qquad
 W'_j=\tfrac12(x_j+y_j-\sqrt{-3}(x_j-y_j)).
\]
Here $W'$ is independent of the notation $W$ for the center sums. We have $Z_jW'_j=N_j$ and $Z_j+W'_j=x_j+y_j$. With
\[
 \sigma=\sum Z_j(W'_j)^2,\qquad \tau=\sum Z_j^2 W'_j
\]
the two output rows in the same split coordinates are
\begin{equation}\label{split}
 \big(\sqrt{-3}\,\sigma Z,\ -\sqrt{-3}\,\tau W'\big).
\end{equation}
Indeed $L_{A-2B,A+B}$ in the notation of \eqref{R} multiplies the first split coordinate by $\sqrt{-3}\sum W'_jN_j$ and the second by $-\sqrt{-3}\sum Z_jN_j$.

On $\sigma\tau\ne0$ each nonempty fiber has dimension one. Inputs giving the same output can only scale the two rows by $\lambda,\mu$, and the exact condition is $(\lambda\mu)^2=1$. The inverse images of the sets just bounded thus have dimension at most $2m-2$ in $2m$ variables.

The polynomials $\sigma,\tau$ are distinct irreducibles, each a primitive linear form in one row over the polynomial ring in the other. On $\sigma=0$, $\tau\ne0$, the output is projectively dense in the plane with only the second row nonzero. Indeed for general $W'$ the linear equation in $Z$ defining $\sigma=0$ does not annihilate the rank-$m$ quadratic $\tau$. On that plane each pair of center entries has a fixed ratio equal to the negative of a nontrivial cube root of unity. Its square is nonreal, so $D$ restricts to a diagonal form of rank $m$: two nonzero coordinates of $P$ in $\Q(t)$ cannot cancel with this ratio squared. Hence $p_i D-hW_i$ does not vanish identically there, since the second term has rank at most two. The other plane works in the same way. This proves the claimed coprimalities.
\end{proof}

\begin{lem}\label{line}
Let $f_1,\ldots,f_k$ be nonconstant homogeneous integer polynomials in the same parameters, pairwise coprime over $\Q$. Suppose a nonempty open set of parameters is specified at the real place and at each prime, invariant under common nonzero scaling. Fix a finite set $S_0$ of primes. One can choose an integer tuple satisfying the real condition and those at a finite set $S\supseteq S_0$ such that outside $S$ at most one value $f_j$ is divisible by any given prime. We may require all the values to be nonzero.
\end{lem}
\begin{proof}
Choose an integral direction $v$ in the real open set with $\prod_i f_i(v)\ne0$, using rational density and scaling. Include in $S$ the primes in $S_0$, those at most $\sum_i\deg f_i$ and those dividing $\prod_i f_i(v)$. At each $p\in S$ choose integral local parameters in the indicated open set by scaling, and retain a sufficiently small congruence class. The Chinese remainder theorem gives a translate of a full lattice.

Choose a base point $u$ in that translate so that the univariate polynomials $f_i(u+Tv)$ have pairwise nonzero resultants. In $N$ parameters each pair of original zero sets meets in dimension at most $N-2$ over $\C$. Translating their intersection along the line spanned by $v$ gives a set with closure of dimension at most $N-1$. The lattice translate is Zariski dense, so all these closed sets can be avoided simultaneously.

Outside $S$ only primes dividing one of these nonzero integer resultants need attention. At each such prime the leading coefficients $f_i(v)$ are units and the sum of degrees is less than $p$. Choose a residue of $T$ avoiding all roots. Require $T$ to be zero modulo the chosen prime powers in $S$. The Chinese remainder theorem gives arbitrarily large positive $T$ meeting all requirements, and the real projective direction tends to $v$.
\end{proof}

In applying Lemma~\ref{line}, the polynomials are those of Lemma~\ref{gcd}, with a common fixed denominator of the vector cleared first. The reduced prefix and final center give an integral vector $Y$ at the chosen parameters. It represents the same direction as the raw sequence, since the removed factor is nonzero on the required open sets. Only the raw sequence is used for the forward maps. We include general position of the successive points and all $D\ne0$ among the local conditions. Homogeneity follows from \eqref{R}, \eqref{sec} and homogeneity of the polynomial gcd. Each $f_i$ has degree eight in the final parameters and $J(Y)$ has degree twenty-four there. None is identically zero by Lemma~\ref{gcd}.

\paragraph{Nine variables.}
Apply Lemma~\ref{line} to the four pair sums with $2\in S_0$. At every finite place impose isotropy of the adjacent-pair form and over $\R$ impose both signs. The local open sets exist by Lemma~\ref{loc} and the permutation construction. For every remaining prime at least three coefficients are units, so the ternary argument of Lemma~\ref{loc} applies. Hasse--Minkowski \cite[Theorem~6.1]{sch} gives a rational zero other than the origin. Lemma~\ref{tangent} and the reversed secants finish the nine-variable case.

\section{Seven variables and two norm conditions}\label{seven}

Three pair sums leave only two guaranteed units at a new prime. A binary form on those units can be anisotropic. We use a change of pairing and an additional rational point on a quadric.

\subsection{A simultaneous norm lemma}

We spell out the consequence of the Ch\^atelet surface theorem needed here. For a quadratic field $E=\Q(\sqrt{\delta})$, say that a nonzero element of $\Q_v$ is a local norm if it is the norm of an invertible element of $E\otimes\Q_v$, including the split case.

\begin{lem}\label{norm}
Let $g\in\Q[T]$ be an irreducible quadratic and $l\in\Q[T]$ a nonconstant linear polynomial. Suppose that for each place $v$ of $\Q$ there is $t_v\in\Q_v$ for which $g(t_v)$ and $l(t_v)$ are both nonzero local norms from $E$. Then there exists $t\in\Q$ for which both values are nonzero norms from $E$.
\end{lem}
\begin{proof}
On a smooth projective Ch\^atelet surface with affine equation
\[
 y^2-\delta z^2=g(T)l(T)
\]
take local points over $t_v$ by multiplying the two given norms. The cubic is separable with one linear and one irreducible quadratic factor. Rational points are dense in the Brauer--Manin set \cite{ct1,ct2}. For this result and the Brauer group calculation see \cite[introduction and Proposition~3.1 with generators]{nr}. Modulo constants the group is trivial if $g$ splits over $E$. Otherwise it is generated by $(\delta,g(T))$. Making $g$ monic changes the class only by a constant. Since $g(t_v)$ is a norm, this representative evaluates to zero at each chosen point. Constant classes sum to zero by reciprocity. Thus the chosen adelic point is in the Brauer--Manin set.

Choose a finite set of places containing infinity, $2$, the ramified primes, and all primes at which the coefficients are not integral, a leading coefficient is not a unit or the resultant is not a unit. Approximate the selected points there by a rational point in the displayed affine open with both factors nonzero. At these places both factors remain norms by openness. Elsewhere ignore split primes. At an unramified inert prime the norm condition is even valuation. If $t$ is integral there, at most one of the two values can have positive valuation. If $v_p(t)<0$, then $v_p(g(t))=2v_p(t)$. In either case the norm of the product forces both valuations to be even. Each value is now a global norm by applying \cite[Theorem~6.1]{sch} to its norm conic.
\end{proof}

\subsection{Preparing the target}

After Lemma~\ref{loc}, if some pairing already gives an isotropic ternary form over $\Q$, Lemma~\ref{tangent} finishes. Otherwise arrange mixed signs at the real place. For that pairing $J\ne0$, since the three differences would give an isotropic vector if $J=0$. Permute the pairs to make the third coefficient $c$ have sign opposite to $-J/3$.

Apply Lemma~\ref{line} to $a,b,c,J$ of Lemma~\ref{gcd}, taking all primes at most $23$ in $S_0$. For the real open set use the mixed signs just obtained and the strict inequality $(-J/3)/c<0$. At each prime prescribe local isotropy for the \emph{alternative} pairs
\[
 (1,2),\quad(3,4),\quad(6,7),\qquad \text{singleton }5 .
\]
This is possible by Lemma~\ref{loc} followed by a suitable permutation at that prime. The two types of open conditions are imposed at different places. Let $P$ now denote the resulting integral representative. Write
\[
 a=s_1(P),\quad b=s_2(P),\quad c=s_3(P),\quad z=P_7,\qquad
 k=-J(P)/3,\quad d=c+2z .
\]
Thus $k$ is integral by \eqref{J}, $k/c<0$, and for $p\notin S$ at most one of $a,b,c,k$ is divisible by $p$. The vector remains in general position.

\subsection{Changing the third difference}

Keep $a,b,c,z$ fixed and replace the differences by $(u,v,t)$. By \eqref{J} a new rational point of the cubic requires
\begin{equation}\label{old}
 au^2+bv^2=k-ct^2 .
\end{equation}
Its alternative last pair has sum $(d-t)/2$. A zero for the form of the alternative pairing, with last variable $1$, requires
\begin{equation}\label{new}
 ar^2+bs^2=(t-d)/2 .
\end{equation}
If $-b/a$ is a rational square, the original form is already isotropic. Otherwise set $\delta=-b/a$ and $E=\Q(\sqrt{\delta})$. Equations \eqref{old} and \eqref{new} seek the two norms
\[
 g(t)=(k-ct^2)/a,\qquad l(t)=(t-d)/(2a).
\]
The quadratic is irreducible because $k/c<0$, and the two polynomials have no common root.

\begin{lem}\label{alllocal}
At every place there is a common $t$ giving two nonzero local norms.
\end{lem}
\begin{proof}
At a prime in $S$ take the actual difference $t=P_5-P_6$. Equation \eqref{old} holds with the original differences. Its right side is nonzero since $k/c<0$ and $t$ is rational. Equation \eqref{new} follows from local isotropy of the alternative nonsingular ternary form: its isotropic vectors span, so one has nonzero last entry. The right side is nonzero by general position. At the real place opposite signs of $a,b$ allow arbitrary nonzero right sides. If $a,b$ have the same sign, $-c$ has that sign by the mixed-sign condition. Take $t$ large in absolute value of the appropriate sign.

Let $p\notin S$. If $a,b$ are units, choose $t$ modulo $p$ avoiding the roots of $k-ct^2$ and $t-d$. The former polynomial is nonzero modulo $p$ by the condition on $c,k$. A binary form with unit coefficients represents all units over $\Q_p$ by the finite-field norm map and lifting, or by splitting.

Otherwise interchange $a,b$ if necessary in \eqref{old}--\eqref{new} so that $p\mid a$ and $b,c,k$ are units. Work first over $\F_p$, setting $u=r=0$. We need
\begin{equation}\label{ell}
 t=d+2bs^2,\qquad b v^2=k-c(d+2bs^2)^2,\qquad sv\ne0 .
\end{equation}
If $k\ne cd^2$ in the residue field, the quartic on the right is square-free, by differentiation and $k\ne0$. Its smooth projective double cover of the line has genus one. The Hasse--Weil bound \cite[Theorem~3.12]{stoll54} gives at least $p+1-2\sqrt p$ points. At most two lie at infinity, two over $s=0$, and four over $v=0$. Since $p>23$, a suitable point remains. If $k=cd^2$, then $d\ne0$ and division by $bs^2$ gives
\[
 (v/s)^2=-4c(d+bs^2).
\]
Since $d$ is nonzero in the residue field, this smooth projective conic has $p+1$ points and at most six are lost at infinity or with either affine coordinate zero. In either case lift $s$ arbitrarily, set $t=d+2bs^2$ exactly and lift $v$ by Hensel's lemma. Both right sides are units. The interchange did not change the binary form up to exchanging its variables.
\end{proof}

Lemma~\ref{norm} now gives rational $t$ and solutions of both \eqref{old} and \eqref{new}. Form $Q$ with these new differences, the same three pair sums and singleton $z$. Its alternative pairing has nonzero coefficients and is isotropic by \eqref{new}. The linear functional of \eqref{iso} is nonzero, since \eqref{old} has nonzero right side and the first two pairs did not change their sums. Thus the spanning argument of Lemma~\ref{tangent} applies even if $Q$ is no longer in general position.

\paragraph{Returning to the target.}
If the original three-coefficient form at the prepared $P$ is isotropic, finish there. Otherwise, for $P\ne Q$ put $A=P-Q$. Its three pairs are opposite and its singleton is zero, so all such centers are covered by a linear map. Now
\[
 D=B(A,P)=\tfrac14 q_P\big((u_i(P)-u_i(Q))_{i=1}^3\big)\ne0
\]
by anisotropy. From $C_7(P-A)=0$ we have $B(P,A)=D$, hence $T_A(P)=DQ$. Apply \eqref{inv} in reverse. If $P=Q$ omit this step. This proves the seven-variable direction assertion.

\clearpage
\section{Finiteness and the limit of the tangent argument}\label{dirend}

For seven and nine variables the maximum number of secants used is bounded by
\[
 1+3+(n-1)^2+1+\mathbf 1_{\{n=7\}} .
\]
The terms account for general position, the parity adjustment, the permutation positions, the final center and the possible difference change. Each step in the forward construction uses a center from \eqref{R} with one zero, or the final opposite-pair linear family. The number of steps, the slots and the permutations can all be selected from finite lists. The forward maps start with \eqref{tanmap} and apply the reverse list of secants. Choices of primes, polynomial gcds and rational approximations are confined to the inverse proof. Rational input directions for the centers can be realized using integral parameters by homogeneity of \eqref{R}. Formula \eqref{inv} preserves nonzero proportionality. This proves Theorem~\ref{direction}. Proposition~\ref{upgrade} now gives exact coverage via \eqref{div}.

\paragraph{An anisotropic pairing in seven variables.}
Take $P=(2,-7,-5,-9,-3,6,10)$. Then $(a,b,c)=(-5,-14,3)$, $k=-386$ and $d=23$. The first ternary form is anisotropic over $\Q_3$: reduction modulo $3$ forces the first two coordinates to vanish modulo $3$, and then the third does too. In \eqref{old}--\eqref{new} take
\[
 (u,v,t)=(9,2,-5),\qquad (r,s)=(0,1).
\]
The two right sides are $-461$ and $-14$. This gives $Q=(2,-7,-6,-8,-1,4,10)$ and $B(P-Q,P)=-2$. The alternative pair sums $(-5,-14,14)$ admit $(0,1,1)$ with nonzero linear functional $-112$. Thus the change of differences can remove a genuine local obstruction for a chosen pairing.

\paragraph{A small nine-variable example.}
For $P=(1,1,1,1,1,1,1,1,-2)$ the first four adjacent sums are positive. With $A=(1,1,-1,0,0,0,0,0,-1)$ one obtains $D=1$, $h=-3$ and
\[
 T_A(P)=(4,4,-2,1,1,1,1,1,-5).
\]
Reorder this as $(-5,1,4,-2,1,1,4,1,1)$. The pair sums $(-4,2,2,5)$ admit $b=(1,1,1,0)$. Equation \eqref{tanmap} returns $108$ times the reordered point. Undoing the permutation and applying $T_A$ gives $11664P$.

\paragraph{Five variables.}
With two pairs the tangent criterion in general position requires $-s_1/s_2$ to be a rational square. The local-permutation argument above also uses a hyperplane of dimension $m-1>m/2$, which fails at $m=2$. After varying one of the two differences, only one square remains on the left in the analogue of \eqref{old}. Section~\ref{fivecover} handles the five-cube problem \cite[\S3, (12)]{survey} by a different pairing and a norm condition.

\clearpage
\section{A direct integral formula from twelve variables on}\label{direct}

This section proves Theorem~\ref{directthm} independently of \eqref{div}. The reader needs only the identities \eqref{R}, \eqref{tanmap}, \eqref{sec} and \eqref{inv} from the preceding sections. Write $C=C_n$ in the ambient space, using the appropriate dimension on each block.

\subsection{The formula and its inverse certificate}

For each $k\ge4$ use the polynomial $Z_k$ specified in Section~\ref{blocks} below. A block of length $k$ contributes $tZ_k$, and a block of length two contributes $(t,-t)$. Every occurrence uses fresh integer parameters, including $t$. Put $r=n-8$. Form three vectors by concatenating blocks of the following lengths.
\[
\begin{array}{c|c|l}
 \text{vector}&\text{block lengths}&\text{change in the partition}\\ \hline
 A&(4,4,r)&\text{initial}\\
 A'&(2,2,4,r)&\text{split the first four}\\
 V&(2,2,2,2,r)&\text{split the next four}
\end{array}
\]
Allow all coordinate orders and all internal orders of the indicated blocks. Place the outputs back in the common original coordinates. Let $K$ be an arbitrary skew-symmetric $n\times n$ matrix with independent upper entries. With $z$ denoting the list of all parameters so far, set
\begin{equation}\label{raw}
 \boxed{\begin{aligned}
 R_V&=(V_i^2)_{i=1}^n,\qquad X=K R_V,\\
 G&=3B(X,V)X-C(X)V,\\
 F(z)&=T_A\big(T_{A'}(G)\big).
 \end{aligned}}
\end{equation}
Indeed $C(A)=C(A')=C(V)=0$ and $B(V,X)=R_V^t K R_V=0$. Consequently $C(F)=0$ identically.

The constants $L_1,L_2,c_*$ defined below by terminating residue computations depend only on $n$. Take integers
\[
 1\le |D_1|\le42L_1^2,\qquad 1\le D_2\le L_2^2,\qquad
 1\le |c|\le c_*,\qquad e>0,\quad e\mid c .
\]
For each such choice put $M=(3e^6c)^4 D_2^6 |D_1|^3$. List all constant tuples $b$ in $[-M/2,M/2)$ componentwise for which $F(b)\equiv0\bmod M$. This is an operation on the finite index set. The final maps, with independent integer inputs $g,u$, are
\begin{equation}\label{final}
 \boxed{\quad g\left(\frac{F(b)}{M}+\Delta_M F(b;u)\right).\quad}
\end{equation}
To compute $\Delta_M$, start each variable at $(b_i,u_i)$, and each integer constant $a$ at $(a,0)$. Add and subtract componentwise, and multiply by
\[
 (a,s)(b,t)=(ab,at+bs+Mst).
\]
Read the second components at the outputs. The pairs encode $a+Ms$, so \eqref{final} equals $g F(b+Mu)/M$. The only quotient in the displayed formula is a precomputed integer vector. This proves polynomiality over $\Z$ and soundness even when parameters vanish. Include also zero and the maps putting $a,-a$ in any two slots and zero elsewhere.

For completeness let $P$ be a primitive zero sum of support at least three. We will arrange
\begin{equation}\label{cert}
 \begin{aligned}
 D_1&=B(A,P),&Y&=T_A(P),\\
 D_2&=B(A',Y),&Y'&=T_{A'}(Y),\\
 0&=B(V,Y'),& c&=B(Y',V)
 \end{aligned}
\end{equation}
within the stated bounds. Put $e=\gcd_i|V_i|$, so $e\mid c$, and take $w^tR_V=e^2$ by B\'ezout. For $K=Y'w^t-w(Y')^t$ we get $X=e^2Y'$ and $B(X,V)=e^4c$. Thus $G=3e^6cY'$. Applying \eqref{inv} twice gives
\begin{equation}\label{mult}
 F(z)=(3e^6c)^4D_2^6D_1^3 P.
\end{equation}
Take $b$ the specified residue of $z$, $u=(z-b)/M$, and $g$ the content of the original target times the sign of $D_1$. This recovers the original ordered point. For a terminating inverse one may enumerate integral parameters of the three centers in increasing simultaneous height, testing \eqref{cert} and the bounds, over the finitely many orders. No bound on the time of this procedure is intended.

\subsection{Block polynomials}\label{blocks}

For even $k$ take \eqref{R} as written. For odd $k=2m+1$ take the polynomial of Lemma~\ref{tangent}, with its displayed free inputs, followed by the following fixed sequence. The only overall scalar per block is the multiplier in Section~8.1. Repeat the list $1,\ldots,k-1$ exactly $k$ times. At index $i$ use a secant with center $(a,-a,b,-b)$ in slots $i,i+1$ and the two smallest remaining slots, zero elsewhere. Use fresh $a,b$ at every step. These maps are weighted homogeneous with positive weights. At the odd starting map use weight one for the $b_i$ and the skew matrix, and three for the $x_i$ and the singleton. All further new parameters have weight one. An ordinary total degree bound $d_k$ is 5 for even $k$. For odd $k$ start with 10, apply $d\mapsto 2d+2$ once per step and add one at the end. Set
\[
 d=\max(d_4,d_r),\qquad p_0=1000(n+d+1)^4 .
\]

\begin{lem}\label{blockproperties}
Over an algebraically closed field of characteristic zero or greater than three, $Z_k$ is dominant on the cubic cone. Over $\R$ or $\Q_p$ its directions approximate every nonzero vector supported on two disjoint opposite pairs, in arbitrary slots.
\end{lem}
\begin{proof}
The cone is geometrically integral, with smooth projective base. For even $k$, $R$ on it is multiplication by a generically nonzero scalar. The local assertion follows by perturbation on the smooth locus. At a general point of the odd cone write $s_i=x_i+y_i$ and $l_i=x_i^2-y_i^2$. The null vectors of $\sum s_i b_i^2$ span, including in dimension two over the algebraic closure. Choose one with $l\cdot b\ne0$. The skew matrix in Lemma~\ref{tangent} realizes $s$ by its inverse construction over the field, so the point occurs up to a nonzero factor. For the local assertion the initial four slots may realize $(a,b,-a,-b)$ up to scale. Use $(1,1,0,\ldots)$ for the vector of auxiliary coefficients, skew entry $K_{12}=a+b$, all other upper entries zero, and the indicated first coordinates of the pairs. Then $V$ begins with $(1,-1,1,-1)$ and the linear functional is $2(a^2-b^2)$, generically nonzero.

Each step can preserve direction or transpose the first two indicated entries. Write $u,v$ for the two sums and $p_1,p_2$ for their differences. Center coefficients $(1,0)$ implement the swap up to factor $u$. Choosing $(vp_2,-up_1)$ gives $h=0$ and $D=uv(up_1^2+vp_2^2)$. These factors are generically nonzero, since the cubic in parentheses has mixed terms and is no multiple of the defining cubic. The fixed sequence permits every permutation by adjacent swaps and skips. Perturb the initial parameters to avoid the finitely many exceptional polynomials for the desired permutation. This proves both assertions. Positive weights allow clearing local denominators without changing direction, and over the algebraic closure allow arbitrary rescaling of nonzero values.
\end{proof}

\begin{lem}\label{classes}
Let $k\in\{4,r\}$ and $p>p_0$. If $E\in\F_p^k$ has at least two nonzero entries, $Q_E(Z_k)=\sum E_i Z_{k,i}^2$ attains either prescribed nonzero square class. One may simultaneously avoid the zero sets of nonzero polynomials in the input parameters of total combined degree at most $25d$.
\end{lem}
\begin{proof}
Work first over $\overline{\F}_p$. The coordinate ring of the cubic cone is normal by Serre's criterion \cite[Tags 00SB and 031S]{stacks}, since it is a hypersurface smooth off the vertex. A square root of $Q_E$ in its fraction field would be integral and hence in the ring. Comparing degrees makes it linear. The rank is at least two and there are no quadratic relations on the cone. This excludes such a root. In the even case restricting the input to the cone proves the nonsquareness of the composite immediately.

In the odd case use the generic point of the cone with function field $L$. For $m\ge3$ take the generic point of the geometrically integral quadric $\sum s_i b_i^2=0$ over $L$. Its function field adds no algebraic constants. For $m=2$ it suffices to adjoin $\sqrt{-s_1/s_2}$. Each $s_i=0$ on the five-variable cone gives a distinct reduced prime divisor, since after cancellation the remaining ternary cubic is geometrically integral. On at least one of these divisors $Q_E$ does not vanish identically. Indeed vanishing on $s_1=0$ forces $E_1+E_2=0$ and all remaining coefficients zero. At the selected divisor $Q_E/(-s_1/s_2)$ has odd order. Thus $Q_E$ stays nonsquare also in this quadratic extension. Substituting the skew matrix of Lemma~\ref{tangent} now realizes the generic point times a nonzero scalar over the respective field. A polynomial square after composition would contradict what was just proved. Specializing the subsequent steps to preserve direction gives the same conclusion for $Z_k$.

Let $h\le 2d$ be the degree of the composite. Choose an $\F_p$-direction where its leading form is nonzero, and use this as first axis. Each geometric irreducible factor has constant leading coefficient in the first variable and full degree in that variable. The product of the distinct factors has nonzero discriminant in this variable, of degree at most $2h^2$ in the others, since $h<p$. Avoid this discriminant and one nonzero coefficient for each extra polynomial. The sum of degrees is less than $p$, so the finite grid suffices, also for coefficients in the algebraic closure. The resulting univariate polynomial has a root of odd multiplicity. By the Weil bound for the quadratic character \cite[Theorem~4]{weil}, each nonzero square class occurs at least $(p-h-h\sqrt p)/2>25d$ times. This suffices.
\end{proof}

\subsection{Two approximation facts}\label{arith}

We use integral points on $q(t)=D$, where $q$ is a nondegenerate indefinite integral form and $D\ne0$. Suppose integral solutions exist in every $\Z_p$. Then integral points approximate the given local points at any finite set of finite places in either of the following cases.
\begin{enumerate}
\item The rank is at least four.
\item The rank is three and $-D\det(q)<0$.
\end{enumerate}
\phantomsection\label{approxref}In rank at least four, $q$ is isotropic over $\R$, so \cite[Proposition~3.2]{cx2} gives strong approximation off infinity. Rational affine changes of coordinates are allowed provided the original local integral lattice conditions are retained at the finitely many exceptional primes. Away from them the models agree.

For the second case apply \cite[Theorem~6.3(iii) and the ensuing computational recipes]{cx1} with $m=3$, $n=1$, $f=q$, $g=\langle D\rangle$. Local points give a rational base point. The quadratic extension defined by $-D\det(q)$ is imaginary, so the real norm quotient has two signs. The identity and a product of reflections in a positive and a negative vector have opposite spinor norm signs in $\mathrm{SO}(q)(\R)$. Applying these transformations to the base point realizes both real values of the local map in part (iii) of that theorem. Choose the real point to cancel the sum of the finite invariants. Since $q$ is isotropic at the real place, the asserted approximation follows. For a description by a quaternion algebra see \cite[Proposition~4.1]{cx2}.

One can also avoid finitely many proper closed subsets by imposing an open condition at an auxiliary prime. A smooth local open ball on a geometrically integral quadric is Zariski dense by the implicit function theorem. In particular, finitely many nonconstant integer coordinates may all be made arbitrarily large in absolute value by excluding finitely many levels. We will also use that a nondegenerate quaternary form over $\Q_p$ represents any nonzero value. Diagonalize and replace the coefficients by rational numbers of the same local square classes, choosing their real signs to make the form indefinite by weak approximation. Replace the value likewise. Use the rational point assertion of \hyperref[approxref]{Proposition~3.2} cited above. In particular every nondegenerate five-variable form over $\Q_p$ is isotropic.

\subsection{The first secant and the constant \texorpdfstring{$L_1$}{L1}}

Let $\mathcal L$ consist of the coordinate forms and all sums and differences of two distinct coordinates. For a partition with directions $U_j$, input blocks $P_j$ and center $A=(t_jU_j)_j$, write
\[
 a_j=B(U_j,P_j),\quad l_j=B(P_j,U_j),\qquad
 D=\sum a_jt_j^2,\quad h=\sum l_j t_j,\qquad Y=DP-hA.
\]
Initially there are three blocks, each containing a nonzero coordinate. At both 3 and 7 distribute the units among as many distinct blocks as possible, up to three. For each prime there are at least two units since $P$ is primitive and $C(P)=0$. Choose up to three unit representatives for each prime. Assign their intersection to distinct blocks, and then extend each assignment to be injective. If both sets have size two and their union has at least three elements, the assignment can use all three blocks. Otherwise use an extra nonzero coordinate if needed. The capacities, all at least four, allow the remaining entries to be filled arbitrarily.

For $f\in\mathcal L$, the polynomial
\begin{equation}\label{test}
 B(A,P)f(P)-B(P,A)f(A)
\end{equation}
is nonzero whenever at least two entries of $P$ are nonzero. If one is outside the support of $f$, use a mixed term. Otherwise $P$ is supported on the two indicated slots, and a square coefficient is $\pm P_iP_j$. The product of the three cubic cones has no relations of degree at most two. Hence by Lemma~\ref{blockproperties} the assertion persists after substitution of the block maps.

\paragraph{Finite prescription at $p\le p_0$.}
Let $\mathcal D=\{\pm1,\pm2,\pm3,\pm6\}$ and $\mathcal D_1=\mathcal D\cup(-7)\mathcal D$. Define $E_p$ as the first $E\ge1$ passing the following finite test. Work modulo $p^{E+4}$. For every vector $P$ nonzero modulo $p$ with $C(P)=0\bmod p$, imposing also the stated unit distribution at $p=3,7$ for that prime, enumerate block inputs and $t$. Require a choice for which $D,h$ and every $f(Y)$ have valuations at most $E$. At odd primes require this separately with $D$ in each square class represented by $\mathcal D_1$ in $\Q_p^\times$. At 2 accept any one class. The precision suffices to read the valuation parity and the unit class, modulo 8 at 2.

To see termination, first fix admissible $p$-adic $P$. At an odd prime any block nonzero modulo $p$ has a pair of unit sum, by considering three slots. At 3 and 7, three active blocks give three unit coefficients from opposite pairs in the center. A nondegenerate ternary form over the residue field is isotropic, and a nonsingular zero lifts to give a hyperbolic plane over $\Q_p$. With only two units $x,y$ in $P$, use a zero residue as partner for each. Then $(-x/y)^3=1\bmod p$, so $-x/y$ is a square and the binary form splits. This handles all required square classes at these primes.

At other odd primes we need only unit classes. If two blocks are active use one unit pair sum in each. If only one block is active it contains at least two units and has two disjoint pairs of unit sum. Indeed otherwise the edges of nonzero sum are pairwise intersecting, hence a star or a triangle. A star forces all entries off its center to vanish. For a triangle every outside entry is opposite to each of the three equal nonzero entries, and there can be only one outside entry. This contradicts $2x^3=0\bmod p$. A binary unit form represents any nonzero residue by intersecting two translates of scaled square sets, each of size $(p+1)/2$. Nonzero residues lift by Hensel's lemma. Both pairs within a single block are allowed in Lemma~\ref{blockproperties}.

At 2 it suffices to make $D$ nonzero. The eight classes are represented by $\mathcal D$, and multiplication by $-7$ changes sign while preserving the local class. In all cases approximate the required directions by the block maps, absorbing individual factors in the $t_j$ and clearing their denominators by a common scaling. Perturb the parameters in the resulting open set to avoid $h=0$ and all the zero sets \eqref{test}. The admissible $p$-adic inputs form a compact set, and each witness works on an open neighborhood. A finite subcover gives a uniform valuation bound, which proves termination of the residue test.

\paragraph{Real signs and scaling.}
Choose real block directions, each with at least two positive and two negative entries, such that the three $a_j$ are nonzero and of mixed signs. Indeed, if no block contained a positive pair sum then each would have negative cube sum. A positive entry, if present, is dominated in absolute value by each other entry. Similarly a negative pair sum must occur. They can be taken in different blocks since every nonzero block has some nonzero pair sum. Use one large opposite pair and a smaller one in each center direction and apply Lemma~\ref{blockproperties}. Choose $d_1\in\mathcal D_1$ in the selected 2-adic class and of the sign giving $-d_1 a_1a_2a_3<0$. Put
\[
 L_1=\prod_{p\le p_0}p^{E_p},\qquad D_1=d_1L_1^2 .
\]
At each small prime rescale all $t_j$ by one factor $\lambda$ to make $D=D_1$. The square class choices give $0\le v_p(\lambda)\le E_p$. Every $f(Y)$ now has valuation at most $3E_p$. At least one derivative $2a_jt_j$ is nonzero. The local implicit function theorem preserves solubility and the valuation bounds under sufficiently small perturbations of the block parameters.

\paragraph{Large primes and one choice of integer directions.}
In each block choose a minor $m_j=P_{ji}U_{jk}-P_{jk}U_{ji}$ with $P_{ji}\ne0$. Let $S_0$ consist of the small primes and the prime divisors of these selected $P_{ji}$. At $p\in S_0$ above $p_0$ we arrange that all three $Y_j$ are nonzero modulo $p$. In each active block ($P_j\ne0\bmod p$) take $a_j,l_j$ nonzero and $U_j$ nonparallel to $P_j$ modulo $p$. These are nonzero polynomial tests of small degree by dominance. If only one block is active use also Lemma~\ref{classes} to put $a_j$ in the class of $D_1$, possible since the block has at least two nonzero residues. Solve $a_jt_j^2=D_1$ there. With at least two active blocks solve on two, setting the other active variables to zero. A binary nondegenerate form represents a nonzero value in $p-1$ or $p+1$ ways by the split product or the finite field norm. Exclude the axes and $h=0$, losing at most six points. In every inactive block take $U_j\ne0$ and $t_j=1$. Thus all output blocks are nonzero, and a unit derivative permits lifting.

Outside $S_0$, $I_j=a_jl_jm_j$ is a nonzero polynomial modulo $p$ of degree less than $p$. Select the three sets of direction parameters successively over $\Z$. Preserve the finitely many local open conditions above. At every prime outside $S_0$ dividing an earlier nonzero integer $I_i$, now require $I_j\ne0\bmod p$, possible by the finite grid bound. Impose these congruences by the Chinese remainder theorem. The real conditions, including $I_j\ne0$, can be met simultaneously. For real parameters $z_i$ of positive weights $w_i$, take integers in the prescribed classes within bounded distance of $T^{w_i}z_i$ as $T\to+\infty$. The scaled outputs approach the required directions. Thus outside $S_0$ at most one test fails at each prime. Two unit coefficients suffice to represent $D_1$ and lift. Each passing block has $Y_j\ne0\bmod p$ for any such solution by the minor condition.

Apply the ternary case of Section~\ref{arith} to $D=D_1$, preserving the local conditions in $S_0$. Take $h\ne0$ and all $|t_j|$ sufficiently large. Since $|h|\ge1$, each $Y_j$ has at least two entries of each sign. At every large prime at least two blocks are nonzero modulo $p$. At every small prime all $f(Y)$ have valuation at most $3E_p$, in particular none vanish over $\Q$.

\subsection{The second secant and the constant \texorpdfstring{$L_2$}{L2}}

Split the first four entries of $Y$ into a positive pair and a negative pair. Reuse the notation $a_j,l_j,t_j$ for this new partition into four blocks, with $U_1=U_2=(1,-1)$. Write
\[
 q_2=B(A',Y)=\sum a_j t_j^2,\quad h_2=B(Y,A'),\qquad Y'=q_2Y-h_2A'.
\]
The first two coefficients have opposite real signs. Call blocks 3 and 4 long.

For $p\le p_0$ take the least $E=E'_p\ge 3E_p+1$ such that, modulo $p^{E+4}$, every $Y$ with $v_p(f(Y))\le3E_p$ for all $f\in\mathcal L$ admits parameters with $q_2$ in the nonzero square class of 1 and $q_2,h_2,f(Y')$ all of valuation at most $E$. Indeed over $\Q_p$ both long directions can be chosen with $a_j\ne0$. The resulting quaternary form represents 1. The homogeneous quadratic expression for each $f(Y')$ is nonzero, by the coefficient $a_i f(Y)$ from a block disjoint from the support of $f$. It cannot vanish identically on $q_2=1$. Avoid all these zeros and $h_2=0$, clear denominators in $t$ by common scaling, and apply compactness as before. Set
\[
 L_2=\prod_{p\le p_0}p^{E'_p},\qquad D_2=L_2^2 .
\]
The same rescaling and local openness argument gives $q_2=D_2$ with $v_p(f(Y'))\le3E'_p$.

At large primes dividing some $f(Y)$ we require that every two entries of $Y'_3$ have nonzero sum modulo $p$ and that $Y'_4\ne0\bmod p$. At least one long block is active by the first step. In active long blocks again take $a_j,l_j$ units and nonparallel directions, in inactive ones nonzero directions and $t_j=1$. Require all two-entry sums of $U_3$ nonzero.
\begin{itemize}
\item If both long blocks are active use them for a binary representation of $D_2$. If only one is active and some pair sum is a unit, use that pair and the active block. Set all other variables except those in inactive long blocks to zero. Avoid zero values of the two selected variables and $h_2$. If block 3 is active, also exclude $D_2 f(Y_3)-h_2t_3 f(U_3)=0$ for each two-entry sum $f$ there. When $f(Y_3)\ne0$ the exclusion is proper by setting $t_3=0$ over the algebraic closure. Otherwise the preceding conditions suffice. Each extra quadratic excludes at most four points of the conic. If block 3 is inactive its condition already holds. Block 4 is nonzero by nonparallelism or inactivity with $h_2\ne0$.
\item If only one long block is active and both pair sums vanish, the active block itself has cube sum zero modulo $p$, hence at least two nonzero entries. Set the pair variables to zero. By Lemma~\ref{classes} make its coefficient a nonzero square. If it is block 3, also avoid $a_3 f(Y_3)-l_3 f(U_3)=0$ for all six sums, using \eqref{test} on this block. All extra tests together have degree at most $25d$. Solve for the one active variable, giving both required output conditions.
\end{itemize}
In either case we have a unit derivative and can lift.

At all remaining primes the first two sums are units and are multiplied by $D_2$ under the secant. For the long blocks use the preceding successive choice of parameters with tests $a_j l_j m_j$, adjoining to the test for block 3 the following twelve factors. For each of its three pairings choose independently either sum or difference in each pair and let $\sigma$ extract the two chosen quantities. Adjoin
\[
 \det(\sigma Y_3,\sigma U_3).
\]
Each is a nontrivial linear form on $U_3$ since all the $f(Y)$ are units here. The total degree of the block test is at most $16d$. Ensure that at most one long block fails. If block 3 passes, then for any pairing at least one output pair there has both sum and difference units. Otherwise choose a vanishing quantity from each, contradicting the determinant test. If block 4 passes, its output is nonzero modulo $p$. The original two pair coefficients alone suffice for local representation of $D_2$.

Choose the long directions in real open sets with at least two entries of each sign and nonzero coefficients. Apply the quaternary case of Section~\ref{arith}, taking $h_2\ne0$ and the long variables sufficiently large in absolute value. Both long outputs have at least two entries of each sign. The original pair sums retain their signs since $D_2>0$. Split block 3 into a positive and a negative pair.

\subsection{The five-block tangent and the constant \texorpdfstring{$c_*$}{c*}}

In the final partition write $V=(v_i W_i)_{i=1}^5$, with $W_i=(1,-1)$ for $i\le4$ and $W_5=Z_r$. Define
\[
 \alpha_i=B(W_i,Y'_i),\quad \beta_i=B(Y'_i,W_i),\qquad
 q(v)=\sum\alpha_i v_i^2,\quad \ell(v)=\sum\beta_i v_i.
\]
The first four coefficients of $q$ include two positive and two negative ones. For a pair $(x,y)$ the coefficients are $x+y$ and $(x+y)(x-y)$.

For $p\le p_0$ take the first $m=m_p\ge6E'_p$ such that modulo $p^{m+1}$, for every $Y'$ with $v_p(f(Y'))\le3E'_p$ for all $f\in\mathcal L$, some last-block parameters make every $\alpha_i,\beta_i$ of valuation at most $m$. This terminates by dominance in characteristic zero and compactness. Put
\[
 c_*=\prod_{p\le p_0}p^{m_p+1}.
\]
For any directions meeting these local conditions take a primitive $p$-adic integral zero of $q$ by five-variable isotropy. Flip the sign at a unit coordinate $v_i$. The two values of $\ell$ differ by $2\beta_i v_i$, so one has valuation at most $m_p+1$. Scaling by $c_*/\ell(v)\in\Z_p$ gives $q(v)=0$, $\ell(v)=c_*$ locally.

At each large prime the second step ensures at least three unit $\alpha_i$, with a unit $\beta_i$ among them, after choosing $\alpha_5,\beta_5$ units whenever the last block is active and needed. Indeed at the exceptional primes the two new sums are units and the last block is active. Elsewhere the first two sums are units and either one new pair has both sum and difference units or the last block is active. Only finitely many primes need any choice, since outside the divisors of the $f(Y')$ all four pairs suffice. Dominance and the finite grid bound give those choices. On the unit part of $q$ the null vectors modulo $p$ span by splitting off a hyperbolic plane. Take a zero with $\ell\ne0$, setting unused coordinates to zero, then scale to $c_*$. The gradients of $q$ and $\ell$ are independent, since the first is nonzero and their pairings with $v$ are $0,c_*$ respectively. This solution lifts.

At the real place choose $\alpha_5\beta_5\ne0$ and
\[
 J=\sum_i \beta_i^2/\alpha_i\ne0.
\]
The last ratio is nonconstant. Otherwise on the last cubic cone a nonzero linear form squared would be proportional to a diagonal form of rank at least two, impossible by the absence of quadratic relations. The ratio is invariant under scalar multiplication of the direction. Choose one integral parameter tuple for $W_5$ by the congruence and weighted approximation argument above. With $H=\operatorname{diag}(\alpha_i)$, set
\[
 v=(c_*/J)H^{-1}\beta+w,\qquad \beta^tw=0,\qquad
 q(w)=-c_*^2/J .
\]
The restriction of $q$ to $\ker\ell$ has rank four because $J\ne0$. It is indefinite since $q$ has at least two signs of each kind. The right hand side is nonzero. The local integral solutions just constructed, in the original coordinates, therefore give an integral $v$ by Section~\ref{arith}. This proves \eqref{cert} with $c=c_*$ and completes the proof of Theorem~\ref{directthm}.

\clearpage
\subsection{An exact twelve-variable check}\label{worked}

The constants above are loose. Here is a smaller witness using the same maps and the indicated block orders within the common coordinates. Put
\[
\begin{aligned}
 P={}&(41259,-41269,-2233,2261,4,-1,\\
     &\hspace{14mm}-19493,19486,-40487,2236,-2262,40499),\\
 A={}&9(-2,2,0,0,0,0,1,-1,2,0,0,-2),\\
 A'={}&9(-1,1,3,-3,0,0,-1,1,0,-3,3,0),\\
 V={}&18(1,-1,1,-1,1,-1,1,-1,1,-1,1,-1).
\end{aligned}
\]
Within each four-block of a secant center put the positive position first and its negative partner second, and use $R(1,-1,0,0)=9(1,-1,0,0)$ times the required scalar. The last block of $V$ uses $R(1,-1,1,-1)=18(1,-1,1,-1)$. The other pairs use their linear maps. Direct calculation gives
\[
 D_1=81,\quad D_2=6561,\quad e=18,\quad c=-40669853253264 .
\]
The last intermediate point is
\[
 Y'=81^3(6,-16,20,8,4,-1,7,-14,15,-17,-9,-3).
\]
One may take $w$ equal to the first standard basis vector. Equations \eqref{raw}--\eqref{mult} now specify all coefficients of one map and an input returning $P$. There are 15, 12 and 9 parameters for the three centers, 66 for $K$ and one final scalar. The count 103 is per map and carries no minimality claim.

\paragraph{Scope of the computation.}
The accompanying integer circuit verifies this example, including the content $18$ and the two exact secant multipliers. The proof of finiteness uses the three terminating residue procedures. Their full tables have not been generated. The argument in this section starts with three blocks of length at least four. We next reduce the number of slots required for the same sequence of ranks.

\clearpage
\section{Ten and eleven variables}\label{short}

\begin{thm}\label{shortthm}
For $n=10,11$ formulas \eqref{raw} and \eqref{final} with the centers and constants below, together with zero and the opposite-pair maps, give a polynomial cover of $\cX_n(\Z)$. The index set is finite and computable. Every target has a terminating inverse.
\end{thm}

Here the three, four and five variables of the successive quadratic forms fit into fewer slots. The first two coefficients come from a moving line on the Segre cubic. The second secant pairs entries \emph{across} the two initial blocks. We must ensure that these new groups remain usable modulo every large prime. We prove this simultaneously for a finite list of possible pairings before choosing one by real signs.

\subsection{The centers and the moving line}

Write $r=n-6\in\{4,5\}$. All orders in the following prescription are included. Let $E$ consist of six positions and $W$ of the other $r$. For $\xi=(x,y,z)$ let $L,N$ have consecutive pairs
\begin{equation}\label{movingline}
 (x,-x),\qquad (y^2-z^2-yz,\,y^2-z^2+yz),
\end{equation}
respectively, followed in each case by the two cyclic replacements. Use the following independent inputs.
\begin{enumerate}
\item $A=(tL+uN,wU)$ on $E,W$, where $U=Z_r$ from Section~\ref{blocks}. The variables are $\xi,t,u,w$ and the inputs of $U$.
\item Select three distinct positions $I$ of $E$ and three distinct positions $J$ of $W$, matched in the indicated orders. On the three pairs put $(b_i,-b_i)$ for $1\le i\le3$. Put $b_4 U'$ on the remaining $r$ positions $H$, with a fresh $U'=Z_r$. This gives $A'$.
\item Keep these three pairs and split $H$ into two more pairs and, for $r=5$, a singleton. Put $(v_i,-v_i)$ on the five pairs, zero on the singleton. This gives $V$.
\end{enumerate}
Use all upper entries of $K$ and the scalar $g$ as in Section~\ref{direct}. There are $69$ inputs per principal map for ten variables and $163$ for eleven, counting the gates of Section~\ref{blocks}.

The six entries of $tL+uN$ sum to zero and their cubes sum to zero. Indeed, with $s=y^2-z^2$, one has $s^3+3s(yz)^2=y^6-z^6$, and the two mixed terms vanish by $\sum_{\rm cyc}x^2s=\sum_{\rm cyc}s=0$. Thus the forward identities and the recovery calculation \eqref{cert}--\eqref{mult} apply unchanged.

For the six-coordinate model of the Segre cubic see \cite[p.~1093]{man}. We give the geometry needed here. Over an algebraically closed field of characteristic zero or greater than three, the cone $\sum X_i=\sum X_i^3=0$ in six slots is integral. Its projective singularities have all squares equal, hence are finite, whereas distinct components would intersect in positive dimension. In its linear span there is no quadratic relation. The line construction dominates this cone. Indeed write $s_i,d_i$ for half sums and half differences. Then
\[
 \sum s_i=0,\qquad s_1s_2s_3+\sum s_i d_i^2=0 .
\]
The second identity says that the matrix of $\xi\mapsto d\times\xi-\operatorname{diag}(s)\xi$ is singular. Generically it has rank two with kernel generated by a vector $\xi$ whose squares are not all equal. For example use $N(1,2,3)$, with a minor $-36$. Taking the dot product with $\xi$ gives $\sum s_i\xi_i^2=0$. Thus $s=u(y^2-z^2,z^2-x^2,x^2-y^2)$ and $d+u(yz,zx,xy)=t\xi$. This proves the assertion. Over $\R$ and $\Q_p$ we can approximate any arrangement of three opposite pairs, including zero pairs. A singular point can first be perturbed within that arrangement. Near a smooth point every open neighborhood meets the preceding dense open set by the implicit function theorem.

Two small coefficient checks will be useful. Set $\delta_{ij}=L_iN_j-L_jN_i$. The fifteen $\delta_{ij}^2$ are linearly independent in every odd characteristic. Indeed take the coefficient rows of $x^i y^j z^{6-i-j}$ for $i=0,1$ with all $j$, then $(i,j)=(2,0),(2,2)$. In increasing lexicographic order for rows and pairs, the determinant is $2^{28}$. For every triple of slots, its three $\delta_{ij}$ are linearly independent over $\Q$. Both computations can be reproduced by the following short exact procedure.
\begin{quote}\small
For a list of degree-$k$ forms put their coefficients in columns, looping through $0\le i\le k$, $0\le j\le k-i$. For the squares retain the rows just specified and take the determinant. For the three minors on each of the twenty triples use $k=3$ and all rows. Computing the Smith entries from the minors by \cite[Theorem~2.4]{smith} gives $(1,1,2)$ or $(1,2,2)$.
\end{quote}
In particular, if at least two entries of $P_E$ are nonzero, the generic binary restriction of $\sum_{i\in E} P_i X_i^2$ to our line has rank two, by the determinant $\sum_{i<j}P_iP_j\delta_{ij}^2$. For a triple $I$ and any fixed nonzero rational column $a$ of length three, $\det[L_I,N_I,a]$ is a nonzero polynomial.

\subsection{Preparing the first secant}

We need only primitive $P$ of support at least four, by Fermat's last theorem for exponent three \cite[Theorem~4]{flt}. Choose the blocks so that $P_W\ne0$, $P_E$ has either three or six nonzero entries, at least one a unit at 7, all three initial pair sums in $E$ are nonzero and $\sum_E P_i\ne0$.

Here are details of this choice. Fix a 7-adic unit $k$ among the entries. With at least three zeros, pair three nonzero entries including $k$ with zeros. If every such triple summed to zero, all other nonzero entries would equal $-k/2$, requiring support nine by the cube equation, which is impossible here. Otherwise, with at most two zeros choose six nonzero entries including $k$ of nonzero sum. Failure would similarly require support $126$. Six nonzero entries can be matched avoiding opposite pairs unless they are all $\pm a$ with odd multiplicities. To see this start with a matching minimizing opposite pairs. With a bad pair $a,-a$, every other pair must be $a,a$ or $-a,-a$ since otherwise one can rematch those four. Equal multiplicities are excluded by the sum. In the case of five $a$ and one $-a$, replace $-a$ by any outside nonzero entry other than $-a,-5a$. If none exists replace one $a$ by an outside nonzero entry. This preserves a unit at 7 and gives a permissible matching and sum.

Write $T=(t,u,w)^t$ and
\[
 q_1(T)=B(A,P)=a t^2+2m tu+f u^2+\gamma w^2,\quad
 h=B(P,A),\qquad Y=q_1 P-hA.
\]
Here $a=\sum_E P_i L_i^2$, $m=\sum_E P_i L_iN_i$, $f=\sum_E P_i N_i^2$, $\gamma=B(U,P_W)$. As polynomials in $\xi$, $a,m$ are coprime over $\overline{\Q}$. The ternary $a$ has rank three and the coefficient of $xyz$ in $m$ is $-\sum_E P_i\ne0$, impossible for a linear multiple of $a$.

Let $\mathcal A$ consist of the six single coordinates on $E$ and all $X_i\pm X_j$ with $i\in E,j\in W$. For every $P$ of support at least two over the fields used in the dominance argument,
\[
 q_1\,\lambda(P)-h\,\lambda(A)\ne0
 \quad\text{as a polynomial, for each }\lambda\in\mathcal A.
\]
Indeed we may test on the whole linear span $\sum_E A_i=0$ by dominance and degree. When $\lambda(P)=0$, the only obstruction would be $h$ identically zero. This requires $P_W=0$ and all six squares on $E$ equal, then $\lambda(P)\ne0$. Otherwise restrict to $A_i=0$ and, for a cross form, also $A_j=0$. Vanishing would force every coefficient of the diagonal form outside the indicated slots to vanish. On the remaining five $E$ slots this follows by testing opposite pairs. We are left only with the cross case supported on $i,j$, where the coefficient of $A_i^2$ after substitution of the linear relation is $\pm P_i P_j\ne0$ (eliminate an unused slot).

\paragraph{The small primes.}
Use $d=\max(5,d_r)$ and $p_0=1000(n+d+1)^4$ with the present $r$. Use $\mathcal D_1$ of Section~8.4. For $p\le p_0$ choose the first $E_p\ge1$ passing the following test modulo $p^{E_p+4}$. Take every $P$ primitive modulo $p$ with $C(P)=0\bmod p$, requiring also $C(P)=0\bmod 9$ at 3 and $P_E\ne0\bmod7$ at 7. For each class represented by $\mathcal D_1$ at odd $p$, or some class at 2, require inputs with $q_1$ in that class and
\[
 v_p(q_1),\ v_p(\lambda(Y))\le E_p\qquad(\lambda\in\mathcal A).
\]
There is no valuation test on $h$.

For local approximation use disjoint pairs within each block. Their sums nonzero modulo $p$ give unit coefficients by taking opposite entries in the center. For $p=2$ it suffices that $q_1$ is not identically zero over $\Q_2$. At odd primes two unit coefficients give all unit classes. There are two such pairs if both blocks are active. With one active block the star or triangle argument of Section~8.4 applies.

At 3 and 7 we need three unit coefficients or two giving a split binary form. In the following counts units are entries of $P$.
\begin{itemize}
\item With exactly two units match each with a zero residue in its block. Their negative ratio is a cube root of unity and hence a square.
\item If both blocks are active, a block with at least two units has two disjoint unit sums except possibly for $(a,a,a,-a)$ in four slots, by the same star or triangle argument. This exception matters only with a single unit $k$ in $E$. Then $k^3=-2a^3$ modulo $p$, impossible at 7. At 3, $k=a$ and the coefficients $k,2a$ split.
\item With only $W$ active we need consider only 3. Unit cubes are $\pm1$ modulo 9. With at most five entries there are equally many of each sign. For four units use the two same-sign pairs.
\item With only $E$ active, three units can all be matched to zeros. With four first take a nonopposite pair, then match the other two to zeros. With five match one to zero leaving four admitting a good matching. Indeed if the first four exhibit the only obstruction, three $a$ and one $-a$, interchange the fifth with $-a$ unless the fifth equals $-a$, in which case interchange it with an $a$. With six, the matching argument above leaves multiplicities $5,1$ or $3,3$ of $a,-a$. The former contradicts the cube equation and the latter gives split coefficients $2a,-2a$.
\end{itemize}
By local density of \eqref{movingline} and Lemma~\ref{blockproperties} this gives the required classes. Scaling $\xi$ by $k$ scales $L,N$ by $k,k^2$, absorbed in $t,u$. Clear remaining denominators by common scaling of $T$. Perturb to avoid the finitely many proper polynomial zeros just proved. Compactness as in Section~8.4 proves termination.

Over $\R$ choose $\xi$ so the binary part has rank two and represents a value of one sign, with $\gamma$ of the other sign. Use a dominant opposite pair in each block. There are pair sums of opposite signs in different blocks by the cube-sum argument of Section~8.4. Take $U$ with at least two entries of each sign. Density and openness allow the additional nonvanishings below. Choose $d_1\in\mathcal D_1$ in the selected 2-adic class and of the sign giving $-d_1\det(q_1)<0$. Set
\[
 L_1=\prod_{p\le p_0}p^{E_p},\qquad D_1=d_1 L_1^2.
\]
Rescaling $T$ at the small primes gives $q_1=D_1$ with $v_p(\lambda(Y))\le3E_p$. A derivative in $T$ is nonzero. The open conditions persist under sufficiently small changes of $\xi$ and the inputs of $U$.

\subsection{Simultaneous control of cross pairs}

For ordered triples $I,J$ as above write $E_0=E\setminus I$ and $W_0=W\setminus J$. Call the choice admissible if
\begin{equation}\label{adm}
 P_{E_0}\ne0,\qquad P_{W_0}\ne0,\qquad s=P_I+P_J\ne0
\end{equation}
as rational vectors. These conditions are used only in the inverse. We shall obtain
\begin{equation}\label{cross}
 Y_{E_0}\ne0,\qquad Y_I+Y_J\ne0\pmod p
\end{equation}
for every admissible choice at every $p>p_0$, with nonvanishing understood vectorwise.

\paragraph{Counting convention.}
Over $\F_p$ a quadratic form of rank at least two in $k=3$ or 4 variables represents a prescribed unit with a unit derivative, even with the proper exclusions below. Indeed the affine level is geometrically integral since homogenization has rank at least three. After diagonalizing, fix the last $k-2$ variables and solve in two nondegenerate coordinates. This gives at least $(p^{k-2}-2p^{k-3})(p-1)$ points by ignoring zero right sides. A proper equation of degree $j$ excludes at most $2jp^{k-2}$ by B\'ezout. In detail the sum of the degrees of the geometric components is at most $2j$, and a component of dimension $b$ and degree $e$ has at most $ep^b$ grid points by induction, slicing by a nonconstant coordinate. There are at most $\binom63 r(r-1)(r-2)\le1200$ matchings, counting each once, and fewer than $3000$ exclusions on each level, of degrees at most three. For choosing directions ordinary grid avoidance suffices with combined degree below $10^5(d+1)$.

\paragraph{First finite set.}
Fix an integral direction $\xi_\infty$ in the chosen real open set with $a(\xi_\infty)\ne0$, using homogeneity. Require rank two on every triple of $[L,N]$, no zero row or pair of equal or opposite rows, and nonzero determinants
\[
 \det[L_{E_0},N_{E_0},P_{E_0}],\qquad \det[L_I,N_I,s]
\]
for every admissible matching. These conditions follow generically from the coefficient checks. Let $S$ consist of the small primes and the prime divisors of $a(\xi_\infty)$, of all nonzero entries of $P$ and of all nonzero entries of the vectors $s$ in \eqref{adm}.

At $p\in S$ above $p_0$ require every $\lambda(Y)$ for $\lambda\in\mathcal A$ nonzero modulo $p$. If $E$ is active, arrange rank at least two for $q_1$. This follows from the squared minors with two units in $E$. With just one the binary part is generically nonzero and $W$ is active, giving $\gamma\ne0$. Keep each test a nonzero quadratic in $T$ by retaining one nonzero coefficient. A nonzero homogeneous polynomial cannot vanish on the entire nonzero level, by scaling over the algebraic closure. Thus the counting argument applies. With only $W$ active use Lemma~\ref{classes} for $r=4$ or 5 to put $\gamma$ in the class of $D_1$ and keep $B(P_W,U)\ne0$. Solve $\gamma w^2=D_1$. Each test now varies with the indicated coordinate on $E$, so grid avoidance in $\xi,t,u$ suffices. All these solutions lift and give open conditions.

\paragraph{Keeping the binary part nonzero.}
Choose $\xi_0$ by Chinese remaindering in the prescribed neighborhoods at $S$, so that
\[
 \operatorname{Res}_v\big(a(\xi_0+v\xi_\infty),m(\xi_0+v\xi_\infty)\big)\ne0
\]
using the actual degrees in $v$. Indeed with variable $\xi_0$ these polynomials remain coprime by invertible translation, hence also over $\Q(\xi_0)$, and a congruence class is Zariski dense. Take $v$ divisible by the prescribed moduli and, at each prime outside $S$ dividing this nonzero resultant, avoid the at most two roots of $a$ in $v$. Its leading coefficient is a unit there. For sufficiently large positive such $v$, the integer $\xi=\xi_0+v\xi_\infty$ retains the real conditions and rational nonvanishings. Outside $S$ the binary part of $q_1$ never vanishes identically, since $a,m$ cannot vanish together.

\paragraph{Choosing the last direction.}
Outside $S$ there are only finitely many primes where the binary part or any triple restriction $[L_I,N_I]$ loses rank. There choose $\gamma$ a unit. Whenever $[L_I,N_I]$ has rank one also require $U_J$ outside its span for every relevant $J$. These tests are proper by dominance on the $W$ cone and its lack of linear or quadratic relations. Elsewhere outside $S$ the binary part already has rank two.

Over $\Q$ require $B(P_W,U)\ne0$ and all entries and two-entry sums and differences of $U$ nonzero. For each admissible choice set
\[
 R=[L_I,N_I,U_J],\qquad Z=\operatorname{adj}(R)s,
 \qquad \det R\ne0,\qquad q_1(Z)-(\det R)h(Z)\ne0 .
\]
Here $h$ is evaluated as a linear form in $T$. The determinant is a nonzero linear form in $U$. The last test is a quadratic in $U$. The last coordinate of $Z$ is $\det[L_I,N_I,s]\ne0$. For $k\in W_0$ with $P_k\ne0$, the coefficient of $U_k^2$ is $P_k Z_3^2\ne0$, since $R$ uses only $U_J$. Thus the test is proper on the cubic cone. Weighted approximation as in Section~8.4 gives an integral choice of the parameters of $U$, keeping the conditions at $S$, at infinity and at the indicated exceptional primes.

\paragraph{The remaining local conditions.}
Outside $S$ and the divisors of the nonzero determinants and quadratic tests above, \eqref{cross} is automatic on $q_1=D_1$. The first assertion follows from $\det[L_{E_0},N_{E_0},P_{E_0}]\ne0$. Failure of the second gives $D_1s=h(T)RT$, hence $h(T)\ne0$ and $T$ proportional to $R^{-1}s$. Substitution gives $q_1(R^{-1}s)=h(R^{-1}s)$, a contradiction.

At the remaining finitely many primes outside $S$, the rank of $q_1$ is at least two. For either projection in \eqref{cross} write the test vector as $q_1(T)b-h(T)DT$, with $b$ the corresponding nonzero projection of $P$ and $D$ projecting the center. If $D$ has rank at least two this cannot vanish identically, since its image would have to lie in the line spanned by $b$ when $h$ is nonzero, and otherwise the assertion is immediate. For the first projection with rank loss the pure $w^2$ coefficient is $\gamma b\ne0$. For the second projection rank below two is possible only when $[L_I,N_I]$ is zero modulo $p$, by the choice of $U$. Restrict to $w=0$ and use the nonzero binary part. Thus all exclusions are proper. Count and lift as above. At every other prime outside $S$ the rank alone suffices.

Apply the ternary approximation of Section~\ref{arith} preserving these finitely many open conditions. Take $h\ne0$, $|w|$ and the absolute values of the six entries of $tL+uN$ arbitrarily large by excluding finitely many levels. We may also require every two-entry sum and difference of $Y$ nonzero over $\Q$. For a form within $E$ with nonzero value on $P$ use the $w^2$ coefficient, and within $W$ use the binary part. If its value on $P$ vanishes use $h$ and the corresponding nonzero linear form on the center. The cross forms already satisfy the small-prime tests. Each block of $Y$ has at least two entries of each sign. Indeed $|h|\ge1$ and the center dominates $D_1P$ coordinatewise. Six nonzero real entries with both sum and cube sum zero cannot have just one entry of either sign, by strict superadditivity of the cube on positive numbers.

\subsection{The matching and the second secant}

Reserve a slot of $W$ with $P_j\ne0$. Among the remaining positions choose a triple including a positive and a negative entry of $Y_W$. Match these to a positive and a negative entry of $Y_E$. We can do this subject to \eqref{adm}.
\begin{itemize}
\item If $P_E$ is nonconstant, match the third $W$ slot first, to an $E$ slot giving nonzero sum on $P$. Both signs are still available on $Y_E$. With three nonzero entries of $P_E$, use a zero of $P_E$ for this third match if possible. Otherwise include a zero of $P_E$ in the two signed matches, by taking any remaining such slot and one of the opposite sign on $Y_E$. This leaves a nonzero entry of $P_E$ unused.
\item If $P_E$ is constant $a$, include in the selected $W$ triple a slot with $P_j\ne-a$. Where $P_W$ has a zero use that slot. Otherwise choose a slot different from $-a$ before reserving a different one. Such a slot exists since $6>r$ and $C(P)=0$. Any prescribed slot among the unreserved ones can be included in a triple with both signs.
\end{itemize}

Write $a_i$ and $d_i$ for the three cross sums and differences of $Y$ and set
\[
 a_4=B(U',Y_H),\quad l_4=B(Y_H,U'),\quad
 q_2=\sum_{i=1}^4 a_i b_i^2,\quad
 h_2=\sum_{i=1}^3 a_id_i b_i+l_4 b_4,\quad Y'=q_2Y-h_2A'.
\]
The first three $a_i$ include both signs and at least one is a unit at every large prime. $Y_H$ is nonzero there. For $\mathcal B$ take the three cross sums and differences and all two-entry sums and differences inside $H$.

\paragraph{Small primes.}
For $p\le p_0$ take the first $E'_p\ge3E_p+1$ passing this test modulo $p^{E'_p+4}$. Take every $Y$ with all $a_i,d_i$ for $i\le3$ of valuations at most $3E_p$ and at least one entry in $Y_H$ of valuation at most $3E_p$. Our $Y$ qualifies by the tests on $E$. Require $q_2$ of square class one and $q_2,h_2$ and every $\lambda(Y')$ for $\lambda\in\mathcal B$ of valuations at most $E'_p$. Indeed take $a_4$ and all two-entry sums and differences of $U'$ nonzero over $\Q_p$. The rank-four form represents 1. For a form with $\lambda(Y)\ne0$ use a square coefficient in another block to prove properness. Otherwise the form is in $H$ and $-h_2 b_4\lambda(U')$ is nonzero as a polynomial. Again clear denominators, use compactness and rescale, obtaining $q_2=D_2=L_2^2$, $L_2=\prod_{p\le p_0}p^{E'_p}$ and valuations at most $3E'_p$ on $\mathcal B$ at $Y'$.

\paragraph{Large primes.}
At primes above $p_0$ dividing some $\lambda(Y)$ for $\lambda\in\mathcal B$, choose $a_4,l_4$ and all two-entry sums and differences of $U'$ units. Solve on block 4 and one unit cross coefficient, setting the other variables to zero. Avoid $h_2 b_4=0$ and require all sums and differences in $Y'_H$ units. If the original value is nonzero this is a proper exclusion by setting $b_4=0$ over the algebraic closure. Otherwise the requirement already follows from the choices. Each quadratic exclusion costs at most four points of the conic. This gives at least three unit pair sums after any final split, including a pair with unit difference, since the chosen cross sum is multiplied by $D_2$.

Choose $U'$ integrally with these conditions and the small-prime ones. Use the following additional real and rational requirements. Take at least two entries of each sign in $U'$, and $a_4\ne0$. For every final split in $H$ with sums $s_4,s_5$ and singleton $z_0$ (zero if absent), require
\[
 s_4(U')^3+s_5(U')^3+4z_0(U')^3\ne0.
\]
Use $(1,12,-9,-10)$ with a zero appended if necessary in the chosen order to see properness. Also, selecting a sum or difference in each of the two pairs by a two-row matrix $\sigma$, require $\det(\sigma Y_H,\sigma U')\ne0$ for every choice. These are nontrivial linear forms. All requirements follow by dominance and weighted approximation.

At every other large prime the three cross sums are units. Away from the divisors of these last determinants, at least one of the two new pairs has both sum and difference units. Otherwise choosing a vanishing quantity in each pair contradicts the corresponding determinant, since $\sigma Y'_H=D_2\sigma Y_H-h_2b_4\sigma U'$ and $\sigma Y_H$ has unit entries. At the finitely many extra divisors take $b_1=b_4=0$ and solve on pairs 2 and 3. Pair 1 then retains a unit difference as well as a unit sum. All these local solutions lift.

Apply quaternary approximation from Section~\ref{arith} with $h_2\ne0$ and $|b_4|$ sufficiently large. For every split also require
\[
 \sum_{i=1}^5 s_i(Y')^3+4z_0(Y')^3\ne0 ,
\]
where $s_i$ denote the five pair sums. This is a proper exclusion. Evaluate the homogeneous polynomial on $q_2=0$ over the algebraic closure with $h_2 b_4\ne0$, possible by rank four. Then $Y'=-h_2 A'$ and the test follows from that on $U'$. Homogeneity gives properness on $q_2=D_2$. Now split $Y'_H$ into a positive pair and a negative pair, leaving the singleton if present.

\subsection{Closing the inverse}

Write $\alpha_i=s_i(Y')$, $\beta_i=\alpha_i u_i(Y')$ with $u_i$ the pair differences. All are nonzero. The first three sums retain both signs, so $q(v)=\sum\alpha_i v_i^2$ has at least two signs of each kind. Also
\[
 J=\sum_{i=1}^5\beta_i^2/\alpha_i
 =-\tfrac13\left(\sum_{i=1}^5\alpha_i^3+4z_0(Y')^3\right)\ne0
\]
by the cube equation. At each small prime the valuations of $\beta_i$ are at most $6E'_p$. Take $c_*=\prod_{p\le p_0}p^{6E'_p+1}$. At each large prime at least three $\alpha_i$ are units, with a unit $\beta_i$ among them. The local sign change and finite-field arguments in Section~8.6 therefore give $q(v)=0$ and $\sum\beta_i v_i=c_*$ integrally at every finite place. The same translation to an indefinite rank-four form gives an integral $v$. This proves \eqref{cert}. Use the very same lists of $D_1,D_2,c,e,b$ in Section~8.1 with the constants defined here. Search by height as there. This proves Theorem~\ref{shortthm}.

The constants specify a finite algorithm. No claim of practical enumeration of this index set, or of a fast inverse for arbitrary large targets, is intended. See Section~\ref{cancel} for a different construction down to $n=8$.

\paragraph{Two checks with the same layout.}
Take $E=(1,\ldots,6)$, $I=(1,2,3)$, $J=(7,8,9)$ and $H=(4,5,6,10)$ followed by 11 if present. Pair consecutive positions in $H$. Put $w=b_4=0$, with unused block inputs zero, and $v=(1,0,1,0,0)$. For the two rows use the following targets and parameters.
\[
\begin{aligned}
 P_{10}&=(-7,-5,-16,15,6,8,10,2,13,-14),\\
 P_{11}&=(9,13,-7,11,-10,-3,-6,2,4,-14,1).
\end{aligned}
\]
\begin{center}\small
\begin{tabular}{@{}ccccrrr@{}}\toprule
$n$&$\xi$&$(t,u)$&$(b_1,b_2,b_3)$&$D_1$&$D_2$&$c$\\ \midrule
10&$(3,2,1)$&$(2,1)$&$(-2,-1,-1)$&737&62162&594969949515781920\\
11&$(1,2,3)$&$(2,1)$&$(-1,-1,-1)$&557&8782&9427143980096448\\ \bottomrule
\end{tabular}
\end{center}
Both have $e=1$. These indices satisfy the stated bounds without computing the full tables. In fact $L_1,L_2,c_*$ are each at least the product of the primes up to $997$, since every exponent is positive. The accompanying script constructs $K$, compiles the two residue maps and checks every returned entry, including at two further scales. These examples use more zero center inputs than the existence argument requires.

\clearpage
\section{What a paired tangent can and cannot do}\label{limit}

A paired vector has entries $(v_i,-v_i)$ on disjoint ordered pairs and is zero elsewhere. Complete the pairing with zero weights, leaving one singleton if necessary. A \emph{direct paired tangent} means precisely
\[
 G=3B(X,V)X-C(X)V,\qquad B(V,X)=0,\qquad V\ \text{paired}.
\]
We allow arbitrary $X$ satisfying this equation. In particular all choices of the skew matrix in \eqref{tanmap} are allowed. The condition on a target direction $P$ is severe. Since $B(V,G)=0$, a nonzero output proportional to $P$ requires
\begin{equation}\label{qpair}
 \sum_{i=1}^{\lfloor n/2\rfloor} s_i(P)v_i^2=0,\qquad v\ne0 .
\end{equation}
Here and below, general position means nonzero entries of pairwise distinct absolute values.

\begin{thm}\label{boundary}
Among $n\ge6$, the direct paired tangent covers every general-position rational direction on $\cX_n$ exactly for $n\ge10$. For each $6\le n\le9$ there are infinitely many general-position primitive targets such that for \emph{every} pairing, \eqref{qpair} has no solution over some $\Q_p$.
\end{thm}

We first record how we combine the local conditions. For even $n$ the directions of integral points on the cubic approximate prescribed nonzero local points on the cubic at any finite set of primes simultaneously. By Section~\ref{blocks}, or directly by \eqref{R}, the input at each prime can be perturbed on the smooth cone so $H\ne0$. At such a point the value of $R$ is proportional to the input. Approximate the finitely many inputs by a single integral tuple after local scaling, using the Chinese remainder theorem. Proper algebraic exceptions in the parameters can be avoided since a congruence class is Zariski dense. In particular we can avoid any finite list of directions and require general position. The same conclusion holds on the even cone in a specified zero slot for odd $n$, with general position imposed on the remaining entries.

In this last case remove the zero slot, say the last, by a small projective perturbation. For the integral point $W$ just obtained, put $A=(a,b,-b,0,\ldots,0,-a)$,
\[
 a=W_2^2-W_3^2,\qquad b=-W_1^2 .
\]
Then $B(W,A)=0$, and $B(A,W)$ can be taken nonzero. This extra open condition holds at $(1,-1,2,-2,0,\ldots,0)$. At the initial $a$, $T_A(W)$ has direction $W$. Vary $a$ by a nonzero multiple of a sufficiently large product of prime powers. The last coordinate becomes nonzero, and the other exclusions cost only finitely many values of $a$. This also gives infinitely many directions since the last coordinate vanishes at the initial value but varies away from it. Local conditions throughout are on directions. Dividing out the global content has no effect on them.

\begin{proof}[Proof of Theorem~\ref{boundary}]
For $n\ge10$ arrange two pair sums of opposite signs. If each sign occurs at least twice use same-sign pairs. If one sign occurs once, that entry has greater absolute value than each other entry by the cube equation. Use it in one pair and two of the remaining entries in another. Complete to five pairs. The five coefficients are nonzero. The same application of Meyer's theorem as in Section~\ref{moves} gives a nonzero rational zero. At any active coordinate changing the sign changes $\sum s_i u_i v_i$ by a nonzero amount. Lemma~\ref{tangent}, leaving any unused entries of $X$ free, gives the assertion.

For the converse assign a distinct prime $p\equiv79\pmod{168}$ to every pairing, using Dirichlet's theorem \cite[Theorem~18.1]{cft48}. There are at most $945$ pairings. At that prime choose two of the pairs, avoiding the last slot when $n$ is odd. In their four positions place
\[
 (-1,-6,9,-8).
\]
These cubes sum to zero. In all other positions place $p$, except for the last position when $n$ is odd, where we place zero. This is a solution modulo $p^2$. Hensel lifting one of the first four specified entries gives a local point preserving all residues modulo $p^2$.

Any split of the four entries into two pairs has sums $a,b$ with $-ab$ equal to $7,112$ or $27$. All are nonsquares modulo $p$ by quadratic reciprocity \cite[Theorem~3.1]{cft48}. The remaining one or two coefficients have valuation one, and after division by $p$ are $1$ or $2$ modulo $p$. As $p\equiv7\bmod 8$, a binary form on these units is anisotropic too. In \eqref{qpair} reduction first forces the two coordinates with unit coefficients to vanish modulo $p$. After division by $p$ the remaining coordinates vanish modulo $p$. This contradicts primitivity of any local zero. The same holds throughout these open neighborhoods, after a common scaling of coefficients. Apply simultaneous approximation as above.
\end{proof}

\subsection{An obstruction to exact scale after paired secants}

A second obstruction persists even in dimensions where \eqref{qpair} always works in general position. Consider the raw output $F$ obtained from $G$ by at most $r$ secants $T_A$, each with an independently paired center. Allow all pairings and integer arguments. We permit any fixed finite set of nonzero integer divisors $M$ and an arbitrary integer multiplier $g$, with $F/M$ integral before applying $g$. This includes any finite selection of residue maps \eqref{final} of this type, irrespective of how their integer inputs are parametrized.

\begin{thm}\label{countbar}
For even $n=2m\ge6$, these maps miss infinitely many general-position primitive targets whenever
\[
 (r+1)2^m<\binom{2m}{m}.
\]
In particular a single paired secant in six variables cannot suffice. In eight variables even three paired secants cannot suffice. In every $n\ge6$, including odd $n$, direct paired tangents alone with fixed finite divisors cannot give exact coverage.
\end{thm}
\begin{proof}
For each ordered list of at most $r+1$ pairings choose a different odd prime $p>3$ dividing none of the allowed divisors. For the moment $n=2m$. There are $\binom{2m}{m}$ vectors of signs with zero sum. Only $2^m$ lie in the paired linear space of any one pairing. Choose a balanced sign vector $U$ outside every paired space of this list. It is an exact zero of the cubic. Prescribe its projective reduction at $p$. The simultaneous approximation argument gives infinitely many primitive targets $P$ in general position satisfying all prescriptions.

If $P=gF/M$ then $g=\pm1$ by primitivity. Modulo the prime for this list, $F$ is therefore a nonzero multiple of $U$. For every paired center in the list, $B(U,A)=0$ since $U_i^2=1$. Suppose $T_A(Z)$ is a nonzero multiple of $U$. Writing $D=B(A,Z)$, one must have $D\ne0$ modulo $p$, since otherwise $T_A(Z)$ lies in the paired space of $A$. Equation~\eqref{inv} now gives $D^3 Z=T_A(T_A(Z))$, so $Z$ too is a nonzero multiple of $U$. Repeating gives the same assertion for $G$. But
\[
 B(G,V)=9 B(X,V)^3
\]
by $C(V)=B(V,X)=0$. Thus $B(X,V)=0\bmod p$, and $G$ belongs to the paired space of $V$, a contradiction.

For a direct tangent in odd dimension take one prime for each pairing. In two complete pairs put $(1,1)$ and $(-1,-1)$, with all other entries zero. Choose these pairs away from the last slot. Again $B(U,V)=0$ and $U$ lies outside the paired space in question. The same approximation and last step prove the claim.
\end{proof}

This obstruction concerns only the specified centers and fixed divisors. In particular the blocks $Z_k$ and the moving line in Sections~8 and~9 are not restricted to a finite union of paired subspaces. The theorem puts no lower bound on the number of general secants or on arbitrary polynomial maps.

\subsection{A bounded inverse and a small exact family}\label{practical}

Use $m=\min(5,\lfloor n/2\rfloor)$ pairs, leaving $n-2m$ free single entries in $X$. Set $B_0=\prod_{p\le997}p$. We give an explicit sufficient range for the direct branch. For comparison with the elementary descent below, see the small-zero bound in \cite{cass}.

\begin{lem}\label{smallzero}
Let $q=\sum_{i=1}^m s_i t_i^2$ have nonzero integral coefficients and a nonzero rational zero. Put $S=\sum|s_i|$ and $L=\lfloor\sqrt{3S}\rfloor+1$. Then there is a nonzero integer zero of sup norm at most $L^{m-1}$.
\end{lem}
\begin{proof}
Let $x$ be a nonzero integral zero of least sup norm $N$, with $x_m=N$ after reordering and sign change. Suppose $N>L^{m-1}$. Partition the unit $(m-1)$-cube into $L^{m-1}$ equal boxes. Comparing fractional parts of $j(x_1,\ldots,x_{m-1})/N$ for $0\le j\le L^{m-1}$ gives $1\le h\le L^{m-1}$ and an integral $y$ with $y_m=h$ and $\|w\|_\infty<1/L$ for $w=y-hx/N$. Thus $\|y\|_\infty=h<N$. Write $b$ for the symmetric bilinear form of $q$ with $b(x,x)=q(x)$. The integral zero
\[
 z=q(y)x-2b(x,y)y=q(w)x-2b(x,w)w
\]
has norm at most $3SN/L^2<N$. Thus $z=0$. Minimality gives $q(y)\ne0$, so $x,y$ are proportional, contradicting $q(y)\ne0$.
\end{proof}

Use \eqref{tanmap} with the $m$ pairs and the extra single entries, and optionally one secant with its own $m$ pairs and weights. In the inverse, normalize the target to a primitive $P$. Without a secant take $Y=P$. With a secant choose $A$ and take $D=B(A,P)\ne0$, $Y=T_A(P)$. Take primitive $v$ satisfying \eqref{qpair} for $Y$, $c=B(Y,V)\ne0$. As in Lemma~\ref{tangent}, set $s=s(Y)$, choose $w$ with $\sum w_i v_i^2=1$, and use $K=sw^t-ws^t$ to realize $X=Y$. Thus $G=3cY$. To use \eqref{final}, take
\[
 \begin{array}{c|cc}
 &F&M\\ \hline
 \text{direct}&G&3|c|\\
 \text{one secant}&T_A(G)&(3c)^2 |D|^3
 \end{array}
\]
with $0<|c|\le B_0$ and, where used, $0<|D|\le B_0$. All orders and all fixed admissible residues are allowed. The sign of $g$ is respectively that of $c$ or $D$, and $|g|$ restores the original content. These are finite families for fixed $n$. The numbers of free inputs per map are $n+\binom m2+1$ and $n+m+\binom m2+1$. Include also the linear maps containing just opposite pairs, with a zero singleton when needed.

\begin{cor}\label{finiteheight}
Let $P$ be primitive in general position and $H=\|P\|_\infty\le10^{80}$. If a choice of $m$ pairs gives a rationally isotropic form, the direct family just described recovers $P$ and every integral multiple. For $n\ge10$ such a choice always exists.
\end{cor}
\begin{proof}
Use Lemma~\ref{smallzero}, divide out the content and choose signs to get $c\ne0$. Since $S\le10H$ and $L<7\sqrt H$,
\[
 |c|\le m H^2 L^{m-1}\le 5\cdot7^4 H^4<B_0.
\]
The last inequality follows already by multiplying the primes up to $997$, a product of $416$ decimal digits. For $n\ge10$ use the sign choice and Meyer argument above.
\end{proof}
The height bound is deliberately conservative. Searching all weights up to the lemma's bound is a finite mathematical algorithm. The calculator separates a fast search using ternary equations from a bounded test of this corollary. The latter can require prohibitive time. A miss by the fast search is inconclusive.

\subsection{Six variables, with an inverse that changes the pairing}\label{sixcheck}

Take $P=(2,7,55,-1,-21,-54)$. Pair the first entry with each of the other five, in order. For the remaining four indices $i<j<k<l$ use $ij|kl$, $ik|jl$, $il|jk$ in that order. The following lists one obstructing prime for each of the fifteen possibilities.
\[
 \begin{array}{c|ccccc}
 \text{partner of position 1}&2&3&4&5&6\\ \hline
 ij|kl &3&19&31&5&31\\
 ik|jl &11&5&7&19&17\\
 il|jk &11&11&47&47&13
 \end{array}
\]
To check a column, remove even powers of the indicated prime from each coefficient by rescaling over $\Q_p$. Group the remaining units by valuation parity after removing a possible factor of $p$. Each group has size one or two. For each binary group with units $a,b$, $-ab$ is a nonsquare. Reduction and division by $p$ then work as in Theorem~\ref{boundary}. For instance $(9,54,-75)$ at $3$ reduces to $(1,6,-75)$, with $-2(-25)\equiv2\bmod3$.

Nevertheless take
\[
 \begin{aligned}
 A&=(2,1,1,-2,-1,-1),&D&=-9,& B(P,A)&=-277,\\
 Y&=(536,214,-218,-545,-88,209),\\
 V&=(11,0,0,-11,-3,3),&B(V,Y)&=0,&c&=792 .
 \end{aligned}
\]
Use pairs $(1,4),(2,3),(5,6)$ for the tangent. Their sums are $(-9,-4,121)$ and $-9\cdot11^2+121\cdot3^2=0$. Take $w=(-2,0,27)$, since $-2\cdot121+27\cdot9=1$.

The upper entries of $K$ are $(-8,-1,-108)$. The secant uses pairs $(1,4),(2,5),(3,6)$ with weights $(2,1,1)$. Thus the raw input tuple and the integer divisor are
\[
 b=(2,1,1,\,11,0,-3,\,536,214,-88,\,-8,-1,-108),
 \qquad M=4\,115\,479\,104 .
\]
Indeed $F(b)=-MP$. In \eqref{final} take twelve zero inputs and $g=-1$. Changing these inputs with $b$ fixed gives a polynomial family. The prime table excludes all direct paired tangents even for rational directions. Theorem~\ref{countbar} explains why the success of one paired secant here cannot establish exact coverage for all six-tuples.

\subsection{Testing the ternary equation before factoring}

For six terms the fast inverse can lead to many auxiliary equations
$ax^2+by^2+cz^2=0$ with $abc\ne0$. Two inexpensive necessary conditions limit the number of factorizations. First remove powers of four from the coefficients independently. A rational zero gives a primitive integral zero of the rescaled equation. Its three squares modulo eight belong to $\{0,1,4\}$, at least one being $1$.

Second, let $u$ be the largest odd divisor of $|a|$ coprime to $bc$. It can be obtained by removing powers of two, then repeatedly dividing by the gcd with $bc$ until that gcd is one. If $u>1$, we require the Jacobi symbol
\[
 \left(\frac{-bc}{u}\right)=1,
\]
and likewise cyclically. Indeed if $p\mid u$ has odd valuation in $a$, remove even powers of $p$ from $a$ by rescaling the first variable. A nonsquare $-bc$ modulo $p$ forces both other variables divisible by $p$, then the first as well, a contradiction. Even valuations contribute $1$ to the symbol.

The web calculator applies these tests before splitting coefficients in the six-term secant search. For example, one coefficient of a successful auxiliary equation factors as
\[
 7\,074\,301\,963\,581\,348\,764\,984\,128\,577
 =31\,805\,426\,251\cdot222\,424\,372\,110\,369\,827 .
\]
Such factors help to construct a candidate. Once the inputs have been found, their evaluation and comparison with the target require no factorization.

\clearpage
\section{Which residue classes lift to integral solutions?}\label{lift}

We give a separate result valid already in six variables. It uses no simultaneous divisibility theorem or strong approximation theorem. For a finite family of polynomial maps, call a vector attained modulo $N$ if some value on integral inputs is congruent to it coordinate by coordinate. We allow $N=1$.

\begin{thm}\label{res}
For fixed $n\ge6$ there is a computable finite family of integer polynomial maps into $\cX_n$, in unrestricted integer parameters, with the following property. Given $z\in\Z^n$ and $N>0$, put
\[
 d=\gcd(N,z_1,\ldots,z_n),\qquad L=N/d,\qquad Q=z/d.
\]
The following are equivalent.
\begin{enumerate}
\item An integral zero of $C_n$ is congruent to $z$ modulo $N$.
\item The vector $z$ is attained modulo $N$ by the family.
\item $L\gcd(L,3)$ divides $C_n(Q)$.
\end{enumerate}
In fact the same family, interpreted over $\Z_p$, covers every $\Z_p$-point for each prime $p$.
\end{thm}

For example $(1,1,2,0,0,0)$ modulo $5$ lifts to $(6,-4,-3,-5,0,0)$.
In contrast $(2,0,0,0,0,0)$ modulo $4$ and $(1,1,1,0,0,0)$ modulo $3$ both solve the cubic congruence but neither lifts. Testing the criterion only uses gcd, exact division and arithmetic modulo $L\gcd(L,3)$. The existence of values at every precision does not give a single parameter tuple attaining a prescribed integer point.

\begin{proof}[Reduction to polynomial coverage over the local rings]
Assume (1) and divide a lift by $d$. The resulting zero differs from $Q$ by a multiple of $L$. Cubing shows that the difference of the cube sums is divisible by $L$, and even by $3L$ when $3\mid L$.

Assume (3). For every $p\mid N$ with $e=\operatorname{ord}_p L>0$, some coordinate of $Q$ is a unit at $p$. For $p\ne3$ lift to an exact zero over $\Z_p$ by varying that coordinate. At $3$ start with $C_n(Q)\equiv0\bmod 3^{e+1}$. Adding $3^j t$ to a unit $u$, $j\ge e$, changes its cube by $3^{j+1}u^2t\bmod 3^{j+2}$, so each extra digit can be corrected. Multiply by $d$ to recover the prescribed class modulo $p^{\operatorname{ord}_p N}$. If $p\mid N$ but $e=0$, simply use the zero vector.

We will construct a \emph{single} polynomial tuple $H$ with $C_n(H)=0$ and a fixed positive integer $M$ such that
\begin{equation}\label{targetlocal}
 M\cX_n(\Z_p)\subset H(\Z_p^r)\qquad\text{for every prime }p.
\end{equation}
Use all residues $b$ modulo $M$ with $H(b)\equiv0\bmod M$, and the maps
\[
 H(b)/M+\Delta_M H(b;u)
\]
of \eqref{final}, with no extra multiplier needed. This gives local coverage by choosing $b$ to agree with the local inputs at $p$ to the precision of $M$ and with zero inputs at its other prime divisors, since $H(0)=0$. For simultaneous congruences choose integral inputs $w$ agreeing with the local ones modulo $p^{\operatorname{ord}_p(MN)}$ for each $p\mid MN$, using zero at primes absent from $N$. Take $b\equiv w\bmod M$ and $u=(w-b)/M$. This proves (2). Each polynomial value is an integral zero, giving (1).
\end{proof}

\clearpage
\subsection{One fixed sequence of secants}\label{onesec}

Use the first three adjacent pairs in \eqref{tanmap}, with all $n-6$ remaining entries of $X$ free and the corresponding entries of $V$ zero. Denote the resulting tuple in $n+3$ parameters by $\Phi(t)$. Explicitly, for a skew matrix $K$ of order three put
\[
 s=K(v_1^2,v_2^2,v_3^2)^t,\quad X_{2i-1}=x_i,\quad X_{2i}=s_i-x_i,\quad
 (V_{2i-1},V_{2i})=(v_i,-v_i)
\]
for $1\le i\le3$, and $\Phi=3B(X,V)X-C_n(X)V$. With fresh inputs at each step take
\[
 \begin{aligned}
 k&=5\lfloor n/2\rfloor+19,\qquad r=(k+1)(n+3)+1,\\
 H&=g\, T_{\Phi(t_1)}\circ\cdots\circ T_{\Phi(t_k)}\big(\Phi(t_{k+1})\big).
 \end{aligned}
\]
The scalar $g$ multiplies the final vector. In the inverse put $Y_0=P$, $A_i=\Phi(t_i)$, $D_i=B(A_i,Y_{i-1})$ and $Y_i=T_{A_i}(Y_{i-1})$. If $\Phi(t_{k+1})=3cY_k$, then \eqref{inv} gives
\begin{equation}\label{locmult}
 H=g\lambda P,\qquad
 \lambda=(3c)^{2^k}\prod_{i=1}^k D_i^{3\cdot2^{i-1}} .
\end{equation}
This also holds with any positive number of steps in place of $k$.

\subsection{Unit factors at large primes}

Call $Z$ regular here if the three pair sums are nonzero modulo $p$ and at least one of the three differences is nonzero modulo $p$. Suppose $p\ge5$ and $Z$ is a regular local zero. Then $\Phi$ attains $3cZ$ with $c$ a unit. Indeed set $v_j=1$ at a nonzero difference. Solve $\sum s_i(Z)v_i^2=0$ modulo $p$ in the two remaining variables by intersecting two sets of size $(p+1)/2$. Change the sign of $v_j$ if necessary to make $c=B(Z,V)$ a unit, and lift in $v_j$. As in Lemma~\ref{tangent}, the unit coordinate supplies $w$ with $\sum w_i v_i^2=1$. Set $K=s(Z)w^t-ws(Z)^t$ and take $X=Z$. The argument works also over the residue field.

Let $p\ge37$ and $P$ be primitive at $p$. We find a regular center $A$ modulo $p$ with $D=B(A,P)\ne0$ and $T_A(P)$ regular. If the first six entries of $P$ vanish modulo $p$, use $(1,0,1,0,-1,0)$ there and $-1$ in one further unit position of $P$, with all other entries zero. Then $D$ and $B(P,A)$ are nonzero.

Otherwise take $A$ supported on the first six slots. The six-variable cone has at least
\[
 (p-1)^3(p^2-p-1)>30p^4
\]
regular points. For each triple of nonzero sums $s_i$ the differences $u_i$ satisfy
$3\sum s_i u_i^2=-\sum s_i^3$. A nondegenerate ternary form splits off a hyperbolic plane over the finite field by the preceding intersection argument. In coordinates $xy+az^2$, each $z$ gives at least $p-1$ choices of $x,y$. Remove at most the zero difference triple.

Exclude $D=0$ and $Df(P)-B(P,A)f(A)=0$ for the three sums and the first difference $f$. All five quadratics in the six variables are nonzero. For the latter four, if $f(P)=0$ use the product of two nonzero linear forms. Otherwise use a square coefficient at a nonzero position outside the pair, if present. With just the pair active use a square coefficient if both entries are nonzero and the cross term if only one is. The cubic cone is geometrically integral, so none vanishes identically on it. Each exclusion costs at most $6p^4$ by the degree bound of Section~9.3. This proves the assertion.

Realize a unit multiple of $A$ by $\Phi$ modulo $p$ and lift its \emph{parameters} arbitrarily to $\Z_p$. The new center is an exact zero and both open conditions persist. Repeat this step as often as required, each time with a primitive input. The final point is regular. All factors in \eqref{locmult} are units. In particular the map with just one secant and $2n+7$ inputs suffices at every $p\ge37$.

\clearpage
\subsection{The finitely many remaining primes}

We work first over $\Q_p$. We claim that for every nonzero local point $P$ there are exactly $k$ steps with $D_i\ne0$ after which $Y=Y_k$ is in general position and
\begin{equation}\label{trilocal}
 \sum_{i=1}^3 s_i(Y)v_i^2=0,\qquad c=B(Y,V)\ne0
\end{equation}
is solvable. It suffices to find a nontrivial zero of the quadratic form, since a sign change gives the second condition. This requirement is open at such a point, by a nonzero derivative. In discussing residues we always take a primitive representative.

\paragraph{Available moves.}
The directions of $\Phi$ are Zariski dense on the projective cubic. Indeed over an algebraic closure Lemma~\ref{tangent} applies to the first three sums at a general point. Over $\Q_p$ we can approximate any center with two opposite nonzero entries. For entries in distinct initial pairs, take $v$ supported on those pairs with both weights of magnitude one and signs making $c\ne0$. In every other case two initial pairs are unused. Add a small opposite pair across those two pairs and apply the same argument with $v$ supported there. We can also approximate $(a,b,-a,-b,0,\ldots)$ since $v=(1,1,0)$ gives $c=2(a^2-b^2)$, and we may perturb $a,b$. In particular we can approximate the center $(1,1,-1,-1,0,\ldots)$. A sparse opposite pair swaps two coordinates up to their sum.

For fixed nonzero $Y$, the map on center directions $A\mapsto T_A(Y)=-T_Y(A)$ is birational by \eqref{inv}. The conditions $B(Y,A)\ne0$ and $B(A,Y)\ne0$ are nonempty open conditions since no nonzero linear or quadratic form vanishes on the cone. Thus in any open parameter neighborhood we may keep $D\ne0$ and put the image in general position. A nonzero polynomial over $\Q_p$ cannot vanish on a parameter ball. Use one such step initially. We can pad the sequence immediately afterwards with any number of identity steps on directions. Indeed, writing $l_i=Y_i^2-Y_{i+2}^2$ for \emph{coordinates} of this point, take $a=l_2,b=-l_1$ in the four-entry center above. Then $B(Y,A)=0$, and we may require $D(a^2-b^2)\ne0$ in the initial open choice, as seen at $(1,2,0,0,-1,-2,0,\ldots)$. Thus this center occurs exactly in direction. All moves below can be made first in the indicated slots by swaps and then approximated as closely as needed. We may retain general position after each move.

\paragraph{Odd primes.}
At least two entries are units. If exactly two, pair each with a nonunit. For the two units $a,b$, $(-a/b)^3=1$ in the residue field, so $-a/b$ is a square. This gives a binary zero which lifts. With at least three units, use three mixed pairs if available. With two nonunits choose a unit pair with unit sum and two mixed pairs. With one nonunit choose two disjoint unit pairs with unit sums and one mixed pair. Three units always supply a unit pair of unit sum. With no nonunits and $n\ge7$ this gives three disjoint pairs.

For six units minimize the number of zero sums in a matching. If a pair $(a,-a)$ remains, any other pair containing an element outside $\{a,-a\}$ permits a cross pairing with both sums nonzero. Thus all entries would be $\pm a$, with both sign counts odd. Counts $1,5$ or $5,1$ contradict the cube sum in odd characteristic. Counts $3,3$ give two opposite nonzero sums by pairing equal signs. In that case use a binary zero. Otherwise we have three unit sums and the ternary argument above applies. In every case permute the desired pairs into the first six slots.

\paragraph{The prime two.}
The number of odd entries is positive and even. If all are odd, choose four with sum divisible by four, possible by taking four in one residue class or two of each. Move them into positions $1,2,5,6$. Use
\[
 A=(3,5,4,-6,1,-1,0,\ldots).
\]
This center is in the image up to scale, with $v=(1,2,0)$, sums $(8,-2,0)$ and $c=-56$. Here $D\equiv0\bmod4$ and $B(P,A)\equiv6\bmod8$ for the current primitive point $P$. Thus $T_A(P)/2$ has exactly four odd entries. We may perturb the center so $D\ne0$ while preserving this parity conclusion. When there are at least four odds and an even, put three odds and an even in the first four slots and use $(1,1,-1,-1,0,\ldots)$. Both coefficients are odd, so those four parities flip and the odd count falls by two. Continue until two odds remain.

The odd entries sum to zero modulo eight. We want two or four even entries with sum zero modulo eight. Pair the odds separately with two of the chosen evens and, if necessary, pair the two other chosen evens together. The selected pair sums total zero modulo eight and the first two are odd. Give the selected weights value one, all other weights zero, and adjust the first weight by taking a square root of a unit congruent to one modulo eight. This gives \eqref{trilocal} after the possible sign change.

If no two even entries sum to zero modulo eight, residues $0,4$ occur at most once each and $2,6$ cannot both occur. Four equal residues work, as do $0,4$ and two copies of $2$ or of $6$. Thus only $n=6$ can fail, with residues in some order
\[
 P=(e,o,b,b,b,-o),\qquad e\in\{0,4\},\quad b\in\{2,6\},\quad o\ \text{odd}.
\]
Use in order the two centers
\[
 A=(-1,-1,0,1,1,0),\qquad A'=(-1,0,-1,0,1,1).
\]
These are permutations of the four-entry move, each performed by first arranging four slots and retaining the new labels. Modulo eight $Y=T_A(P)=(e+o+2b)P+A$, $B(A',Y)=-1$, $B(Y,A')=5$. Hence $T_{A'}(Y)=-Y+3A'$ has two odd entries. Positions $2,6$ have residues $-e-4,e$, one zero and one four. Position 5 is $2-ob$, also zero or four. Two even entries now sum to zero modulo eight.

Placing $j$ named entries requires at most $j$ transpositions. We used one initial step, at most seven steps for the all-odd case, at most $5(\lfloor n/2\rfloor-1)$ for parity reduction, at most ten for the two exceptional moves and at most six for the final permutation. For the exceptional moves only the four occupied slots need be placed each time, since the positions in the displayed calculation may be tracked by relabeling. The sum is $k$. This proves the claim after padding. To justify approximations, each finite string of swaps acts at a point in general position. Its intermediate pair sums are nonzero. The residue conditions on normalized images and the terminal nonsingular isotropy condition are open. One can therefore approximate each required permutation sufficiently closely before the next move, retaining those conditions. The generic choices just described apply within these neighborhoods.

\subsection{A terminating choice of the fixed divisor}\label{fixedlocal}

For each prime $p<37$, choose integral inputs for the centers in the preceding argument. This is possible since $\Phi$ is homogeneous of weight ten for weights one on $v,K$ and three on the other inputs. Take $v$ in \eqref{trilocal} primitive over $\Z_p$ and realize $X=Y$ as before. Thus all factors of $\lambda$ in \eqref{locmult} are integral and nonzero. Here is a finite procedure making their valuations uniformly bounded.

Try precisions $a=1,2,\ldots$. For every primitive $P$ modulo $p^a$ with $C_n(P)=0\bmod p^a$ require witnesses $t_1,\ldots,t_k,v$ modulo $p^a$ with $v$ primitive, all $D_i$ nonzero modulo $p^a$, the quadratic in \eqref{trilocal} zero modulo $p^a$, and $c$ nonzero modulo $p^a$. For some coordinate $j$ require
\[
 b=\operatorname{ord}_p(2s_j(Y)v_j),\qquad
 a>2b,\qquad a>b+\operatorname{ord}_p(c).
\]
All tests are finite. A successful witness works for every exact lift of the input. Lift the center parameters arbitrarily, then apply \cite[Lemma~9.16]{cft48} in $v_j$ with correction divisible by $p^{a-b}$. This preserves primitivity and the valuation of $c$.

The procedure terminates. Otherwise take failing inputs of unbounded precision and pass to a convergent subsequence in $\Z_p^n$. The limit is a primitive exact point. It has the above witnesses at some precision, since the derivative in at least one coordinate is nonzero. Every sufficiently close higher-precision input inherits the witness: lift the center parameters and apply the same Hensel step to its quadratic, which needs no exact cube equation. Reducing back to the higher precision gives a contradiction.

Take $M$ with exponent at each such prime equal to
\[
 (a-1+\operatorname{ord}_p3)\,2^k+3(a-1)(2^k-1)
\]
at its successful precision, and no other prime factors. Now $g=M/\lambda$ belongs to $\Z_p$ locally at every prime. For a nonprimitive point multiply $g$ by its local content. Use zero for the zero point. This gives \eqref{targetlocal} and completes the proof of Theorem~\ref{res}.

\paragraph{Numerical checks.}
The accompanying Python script tests all the exceptional residue moves above. For $n=6$ and $2\le N\le10$ there are $11\,439$ input classes up to permutation. Exactly $1\,553$ solve the raw congruence. The criterion retains $1\,113$, and for each retained class a separate search found an integral lift with coordinates of absolute value at most $96$. The search matches sums of two triples. It supplies no evidence of impossibility in a missed class. The necessity argument proves the exclusions.

\paragraph{Scope.}
The finite search for $M$ can be extremely large. It need never be run to decide the criterion of Theorem~\ref{res}. Even though a fixed finite family suffices for \emph{all} moduli, its witnesses may vary with the modulus. Section~\ref{cancel} supplies separate arguments to recover the exact integral scale for $n\ge8$.

\clearpage
\section{Cancelling the secant multipliers}\label{cancel}
We now give a different exact construction. A secant normally costs $D^3$ in the inverse. Its large prime factors can all be removed \emph{in the polynomial ring}, by coordinating the centers and the final tangent. This leaves four pairs for the last step, even in eight variables.

\begin{thm}\label{eight}
For each $n\ge8$ the maps in Sections~\ref{recipe}--\ref{recovery} give a finite polynomial cover of $\cX_n(\Z)$ with a terminating inverse. This construction does not require \eqref{div}. The upper bounds below are for finiteness only.
\end{thm}

\subsection{Free inputs and the forward maps}\label{recipe}

Use the first four adjacent pairs. The other $n-8$ positions are singletons. Write $V(v)=(v_1,-v_1,\ldots,v_4,-v_4,0,\ldots,0)$, $r(v)=V(v)^{[2]}$ (coordinatewise squares). Write $s_i,u_i$ for pair sum and first minus second. Use the tangent
\[
 G(X,v)=3 B(X,V(v))X-C_n(X)V(v),\qquad r(v)^tX=0 .
\]
For a center $\Psi(t)$ take $v$, a skew matrix $K$ of order four (six upper entries), four first entries and the singletons of $X$ as inputs. Complete $X$ by $s(X)=K(v_i^2)_i$, and set $\Psi(t)=G(X,v)$. This costs $n+6$ inputs. Give $v,K$ weight one and the specified entries of $X$ weight three. Then $\Psi$ has weight ten. Write $[e]t$ for multiplying each input by $e$ to its weight.

Here is a polynomial choice $I(A)$ of center inputs. Put
\[
 a=A_2^2-A_4^2,\quad b=A_3^2-A_1^2,\quad
 U=(a,b,-a,-b,0,\ldots,0).
\]
Take $v=(1,1,0,0)$, $K_{12}=a+b$ with other upper entries zero, and the specified entries of $U$. Thus
\[
 L(A)=\Psi(I(A))=6(a^2-b^2)U,\quad B(A,L(A))=0,\quad
 \delta(A)=B(L(A),A).
\]
The last polynomial is nonzero in the first four entries, e.g. at $(1,2,0,0)$. In particular $T_{L(A)}(A)=\delta(A)A$.

Choose $0\le k\le k_0=5\lfloor n/2\rfloor+19$. Introduce free variables $d_i$ for $1\le i\le k$. Write $E_j=\prod_{i<j}d_i$, $E_{ji}=\prod_{l<j,\,l\ne i}d_l$, $E=E_{k+1}$ and $E^{(i)}=E_{k+1,i}$. With a fresh tuple $t_j^0$ and scalars $z_{ji}$ form, in increasing order,
\begin{equation}\label{ctrnew}
 t_j=E_j t_j^0+\sum_{i<j}[z_{ji}E_{ji}]I(A_i),\qquad
 A_j=\Psi(t_j),\qquad w_j=\text{the four weights in }t_j .
\end{equation}
The first multiplication in $t_j$ is ordinary scalar multiplication. With fresh variables $v^0\in\Z^4$, $R^0,l\in\Z^n$ and $\xi_i,\eta_i\in\Z$ take
\begin{equation}\label{terminal}
 \begin{split}
 v&=Ev^0+\sum_i E^{(i)}\xi_i w_i,\qquad
 R=ER^0+\sum_i E^{(i)}\eta_i A_i,\\
 X&=(r(v)^tl)R-(r(v)^tR)l,\qquad Z_{k+1}=G(X,v).
 \end{split}
\end{equation}
In descending order apply the following operation:
\begin{equation}\label{drop}
 Z_i=\operatorname{drop}_{d_i,3}\big(T_{A_i}(Z_{i+1})\big),\qquad F=Z_1 .
\end{equation}
On a polynomial in $d_i$ the operation sends $\sum a_jd_i^j$ to $\sum_{j\ge3}a_jd_i^{j-3}$. All steps use integer polynomial arithmetic, including at $d_i=0$.

For an explicit finite index bound use $m=1+n(n-1)$ and put
\[
 L_0=0,\quad N_j=L_{j-1}+4,\quad a_j=6N_j+6,\quad
 L_j=m(1000n^4+20a_j+20)\quad(1\le j\le k_0).
\]
Set $H=2^{k_0+2}L_{k_0}$ and $B_0=2048(H+1)\, 2^{k_0+3}$. Use \eqref{final} for this $F$ and every $1\le M<2^{B_0}$, with all centered residue tuples $b$ for which $F(b)\equiv0\bmod M$. Include every output permutation and the zero and opposite-pair maps. There are
\[
 k(n+9)+k(k-1)/2+2n+5
\]
free integers including $g$ in each principal map. Neither $M$ nor the residue tuple belongs to the free inputs. The extra short lengths and unused indices simplify implementation.

\subsection{Why three coefficients disappear}\label{dropwhy}

Let $A,Z$ be polynomial zeros of $C_n$ and $d$ a free variable. Suppose $Z=sA+dR$ with $s$ nonzero modulo $d$ as a polynomial. Put $b=B(A,R),\,h=B(R,A)$. Expansion and cancellation of $d$ give
\[
 3s^2b+3sdh+d^2 C_n(R)=0.
\]
Reducing modulo $d$ in an integral domain of characteristic zero gives $b=db_1$. Cancelling again gives $d\mid sb_1+h$. Thus
\[
 T_A(Z)=d^2 bR-d(sb+dh)A
\]
is divisible by $d^3$ coefficient by coefficient. Its quotient is again a polynomial zero of the cubic.

Fix $i$ and put $d_i=0$, leaving the other variables indeterminate. Every $A_j$ for $j>i$ becomes a nonzero scalar multiple of $L(A_i)$ by \eqref{ctrnew}. In \eqref{terminal}, $v$ and $R$ become scalar multiples of $w_i$ and $A_i$. Since $B(V(w_i),A_i)=0$, $X$ and $G(X,v)$ become scalar multiples of $A_i$. All scalars here are nonzero in the fraction field: $B(A_i,V(w_i))$ and $\delta(A_i)$ are nonzero generically. Indeed $t_i$ varies freely over that field via $t_i^0$, and the dominance and nonvanishing for $\Psi$ are verified below. Each intervening reversed secant preserves this direction with nonzero scalar, since $\delta(A_i)\ne0$ and the other $d_j$ are invertible in that field. Descending induction now justifies every drop. No nonvanishing condition is imposed at evaluation.

An alternative evaluation is to replace all $d_i$ by $d_i+T$, using one extra indeterminate. Compute the raw reverse chain without drops. Its exact monic divisor is $\prod_i(T+d_i)^{3\cdot 2^{i-1}}$, meaning the quotient is $F$ with the same shifted inputs. Read the constant coefficient after monic long division, which only uses additions, subtractions and multiplications. This also works in the ring of pairs in \eqref{final}.

\subsection{Avoiding common prime divisors}\label{newavoid}

For a current point $P$ over $\Q$ of support at least three, assume some $s_i(P)\ne0$ and at least one nonzero coordinate beyond the first four. Put
\[
 A=\Psi(t),\quad D=B(A,P),\quad h=B(P,A),\quad Y=T_A(P).
\]
We need the following pairs of polynomials in $t$ to be relatively prime over $\C$:
\begin{enumerate}
\item $D$ with each of $h,\delta(A),B(A,V(v))$;
\item when $P$ is in general position, any two of the eight $s_i(Y),u_i(Y)$.
\end{enumerate}

First let $A$ vary on the whole cubic cone. Its hyperplane sections through the origin are geometrically integral: the singular points of a projective section satisfy $(A_j^2)_j$ proportional to its normal and so are finite. Reducibility or a repeated component would give a positive dimensional singular set. On $h=0$ the restriction of $D$ has rank at least $\#\operatorname{supp}(P)-2\ge1$, and cannot vanish on that cubic section. For $\delta(A)=0$ project to the first four entries. Over each fixed choice the cubic and $D$ on the remaining $n-4$ slots have coprime leading parts. Indeed the diagonal cubic is irreducible and the quadratic is nonzero. The fiber has dimension at most $n-6$, giving total dimension at most $n-3$. For two distinct tests $f,g$ in (2), common vanishing when $h\ne0$ requires
\[
 f(P)g(A)-g(P)f(A)=0,\qquad f(P)D-hf(A)=0.
\]
The first is a hyperplane. The second quadratic has rank at least $n-2$ and is still nonzero on it. This gives codimension at least two on the cone in each case.

Here are the details of the pullback. Put $\beta=B(X,V(v))$ in the center chart. On $\beta\ne0$ change coordinates to
\[
 A'=X-\lambda V(v),\quad \lambda=C_n(X)/(3\beta).
\]
Conversely $A'$ varies on the cone with $q_{A'}(v)=\sum s_i(A')v_i^2=0$, $B(A',V(v))\ne0$, $\lambda$ is free, $X=A'+\lambda V(v)$ and $K(v_i^2)_i=s(A')$. Then $\beta=B(A',V(v))$ and $A=3\beta A'$. For every such $A'$ the $v$ equation has nonzero gradient at the allowed $v$, and $K$ ranges over an affine space of dimension three. Thus the fibers over $A'$ have dimension seven. For a general $A'$ the nonsingular isotropic cone over the algebraic closure spans the four-space, so such $v$ exist. These arguments also give projective dominance in characteristic $p\ge5$. In particular $B(A,V(v))=9\beta^3$. The codimension bounds persist on this open set.

Finally, the only possible divisorial exception is $\beta=0$. For $v_i$ all nonzero, $s=K(v_i^2)_i$ ranges over a hyperplane. Off $s=0$, the equation $\sum s_i v_i u_i(X)=0$ is one nonzero linear equation in the differences. This gives a single irreducible divisor, with $v$ unrestricted generically. The set $s=0$ here has codimension three. No hyperplane $v_i=0$ is a component, as the other three weights suffice for a nonzero linear equation. Generically on the divisor $C_n(X)\ne0$, since the quadratic part in the differences has rank four before restricting to that hyperplane for general $s$. Thus $A$ is a nonzero multiple of $V(v)$. Now $D$ is generically nonzero by $q_P\not\equiv0$. In (2) every sum test becomes $D s_i(P)$, and each difference test is generically nonzero as well, by setting the corresponding $v_i=0$ in the expression with center $V(v)$ and using the other three weights. This proves both assertions.

\subsection{Local choices and explicit bounds}\label{newloc}
In the inverse we will take $k=k_0$. The forward list of moves on the \emph{target} is
\[
 Y_0=P,\quad D_j=B(A_j,Y_{j-1}),\quad h_j=B(Y_{j-1},A_j),
 \qquad Y_j=T_{A_j}(Y_{j-1}).
\]
The centers for now have independent inputs. Write $Y=Y_k$, $s_i=s_i(Y)$, $u_i=u_i(Y)$ and
\[
 q(v)=\sum s_i v_i^2,\quad \ell(v)=\sum s_i u_i v_i,\qquad
 J=\sum s_i u_i^2=-(\sum s_i^3+4\sum_{j>8}Y_j^{\,3})/3
\]
where in this last sum the subscript denotes a coordinate of $Y$.

\paragraph{Real place.}
Our open requirement is that $q$ have three signs of one kind and one of the other, with $J$ of the majority sign. Start by moving into general position by projective dominance and the birational involution described in Section~\ref{onesec}. We can approximate any transposition: a center supported on two opposite entries in distinct pairs is attained up to scale using just those two weights of magnitude one, with signs giving $B(X,V)=2$ for entries of magnitude one. In any other case add a small opposite pair across two unused pairs, using those weights instead. Such a transposition acts up to the sum of the two entries. We can therefore arrange, writing $P'$ for the current point, that $P'_1+P'_3$ and $P'_2+P'_4$ have opposite signs. Use same-sign pairs if possible. A unique entry of its sign has magnitude exceeding every other magnitude. Avoid equality of the two absolute sums by general position in the open choice (also avoid the corresponding linear equation).

Consider a limiting center $U=(a,b,-a,-b,0,\ldots)$ with
\[
 a^2(P'_1+P'_3)+b^2(P'_2+P'_4)=0 .
\]
Then $ab(a^2-b^2)\ne0$, and the signs can give $B(P',U)\ne0$ and $a+b>0$. It is attained in direction with $v=(1,1,0,0)$. On $C_n(A)=B(A,P')=0$ we can vary the four sums and the singletons near $U$ independently. Indeed on variations fixing these entries the cubic differential contains $3(a^2-b^2)$ along $(1,-1,0,0,\ldots)$, and the other differential is nonzero along $(1,0,-1,0,\ldots)$ where the cubic differential vanishes. Keep the first sum $a+b$, decrease the second to $-a-b-\epsilon$, give the other two sums value $\epsilon>0$ and keep the singletons zero. For small $\epsilon$ this gives $J>0$ for the center. The image is proportional to the center. Nearby centers with $D\ne0$ preserve the desired signs up to simultaneous reversal. They are attainable in direction, since two opposite-sign sums give a binary real zero with $\ell\ne0$ by a sign choice. Padding by first-pair swaps preserves the open requirement. As in Section~\ref{onesec} we can keep general position at each step by small perturbations.

\paragraph{Small primes.}
At each $p\le200$ start from a primitive $p$-adic input. We require a primitive local zero of $q$, with nonzero $\ell$ of controlled valuation. We detail the bounds so no compactness constant needs to be computed.

For any primitive current $P'$ over $\Z_p$ the following $m$ polynomials in the center inputs have product of Gauss valuation at most $1000mn^4$:
\[
 D=B(A,P'),\qquad f(T_A(P'))\quad (f=X_i\pm X_j,\ i<j).
\]
Here Gauss valuation means the minimum valuation of the coefficients. Before substitution these are quadratics in $A$, each with some unit coefficient. For a test with $f(P')=0$ modulo $p$ use the product of nonzero linear forms. Otherwise use a square outside the two slots when possible. With both slots units the square coefficient on the first is $\pm P'_j$, and with only one active slot a cross term suffices.

For a uniform bound take the matrix of all quadratic monomials in $\Psi$ evaluated on the integer grid $0,\ldots,20$ in each input. It has column rank $r=n(n+1)/2$ by dominance, absence of quadratic relations on the cubic, and the degree bound twenty. On this grid $|X_i|\le24020$ and $|\Psi_i|\le 2^{55}n$. A nonzero maximal minor has absolute value at most $r!(2^{110}n^2)^r<2^{1000 n^4}$. The adjugate identity bounds the Gauss valuation of each substituted quadratic by $1000n^4$. Gauss valuations add under multiplication.

In any prescribed input ball $t=t_0+p^{a_j}x$ with integral $t_0$, translation preserves Gauss valuation and the dilation increases it by at most $20ma_j$. Some integral $x$ evaluates the product at valuation at most $L_j$. Indeed, expansion in products of binomial polynomials uses integral finite differences of the values, with monomial denominators of valuation at most the total degree $20m$. Consequently each test, including $D$, has valuation at most $L_j$. After primitive normalization every new pair sum and difference still has valuation at most $L_j$.

Use an unrestricted initial move with this estimate. Subsequent moves need only control the primitive direction modulo $p^3$, up to a unit. In a desired swap the pair sum has valuation at most $L_{j-1}$. The preceding construction gives a center $6U$ for a sparse opposite pair $U$ in distinct pairs, or $6p^{2N_j}(U+p^{N_j}U')$ using an extra disjoint opposite pair $U'$ in two unused pairs. All the inputs are integral by the skew construction of Lemma~\ref{tangent}. The extra perturbation costs at most $L_{j-1}$ digits after normalizing the swap. Even in the second case the output content valuation is at most $4N_j+2+L_{j-1}$. Thus the whole input ball of precision $a_j$ preserves the required primitive residues.

Now follow the parity and unit moves of Section~\ref{onesec}, using a fourth weight zero. For odd $p$ two units give a lifting binary zero as there, and at least three units give three pairs of unit sum since $n\ge8$. At $2$ the all-odd move has the same center with $v=(1,2,0,0)$, multiplied by $3(-56)$, and the primitive output before this scalar costs just one digit. For the four-entry parity flip replace $(1,1,-1,-1)$ by $(1,1+2^{N_j},-1,-1-2^{N_j})$. The center scalar $6(1-(1+2^{N_j})^2)$ has valuation $N_j+2$. Both moves therefore also work throughout the prescribed balls. With two odds at least six evens remain, so the exceptional six-entry case never occurs. After placing the selected entries pad by swaps within the first pair. The step count is at most $k_0$ before padding. The local zero of the primitive form depends only on these residues: a simple unit zero lifts for odd $p$, and at two the selected sum is zero modulo eight with a unit coefficient of weight one.

Returning to unnormalized points, content valuations are at most $(2^j-1)L_{k_0}$ by quadratic homogeneity in the current point. Hence every $D_j$ has valuation at most $2^{k_0}L_{k_0}$. Every final sum and difference has valuation at most $2^{k_0}L_{k_0}$. Flipping a unit coordinate of the primitive local zero changes $\ell$ by twice a product of a sum, a difference and a unit. We may therefore achieve valuation at most $H$ for $\ell$. The residue and valuation conditions persist in open neighborhoods of these choices.

\subsection{Choosing the integral centers}\label{newint}

Normalize a nonzero target by its positive content. Support two is immediate and support one is impossible. Order the coordinates with some $s_i(P)\ne0$ and a nonzero entry beyond the first four. This is possible already with three nonzero entries by placing two of the same sign together. Choose integral center inputs in succession. At every step retain the previously prescribed small-prime balls and real conditions by taking product neighborhoods for the entire list in advance. We require general position over $\Q$ after each step. At primes $p>200$ we maintain the following:
\begin{enumerate}
\item The current point is primitive. The $D_i$ already chosen have disjoint prime supports outside the small primes.
\item If $p\mid D_i$, then $h_i,\delta(A_i),B(A_i,V(w_i))$ are units at $p$. All later center inputs equal $I(A_i)$ modulo the full $p$-part of $D_i$.
\item At the final step, away from every $D_i$, at most one of the eight final sums and differences vanishes modulo $p$.
\end{enumerate}
Indeed, when $p\mid D_i$, the new point is $-h_i A_i$ modulo that prime power. At each later step it remains a unit multiple of $A_i$, with a unit new $D_j$, by the definition of $\delta$. These prescriptions are therefore consistent and need no further avoidance at those primes.

At a fresh large prime use the coprime pairs of Section~\ref{newavoid}, including (2) only in the last step. They exclude exactly the simultaneous events we need to avoid, possibly more. For any finite list of fresh primes we can simply require $D$ and, at the last step, all eight tests to be units. They are nonzero polynomials modulo $p$ by primitivity, the quadratic coefficient check above and dominance. Their total degree is at most $180<p$.

For clarity, apply the argument of Lemma~\ref{line} only to the indicated pairs. Choose an integer real direction in the open set with all test polynomials nonzero, including those expressing general position over $\Q$. Use weighted scaling of the inputs, under which each test is homogeneous. The real conditions are invariant under these scalings, since the projective direction at each subsequent step is unchanged. Include all fresh large primes dividing the directional values of $D$ or the eight required tests in the preceding finite list. On a translate $u+[T]t$ of this weighted direction, a generic $u$ in the prescribed lattice makes the resultants for the indicated pairs nonzero. Indeed the bad translates are contained in a set of dimension at most the input dimension minus one, by adjoining one parameter to the common zero set. At the remaining finitely many prime divisors of the resultants, avoid roots of $D$ and the required tests using their unit leading coefficients and the same weighted total degree bound $180$. Take $T$ sufficiently large and positive with these residues and divisible by the previously prescribed prime powers. This proves the three requirements by induction: at a fresh divisor of $D$, nonzero $B(A,V(v))$ ensures the new point is primitive, and elsewhere use $B(A,Y)=D^2$.

Write $D_i=f_i d_i$ with $f_i>0$ supported on primes at most $200$ and $d_i$ a signed integer prime to those primes. The $d_i$ are pairwise coprime. We can now realize the actual chosen $t_j$ by \eqref{ctrnew}. Take $z_{ji}E_{ji}\equiv1\bmod d_i$ for $i<j$. The residual tuple is divisible by $E_j$ componentwise, giving integral $t_j^0$. Congruences modulo $\pm1$ are vacuous.

\subsection{The last integral point and recovery}\label{recovery}
Put $c_*=\prod_{p\le200}p^H$, the product being over primes. We solve
\[
 q(v)=0,\qquad \ell(v)=c_* .
\]
At small primes scale the local zeros just constructed. At a large prime away from all $D_i$ at least three sums are units, with at least one corresponding unit difference. The finite-field argument of Section~8.6 gives a smooth solution, hence an integral local lift. At a prime power $p^e\Vert d_i$, the final point $Y$ is a unit multiple of $A_i$ modulo $p^e$. Thus $q(w_i)=0\bmod p^e$ and $\ell(w_i)$ is a unit. Scale $w_i$ to the desired linear value modulo $p^e$. The gradient of $q$ is nonzero modulo $p$ because $\ell$ is a unit there. Pairing both gradients with the vector gives $0,c_*$, so they are independent. Hensel lifting preserves the congruence to a scalar multiple of $w_i$.

Let $S=\operatorname{diag}(s_i)$ and $b=(s_i u_i)_i$. Translating by $(c_*/J)S^{-1}b$ reduces the problem to the ternary form $q'$ on $\ker\ell$ with value $a=-c_*^2/J$. This form is indefinite since the removed line has the majority sign. In square classes
\[
 -a\det q' \ \sim\ c_*^2\det(S)/J^2<0 .
\]
Section~\ref{arith} gives a global integral solution preserving the indicated congruences. To see the lattice condition explicitly, first take any integral solution of the linear equation alone (the gcd divides $c_*$ locally at every prime) and an integral basis of its kernel. In these three coordinates translate to the rational center of the quadric, clear denominators with a common integer and impose the resulting congruences at its prime divisors. The ternary approximation statement then applies with the same real sign. Dividing $v$ by its positive content leaves a primitive vector, with $c=\ell(v)$ a positive divisor of $c_*$. This division is by units at every prime of $E$.

Use \eqref{terminal} with $R=Y$. The two scalar congruences $v\equiv E^{(i)}\xi_i w_i$ and $Y\equiv E^{(i)}\eta_i A_i$ modulo $d_i$ have solutions by the preceding construction and the Chinese remainder theorem. Subtract the sums in \eqref{terminal} and divide by $E$ to get the remaining integral inputs. Primitivity gives $l$ with $r(v)^tl=1$, so $X=Y$ and $Z_{k+1}=3cY$. By \eqref{inv} and \eqref{drop} the output on these inputs is $MP$, with
\begin{equation}\label{newM}
 M=(3c)^{2^k}\prod_{i=1}^k f_i^{3\cdot2^{i-1}} .
\end{equation}
Every $f_i$ and $c$ is at most $c_*<2^{2048 H}$, whence $M<2^{B_0}$. Apply \eqref{final} and restore content and order. This proves Theorem~\ref{eight}.

One terminating inverse needs no local arithmetic at run time. Enumerate lengths, orders and raw inputs by increasing simultaneous height, compare $F$ with the primitive target, and keep any nonzero integral multiple of absolute value below the stated bound. The sign is absorbed into $g$. An alternative is to enumerate independent center inputs, primitive $v$ and nonzero divisors $d_i$ of the $D_i$, test the congruences above and use the constructive recovery. The preceding proof guarantees a witness. Neither procedure has a practical running time bound. See Section~\ref{height43} for a different reduction. In six and seven variables the same three-coefficient cancellation is available with three pairs, but prescribing $\ell$ then leaves a binary equation. The ternary strong approximation argument does not apply.

\subsection{An eight-variable computation}\label{newex}
Take
\[
 P=(1,12,-2,-11,5,8,-3,-10),\qquad w=(1,1,0,0).
\]
Use one center, with $K_{12}=3,\ K_{13}=-4$ and the other upper entries zero. Choose the first entries $(1,3,4,0)$. Thus
\[
 \begin{aligned}
 X_1&=(1,2,3,-6,4,0,0,0),& A&=(26,-296,-154,424,-360,0,0,0),\\
 D&=-324900,& h&=-910.
 \end{aligned}
\]
Set $d_1=D$, $\xi_1=1$, $\eta_1=-h$, $v^0=0$, $R^0=P$ and $l=(1,0,\ldots,0)$. This gives $v=w$ and
\[
 X=Y=(-301240,-4168160,509660,3959740,-1952100,-2599200,974700,3249000).
\]
Here $c=-32702599800000$ and $F=(3c)^2P$ exactly. Take
\[
 M=9\,625\,140\,303\,110\,640\,360\,000\,000\,000
\]
with the specified inputs as centered residues. At the raw polynomial level, changing only $d_1$ to zero gives a nonzero zero-sum vector with first coordinate $410841525688776000000000$. The corresponding raw input need not belong to the preceding fixed residue class. This illustrates cancellation. The first four coordinates of $P$ already sum to zero, so a direct tangent also works.

The accompanying script checks both this example and $P=(4,14,-3,-15,6,8,-1,-2,-5)$ with the same center extended by zero. It also recovers both targets with two steps, using $I(A)$ for the second center. These are short checks of the polynomial operations, not a test of all local or approximation arguments.

\clearpage
\section{One paired secant in six or more variables}\label{graphsec}

Here both the secant center and the terminal tangent direction consist of opposite pairs, with any unused slots zero. Their matchings may differ. We remove the entire secant cost, including when the two directions specialize to a line on the cubic. The remaining tangent cost is a separate question.

\begin{thm}\label{graphth}
Fix $n\ge6$ and the two matchings. There is an explicit finite list of unrestricted integer polynomial maps into $\cX_n$ with the following property. Suppose
\[
 C_n(P)=0,\quad D=B(A,P)\ne0,\quad Y=T_A(P),\quad
 B(V,Y)=0,\quad c=B(Y,V)\ne0
\]
for integral paired $A,V$ in those matchings, with the weights of $V$ primitive. Then some value of the list is $(3c)^2P$, with no dependence of the multiplier on $D$ except through $c$. Recovery from this witness requires no prime factorization. Consequently for any fixed positive bound on $|c|$, all targets admitting such a witness are covered exactly by a finite list of polynomial maps into $\cX_n$, without bounding $D$.
\end{thm}

\subsection{A divisibility calculation for differences of squares}\label{graphdiv}

Use a finite graph with vertices $0,\ldots,m$, loops and repeated oriented edges allowed, and $v_0=0$. Define $\theta_e(v)=v_i^2-v_j^2$ on edge $e=(i,j)$. We first give polynomial tuples satisfying
\begin{equation}\label{graphrel}
 d u=h\,\theta(v)^t a
\end{equation}
identically and attaining every integral solution with $d\ne0$. We need no assertion of completeness on $d=0$.

\paragraph{An auxiliary monomial.}
Write $C$ for a connected component, and use all sign patterns $\sigma$ on the nonzero vertices, setting $\sigma_0=1$. For every $\sigma$ take fresh variables $b_\sigma$ and $b_{\sigma,S}$, one for every subset $S$ of the set of components, including the empty set. Put
\[
 G_\sigma=b_\sigma\prod_S b_{\sigma,S}^2,\quad
 L_{\sigma C}=\prod_{S\ni C} b_{\sigma,S},\quad
 N_{\sigma C}=b_\sigma\prod_{S\not\ni C} b_{\sigma,S}^2,\quad
 G=\prod_\sigma G_\sigma .
\]
Thus $L_{\sigma C}^2 N_{\sigma C}=G_\sigma$. With fresh $z_{\sigma C},x_{\sigma i}$ set
\[
 W_{\sigma i}=L_{\sigma C}(\sigma_i z_{\sigma C}+N_{\sigma C}x_{\sigma i})
 \quad(i\in C).
\]
Fix $z_{\sigma C}=0$ in the component containing $0$, and $x_{\sigma 0}=0$. Each edge difference of squares for $W_\sigma$ has factor $G_\sigma$, with quotient
\[
 2z_{\sigma C}(\sigma_i x_{\sigma i}-\sigma_j x_{\sigma j})
       +N_{\sigma C}(x_{\sigma i}^2-x_{\sigma j}^2).
\]
With fresh $y$ ($y_0=0$) take
\[
 v'=G y+\sum_\sigma \Big(\prod_{\tau\ne\sigma}G_\tau\Big)W_\sigma .
\]
Then $\theta(v')=G\Theta$ with $\Theta$ integral polynomial. In the square expansion the diagonal quotients use the displayed expression and each mixed product already contains $G$. Delete the indicated monomial factors before evaluation.

We claim this realizes $G=g,\ v'=2v$ for every positive $g$ dividing all $\theta_e(v)$. To see this without factoring, start with $2,g$, the absolute vertex entries and all absolute sums and differences between vertices, dropping zeros, ones and duplicates. Repeatedly replace two distinct bases sharing a gcd $b>1$ by $b$ and their quotients by $b$, again discarding ones and duplicates. The product of the distinct bases decreases strictly. Every original nonzero number remains a product of the final pairwise coprime bases. One base is $2$ and the others are odd. For a base $p$ write $\nu$ for its exponent in such products, with $\nu(0)=\infty$. On the numbers so represented divisibility by powers of $p$ is measured by this exponent, even for composite $p$.

Consider a base with $e=\nu(g)>0$. Entries in each component have congruent squares modulo $p^e$ by following paths. Put
\[
 r_C=\min\big(\lfloor e/2\rfloor,\min_{i\in C}\nu(v_i)\big).
\]
If all entries have order at least $\lceil e/2\rceil$, take common value zero. This case includes the component of $0$. Otherwise choose an entry $v_j$ of order $r_C<e/2$. For each $i$ the product $(v_i-v_j)(v_i+v_j)$ is divisible by $p^e$. The two orders sum to at least $e$, and the smaller is at most $r_C+\nu(2)$ because their difference is $2v_j$. Hence for a suitable sign
\[
 2v_i\equiv \sigma_i\,2v_j\pmod {p^{e-r_C}}.
\]
The factor two includes the dyadic case. The use of both sums and differences in the original list ensures this argument for a composite base as well.

Assign $p^e$ to the resulting pattern $\sigma$. Starting all monomial inputs at one, multiply $b_\sigma$ by $p^{e\bmod 2}$ and, for each $1\le l\le\lfloor e/2\rfloor$, multiply $b_{\sigma,S_l}$ by $p$ for $S_l=\{C:r_C\ge l\}$. Thus $L_{\sigma C}$ has order $r_C$, and $L_{\sigma C}N_{\sigma C}$ has order $e-r_C$. The displayed congruence allows $W_{\sigma i}$ to realize $2v_i$ modulo $p^e$, or this vector times any common unit. First match the common signed value with $L_{\sigma C}z_{\sigma C}$ modulo $p^{e-r_C}$ and then correct each entry separately. Take the common unit inverse to $\prod_{\tau\ne\sigma}G_\tau$. Combine all bases by the Chinese remainder theorem. The remaining difference is divisible by $G=g$, so $y$ completes the claim.

\paragraph{The remaining linear equation.}
Take new scalars $t,h_0,q$, a skew matrix $K$ on the edges and a fresh edge vector $x$. Form
\[
 d'=tGq,\quad h'=th_0,\quad a'=K\Theta+qx,\qquad u'=h_0\Theta^t x .
\]
Then $d'u'=h'\theta(v')^ta'$. At a target of \eqref{graphrel}, put $t=\gcd(d,h)$, $h_0=h/t$, $g=\gcd(d/t,(\theta_e(v))_e)$ and $q=d/(tg)$. For $\theta_0=\theta(v)/g$ we have $\gcd(q,(\theta_{0e})_e)=1$ and $q\mid\theta_0^t a$. Take $w$ with $w^t\theta_0\equiv1\bmod q$ and $K=aw^t-wa^t$. By the claim, $\Theta=4\theta_0$. Thus $K\Theta\equiv4a\bmod q$ and we can take $a'=4a$. The resulting $u'$ equals $16u$.

The polynomial tuple $(16d',16h',8v',4a',u')$ has therefore attained $16(d,h,v,a,u)$. Divide it by the \emph{fixed} 16 using all permitted input residues as in \eqref{final}, with no multiplier $g$ from that formula. The output satisfies \eqref{graphrel} identically by the displayed scaling and the identity for the primed tuple. This proves the divisibility assertion.

\subsection{A formula valid also on the exceptional line}\label{graphdrop}

Write $V$ with weights $v_i$ on its pairs and zeros elsewhere. Each pair of $A$ with weight $a_e$ gives an edge from the vertex of its first slot to that of its second slot in the matching of $V$, using vertex zero for unused slots. Then $B(V,A)=\theta(v)^ta$. Take the polynomial tuples of \eqref{graphrel}. With two new free vectors $l,P_0$ put
\[
 e=B(V,l),\quad t=eh,\qquad U=eP_0-(u+B(V,P_0))l,\qquad X=tA+dU .
\]
Here $B(V,X)=0$ identically. In particular $tB(V,A)=-dB(V,U)$. Use
\[
 \begin{aligned}
 b&=B(A,V),& a_*&=B(V,A), & \gamma&=\sum_i A_iU_iV_i,\\
 \alpha&=B(A,U),&\beta&=B(U,A), & r&=B(U,V),\quad f=C_n(U),\\
 p&=t^2b+2td\gamma+d^2r,& Q&=3t^2\alpha+3td\beta+d^2 f .
 \end{aligned}
\]
Set
\begin{equation}\label{shortdrop}
 \begin{aligned}
 R&=3p U-QV,\qquad s=3pt,\\
 L&=6t\gamma\alpha+3d r\alpha-3t\beta b-d f b,\\
 W&=3p(3t r\alpha-t b f+3d r\beta-2d f\gamma)
          +Q\big((3t\beta+d f)a_*-3t\alpha B(V,U)\big),\\
 F&=LR-WA .
 \end{aligned}
\end{equation}
Indeed $Z=3B(X,V)X-C_n(X)V=sA+dR$ and $B(A,R)=dL$. Expanding $sL+B(R,A)$ gives $3pd(3t r\alpha-t b f+3d r\beta-2d f\gamma)+Q^2a_*$. Since $Qa_*=d((3t\beta+d f)a_*-3t\alpha B(V,U))$, the sum is $dW$. Consequently
\[
 T_A(Z)=d^3 F .
\]
No assumption on $s$ modulo $d$ is needed. Each residue substitution has nonzero polynomial $d$ since $tGq$ in the preceding construction is nonzero as a polynomial and the input substitutions are full rank. Cancelling in the polynomial ring gives $C_n(F)=0$, including at inputs with $d=0$.

In Theorem~\ref{graphth} take $d=D$, $h=-B(P,A)$, $P_0=P$. From $B(V,Y)=0$ we have $u=-B(V,P)$ in \eqref{graphrel}. Choose $l$ with $B(V,l)=1$ by primitivity. Then $U=P$, $X=Y$, $Z=3cY$. Equation~\eqref{inv} gives $F=(3c)^2P$. Apply \eqref{final} with $M=(3|c|)^2$ for the bounded assertion.

\paragraph{Scope and a check.}
For the six-variable example on page~\pageref{sixcheck} we have $B(A,V)=0$, $D=-9$ and $c=792$. The last fixed divisor drops from $4\,115\,479\,104$ to $5\,645\,376$. The input residue step modulo $16$ above is separate. In particular no bound on $D$ is needed in this one-step family. Neither existence of the required one-step witness for every target nor uniform boundedness of $c$ is proved. The absence of factoring concerns the conversion of a given witness. Finding its tangent weights may still require solving a conic.

\subsection{The remaining tangent multiplier is unbounded for six terms}\label{unbounded}

\begin{prop}\label{oddbar}
There are primitive six-term targets $P$ in general position admitting a direct paired tangent witness, for which \emph{every} nonzero terminal value $B(Y,V)$ after any number of paired secants is arbitrarily large in absolute value. Here $Y$ denotes the actual iterated polynomial value with no intermediate divisions, and $V$ can use any matching. This holds in particular for the witness condition of Theorem~\ref{graphth}, even on targets admitting a one-step witness.
\end{prop}
\begin{proof}
Let $t$ be a positive odd integer and take
\[
 \begin{aligned}
 X&=(1+t,1+2t,-1+4t,-1-7t,1+3t,-1-3t+3t^2),\\
 V_0&=(1,-1,1,-1,0,0),\qquad b=-4(3t+2),\\
 h&=t(3t^4-9t^3+6t^2-24t-19),\qquad R=bX-hV_0 .
 \end{aligned}
\]
Direct expansion gives $B(V_0,X)=0$, $B(X,V_0)=3tb$ and $C_6(X)=9th$. Thus the tangent at these inputs equals $9tR$ and
\[
 C_6(R)=0,\qquad B(V_0,R)=0,\qquad B(R,V_0)=3tb^3\ne0 .
\]
At $t=1$ we get $R=(3,-103,-17,117,-80,20)$, so general position fails for only finitely many $t$. Since
\[
 R\equiv-8(1,1,-1,-1,1,-1)\pmod t,
\]
the content of $R$ is coprime to $t$. Put $P=R/\operatorname{cont}(R)$. Then $P$ is still a unit multiple of the same sign vector modulo $t$. The witness with $V_0$ survives. Swapping any two coordinates by a sparse opposite-pair center also gives a one-step witness, using the swapped $V_0$ and the nonzero sum of the two coordinates.

Whenever all six entries of $Y$ have the same square modulo $t$, every integral paired $A$ satisfies $B(Y,A)\equiv0\bmod t$. Therefore
\[
 T_A(Y)\equiv B(A,Y)Y\pmod t.
\]
The common-square condition persists even if the scalar is a nonunit. By induction $t\mid B(Y,V)$ at the end of every such chain, regardless of its length or the matching of $V$. Hence every nonzero terminal value has absolute value at least $t$. The resulting primitive targets include infinitely many distinct points since $B(P,V_0)\ne0$.
\end{proof}

This limits the strategy of bounding the \emph{raw} final tangent value after the cancellation in Theorem~\ref{graphth}. It does not apply to a move using a center of nonzero coordinate sum, to a chain that divides intermediate content, or to arbitrary parametrizations. In fact $R$ itself is a single polynomial tuple. The example suggests testing such changes before lengthening a chain of paired moves.

\paragraph{A center that removes this local obstruction.}
For $U=(1,1,-1,-1,1,-1)$ use
\[
 A=(3,4,5,-6,0,0),\quad W=(1,2,-1,-2,-2,2),\quad
 Z=T_A(U)=(-54,-60,6,72,-36,36).
\]
Then $C_6(A)=0$, $\sum A_i=6$, $B(A,U)=-36$, $B(W,A)=0$ and $B(A,W)=-56$. In particular this center is available in a three-pair tangent chart up to a fixed scalar. With pairs $(1,3),(2,5),(4,6)$ the sums of $Z$ are $(-48,-96,108)$. We have
\[
 B(W,Z)=0,\qquad B(Z,W)=-288 .
\]
If $P\equiv\lambda U\bmod t$ with $\lambda$ a unit, then $T_A(P)\equiv\lambda^2Z\bmod t$. At every prime $p>3$ dividing $t$, the quadratic in the weights has a zero modulo the full $p$-part of $t$ at $(1,2,-2)$, with derivative $-96\lambda^2$ modulo $p$ in the first weight. It lifts over $\Z_p$ while the new tangent value remains a unit. This gives local choices only. It does not supply one global integral weight vector with bounded tangent value.

\clearpage
\section{Short integral formulas and a limit on one-step recovery}\label{shortsec}
We give two ways to avoid the large raw tangent value of Proposition~\ref{oddbar}. The first applies to general paired tangent witnesses. The second replaces a whole section of the cone by a different formula. It also gives two sections in seven variables. We then move off these sections and test the limits of that procedure. None of this section uses \eqref{div}.

\subsection{Two factors in a direct tangent}\label{saturate}
For fixed $n\ge6$ write $L_\tau$ for the space of opposite pairs in a matching $\tau$, with any single slot zero. We use full matchings throughout, allowing zero weights. Write
$G(X,V)=3B(X,V)X-C_n(X)V$.

\begin{prop}\label{satth}
Let $P,V$ be primitive integral vectors with $C_n(P)=0$, $V\in L_0$ for one matching, $B(V,P)=0$ and $c=B(P,V)\ne0$. Set
\[
 e=\gcd_{i<j}(P_i V_j-P_j V_i),\qquad
 X=(P-\lambda V)/e,
 \qquad \lambda=w^tP,\quad w^t V=1.
\]
For each matching $\tau$ let $g_\tau$ be the gcd of all pair sums and single entries of \emph{both} $X$ and $V$ in $\tau$, and set $m=\operatorname{lcm}_\tau g_\tau$. A fixed integer polynomial construction for given $n$ and $L_0$ attains
\[
                  \frac{3c}{e^3m}\,P .
\]
In particular $e^3m\mid 3c$. For each fixed bound on $|3c/(e^3m)|$, finitely many polynomial maps into $\cX_n$ attain all such targets exactly.
\end{prop}
\begin{proof}
The vectors are independent by the assumption on $c$. Contracting the minors against $w$ proves integrality of $X$. We have $B(V,X)=0$. On this hyperplane
\[
 G(X+jV,V)=G(X,V),\qquad G(eX,V)=e^3G(X,V).
\]
Thus $e^3G(X,V)=3cP$. None of the $g_\tau$ is zero, since $X,V$ in the same space would give $G(X,V)=0$.

Take independent variables $d_\tau$, $M=\prod_\tau d_\tau$ and $M_\tau=\prod_{\rho\ne\tau}d_\rho$. Form
\[
 V'=M V_*+\sum_\tau M_\tau V_\tau,\qquad
 X_0=M R+\sum_\tau M_\tau R_\tau,
\]
where $V_*\in L_0$, $V_\tau\in L_0\cap L_\tau$, $R_\tau\in L_\tau$ and $R$ is arbitrary. All are linear formulas with independent integer inputs. The union of the two matchings consists of even alternating cycles and paths, counting a shared edge twice. Use one alternating weight per cycle and zero on every component with a single slot from either matching. These formulas describe the intersection over every residue ring as well.

With a fresh vector $l$ set $X'=B(V',l)X_0-B(V',X_0)l$. Now $B(V',X')=0$. Modulo each $d_\tau$, both $X'$ and $V'$ lie in $L_\tau$, so $G(X',V')$ is divisible by $M$ in the polynomial ring. Delete this monomial before evaluation. The resulting tuple has zero cube sum identically, including when some $d_\tau=0$.

For recovery choose pairwise coprime $d_\tau\mid g_\tau$ with product $m$ by assigning each maximal prime power to a matching attaining it. Equivalently one can separate coprime bases as in Section~\ref{graphdiv}. Prescribe $V_\tau,R_\tau$ modulo $d_\tau$ as $V,X$ times the inverse of $M_\tau$, ignoring moduli one. Then $V_*,R$ complete the values $V'=V$, $X_0=X$. Choose $B(V,l)=1$ by primitivity. This gives $X'=X$ and proves the formula. Use \eqref{final} for the fixed bound.
\end{proof}

For Proposition~\ref{oddbar} let $g$ be the content of $R$ there. The original $X$ and $V_0$ have minors of gcd one since the first pair sum $2+3t$ and the fifth entry $1+3t$ differ by one. Thus $g=\gcd(b,h)$ and $e=|b|/g$. For odd $t$, $h$ is odd and the absolute resultant of $3t+2$ and $h$ is $474=2\cdot3\cdot79$. Since $3\nmid 3t+2$ we have $g\mid79$. The new $X$ in Proposition~\ref{satth} differs from the old one up to sign by an integral multiple of $V_0$. In pairs $(1,4),(2,3),(5,6)$ the old $X$ has sums $-6t,6t,3t^2$ and $V_0$ has sums zero. This gives gcd $3t$. The original matching gives gcd $\gcd(3t+2,3t^2)=1$. All other matchings pair a zero of $V_0$ with a unit, or pair equal units, in which latter case the fifth and sixth entries of $X$ have odd sum. Thus $m=3t$ and
\[
           \left|\frac{3c}{e^3m}\right|=3g\in\{3,237\} .
\]
Both values occur, for instance at $t=1$ and $t=131$. The bound is uniform on the primitive family, despite the unbounded raw value. The next construction uses only parity on the entire section containing this family.

\subsection{Three sections with nineteen free integers}\label{ringsec}
Write the initial four entries as $a,b,c,d$, and impose $a+b+c+d=0$. Let $x,y$ or $x,y,z$ denote the remaining entries.
\begin{thm}\label{ringth}
Each of the following sets of ordered integral solutions of $C_n=0$ has a finite polynomial cover with nineteen free integers per map.
\begin{center}
\begin{tabular}{cll}
\toprule
Case & Terms & Conditions on the entries\\
\midrule
$\mathrm E$ & six & $a+b+c+d=0$\\
$\mathrm M$ & seven & $a+b+c+d=0,\quad x+y=2z$\\
$\mathrm S$ & seven & $a+b+c+d=0,\quad x+y+z=0$\\
\bottomrule
\end{tabular}
\end{center}
Any permutation of the positions is allowed. Recovery uses gcds in $\Z$ and two Euclidean quadratic rings. It requires no integer factorization. The only fixed denominator in the formula is two, removed by parity classes.
\end{thm}

Set $U_1=a+b$, $U_2=a+c$, $U_3=b+c$. The first four cubes sum to $-3U_1U_2U_3$. In case $\mathrm E$ we have $3\mid x+y$ by reduction modulo three. Use the following rank-two rings, writing $Z=(u,v)$ in the usual basis $1,\omega$ with $\omega^2+\omega+1=0$, or $1,\sqrt{-2}$, or in the two product coordinates.
\[
\begin{array}{c|c|c|c|c|c}
 &\text{ring}&N(Z)&L(Z)&\text{tail } H(Z)&\epsilon\\\hline
 \mathrm E&\Z[\omega]&u^2-uv+v^2&v&(u+v,2v-u)&3\\
 \mathrm M&\Z[\sqrt{-2}]&u^2+2v^2&u&(u+v,u-v,u)&1\\
 \mathrm S&\Z\times\Z&uv&-u-v&(u,v,-u-v)&1
\end{array}
\]
All admissible tails have this form. The cubic equation becomes
\begin{equation}\label{threeproduct}
               U_1 U_2 U_3=\epsilon L(Z)N(Z).
\end{equation}

\paragraph{Formula.}
Take ten variables $h_I$ indexed by triples of nonnegative integers of sum three, and put
\[
 H_0=\prod_I h_I,\qquad f_j=\prod_I h_I^{I_j}\quad(1\le j\le3).
\]
The other nine inputs are three ring elements $P,Q,W$ and three integers $r,s,l$. Choose the index of one slot for the factor $3$ in case $\mathrm E$, putting $\epsilon_j=1$ in every other slot. In the two remaining cases all $\epsilon_j=1$. Compute
\[
 \begin{aligned}
 J&=PQ,\qquad L(J(u,v))=\alpha u+\beta v,\\
 K&=l(\beta,-\alpha)+rsW,\qquad Z=H_0 JK,\\
 (r_1,r_2,r_3)&=(r,s,L(JW)),\qquad (Z_1,Z_2,Z_3)=(P,Q,K),\\
 U_j&=\epsilon_j f_j r_j N(Z_j).
 \end{aligned}
\]
Since $L(JK)=rsL(JW)$ and $f_1f_2f_3=H_0^3$, equation \eqref{threeproduct} holds identically. Output
\begin{equation}\label{nineteen}
 \tfrac12\big(U_1+U_2-U_3,\ U_1+U_3-U_2,\ U_2+U_3-U_1,\
     -U_1-U_2-U_3,\ 2H(Z)\big).
\end{equation}
For each permitted permutation and slot index take the bit vectors $b$ of length nineteen for which the numerator is even at $b$. Substitute $b+2t$ in that numerator and apply \eqref{final} with fixed divisor two. Each $t$ is completely free. This specifies the finite list without a parity test on its free inputs.

\paragraph{Recovery of the factors.}
First suppose the right side of \eqref{threeproduct} is nonzero. Remove the factor $\epsilon$ from a slot divisible by it. Write $Z=H_0 Z'$ with $H_0>0$ the coordinate gcd. Distribute $H_0^3$ among the three remaining slots by taking gcds with one copy of $H_0$ at a time. To retain the ten inputs, start with the single factor $H_0$ carrying label $(0,0,0)$. At each pass split every current factor among the slots by successive gcds, dividing the slot by the piece it takes and adding one to the corresponding component of that piece's label. The entire factor is consumed because the product remaining is divisible by it. After three passes multiply pieces with identical labels. This gives the $h_I$ and permits removal of $f_j$ from slot $j$. Denote the signed remainders by $b_j$, with product $L(Z')N(Z')$.

Every positive divisor $m$ of $|N(Z')|$ can be extracted as the norm of a ring divisor of $Z'$. In the product ring distribute $m$ between the two coordinates by gcd. In either quadratic ring take the ring gcd of $m$ and $Z'$. Rounding both rational coordinates independently in the division algorithm leaves norm at most $3/4$ before rescaling, so this gcd exists. To see its norm, the quotient by $(Z')$ has additive group cyclic of order $|N(Z')|$. Indeed the multiplication matrix has entries of gcd one by primitivity and determinant $N(Z')$. Quotienting further by $m$ gives order $m$. The remaining ring factor is still primitive, since an integer dividing both its coordinates would divide $Z'$.

In case $\mathrm M$, if $N(Z')$ is even, its order at two is exactly one, since $Z'$ then has even first coordinate and odd second coordinate. Reserve that factor two for slot three, permuting the slots so $b_3$ is even. Permutations of the three $U_j$ are induced by permutations of $a,b,c$. For the first two slots successively extract a factor from $Z'$ of norm the gcd of the absolute slot and the absolute remaining norm, omitting the reserved two. Call the factors $P,Q$ and the remainder $K$. The remaining norm divides $b_3$ by the product identity. Use signed quotients $r_j=b_j/N(Z_j)$, so $r_1r_2r_3=L(JK)$. In the split ring the last norm may be negative, as allowed by this rule.

\paragraph{Recovery of the last linear expression.}
The row $(\alpha,\beta)$ is primitive. For $J=(p,q)$ it is $(q,p-q)$ in $\mathrm E$, $(p,-2q)$ in $\mathrm M$ and $(-p,-q)$ in $\mathrm S$. The element $J$ divides the primitive $Z'$ and its first coordinate is odd in the only case needing this extra condition, namely $\mathrm M$. Take $r=r_1$, $s=r_2$ and integers $i,j$ with $i\alpha+j\beta=1$. If $K=(k_1,k_2)$ take $l=jk_1-ik_2$. Then
\[
            K-l(\beta,-\alpha)=(i,j)L(JK).
\]
Thus $W=(i,j)r_3$ works. One may reduce $l$ modulo $|rs|$ and adjust $W$ accordingly. This recovers the given point, including its exact scale.

If the right side is zero, choose $U_3=0$. In the split case permute the tail so $z=0$, possible since $xyz=0$. In all cases $L(Z)=0$. Take $P=Q=1$ in the ring, all $h_I=1$, $W=0$, and put any factor three in slot three. The row at $J=1$ is primitive, so choose $l$ with $Z=l(\beta,-\alpha)$. Take $r=U_1,s=U_2$. The same formulas work. In either case the recovered inputs give one of the permitted parity classes. This proves Theorem~\ref{ringth}.\qed

\subsection{Recovery from ordered coordinates after one or two moves}\label{shortmoves}
For a nonzero primitive integral target $P$ and a paired center $A$ put
\[
 D=B(A,P)\ne0,\quad e=\operatorname{cont}(T_A(P)),\quad
 Y=T_A(P)/e,\qquad \kappa=D^3/e^2 .
\]
By \eqref{inv}, $T_A(Y)=\kappa P$. In particular $\kappa$ is an integer since $P$ is primitive. This gives a different sufficient condition for exact recovery, with no bound required on the raw tangent value. The contents and divisions here belong to the inverse.

Fix a positive bound $K_0$. If $Y$ is in a section of Theorem~\ref{ringth} and $1\le|\kappa|\le K_0$, take the nineteen-input numerator $F$ of \eqref{nineteen} and use $T_A(F)$ with fixed divisor $4|\kappa|$. If the next inverse move with paired center $A'$ has primitive result $Y'$ in one of these sections and multiplier $\kappa'$ also bounded by $K_0$, use
\[
             T_A(T_{A'}(F))\qquad\text{with fixed divisor }
                  16|\kappa|\,|\kappa'|^2 .
\]
Here $F$ attains $2Y'$ in the latter case. Each center adds three free weights. As before, for each modulus $M$ in these lists take the residue vectors with $F$ even and the final numerator zero modulo $M$, followed by the substitution $b+Mt$ and \eqref{final}. A free overall multiplier restores the original content and the sign of $\kappa$. This gives $20,23,26$ free integers respectively with the optional multiplier. The forward formulas have no search or variable denominator. The zero target is included.

For example the target $(2,7,55,-1,-21,-54)$ from Section~\ref{sixcheck} uses
\[
 A=(1,0,-2,-1,0,2),\quad D=e=5,\quad Y=(45,7,-31,-44,-21,32).
\]
The entries in positions $1,2,3,5$ sum to zero. Thus $\kappa=5$ and the single residue modulus in this formula is $20$. The earlier modulus $16(3\cdot792)^2$ was for a different witness and different inputs.

\subsection{An infinite test with no direct isotropic pairing}\label{hardprogression}
\begin{prop}\label{progression}
Infinitely many primitive six-tuples in general position satisfy all of the following.
\begin{enumerate}
\item Every one of the fifteen direct paired tangent equations \eqref{qpair} is anisotropic at some finite place.
\item Every nonzero raw final tangent value after any number of paired secants is at least $t$ in absolute value, with $t$ arbitrarily large along the family.
\item They are recovered by the one-step formula of Section~\ref{shortmoves} with $|\kappa|=1$ and a fixed center, while $|D|$ tends to infinity.
\end{enumerate}
\end{prop}
\begin{proof}
Put $A=(0,0,-1,2,-2,1)$ and $P(t)=T_A(Y(t))$. In \eqref{nineteen} take
\[
 (U_1,U_2,U_3)=(2,t,3t(1+2t^2+4t^4)),\qquad Z=(-1,2t^2)
\]
in case $\mathrm E$ to define $Y(t)$ for positive odd $t$. Equation \eqref{threeproduct} holds, the first two entries sum to two and the last is odd, so $Y(t)$ is integral and primitive. Modulo $t$ it reduces to $U=(1,1,-1,-1,-1,1)$. We have $B(A,U)=-8$ and $B(U,A)=0$, so $P(t)\equiv-8U\bmod t$. The induction of Proposition~\ref{oddbar} proves the second assertion.

Write $d=B(A,Y(t))$, $h=B(Y(t),A)$. Direct expansion and the Sylvester determinant give
\[
\begin{aligned}
 d&=-18t^5-9t^3+12t^2-6t-8,\\
 h&=t(36t^9+36t^7+33t^5+36t^4+20t^3+18t^2+20t+12),\\
 |\operatorname{Res}_t(d,h)|&=2^{26}3^{10}\cdot73\cdot18773 .
\end{aligned}
\]
Any prime dividing the content of $P(t)$ divides $d$ since $B(A,P(t))=d^2$, hence divides $h$ as well. At $t=1$,
\[
 Y=(-9,11,10,-12,1,5),\qquad P=(261,-319,-79,-74,393,-356).
\]
This $P$ is primitive. Take $t=1+jN$, $j\ge0$, where
\[
 N=2\cdot3\cdot73\cdot18773\prod_{p\in\{5,7,11,13,37,109,157\}}p^2 .
\]
This keeps $P(t)$ primitive. In the inverse $D=d^2$, $e=|d|^3$ by \eqref{inv}, and $|\kappa|=1$. The primitive point recovered is $\operatorname{sgn}(d)Y(t)$, still in the section.

List the pairs with smaller indices first and in increasing order of their first indices. Order the fifteen matchings lexicographically. The following entries $(i,p)$ give the pair whose sum has valuation one at $p$.
\[
\begin{array}{ccccc}
(3,37)&(2,157)&(2,5)&(1,13)&(1,7)\\
(1,7)&(1,11)&(2,37)&(1,11)&(1,109)\\
(3,5)&(1,109)&(1,5)&(1,5)&(1,5)
\end{array}
\]
Indeed at $t=1$ the other two sums $b,c$ satisfy $(-bc)^{(p-1)/2}\equiv-1\bmod p$ in each entry. The table is read by rows. These tests persist modulo $p^2$ along the progression. Thus a primitive local zero would have the other two weights zero modulo $p$, forcing the remaining one zero as well. General position and the absence of any four-term linear zero hold at $t=1$ and hence with finitely many exceptions. Growth of $D$ gives infinitely many distinct targets.
\end{proof}

\subsection{Why unrestricted weights in one move do not suffice}\label{shortlimit}
\begin{thm}\label{onebar}
For $n=6,7$ there are infinitely many primitive integral points $P$ in general position with no four coordinates summing to zero, such that $T_A(P)$ has no four coordinates summing to zero for \emph{any} paired rational center $A$ with $B(A,P)\ne0$. In particular the direct and one-step formulas in this section miss these directions even if the scale bound is removed.
\end{thm}
\begin{proof}
Fix four positions and let $\Lambda$ be their sum. Fix a matching for $A$, with three pairs and a single unused position when $n=7$. Orient crossing pairs from inside to outside the four positions. Write their number as $k$. When $k=0$ we have $\Lambda(T_A(P))=B(A,P)\Lambda(P)$. For $k>0$ assign a fresh prime $p>37$ with $p\equiv335\bmod444$ to this choice of positions and matching. Such primes exist by the same progression theorem as in Section~\ref{limit}.

Use two active pairs and a third pair with entries $(p,0)$ in the prescription for $P$ modulo $p^2$. Put zero in any single position for $k<3$. For $k=2$ take two crossing pairs as the active ones, with entries $(3,5)$ and $(4,-6)$ respectively. For $k=1$ the single position is inside, and there is one pair entirely inside and one entirely outside. Use $(3,5)$ on the crossing pair, $(4,-6)$ on the inside pair, and $(p,0)$ on the outside pair. For $k=3$ put $(1,1)$ on both active pairs. In the single position, necessarily inside, choose $u$ with $u^3\equiv-4\bmod p^2$. Cubing is bijective on these units since $p\equiv2\bmod3$. Here $2+u$ is nonzero modulo $p$ as $(-2)^3\ne-4\bmod p$. Each prescription solves $C_n=0\bmod p^2$.

Let $x,y,z$ be the center weights on the two active pairs and the third pair respectively. Consider
\[
 Q=\Lambda(P)B(A,P)-B(P,A)\Lambda(A).
\]
Modulo $p$ its binary part is given below, together with the discriminant.
\[
\begin{array}{c|c|c|c}
 k&\Lambda(P)\bmod p& Q(x,y,0)\bmod p&\text{discriminant}\\\hline
 2&7&72x^2+36xy+6y^2&-432\\
 1&1&24x^2+20xy-2y^2&592\\
 3&2+u&2(2+u)(x^2+y^2)&-16(2+u)^2
\end{array}
\]
The first two discriminants are $-3\cdot12^2$ and $37\cdot4^2$. Both are nonsquares by quadratic reciprocity since $p\equiv2\bmod3$ and $p\equiv2\bmod37$. The third is a nonsquare since $p\equiv3\bmod4$. All terms involving $z$ vanish modulo $p$. Its square coefficient modulo $p^2$ is $p\Lambda(P)$, of order one, and each mixed coefficient involving $z$ is divisible by $p$. A primitive local zero must have $p\mid x,y$ and then $p\mid z$, which is impossible.

Apply Theorem~\ref{res} to the combined prescriptions. For general position one may add at a fresh prime the reduction of a general-position point, for instance $(261,-319,-79,-74,393,-356)$ or $(1,3,8,-2,-4,-5,-7)$ respectively, avoiding all coordinate zeros and coincidences up to sign. For each four-set there is a crossing choice, hence its sum is nonzero. The resulting point is primitive at every prescribed prime. Removing global content preserves all nonvanishings and anisotropy. To obtain arbitrarily many directions, exclude any given finite list by an additional fresh prime at which the prescribed vector is a nonzero multiple of $(1,-1,0,\ldots,0)$ and each listed general-position point has all entries nonzero. This is again permitted by Theorem~\ref{res}.

Finally a one-step output in general position cannot have $B(A,Y)=0$ at its input $Y$, since it would then be a multiple of the paired center. Otherwise \eqref{inv} takes its direction back to that of $Y$. This proves the stated exclusion for the forward formulas as well.
\end{proof}

\paragraph{Computational scope.}
The accompanying calculator uses $K_0=64$. The direct test checks the three stated sections for all orders. Its additional search uses paired weights of height at most two for one move, then a limited search with height one for both moves. Among primitive targets of height at most fifteen, without zero entries or opposite pairs and identified up to permutation and simultaneous negation, the counts first found at zero, one and two moves were $(21,35,0)$ out of $56$ for six entries and $(76,175,9)$ out of $260$ for seven. Repetitions of the same signed entry were allowed. These are finite tests, with no assertion that two moves suffice in general. Theorem~\ref{onebar} concerns a single move even with unlimited weights.

\clearpage
\section{One move with bounded cost and unrestricted weights}\label{normal}
The obstruction in Theorem~\ref{onebar} concerns rational directions. There is also an effective integral question. Fix $K_0\ge1$ and ask whether the inverse of Section~\ref{shortmoves} can reach a specified section with $|\kappa|\le K_0$, using any integral paired center. In this section the cost of a move means $|\kappa|$, with both points taken primitive as in Section~\ref{shortmoves}. No bound on the three weights is imposed.

\begin{thm}\label{level}
Fix a primitive integral point $P$ on $\cX_n$ for $n=6,7$ and a matching of the center. Write
\[
 s_i=P_{j_i}+P_{k_i},\quad b_i=P_{j_i}^2-P_{k_i}^2,\quad
 G=\gcd(s_1,s_2,s_3,\text{any single entry of }P).
\]
The center $A=A(a)$ has entries $(a_i,-a_i)$ on these three pairs and zero elsewhere. Write the desired section as a system $\mathcal L(Y)=0$ of integral linear equations, and put
\[
 S=\mathcal L(P),\qquad R a=\mathcal L(A(a)).
\]
Assume $S\ne0$. If $G=0$ or $b=0$ there is no such move. Otherwise a move of cost at most $K_0$ exists if and only if the following finite list contains a system with an integral solution $a$.
\begin{equation}\label{levels}
\begin{gathered}
 \sigma=\pm1,\qquad u,v,m,w>0,\quad u\mid G,\quad m v^3\le K_0,\quad
 w\mid v\gcd_j S_j,\quad \gcd(u,vw)=1,\\
 \sum_i s_i a_i^2=\sigma mvu^2,\qquad b^t a=mu^2w,\qquad
 wRa=\sigma vS,\qquad wA(a)\equiv\sigma vP\pmod u .
\end{gathered}
\end{equation}
When the rows of $R$ and $b^t$ together have rank at least two, each system has a terminating elementary decision and recovery procedure using linear arithmetic and at most one univariate quadratic.
\end{thm}
\begin{proof}
A center of content $f>1$ can be divided by $f$. This divides $D$ and $e$ of Section~\ref{shortmoves} by $f^2$, leaves the primitive result unchanged and divides the cost by $f^2$. Take a primitive center. We have $h=B(P,A)\ne0$ since $D S=hRa$ and $D\ne0$. Change the sign of $A$ so $h>0$. Clearly $G=0$ would give $D=0$, and $b=0$ would give $h=0$.

Reduce the fraction $e/|D|=u/v$ to lowest terms. Since $e$ divides $D$ times each pair sum and the single entry, $u\mid G$. Write $|D|=fv$ and $e=fu$. Integrality of $|\kappa|=fv^3/u^2$ forces $f=mu^2$. Thus
\[
 D=\sigma mvu^2,\qquad e=mu^3,\qquad \kappa=\sigma mv^3.
\]
Since $e\mid DP-hA$ coordinatewise, primitivity of $A$ gives $mu^2\mid h$. Write $h=mu^2w$. The remaining conditions follow on dividing by $mu^2$, using primitivity of $P$ for $\gcd(w,u)=1$.

Conversely set $Y=(\sigma vP-wA)/u$. It is integral, lies in the section, and $T_A(P)=mu^3Y$. By \eqref{inv}, $T_A(Y)=\sigma mv^3P$. If $Y$ has content greater than one, normalizing it only decreases the cost. In particular the reconstruction can use $Y$ directly with the divisor $4mv^3$ of Section~\ref{shortmoves}. The congruence in \eqref{levels} is required only in the inverse.

For the rank assertion choose two independent rows. By a nonzero minor $\delta$ the solutions of these rows are $a=(B+Cz)/\delta$ with one weight $z\in\Z$ and fixed integer vectors $B,C$. Each remaining linear equality either holds identically, is impossible, or determines $z$. Substitute in the quadratic and multiply by $\delta^2$. A nonzero polynomial gives at most two integer candidates. If it vanishes identically, integrality of $a$ and the congruence depend only on $z\bmod |\delta|u$. The linear congruences can be solved by gcds or by checking those finitely many classes. This treats a whole line without assuming that the quadratic has finitely many roots.
\end{proof}

\begin{cor}\label{genericdec}
For a general-position integral point in six variables the direct and bounded-cost one-move test into the sections of Theorem~\ref{ringth} is decidable with unrestricted weights. The same holds in seven variables if the total coordinate sum is nonzero.
\end{cor}
\begin{proof}
Remove content and first test the sections directly. In general position every $b_i$ is nonzero. In six variables the row for the four-set has at most two nonzero entries. If it vanishes, the section is impossible for this matching. Otherwise it is independent of $b^t$.

In seven variables a paired move multiplies the coordinate sum by $D$, before normalization. With nonzero sum only case $\mathrm M$ is possible. In addition to the four-set equation, use $3Y_j-\sum_iY_i=0$ for a specified remaining entry $j$. If $j$ is paired, this row on $A$ has one nonzero entry and is independent of $b^t$. If $j$ is single, its equation must already hold on $P$. Then at most two pairs cross the four-set, so the six-variable argument applies. This uses only finitely many choices. One may divide the second equation by three in computing $S,R$ since $3\mid\sum P_i$ and $\sum A_i=0$.
\end{proof}

\paragraph{A sharp cost for a small target.}
Let $P=(30,-4,-11,-13,-18,-26)$. For one move to a four-set of sum zero, the minimum cost is $114$. For two moves, costs $59$ and $4$ suffice. The latter follow in inverse order with
\[
\begin{array}{c|r|r|l}
 A&D&e& T_A(P_{\rm current})/e\\\hline
 (2,-1,-2,1,0,0)&59&59&(-28,25,47,-42,-18,-26)\\
 (0,1,3,0,-1,-3)&196&1372&(-4,0,-4,-6,1,7).
\end{array}
\]
For the one-step upper bound take $A=(1,-1,2,-2,-1,1)$. Then $D=-114$, $e=114$ and the primitive result is $(-40,14,-9,33,28,16)$.

We give the finite computation for the lower bound so it can be checked separately. Here no four entries sum to zero. For each of fifteen matchings, each four-set with a crossing has two crossings and one internal edge. Orient the first two from inside to outside. There are $180$ such cases. For the levels in \eqref{levels} with $K_0=113$ let $S$ be the four-set sum and use
\[
 L=\sigma vS/w,\qquad a_1=X,\qquad a_2=L-X,\qquad
 b_3 a_3=mu^2w-b_2 L+(b_2-b_1)X .
\]
Multiply the quadratic by $b_3^2$, obtaining
\[
 b_3^2(s_1 X^2+s_2(L-X)^2-\sigma mvu^2)
 +s_3\big(mu^2w-b_2L+(b_2-b_1)X\big)^2=0 .
\]
The accompanying verifier, function \texttt{minimum}, checks $241\,826$ polynomials, including repetitions, none identically zero. For every integral root it checks integrality of $a_3$ and then the last congruence in \eqref{levels}. None passes both checks. This particular lower bound uses a finite computation. It only concerns the stipulated maps and normalization.

\paragraph{Remaining scope.}
The cost bound makes the scalar list finite. It does not prove a uniform bound sufficient for all targets, and no such bound can make one paired move into these sections universal by Theorem~\ref{onebar}. For a point outside the hypotheses of Corollary~\ref{genericdec}, the rank test of Theorem~\ref{level} still applies matching by matching. A consistent rank-one system may leave a binary quadratic problem. The unrestricted first move in a two-move search also lacks the terminal linear equations used in this reduction.

\clearpage
\section{What setting the eighth coordinate to zero gives}\label{slice}

There are two different questions about a polynomial map into $\cX_8$. Computing which parameters give a zero last coordinate leaves an equation in the parameters. To obtain a polynomial cover of $\cX_7$ one still needs unrestricted inputs and a proof of exact coverage. In general even a graph can have a difficult section. The map $(x,y)\mapsto(x,y,x^2-2y^2-1)$ covers its graph. Its zero section is infinite by the powers of $3+2\sqrt2$, but every polynomial map into that section is constant, by taking units in $\Q(\sqrt2)[t]$. Here we analyze two specific maps and give a positive result for a specialization of the construction of Section~\ref{cancel}.

\subsection{The exact multiplier for the common rotation}
For the first three pairs use $H_0,F_0$ of Section~\ref{scale}, and write $(u,v)$ for the fourth pair. Directly from \eqref{R},
\begin{equation}\label{sliceR}
 R_8=0\quad\Longleftrightarrow\quad
 (u^2-uv+v^2)^2=vH_0+(v-u)F_0.
\end{equation}
Indeed the fourth pair contributes $-(u^2-uv+v^2)^2$ to $vH+(v-u)F$. Choosing $v=0,\ u\ne0$ returns $F_0=-u^3$.

\begin{prop}\label{leastR}
Let $P\in\cX_{2m}(\Z)$ be primitive and nonzero, with a fixed ordered pairing. Regard the pairs as $P_i^*=P_{2i-1}+\omega P_{2i}$ in $\mathcal O=\Z[\omega]$, $\omega^2+\omega+1=0$. Put $\delta=\gcd_{\mathcal O}(P_i^*)$, $J=P/\delta$ in pair notation, and
\[
        b_0=H(P)/\Nm(\delta)^2 .
\]
Then $b_0$ is an integer, and the exact set of signed integral multipliers in $R(X)=bP$ is
\[
              \{b_0\Nm(w)^2:w\in\mathcal O\}.
\]
If $b_0\ne0$, $J$ realizes the minimum absolute nonzero multiplier $|b_0|$. If $b_0=0$ the chart misses this direction.
\end{prop}
\begin{proof}
The operator $L_{U,V}$ is multiplication by $U-V\omega$. With $W(X)=\sum X_i^*\Nm(X_i^*)$ one has
$H-F\omega=(1-\omega)\overline{W(X)}$.
It follows that $R(wX)=\Nm(w)^2R(X)$. Since $R(P)=H(P)P$, this gives $R(J)=b_0P$, and primitivity gives integrality. A nonzero $R(X)=bP$ forces $X=wJ$ over the fraction field since rotation is a common multiplication. The coordinates of $J$ generate the unit ideal, so $w\in\mathcal O$. Conversely every such $w$ works, including zero.
\end{proof}

For $P=(P',0)$ in eight slots there are $105$ pairings. Reversing every pair replaces $H(P)$ by $-H(P)$ since $F(P)=0$, and preserves the norm of the gcd. Thus $105\cdot 8=840$ tests suffice for the minimum absolute multiplier. This calculation uses only Euclidean division in $\mathcal O$. For $(1,3,8,-2,-4,-5,-7,0)$ the minimum is $3$. Use ordered pairs $(4,1),(3,2),(5,6),(7,8)$ and $J=((0,1),(2,-1),(-2,-1),(-1,2))$ for multiplier $-3$. The calculation gives a preimage without parametrizing the entire zero locus.

\subsection{The last paired secant}
Let $Z\in\cX_8$, $A=(a_1,-a_1,a_2,-a_2,a_3,-a_3,r,-r)$, $S=Z_7+Z_8$. Use sums $s_i$ and differences $u_i$ for the first three pairs of $Z$. Then $T_A(Z)_8=0$ is precisely
\begin{equation}\label{sliceQ}
 Z_8\sum_{i=1}^3s_i a_i^2+r\sum_{i=1}^3s_iu_i a_i+r^2 S Z_7=0 .
\end{equation}
For $Z_8\ne0$, completing the squares and using $C_8(Z)=0$ gives the equivalent equation
\[
   \sum_{i=1}^3s_i(2Z_8a_i+r u_i)^2
       =-\frac{r^2}3\left(\sum_{i=1}^3s_i^3+4S^3\right).
\]
For $r\ne0$, the quantities $u_i+2Z_8a_i/r$ are precisely the new differences after removing the factor $B(A,Z)$, when that factor is nonzero. The pair sums and the seventh coordinate after this removal are $s_i,S$. The identity \eqref{sliceQ} also covers the zero cases. More generally for any $A,Z\in\cX_8$, writing $A',Z'$ for their first seven entries, expansion gives
\[
 C_7(A_8 Z'-Z_8 A')=3A_8Z_8\, T_A(Z)_8 .
\]
Thus the unrestricted secant with both last entries nonzero still contains the original cubic equation in these seven differences.

\subsection{A fixed map with primitive outputs in prescribed classes}\label{primmap}
We can force the last slot to vanish identically. A stronger form of residue recovery than Section~\ref{lift} at large primes will distinguish exact obstructions from a search that simply ran out of small weights.

For $n\ge6$ let $\Phi$ be exactly the three-pair map of Section~\ref{onesec}, with $n-6$ free single entries. Use two independent copies and put
\[
       J_n(t,t')=T_{\Phi(t)}(\Phi(t')).
\]
Use the input order $(v_1,v_2,v_3,K_{12},K_{13},K_{23},x_1,x_2,x_3)$ followed by the single entries. Append zeros to the two tuples below:
\[
 t_0=(-1,0,1,0,-1,1,-1,1,0),\qquad t'_0=(1,0,0,0,-1,0,1,-1,1).
\]
Then $J_n(t_0,t'_0)=(6,-42,36,0,6,30,0,\ldots,0)$ has content six. Write $b=(t_0,t'_0)$ and use the single integer polynomial map
\begin{equation}\label{primitiveH}
           \mathcal P_n(z)=J_n(b+6z)/6,\qquad z\in\Z^{2n+6}.
\end{equation}
As in \eqref{final}, divide coefficients once, before evaluation. No test for primitivity is required to evaluate this map.

\begin{thm}\label{prim}
Let $n\ge6$ be fixed. For any $N\ge1$ all of whose prime divisors exceed $1000$, and any $Q$ with
\[
   C_n(Q)\equiv0\bmod N,\qquad \gcd(N,Q_1,\dots,Q_n)=1 ,
\]
there are infinitely many primitive values of \eqref{primitiveH} congruent to $Q$ modulo $N$. They can be taken off any prescribed proper algebraic subset of the cone. For seven variables this gives twenty free inputs. The construction uses no simultaneous divisibility theorem.
\end{thm}

\paragraph{Connection with the eight-variable formula.}
Append a zero to a seven-variable target. In \eqref{ctrnew}--\eqref{drop} choose $k=1,d_1=1,\xi_1=\eta_1=0$ and set the fourth weights and last entries of both tangent inputs to zero. In the center choose $x_4=s_4$ so the last entry vanishes. The fourth row of $K$ realizes any required seventh entry of $X$ if the first three weights are primitive, by B\'ezout. In the terminal projection take $R$ to be the second tangent input vector $X$ with a zero appended, and choose $l$ with $r(v)^t l=1$. Every value $J_7$ of content six has primitive weights in both copies: a common weight factor would divide the tangent and its square would divide the content of the secant. Thus every primitive value asserted above is attained by this zero-slot specialization with fixed divisor six. The formula \eqref{primitiveH} itself needs no choices of B\'ezout coefficients. This recovers prescribed congruences. Equality to an arbitrary integer target remains open for this formula.

\begin{proof}[Proof of Theorem~\ref{prim}]
We first show that the coordinates of $J_n$ have no common nonconstant polynomial factor over $\C$. The map $\Phi$ is dominant on the affine cone. At a general $X$ over an algebraic closure, the isotropic vectors for $\sum s_i(X)v_i^2$ span three-space. Choose one with $\beta=B(X,V)\ne0$, realize the sums by $K$, and rescale $v$ and $K$ by $a$ and $a^{-2}$ to multiply the output by $a\ne0$. The same proof holds in characteristic greater than three.

The three sums $s_i=(K(v_j^2)_j)_i$ have no common factor, as seen from their distinct linear forms in $K$ with coprime coefficients. Since the output sums equal $3\beta s_i$, a divisor common to $\Phi$ would divide $\beta$ and $C_n(X)$ by the formula for $\Phi$ and coprimality of the $v_i$. The coefficients $2s_i v_i$ of the three free $x_i$ in $\beta$ have no common factor. Over the fraction field in $v,K$, the linear polynomial $\beta$ cannot divide $C_n(X)$, even with the single entries set to zero: the degree-two part in the three $x_i$ has rank three. Thus $\Phi$ has no common factor.

A divisor in just one block of inputs cannot divide all of $J_n$. At its generic point the corresponding $\Phi$ is nonzero, and a free point of the other cone is generically independent of it with nonzero polar, by dominance and degree. For a divisor involving both blocks fix the first block generically and call its value $A$. For $Z$ on the cone, $T_A(Z)=0$ implies either $Z$ proportional to $A$ or
\[
                B(A,Z)=B(Z,A)=0 .
\]
These sets have codimension at least two. Indeed the hyperplane section is integral by the singular locus argument of Section~\ref{newavoid}, and the diagonal quadratic of rank $n$ retains rank at least $n-2$ there. It cannot vanish on that cubic section. On $\beta\ne0$ in the second block the same codimension bound holds in the inputs. Explicitly write $X=X'+\lambda V$, $\lambda=C_n(X)/(3\beta)$. Then $X'$ is on the cone with $B(V,X')=0$, $B(X',V)\ne0$ and the output is a nonzero multiple of $X'$. For fixed $X'$ the equation in $v$ has nonzero gradient since $B(X',V)\ne0$, giving dimension two. The skew matrix has one free entry in its affine fiber, and $\lambda$ is free. The resulting fiber dimension four equals $(n+3)-(n-1)$. A mixed divisor cannot be supported on $\beta=0$ since $\beta$ only involves the second block. This proves the coprimality assertion.

\paragraph{The local input.}
Fix $p^e\Vert N$ and put $P=6Q\bmod p^e$. We find $A=\Phi(t)$ so $D=B(A,P)$ is a nonzero square modulo $p$ and $Y=T_A(P)$ is regular as in Section~\ref{onesec}. Here we require all three sums and the first difference to be units. These four tests are nonzero polynomials modulo $p$: on the full cone of centers their expressions are $f(P)D-B(P,A)f(A)$. When $f(P)=0$ this is a product of nonzero linear forms up to sign. Otherwise the diagonal form $D$ of rank at least two cannot be proportional to that product. Indeed the absence of mixed terms forces $P$ to be supported on the tested pair, and comparison there would give $P_iP_j=0$. The assertions pull back by dominance.

For precision, $D$ as a polynomial in the first block is geometrically nonsquare by the argument of Lemma~\ref{classes}. The square root on the normal cone would have to be a linear form, impossible by rank. Passing to the function field of the geometrically integral ternary null cone for $v$ adds no algebraic constants, and $\Phi$ there realizes a nonzero scalar multiple of the generic point. The ordinary degree of $D$ is at most $20$ and the four tests have total degree at most $80$. As in that lemma take an axis with nonzero leading term of $D$, and specialize the other coordinates avoiding the discriminant of the product of its distinct factors and a nonzero coefficient of each test. The total degree to avoid is at most $800+80<p$. The resulting univariate $D$ retains a root of odd multiplicity. The Weil bound \cite[Theorem 4]{weil} gives at least $(p-20-20\sqrt p)/2>80$ arguments with nonzero square value. The four tests cannot exclude them all.

Lift these center inputs arbitrarily modulo $p^e$. Regularity provides second inputs with $\Phi(t')=3cY$ for a unit $c$, by the three-sum construction of Section~\ref{onesec} applied over the residue ring. Explicitly one solves for an isotropic vector with first weight $1$ or $-1$, choosing its sign for a unit linear value, and lifts at the first weight. Then
\[
         J_n(t,t')=(3c)^2 D^3P\bmod p^e .
\]
The scalar is a square unit, since $p$ is odd. Rescale the second $v,K$ by $a,a^{-2}$ using an inverse square root. This gives $J_n=P\bmod p^e$ exactly.

\paragraph{Controlling content.}
At prime powers dividing $N$ impose the inputs just obtained. At primes $p\le1000$ impose $b$ modulo $p^{1+\operatorname{ord}_p6}$, ensuring exactly the required content locally. Here is the elementary avoidance step for all other primes. Choose an integral direction $w$ making the leading part of one nonzero coordinate of $J_n$ nonzero. The degree is at most $40$. At every as yet untreated prime dividing that leading value also prescribe the inputs $b$ modulo $p$. In this joint lattice take a generic translate $u$ such that the line $u+Tw$ misses the common zero set over $\C$. Such translates exist since that set has codimension at least two, and allowing $T$ adds at most one dimension. Also require $J_n(u)/6$ outside the given proper subset, possible by dominance of $J_n$ via \eqref{inv} with a fixed general center.

The specialized polynomials in $T$ have gcd one over $\Q$, so an integral combination equals a nonzero integer. At each as yet untreated prime dividing it, avoid the roots of the chosen coordinate using its unit leading coefficient and degree bound. Choose $T$ divisible by the earlier input moduli and satisfying these new avoidance conditions. Infinitely many such $T$ remain. The content is now exactly six. The chosen coordinate is nonconstant along the line and the algebraic exclusions remove only finitely many values. Subtracting $b$ and dividing the inputs by six gives \eqref{primitiveH}.
\end{proof}

\subsection{A first-step obstruction for chains of any length}\label{squarebar}
A fixed bound on the cost in Section~\ref{normal} is a genuine restriction, even if arbitrarily many paired steps are allowed. This applies also to a paired step in eight variables at a seven-variable target padded with zero.

\begin{thm}\label{entry}
For each $n\ge6$ and $K\ge1$ there are infinitely many primitive, general-position values $P$ of \eqref{primitiveH} with no four entries summing to zero and the following properties. Put $P^+=P$ or, for odd $n$, append a zero in any slot.
\begin{enumerate}
\item For every integral paired center $A$ with $D=B(A,P^+)\ne0$, write $e=\operatorname{cont}(T_A(P^+))$. Then $|D^3/e^2|>K$.
\item For every ordered pairing in the even number of slots, $R(X)=bP^+$ is impossible for $0<|b|\le K$.
\end{enumerate}
In particular no positive-length chain whose first inverse step has cost at most $K$ works at such a target. In six and seven variables the direct sections of Theorem~\ref{ringth} also miss it.
\end{thm}
\begin{proof}
For every unordered pair $i,j$ of the original coordinates choose a distinct prime $p> \max(1000,K)$ congruent to $1$ modulo $24\prod_{3<q\le K}q$, with $q$ running over primes. By \cite[Theorems~18.1 and~3.1]{cft48} these primes exist and each signed integer of absolute value from $1$ to $K$ is a square unit at all of them. At the prime for $i,j$, use a nontrivial cube root of unity $\rho$ and prescribe
\[
    P_i=t,\qquad P_j=-\rho t,\qquad P_l=0\quad(l\ne i,j)
                    \pmod p
\]
where $(1-\rho)t$ is a nonsquare. This is a nonzero vector on the cubic. Every matching in either dimension has a pair of original coordinates. At its prime,
\[
              D\equiv (1-\rho)t\, a^2\bmod p
\]
with $a$ the weight on that pair. Also $e\mid D(P_i+P_j)$ by adding those two entries of the secant. Hence $\operatorname{ord}_p(e)\le\operatorname{ord}_p(D)$. If $p\mid D$, the nonzero integer $\kappa=D^3/e^2$ is divisible by $p$. Otherwise $e$ is a unit there, and $\kappa=D(D/e)^2$ is a nonsquare unit. Both cases rule out $0<|\kappa|\le K$. No primitivity of the center is required.

For the rotation, direct substitution in Section~\ref{scale} gives
\[
          H(R(X))=(H(X)^2+H(X)F(X)+F(X)^2)^2.
\]
For each ordered pairing use a fresh prime as above and place $t,-t$ at an original first position and an original second position of \emph{different} pairs, all others zero. Then $H(P^+)=3t^3\bmod p$. Choose this to be a nonsquare. It is incompatible with $b^3 H(P^+)$ being a square at that prime. Theorem~\ref{prim} imposes all the prescriptions simultaneously and allows all the indicated algebraic exclusions. In particular taking out content cannot change these square classes.
\end{proof}

There is an equivalent forward statement. If $T_A(Z)=bP^+$ with $b\ne0$ and $Z$ an integral zero, $B(A,Z)$ must be nonzero since $P^+$ is not paired. Applying \eqref{inv} shows that $Z$ is an integral multiple of the primitive vector $T_A(P^+)/e$, so $b$ is $\kappa$ times a nonzero integer square. The result thus excludes any fixed finite set of final divisors on a raw paired secant, even if its input ranges over \emph{all} integral zeros. It does not exclude polynomial cancellation of variable factors before evaluation or general centers. In particular it imposes no such bound on \eqref{drop}.

\paragraph{Two reproducible examples.}
For $K=128$ the accompanying file \texttt{barriers.json} gives primitive points of maximum coordinate length $576$ and $1214$ decimal digits respectively. A shorter construction than \eqref{primitiveH} works for these examples. Use $V=(1,-1,1,-1,0,0)$ and $W=(1,-1,0,0,1,-1)$, appending a zero in seven variables. Choose $X_4=-X_1-X_2-X_3$ and $U_6=-U_1-U_2-U_5$ with all other entries free. Use
\[
       T_{G(U,W)}(G(X,V))
\]
with the fixed divisors $12$ and $6$ respectively on the specified input residues. The two maps have $10$ and $12$ unrestricted integers. For the second, appending zeros preserves the eighth coordinate identically, and realizes the specialization described above. The actual centers are not paired.

The certificates use several smaller primes per selected edge. For each signed candidate $\kappa$ one prime makes it a unit of opposite square class to the pair sum, with all entries off that edge zero modulo the prime. In six slots the five edges from slot one meet every matching. In seven slots every matching contains an edge among the first five slots, even with an eighth zero. The records certify assertion (1) and absence of a zero four-set. By Proposition~\ref{leastR}, the least absolute rotation multipliers have $1707$ and $3596$ decimal digits. These finite computations are separate from the proof for general $K$.

\paragraph{What remains.}
The single map \eqref{primitiveH} recovers primitive points in prescribed large-prime residue classes. Theorem~\ref{entry} explains the limitation of adding bounded-cost paired steps to this method. The complete constructions in Sections~\ref{full48} and~\ref{all51} use different operations.

\clearpage
\section{A short local map and primitive approximation}\label{productsec}

A finite computation replaces the local chain of Section~\ref{lift} by one secant. The resulting local map gives primitive approximation at all primes and supplies local data in Section~\ref{all51}.

\begin{thm}\label{oneJ}
Let $n\ge6$ and let $J=J_n$ be the two-block polynomial of Section~\ref{primmap}. For every primitive $P\in\cX_n(\Z_p)$ there exist integral local inputs with $J=\lambda P$ and
\[
  0\le \operatorname{ord}_p\lambda\le
  \begin{cases}14 & p=2,3,\\0&p\ge5.\end{cases}
\]
Consequently the maps
\begin{equation}\label{liftJ}
 U=g\,\big(J(b)/m+\Delta_m J(b;z)\big),\quad
 m\mid 6^{14},\quad m>0,\quad J(b)\equiv0\bmod m
\end{equation}
use $2n+7$ unrestricted integers and suffice in Theorem~\ref{res}, including simultaneous approximation. Here $b$ ranges over one set of representatives modulo $m$.
\end{thm}

\begin{proof}
For $p\ge37$ use the one-step proof in Section~\ref{onesec}, before multiplying by $g$. At $5\le p<37$ the same argument works when all first six coordinates vanish modulo $p$. In fact take $X=(1,0,1,0,-1,0)$ in the first six positions with a single extra $-1$ at a unit coordinate of $P$. Weights $(1,0,1)$ give $B(X,V)=2$. Both $D$ and $h$ for this center are units and $T_X(P)$ is regular.

For the other cases the following test uses centers $\Phi(t)=p^a A$ with $A$ primitive. Set
\[
 D=B(A,P),\quad d=\operatorname{ord}_p D,\quad Y=T_A(P),\quad
 s_i=s_i(Y),\quad u_i=u_i(Y).
\]
All center entries outside the tested positions are identically zero. At $p\ge5$ require $a=d=0$, all three $s_i$ units and some $u_i$ a unit. The regular-point argument of Section~\ref{onesec} then applies. At 2 and 3 use precisions $m_p=16,27$ respectively. Require $D\not\equiv0\bmod m_p$. Put $g_0=\gcd(m_p,s_1,s_2,s_3)$ and $l=8,3$ respectively. Require $l\mid m_p/g_0$ and find three weights in $\{0,1,2\}$ at 2 or $\{0,1\}$ at 3 such that
\[
 \sum_i(s_i/g_0)v_i^2=0\bmod l,\qquad
 v_j=1,\quad p\nmid s_j/g_0
\]
for some $j$. Require an index $i$ with $v_i=1$ and $s_i,u_i$ both nonzero modulo $m_p$, satisfying
\begin{equation}\label{tiny}
       2a+3d+2(1+\operatorname{ord}_p(s_i)+\operatorname{ord}_p(u_i))\le14.
\end{equation}

Lift the $j$th weight by the square root of a unit congruent to one modulo eight at 2, or by the simple root at 3. A sign change of the $i$th weight permits $c=B(Y,V)$ with $\operatorname{ord}_p(3c)\le1+\operatorname{ord}_p(s_i u_i)$: the two choices differ in $c$ by twice $s_i u_i$ times a unit. The skew construction with $X=Y$ gives $\Phi(t')=3cY$. Thus
\[
           J(t,t')=p^{2a}(3c)^2 D^3 P.
\]
This explains both the exponent $2a$ and the need to see $D$ at the checking precision.

\paragraph{Finite verification.}
The \hyperref[localcert]{certificate on page~\pageref*{localcert}} gives all the center inputs. Its \href{https://mandolin.github.io/mandolin-maths-base/multicubes/product/section17-v1.11.zip}{machine-readable copy} \texttt{centers.txt} has rows consisting of the prime, input length and actual signed entries of $t$ in the order of Section~\ref{primmap}. For the nine-entry rows append zero singletons. The ten-entry rows use one extra slot. For a nonzero first six-tuple modulo $p$ enumerate the unordered triples of unordered pairs, with repetition, of residues modulo $m_p$ (modulo $p$ at $p\ge5$). At 2 and 3 if the first six entries are all divisible by $p$, include their full residues and one additional entry scaled to one by a unit. Such an entry exists in this case. All other positions of $P$ are irrelevant to $D,h,s_i,u_i$. Unit scaling of $P$ preserves the tests since $Y$ scales quadratically. Swapping the members of a pair only requires negating its weight and exchanging the entries of $X$. Permuting pairs permutes the weights and both indices of the skew matrix. These actions preserve the polynomial image, so the sorting loses no cases.

\begin{center}\small
\begin{tabular}{rrrrr}\toprule
$p$ & precision modulus & first six nonzero mod $p$ & extra slot & centers\\\midrule
2 & 16 & 420100 & 8436 & 43\\
3 & 27 & 9057045 & 16215 & 56\\
5 & 5 & 679 & 0 & 13\\
7 & 7 & 4059 & 0 & 10\\
11 & 11 & 50115 & 0 & 9\\
13 & 13 & 129765 & 0 & 11\\
17 & 17 & 608684 & 0 & 10\\
19 & 19 & 1161279 & 0 & 10\\
23 & 23 & 3542275 & 0 & 9\\
29 & 29 & 13813569 & 0 & 9\\
31 & 31 & 20460495 & 0 & 9\\\bottomrule
\end{tabular}
\end{center}

For each row of this table the number before subtracting the all-divisible cases is $\binom{h+2}{3}$, $h=m_p(m_p+1)/2$. The supplied \texttt{verify.cpp} recomputes each center, tries the tests until success and rejects any uncovered triple. All $49\,272\,716$ tests pass. Only the local lemma uses this enumeration. To check arithmetic sizes, the inputs have absolute value at most three, so $|X_i|\le57$ and $|\Phi_i|<2^{25}$. After removing $p^a$, reduce the center modulo $m_p\le31$ before computing $D,h,Y$.

For the last assertion take $m=6^{14}$. At each prime scale a primitive representative by using $g$, which can absorb both $m/\lambda$ and any local content. Take zero inputs for zero. Use the Chinese remainder theorem on the raw inputs modulo the required local precision times the local part of $m$, as in Section~\ref{lift}. Equivalently for prescribed primitive residues use just the powers $p^{\operatorname{ord}_p\lambda}$ at the participating primes. This gives \eqref{liftJ}.
\end{proof}

\clearpage
\subsection{Primitive approximation without any excluded primes}\label{allprimes}

In Theorem~\ref{oneJ} the variable $g$ may insert unwanted common prime divisors. We eliminate it using two more secants. Use independent copies $J_1,J_2,J_3$ of $J_n$ and put
\[
     W=T_{J_1}\big(T_{J_2}(J_3)\big).
\]
For signed $m$ use centered residues modulo $|m|$.

\begin{thm}\label{allprim}
For fixed $n\ge6$ take the finite family in $6n+18$ inputs
\begin{equation}\label{allmaps}
 \frac{W(b+mz)}m,\qquad
 m=\pm 6^{400}2^a3^c,\quad 0\le a,c\le3,\qquad W(b)=0\bmod |m|.
\end{equation}
The division is on coefficients as in \eqref{final}. Suppose $N>0$, $\gcd(N,Q_1,\ldots,Q_n)=1$ and $N\gcd(N,3)\mid C_n(Q)$. Then infinitely many primitive values of these maps equal $Q$ modulo $N$. They can avoid any prescribed proper algebraic subset of $\cX_n$. Conversely these local conditions are necessary for a primitive integral lift. For general $z$ in Theorem~\ref{res}, an integral lift can have content exactly $\gcd(N,z_1,\ldots,z_n)$ whenever a lift exists.
\end{thm}

\begin{proof}
First we control the possible local scales. For an odd prime and primitive local zero $P$, the pairing argument of Section~\ref{onesec} gives three disjoint pairs whose sums yield a nonsingular isotropic binary or ternary subform over the residue field, with unit coefficients. A nonsingular isotropic form represents every residue with a nonzero gradient: split off a plane $xy$ and take $x=1$. Thus one can choose a primitive paired $A$ with $B(A,P)$ any prescribed $p$-adic integer, by lifting at a unit derivative. At 2 we only need some $A$ with $\operatorname{ord}_2 B(A,P)\le1$. Take an opposite pair on a mixed-parity pair or, if all are odd, on two equal modulo four.

Start with a local primitive target $P_0$ and make two steps. With Theorem~\ref{oneJ} take $A_i=J_i$ proportional to the paired center just chosen for $P_{i-1}$, and put
\[
 D_i=B(A_i,P_{i-1}),\qquad
 T_{A_i}(P_{i-1})=p^{t_i}P_i,\qquad
 \kappa_i=D_i^3/p^{2t_i}\quad(i=1,2),
\]
where $P_i$ is primitive. The new $D_i$ differs from the paired value by a nonzero square. Choose the paired value with valuation zero or one. Then $D_i\ne0$, $\operatorname{ord}_p D_i\le29$, and $T_{A_i}(P_i)=\kappa_i P_{i-1}$ implies $\kappa_i$ integral. With $J_3=\lambda P_2$ from Theorem~\ref{oneJ} the output is
\[
    W=\mu P_0,\qquad \mu=\kappa_1\kappa_2^2\lambda^4,\qquad
    0\le\operatorname{ord}_p\mu\le3\cdot29+6\cdot29+4\cdot14=317.
\]

Choose the two steps at 2 first. Pick $m$ in \eqref{allmaps} with $m/\mu$ a fourth power in $\Q_2$. This is possible since $\pm3^c$ give all odd classes modulo 16 and units congruent to one modulo 16 are fourth powers. For the latter take a square root congruent to one modulo eight, then a second square root. Equivalently solve $(1+8x)^2=1+16y$ by lifting $x+4x^2=y$.

At each odd prime choose the first paired value in the square class of $m$, hence $\kappa_1$ has this class as well. Choose the second paired value in the square class of a square root of $m/\kappa_1$. Then $m/\mu$ is a fourth power. At primes $p\ge5$ both choices can be units, since all the intermediate scalars there are units and $B(A_i,T_{A_i}(P_{i-1}))=D_i^2$. The choices of $m$ at 2 and of the local centers at odd primes are thus compatible.

To realize the remaining fourth power, scaling the first $\Phi$ in $J_1$ by $u$ scales $W$ by $u^4$. For a unit $u$ use $v\mapsto uv$, $K\mapsto u^{-2}K$ in that block. To multiply $\Phi$ by $p^3$ multiply $K$ and the free entries of $X$ by $p$. For $p^{10}$ use the weights of Section~\ref{fixedlocal}. Every integer at least 18 is a nonnegative combination of 3 and 10. At 2 and 3 the required fourth root has valuation at least $(400-317)/4>18$. This proves exact local attainment of $mP_0$ everywhere for the one signed $m$ selected at 2.

\paragraph{No common polynomial divisor.}
Over $\C$ any two dominant polynomial tuples $A,Z$ on the cone, on separate input blocks and each with coprime coordinates, have the same two properties after forming $T_A(Z)$. Dominance follows from \eqref{inv} in directions and quadratic scaling. A divisor on one block alone is excluded as in Section~\ref{primmap}. For a mixed divisor, fix the first block generically. The zero set of $T_A$ on the second cone has codimension at least two, as proved there. The second map has rank $n-1$ on a dense open set by dominance in characteristic zero. On this open set over the smooth locus inverse images preserve codimension locally, by the submersion theorem. A mixed divisor projects densely to each input block, so meets the rank open set for generic first inputs. Its generic fiber over the first block would have codimension one, a contradiction. Applying this observation twice to the tuples of Section~\ref{primmap} proves the assertion for $W$.

\paragraph{Global content.}
Lift $Q$ at the primes of $N$ as in Section~\ref{lift}. At unconstrained primes use any primitive target, for example $(1,-1,0,\ldots)$. Fix the local inputs just constructed to precision $\operatorname{ord}_p m+\max(1,\operatorname{ord}_p N)$ at all primes dividing $mN$ and all primes at most 400. Thus the local content has the exact valuation of $m$. The ordinary degree of $W$ is at most $2(40+160)=400$. Apply the elementary avoidance argument of Section~\ref{primmap}: choose a direction with nonzero top part in a nonconstant coordinate, add local input conditions at primes dividing its leading value, and choose a generic translate in the resulting lattice missing the common zero set along the entire complex line. Also avoid the specified algebraic subset at the translate after division by $m$. The univariate coordinates generate a nonzero integer over $\Z[T]$. At any untreated prime dividing it the selected coordinate has at most 400 roots and the prime exceeds 400. Avoid those residues and preserve the earlier inputs. The resulting values have content $|m|$ and give infinitely many distinct points after division by $m$. Passing to the corresponding input residues gives \eqref{allmaps}.

Necessity follows from Theorem~\ref{res} and primitivity. For general $z$ apply the primitive case to $Q=z/d$ modulo $N/d$ in the notation of that theorem and multiply by $d$. This includes $N/d=1$.
\end{proof}

These results allow arbitrarily many simultaneous local prescriptions. They do not bound the height of a representative by the modulus or recover one specified integer zero. Section~\ref{full48} solves the six-term problem by a different construction.

\clearpage
\section{A limitation on recovery by rational functions}\label{noinv}

A terminating inverse algorithm and a fixed finite list of rational expressions for the inverse are quite different requirements. The difference persists if the target is primitive, the number of inputs is unrestricted and the branch selector may carry out arbitrary computations. This section uses only the large-prime approximation of Theorem~\ref{prim} for its main conclusion.

\begin{thm}\label{noinvthm}
Fix $n\ge6$. For any finite list of polynomial tuples
\[
 G_i:\mathbb A^{r_i}\longrightarrow\cX_n,\qquad C_n(G_i)\equiv0
\]
over $\Q$, give each a proposed parameter tuple $R_i$ of rational functions on $\cX_n$ over $\Q$. There are infinitely many primitive integral zeros $P$ for which no index $i$ satisfies all three conditions
\[
 R_i\text{ is defined at }P,\qquad
 R_i(P)\in\Z^{r_i},\qquad G_i(R_i(P))=P .
\]
One can avoid any prescribed proper algebraic subset of the cone. More precisely, for any $k\ge1$ and any bound $L$, each candidate satisfying $G_i\circ R_i=\id$ generically can be forced to have a coordinate whose reduced denominator is divisible by at least $k$ distinct primes above $L$, all at the same targets.
\end{thm}

\begin{proof}
Let $A=\Q[X_1,\ldots,X_n]/(C_n)$. The projective cubic is smooth and geometrically integral. Its affine cone is singular only at the vertex. As a hypersurface it is Cohen--Macaulay, so $A$ is normal by Serre's criterion \cite[Tags 00SB and 031S]{stacks}. In particular $A$ is the intersection in its fraction field of its height-one localizations, which are discrete valuation rings \cite[Tag 0AVB, with module $A$]{stacks}.

Discard candidates that fail the rational identity. Their success sets lie in proper closed subsets after taking closure, since some difference of rational functions is nonzero. We may also avoid the zeros of all chosen nontrivial denominators.

\paragraph{A pole is necessary.}
Fix a remaining candidate $G,R$. If every component of $R$ belongs to $A$, choose polynomial representatives $\widetilde R$ in the ambient variables. The polynomial tuple $H=G(\widetilde R)$ satisfies
\[
 H=X+C_n(X)W_0(X),\qquad C_n(H)\equiv0
\]
for a polynomial tuple $W_0$. But the homogeneous part of degree three in $C_n(H)$ is exactly $C_n(X)$, a contradiction. This is the obstruction at the vertex even though the desired inverse is tested only on primitive points.

Thus some coordinate $r$ has negative valuation at a height-one prime $\mathfrak p$ of $A$. In $A_{\mathfrak p}$ its reciprocal is in the maximal ideal. Write $r=f/g$ with $f\notin\mathfrak p$ and $0\ne g\in\mathfrak p$, clearing constant denominators to use integer polynomial representatives. There is a nonzero algebraic point $Z$ of the cone with
\[
                   g(Z)=0,\qquad f(Z)\ne0 .
\]
Indeed the open set $f\ne0$ on the divisor is nonempty, and the divisor has positive dimension. Take a closed point there away from the vertex.

\paragraph{Forcing different poles at the same target.}
There are arbitrarily large rational primes $p$ at which these data reduce to $z\in\F_p^n$ with
\[
 z\ne0,\qquad C_n(z)=g(z)=0,\qquad f(z)\ne0 .
\]
To see this choose a number field containing the coordinates of $Z$ and an integral primitive element $\alpha$ with minimal polynomial $h$. Express the coordinates, the inverse of one nonzero coordinate and $1/f(Z)$ in $\Z[\alpha,1/D]$ for some nonzero $D$. A root of $h$ modulo $p\nmid D$ gives the required reduction. \phantomsection\label{primevalues}By Schur's theorem \cite{schur,lin}, infinitely many primes divide nonzero values of a nonconstant $h\in\Z[T]$. If the finite product of all of them were $B$, choose $h(c)\ne0$. The nonconstant integer polynomial $h(c+B h(c)T)/h(c)$ is one modulo $B$. Any value of absolute size above one gives a contradiction.

For each remaining index choose $k$ fresh primes above $\max(L,1000)$ with the indicated residues. At any integral point $P$ in those classes with $g(P)\ne0$, none of these primes cancels from $f(P)/g(P)$. Combine all prescriptions by the Chinese remainder theorem. Their product modulus and combined class satisfy Theorem~\ref{prim}. Apply it off the finite union of all the proper exceptional sets above, including each $g=0$ and any further specified proper subset. If there are no remaining candidates, use modulus one. This gives infinitely many simultaneous failures as asserted.
\end{proof}

\begin{cor}\label{densefailure}
The failures in Theorem~\ref{noinvthm} occur even among the primitive outputs of the single map \eqref{primitiveH}. Alternatively, within any prescribed admissible primitive residue class at any modulus, infinitely many primitive integral points defeat the list.
\end{cor}
\begin{proof}
The first statement is the construction just given. For the second, choose the new primes away from the prescribed modulus and combine the conditions. At 3 keep the extra digit in Theorem~\ref{allprim}. The combined class still satisfies its criterion, so use that theorem in place of Theorem~\ref{prim}.
\end{proof}

\paragraph{Interpretation.}
The conclusion applies to the polynomial families of Theorem~\ref{eight} even if different rational recipes are proposed on different branches and arbitrary divisibility tests select the branch. Finite tables of constants and fixed rational operations alone cannot supply all the actual integers needed by these inverses. The proof does not show that factoring, any particular search, or a long running time is necessary. Extended gcd, repeated Euclidean division and the use of fresh auxiliary witnesses are outside the fixed list model. A rational parametrization on a dense open set can still have a rational inverse there over $\Q$.

Polynomial covers of $C_n(X)=MN$ take values on a larger hypersurface. In particular their $X$-coordinates do not satisfy $C_n(X)=0$ identically. Replaying zero factors with such a map is compatible with the theorem, and imposing their vanishing still costs equations.

\clearpage
\section{Removing two variable factors from a paired move}\label{remove}
The growing costs in Theorem~\ref{entry} suggest asking which factors can be cancelled in the polynomial ring. We give a construction for the sections of Theorem~\ref{ringth}, then a result on choosing a center. Their hypotheses differ.

\subsection{The reduced multiplier}
Use a matching into pairs, with one single slot in odd dimension. A vector is \emph{paired modulo $N$} if each pair sum and the single entry, when present, vanish modulo $N$. For a primitive zero $P$ and a primitive paired center $A$ in this matching put
\[
\begin{aligned}
 D&=B(A,P)\ne0,\quad h=B(P,A),\quad g=\gcd(D,h),\quad
 e=\operatorname{cont}(T_A(P)),\quad Y=T_A(P)/e,\\
 u&=e/g,\quad v=|D|/g,\quad w=h/g,\quad \sigma=\operatorname{sgn}(D),
 \qquad m=g/u^2.
\end{aligned}
\]
Thus $uY=\sigma vP-wA$. The numbers $u,v,w$ are pairwise coprime by the definition of $g$ and primitivity of $P,A$. This includes $h=0$, when $u=v=1$. By \eqref{inv},
\[
        T_A(Y)=\kappa P,\qquad \kappa=D^3/e^2=\sigma m v^3 .
\]
Integrality of $\kappa$ and $(u,v)=1$ give $m\in\Z_{>0}$. Write $G_0$ for the positive gcd of the pair sums of $P$ and $G$ for their gcd together with the single entry, so $G=G_0$ in even dimension. Then $u\mid G$ and the corresponding gcds for $Y$ are $vG_0/u$ and $vG/u$. Define
\begin{equation}\label{reducedmu}
       \ell=\gcd(m,G/u),\qquad \mu=m/\ell,\qquad N=v\ell .
\end{equation}
In particular $Y$ is paired modulo $N$.

\begin{thm}\label{cancelth}
Fix $n=6$ or $7$ and $K_0\ge1$. There is an explicit finite list of integer polynomial maps with at most $36$ unrestricted integers per map, all taking values on $C_n=0$. They attain every multiple of every primitive $P$ with a paired move as above such that $Y$ is in a section of Theorem~\ref{ringth} and $\mu\le K_0$. Neither $v$ nor $\ell$ is bounded. Given the target and a witnessing center, the inputs can be recovered without integer factorization.
\end{thm}
This is a sufficient condition. The images may include further zeros. Theorem~\ref{onebar} prevents a one-move test for these sections from settling the whole question.

\subsection{An identity for the last step}\label{divideboth}
Let $d,q$ be products of independent variables, allowing empty products. Suppose a polynomial zero $R$ is paired modulo $dq$ as a polynomial identity. Let $X$ be the paired vector copying the first entry of $R$ on each pair, with zero in the single slot. Write
\[
 R=X+dqU,\qquad A'=kX+dZ=kR+dW,\qquad W=Z-kqU,
\]
where $Z$ has free paired weights and $k$ is free. With $[X,U,Z]=\sum_i X_iU_iZ_i$ put
\begin{equation}\label{twoout}
\begin{aligned}
 a_*&=3B(Z,U)-3kqB(U,Z)+k^2q^2 C_n(U),\\
 b_*&=6[X,U,Z]+3dqB(U,Z)-3kqB(U,X)-2kdq^2 C_n(U),\\
 F&=a_*R-b_*W .
\end{aligned}
\end{equation}
Then
\begin{equation}\label{twodiv}
                 d^3q F=3T_{A'}(R),\qquad C_n(F)=0 .
\end{equation}
Indeed for $b=B(R,W)$ and $H=B(W,R)$, expansion gives
\[
 T_{A'}(R)=d(kb+dH)R-d^2 bW,\qquad 3k(kb+dH)=-d^2 C_n(W).
\]
Here $C_n(W)=-kq a_*$. Also $B(X,Z)=0$ and $C_n(X+dqU)=0$ give $3b=dq b_*$. The identities follow in the polynomial ring. Formula \eqref{twoout} works also at $k=0$ or $dq=0$. To compute $U$ without numerical division, group terms of $R-X$ by which marked variables of $dq$ occur, removing one copy of each occurring variable. In multiplying groups the common variables reappear once. Only the group containing all marked variables survives after subtraction, with coefficient $U$.

Suppose the inner construction recovers $R=cY$ with $c\in\{1,2,4\}$ and its marked product has value $D_0\mid v\ell$ with $v\ell/D_0\mid6$, all positive. Split each marked variable into two factors, collecting first parts in $d$ and second parts in $q$. Successive gcds realize
\[
 d=\gcd(v,D_0),\qquad q=D_0/d,\qquad d\mid v,\quad q\mid\ell .
\]
A part of prescribed value one may be specialized to one. Take $kw\equiv-u\pmod d$, possible also for $d=1$. This gives $kR\equiv cA\pmod d$, so the weights of $Z$ realize $A'=cA$. Since the secant scales by $c^4$, we attain
\[
       F=\sigma M P,\qquad M=3c^4\mu(v/d)^3(\ell/q).
\]
Take the list of these moduli with $\mu\le K_0$ and $(v/d)(\ell/q)\mid6$. Thus $M\le3\cdot4^4\cdot6^3 K_0$. For each residue vector $b$ modulo $M$ on which $F$ vanishes modulo $M$, use the integer coefficients of $F(b+Mt)/M$ as in \eqref{final}, with a free outer scalar. No residue test on the free inputs remains.

\paragraph{A weaker hypothesis in odd dimension.}
For $3T_{A'}(R)$ to be divisible by $d^3q$ it suffices that the pair sums vanish modulo $dq$ and the single entry vanish modulo $d$, with $d,q$ coprime as monomials. Indeed the identity with $q=1$ proves divisibility by $d^3$. Both polars are divisible by $q$ from the pair sums alone since the center vanishes in the single slot. Thus one can use $\ell_0=\gcd(m,G_0/u)$ instead of $\ell$ whenever this weaker lifting problem is solved. The constructions below impose the condition on the single entry as well.

\subsection{Lifting a section with a marked modulus}\label{sectionlift}
Use the rings, $L$, $N(Z)$ and $\epsilon$ of Theorem~\ref{ringth}, distinguishing the norm by its argument. Write the ordered entries as $(a,b,c_1,c_2,x,y[,z])$ with slots
\[
 U_1=a+b,\qquad U_2=a+c_1,\qquad U_3=b+c_1.
\]
We use $D_0$ also for the marked monomial before splitting. The matching of $A$ stays fixed even when we rearrange coordinates for a formula.

\paragraph{Zero product.}
If $U_1U_2U_3=0$, the four entries are paired and the tail has opposite entries with a zero in odd dimension. Thus $Y$ is exactly paired in a second matching. The union consists of alternating even cycles, including doubled edges, and paths ending in single slots, allowing isolated vertices. Modulo $N$ the entries alternate in sign on each cycle and vanish along each path. Use a free alternating constant per cycle, zero on paths, and add $D_0$ times an arbitrary vector paired in the second matching. This recovers $R=Y$ with $D_0=N$. Below assume nonzero product.

\paragraph{Ordering the positions.}
In $\mathrm M$ the total sum is $3z$, so $z$ vanishes modulo $N_3=N/\gcd(N,3)$. In $\mathrm S$ if the single position $j$ is in the tail name it $z$. Otherwise if two tail entries are paired name the remaining tail entry $z$. Then $z$ vanishes modulo $N$. Three crossings in $\mathrm S$ are treated separately below.

In the seven-variable cases interchange $j$ and the position of $z$ in the matching, leaving the entries fixed. Pairing still holds modulo $N_3$. To return to the original matching require both $z$ and entry $j$ to vanish modulo the marked product along with the modified pair sums. In $\mathrm E$ no interchange is needed. Order the remaining slots as
\[
 \begin{array}{c|ccc}
 \text{crossing}&(a,x)&(b,y)&(c_1,c_2)\\
 \text{internal}&(a,b)&(c_1,c_2)&(x,y).
 \end{array}
\]
If internal and unchanged, $A$ satisfies the section's linear equations. Thus $P$ itself is in that section and Theorem~\ref{ringth} applies directly. In the internal case with $j$ among the first four positions arrange $j=a$.

For the remaining ring constructions take $D_0=N/\gcd(N,6)$ at recovery. Use the entries of $Y$, except that in $\mathrm M$ with $N$ odd use $2Y$ throughout. The numerator of \eqref{nineteen} then recovers $2Y$ or $4Y$. In both orderings $U_1$ and $L(Z)$ vanish modulo $D_0$. In $\mathrm E$ this uses $3L(Z)=x+y$ and $N\mid U_1$. In $\mathrm M,\mathrm S$ we have $N_3\mid U_1$. For the crossing ordering
\[
                  U_2-U_3+2x\equiv0\pmod {D_0}.
\]
If $j$ is at $c_1$ or $c_2$ the stronger congruences $U_2\equiv-x,\ U_3\equiv x$ hold. If $j$ is at $a,b,x$ or $y$ both $x,y$ vanish modulo $D_0$. For the internal ordering with $j=a$ we have $U_2-U_3\equiv0$.

\paragraph{Distribution of factors.}
Set $H=\operatorname{cont}(Z)>0$, $Z'=Z/H$. Remove $\epsilon$ from a permissible slot. In $\mathrm M$ when $N(Z')$ is even, reserve a factor two in slot one \emph{before} distributing $H^3$. This is possible since $U_1$ is even by $N_3\mid U_1$ or the preliminary doubling. The order of that norm at two is one. Distribute $H^3$ by the three gcd passes of Theorem~\ref{ringth} obtaining $h_I,f_i$. Restore the reserved two to slot one. From $Z'$ extract $P_0,Q_0$ for slots two and three in order, omitting the reserved two from the available norm. Write $J=P_0Q_0$, $Z'=JK$. The same norm argument gives
\[
 \begin{aligned}
 F_2&=\epsilon_2 f_2 N(P_0),\quad F_3=\epsilon_3 f_3 N(Q_0),\\
 U_2&=F_2r,\quad U_3=F_3s,\quad U_1=\epsilon_1 f_1 N(K)r_1,\qquad
 L(JK)=rsr_1 .
 \end{aligned}
\]
The row $L(J(i,j'))=\alpha i+\beta j'$ is primitive, using the odd norm of $J$ in $\mathrm M$.

\paragraph{An internal exception.}
When internal with $j$ at $x$ or $y$, all tail entries vanish modulo $D_0$. This occurs in $\mathrm M$. Hence $D_0\mid H$ and $D_0$ still divides slot one after reserving the possible two. Assign one copy of $D_0$ to slot one. Distribute $D_0^2$ and $(H/D_0)^3$ separately by two and three gcd passes. In the forward formula take six new variables $j_I$ indexed by $|I|=2$, mark $D_0=\prod j_I$ and put
\[
 H=D_0\prod_{|I|=3}h_I,\qquad
 f_i=D_0^{[i=1]}\prod_{|I|=2}j_I^{I_i}\prod_{|I|=3} h_I^{I_i}.
\]
Use $K=l(\beta,-\alpha)+rsW_0$, $r_1=L(JW_0)$, $Z=HJK$ and the preceding slots. This makes $U_1$ and the entire tail divisible by $D_0$. Theorem~\ref{ringth} recovers $l,W_0$ as before.

\paragraph{The other ring cases.}
We claim
\begin{equation}\label{rho}
 \rho=\gcd(D_0,h_{300}),\qquad \tau=D_0/\rho
                 \quad\Longrightarrow\quad \tau\mid r_1 .
\end{equation}
Fix a prime $p\mid D_0$. If $x$ vanishes modulo $p$, both coordinates of $Z$ vanish there. The entries $a,b$ also vanish there, by crossing or by $j=a$ in the internal case. Hence $U_2,U_3$ are units by primitivity, since the possible doubling occurred only at odd $N$. Thus the full $p$-part of $H$ occurs in $h_{300}$, and $r,s$ are units. Now $D_0\mid L(Z)=Hrsr_1$ gives the claim at $p$.

If $x$ is a unit, so is $H$. The norms at $L(Z)\equiv0$ become $x^2,2x^2,-x^2$ modulo $p$, respectively. The only possible nonunit norm is the reserved factor at two in $\mathrm M$. Hence $N(J)$ is a unit. The $p$-part of $D_0$ divides $r_1$ by divisibility of $U_1$, allowing the loss of one factor three in $\mathrm E$ or one two in $\mathrm M$. This proves \eqref{rho}. In both cases $F_2,F_3$ are units apart from at most one factor three assigned to one slot in $\mathrm E$. Thus they generate the unit ideal modulo $D_0$. Both are units in the seven-variable cases.

Use free $\rho,\tau$, replace $h_{300}$ by $\rho h'_{300}$ and mark $D_0=\rho\tau$. Put
\[
 K=l(\beta,-\alpha)+\tau rs W_0,\quad
 r_1=\tau L(JW_0),\qquad Z=HJK .
\]
Choose $\alpha i+\beta j'=1$. With $K=(k_1,k_2)$ take $W_0=(i,j')r_1/\tau$, $l=j'k_1-ik_2$. This recovers the data. Identically $D_0$ divides $U_1$ and $L(Z)$. Multiplying $J$ by $(\beta,-\alpha)$ gives $(N(J),0)$, $(0,-N(J))$, $(-N(J),N(J))$ respectively. Thus $x\equiv E_0 l\pmod {D_0}$, where $E_0=HN(J)$ in $\mathrm E$ and $-HN(J)$ otherwise.

It remains to specify $t=(r,s,l)^t$. For an ordinary crossing take
\[
 t=\mathcal K (F_2,-F_3,2E_0)^t+D_0 t_0
\]
with a free skew matrix of order three and a free vector $t_0$. For internal with $j=a$ replace $2E_0$ by zero. Use the same replacement when crossing with $j$ at $a,b,x$ or $y$, and set $\tau=1$ in this last case. Indeed $D_0\mid H$ then forces $D_0\mid h_{300}$. These rules impose the required congruences on the numerator of \eqref{nineteen}. For recovery the column $f$ multiplying $\mathcal K$ is unimodular modulo $D_0$. Take $f^tw_0\equiv1$ and use $\mathcal K=t w_0^t-w_0 t^t$ since $f^tt\equiv0$.

For a crossing with $j$ at $c_1$ or $c_2$ use instead
\[
          t=l_0(-E_0F_3,E_0F_2,F_2F_3)^t+D_0 t_0 .
\]
Here $F_2F_3$ is a unit modulo $D_0$. Choosing $l_0$ to realize $l$ modulo $D_0$ gives both remaining coordinates modulo $D_0$. This finishes the ring cases.

\paragraph{Three crossings in case $\mathrm S$.}
The single slot is $c_2$ and the pairs are $(a,x),(b,y),(c_1,z)$. Set $X'=(z,y,x)$. Then
\[
         U_i\equiv X'_i\pmod N,\qquad \prod U_i=\prod X'_i,\qquad
          \sum X'_i=0 .
\]
Write $U_i=l_i R_i$, $X'_i=l_i S_i$ with $l_i=\gcd(U_i,X'_i)>0$. The two products of the $R_i$ and $S_i$ agree. There are six signed integers $m_{ij}$, $i\ne j$, with
\[
               R_i=\prod_{j\ne i}m_{ij},\qquad
               S_i=\prod_{j\ne i}m_{ji}.
\]
Indeed distribute absolute values by gcds. No diagonal entry is needed since $(R_i,S_i)=1$. The incidence graph of rows and columns with the diagonal removed is a six-cycle. Choose a first sign and successively solve at vertices, with the last sign condition following from product equality. Also $\gcd_i S_i=1$, since a common prime would have to divide some $R_i$.

At each prime power $p^a\Vert N$, at least two tail entries are units modulo $p$. Otherwise the whole vector vanishes modulo $p$ by the tail sum and the pairing. For those two indices $R_i,S_i$ are units and agree modulo $p^a$. Product equality gives the third congruence, and coprimality makes the third pair units too. Thus every $m_{ij}$ is a unit modulo $N$. Mark $D_0=N$ at recovery and take free inputs $a_0,b_0,t_0,u_0$ with
\[
 \begin{gathered}
 m_{12}=a_0,\quad m_{21}=b_0,\qquad
 (m_{13},m_{31},m_{23},m_{32})
   =(b_0t_0,a_0t_0,a_0u_0,b_0u_0)+D_0 e_0 ,
 \end{gathered}
\]
where $e_0$ has four free coordinates. The congruences just proved give the inverse by modular inversion. Use $l=\mathcal K S$ with a free skew matrix. This realizes all $l$ with $S^t l=0$ by the preceding skew argument, now over $\Z$. These formulas give the product and the sum identically. The numerator of \eqref{nineteen} is paired modulo $D_0$ since $U_i\equiv X'_i$.

\paragraph{Number of inputs.}
Before splitting marked factors the largest count is $10+6+9+4+1=30$ in the internal exception, including the center and the outer scale. The ordinary crossing has $10+6+2+6+4+1=29$. At most six extra inputs are needed for the split. Together with \eqref{twoout} and the direct cases this proves Theorem~\ref{cancelth}.\qed

\subsection{Choosing a first center without choosing a section}\label{choosefirst}
\begin{thm}\label{choosecenter}
For a fixed matching write $s_i=P_{j_i}+P_{k_i}$ and $b_i=P_{j_i}^2-P_{k_i}^2$. Suppose $b\ne0$. There is a primitive center $A$ with $D\ne0$ and $\gcd(D,h)=G_0$. Its construction requires no factorization. Consequently $m=G_0/u^2$ and $\gcd(m,G_0/u)=m$. In even dimension $\mu=1$.
\end{thm}
\begin{proof}
Put $S=s/G_0$, $c=\operatorname{cont}(b)/G_0$, $L=b/\operatorname{cont}(b)$ and $Q(a)=\sum S_i a_i^2$. Both $S$ and $L$ are primitive. It suffices to take
\[
 L^ta=1,\qquad Q(a)\ne0,\qquad \gcd(Q(a),c)=1,
\]
since then $D=G_0Q(a)$ and $h=G_0 c$.

Choose $L^t w=1$. At any odd prime, $Q$ does not vanish identically on $L^ta=1$. Indeed homogeneity and the nonzero polynomial $Q$ give a nonzero restriction as a polynomial in affine coordinates, of degree at most two in each variable, hence a nonzero value. At two the value of $Q$ is the nonzero linear form $S^ta$ over the prime field. It and $L^ta$ can both equal one, whether equal or independent. The grid
\[
       a=z+(1-L^tz)w,\qquad z_i\in\{-1,0,1\},
\]
therefore includes a suitable point for each prime separately. Its affine projection is surjective, and the same polynomial degree bound applies to the grid. In particular it has a nonzero value in characteristic zero.

Run through the grid. From the still unassigned factor $c'$ of $c$ strip all primes dividing the current $Q(a)$ by repeatedly dividing a copy of $c'$ by its gcd with $Q(a)$ until coprime. Assign the surviving factor to this $a$ and remove the assigned factor from $c'$. The assigned factors are pairwise coprime and exhaust $c$. Combine the vectors modulo those factors, then correct by $(1-L^ta)w$, a multiple of $c$. For $c=1$ take any grid value with nonzero $Q$. The resulting $a$ is primitive. The claims now follow from \eqref{reducedmu}.
\end{proof}

In six slots, unless all absolute values agree, some matching has $b\ne0$. Equal absolute values force a paired zero. Thus the first center can always be chosen with reduced multiplier one away from these elementary targets. There is no assertion that its $Y$ belongs to a section. Theorem~\ref{onebar} shows why that extra condition matters. For a general construction it would suffice to supply polynomial zeros $R$ attaining bounded multiples of such $Y$ with the marked divisibilities of Section~\ref{divideboth}, up to bounded losses.

\begin{prop}\label{oddsingle}
For every $K$ there are infinitely many primitive seven-variable zeros for which every primitive paired center with $D\ne0$ has $\mu>K$, even without specifying a section.
\end{prop}
\begin{proof}
For every matching choose a distinct prime $p>\max(1000,K)$. Modulo $p^3$ put $1,-1$ on one of its pairs, zero on the other pairs and $p$ on the single slot. These primitive residues satisfy the cubic congruence. Combine them by the Chinese remainder theorem and apply Theorem~\ref{prim}. For this matching $p^3\mid G_0$ and $\operatorname{ord}_p G=1$. If $r=\operatorname{ord}_p u$ then $0\le r\le1$. Both $D$ and $h$ are divisible by $G_0$. Hence
\[
 \operatorname{ord}_p m\ge3-2r,\qquad
 \operatorname{ord}_p\ell\le1-r,\qquad
 \operatorname{ord}_p\mu\ge2-r\ge1 .
\]
This applies to every matching simultaneously.
\end{proof}
The proposition concerns the single entry in \eqref{reducedmu}. The weaker hypothesis of Section~\ref{divideboth} avoids this particular obstruction at the level of multipliers. Section~\ref{pairgcd} implements this lift on the three sections of Theorem~\ref{ringth}.

\subsection{Four families for testing the two cancellations}\label{fourtests}
Take $t=11+8940j$ with $j\ge0$. In the following display $Y_n$ denotes the initial section point, before the sign normalization of an inverse:
\[
\begin{aligned}
 Y_6={}&(1-2t^2,-1+2t+2t^2,2+2t^2,-2-2t-2t^2,-1+2t,1+4t),\\
 Y_7={}&(1+t-32t^2,-1+t+32t^2,3-t+32t^2,\\
       &\hspace{9mm}-3-t-32t^2,-1+8t,1+8t,8t).
\end{aligned}
\]
They are in $\mathrm E,\mathrm M$ respectively, by substitution. They are primitive. For $Y_6$ the last two entries have gcd dividing three, and if both vanish modulo three the first entry is a unit. For $Y_7$ the fifth and last entries are coprime. Take $A=(a,b,c,-c,-a,-b)$ with an extra zero for seven. Use pairs $(1,5),(2,6),(3,4)$, even when the same vector admits several matchings. Put $P=T_A(Y_n)/f$.
\[
\begin{array}{c|c|c|c|c|c|c|c}
 n&(a,b,c)&f&B(A,Y_n)&v&m&\ell&\mu\\\hline
 6&(1+t,-1,2)&4t^3&-2t^2(t-1)(t+2)&t&4&2&2\\
 7&(1+t,-1,3)&t^3&-t^2(t+2)(32t-9)&t&1&1&1\\
 6&(1,1,0)&8t&8t&1&8t&2t&4\\
 7&(1,1,2)&2t&10t&1&2t&t&2
\end{array}
\]
Here $|\kappa|=f$. We include details to distinguish growth of the cost from an unproved minimum over other centers.

For the first row $Q=T_A(Y_6)/(2t^3)$ has entries
\[
\begin{aligned}
 (&11t+13,\ -2t^3-2t^2+3t-11,\ -2t^3-6t^2+2t+30,\\
 &2t^3+8t^2-34,\ 2t^3-17t-9,\ -6t^2-5t+23).
\end{aligned}
\]
All are even. The first entry is two modulo four and nonzero modulo three. Its resultants with entries five and six are $-10368,2484$, of gcd $108$, so $P=Q/2$ is primitive. In row two write $B(A,Y_7)=t^2D_1$, $B(Y_7,A)=t^2H_1$ where
\[
 D_1=-(t+2)(32t-9),\qquad H_1=1024t^3-64t^2-639t+18 .
\]
Then $P=(D_1Y_7-H_1 A)/t$ is integral by evaluation of the numerator at zero. Its second entry $-1024t^3-768t^2+489t-566$ is odd. Its last entry $8D_1$ is coprime to $t$. An odd common prime must divide $D_1,H_1$, whose resultant has absolute value $2^{23}3^3\cdot149$. Neither three nor $149$ divides $D_1$ in this progression.

In row three $P=Y_6-(t^3+t^2-3t-1)A$. Any common prime divides $2t$ by the pair sums. The first entry is odd and the third is two modulo $t$. In row four $P=5Y_7-(1024t^3-128t^2-127t-12)A$. A common prime divides $5t$. The first two entries are $17,7$ modulo $t$, and the coefficient of $A$ is nonzero modulo five. Finally $e/|D|=|B(A,Y_n)|/f$ by \eqref{inv}. Reducing the fraction gives $u/v$ and hence the table by the pair sums. The gcds for the two section points are $2t$ and $t$ respectively. Thus rows one and two allow $v$ to grow, and rows three and four allow $m$ to grow even with $v=1$. The theorem uses a fixed finite family throughout each progression. No minimality over alternative moves is asserted.

\clearpage
\paragraph{The four families avoid the direct sections.}
For completeness there is a short finite sign check for this assertion. For each row and each set $I$ of four positions form
\[
                L_I(j)=\sum_{i\in I}P_i(11+8940j).
\]
The constant coefficient is nonzero and its product with each other coefficient is nonnegative. This proves the assertion for all $j\ge0$. The following is reproducible pseudocode for the $15+35+15+35=100$ checks with rational polynomials:
\begin{quote}\small
For each row, compute $P_i=(B(A,Y_n)Y_{n,i}-B(Y_n,A)A_i)/f$ in $\Q[t]$ by exact division.
For each $I$, initialize $L=0$. Add $P_i(11+8940j)$ for each $i\in I$. Check $L(0)\ne0$ and $L(0)[j^s]L\ge0$ for $s=1,2,3$.
\end{quote}
The script \texttt{checksym.py} performs this check. The families test unbounded costs on specified paths. These particular targets can of course also be written directly as polynomials in the progression index.

\paragraph{What the calculator checks.}
For a given center the program tries all compatible matchings and all applicable ordered section types, with a deterministic representative order inside each type. It reconstructs the fixed residue and the free parameters and compares all the coordinates. The implementation uses the fixed modulus $M$ to evaluate the integer polynomial of \eqref{final}. The division by the variable monomial has already been eliminated by \eqref{twoout}. On the four progressions the displayed charts have $29,29,30,30$ free inputs, respectively, and the corresponding witness choices in the table give fixed moduli $192,768,384,1536$.

As a separate experiment take $0\le j<70$ on each progression. Apply the deterministic implementation of Theorem~\ref{choosecenter} to each matching, one output per matching. In $2100$ six-variable and $14700$ seven-variable trials the prescribed gcd was obtained every time. None of those selected centers sent its target into any of the three sections, even though the centers in the table do. These numbers test the distinction between a good gcd and a good landing point on this particular sample. They give no estimate of a success probability for general inputs.

\clearpage
\section{Using only the gcd of the pair sums}\label{pairgcd}

A single entry can lose most of a common divisor of the pair sums. The cube of the entry retains enough divisibility to lift all three sections of Theorem~\ref{ringth}. We keep the notation of Section~\ref{remove}, including the matching, and write $G_0(P)=G_0$.

\begin{lem}\label{swapcost}
For a paired move as in Section~\ref{remove}, put
\[
 Q=\frac{G_0(P)}{u}=\frac{G_0(Y)}{v}.
\]
Then $Q\mid m$, and
\begin{equation}\label{nucost}
 \nu=\frac mQ=\frac{g}{u G_0(P)}\in\Z_{>0},
 \qquad \mu=\nu\,\frac{G_0(P)}G.
\end{equation}
The numbers $Q,m,\nu$ are unchanged by reversing the move. If $j$ is the single position, then $P_j=u r_*,\ Y_j=\sigma v r_*$ with $Q\mid r_*^3$.
\end{lem}
\begin{proof}
Pair sums in $uY=\sigma vP-wA$ give the formula for $Q$. Both polars at $P$ are divisible by $uQ$, since the weights on a pair are opposite. Hence $Q\mid mu$. Direct expansion gives
\[
       B(A,Y)=mu v^2,\qquad B(Y,A)=-mv^2w.
\]
Both are divisible by $vQ$, so $Q\mid mv$ since $(u,w)=1$. Now $(u,v)=1$ gives $Q\mid m$. In particular $G/u\mid m$, proving \eqref{nucost}. At $Y$ the gcd of the polars is $mv^2$ and the content of the secant is $mv^3$. Thus $u,v$ interchange, with an immaterial possible change of sign of the return point. Finally the pair sums at both points vanish modulo $Q$, so their cubic equations give $Q\mid u^3r_*^3$ and $Q\mid v^3r_*^3$.
\end{proof}

For the choice $g=G_0$ in Theorem~\ref{choosecenter}, now $u=\nu=1$ in \emph{both} dimensions. Outside the directly paired cases we can match two entries of different absolute values, so the hypothesis of that theorem holds. Indeed equal absolute values in seven slots force the zero vector. This statement concerns the first move only.

\begin{thm}\label{newlift}
Fix $n=6$ or $7$ and an integer $K_0\ge1$. A finite list of integer polynomial maps, each using at most $42$ unrestricted integers, takes values on $C_n=0$ and covers every integral multiple of every primitive $P$ with a paired move for which
\[
        \nu\le K_0,\qquad Y\text{ lies in a section of Theorem~\ref{ringth}} .
\]
Given a witnessing center, recovery needs no integer factorization. The ratio $G_0/G$ is unrestricted.
\end{thm}

We give the formulas and proof below. This removes the single-entry loss of Proposition~\ref{oddsingle} from the sufficient condition. It does not ensure that the selected center reaches a section. Theorem~\ref{onebar} still applies.

\subsection{Four placements of the single entry}
If $G_0/G\le2$, Theorem~\ref{cancelth} with bound $2K_0$ suffices. This includes six slots, section $\mathrm S$ (total sum zero), and every zero product in Section~\ref{sectionlift}. Otherwise we are in $\mathrm M$. Use
\[
 Y=(a,b,c_1,c_2,x,y,z),\quad x=z+\omega,\quad y=z-\omega,\quad
 a+b+c_1+c_2=0,\qquad N=vQ.
\]
The single entry is congruent to $3z$ modulo $N$ and
$G_0/G=N/\gcd(N,3z)$. If $z$ is single or $x,y$ are paired, $N\mid2z$, an excluded case. Permute the first four entries and interchange $x,y$ as necessary. Write $U=a+b,\ V=a+c_1,\ W=b+c_1$. The remaining possibilities and their congruences modulo $N$ are
\[
\begin{array}{c|c|ccc|l}
 &j&\multicolumn{3}{c|}{\text{pairs}}&\text{congruences}\\ \hline
 \mathrm T&x&(a,b)&(c_1,c_2)&(y,z)&U=0,\quad 2z-\omega=0\\
 \mathrm V&x&(a,z)&(b,y)&(c_1,c_2)&U=0,\quad 2z-\omega=0,\quad V-W=-2z\\
 \mathrm I&a&(b,x)&(c_1,c_2)&(y,z)&U=0,\quad 2z-\omega=0,\quad V-W=6z\\
 \mathrm D&c_1&(a,x)&(b,y)&(c_2,z)&U=-2z,\quad V=2z-\omega,\quad W=2z+\omega .
\end{array}
\]
When $N$ is odd, replace $Y$ in this table and the inner construction by $2Y$, retaining $N$. This makes $U$ even in every case. Use the numerical marks
\[
 d=v/\gcd(v,6),\qquad q=Q/\gcd(Q,54),\qquad n_0=dq .
\]
By Lemma~\ref{swapcost}, $3z/v$ is integral and its cube is divisible by $Q$, also after doubling. Thus $d\mid z$ and $q\mid(z/d)^3$. In the latter assertion at most a factor $27$ is lost on dividing by three. For every prime $p\mid n_0$, we have $p\mid z$ and the vector used in the table is primitive at $p$.

\paragraph{Splitting a cube.}
For $q\mid h_0^3$ take
\[
 B_0=\gcd(q,h_0),\quad T_0=q/B_0,\quad C_0=\gcd(T_0,B_0),
 \quad b_3=T_0/C_0,\quad b_2=C_0/b_3,\quad b_1=B_0/C_0 .
\]
These are integers since $T_0\mid B_0^2$ and hence $T_0\mid C_0^2$. The forward marks use
\[
 B_0=b_1b_2b_3,\quad T_0=b_2b_3^2,\quad q=b_1b_2^2b_3^3,
 \quad L_0=d B_0,\quad n_0=L_0T_0\mid L_0^3 .
\]
In particular the marks $d,q$ can have common numerical factors but will use disjoint sets of variables.

\subsection{The common norm calculation}
Work in $\Z[\sqrt{-2}]$ with coordinates $(z,\omega)$, norm $\Nm(z,\omega)=z^2+2\omega^2$ and $L_\pm(z,\omega)=2z\pm\omega$. Put $Z=(z,\omega)=HZ'$ with $H=\operatorname{cont}(Z)>0$. We have $UVW=z\Nm(Z)\ne0$. As in Section~\ref{sectionlift}, reserve a factor two in $U$ if $\Nm(Z')$ is even. Its order at two is then one.

In cases $\mathrm T,\mathrm V,\mathrm I$, $N\mid L_-(Z)$, so $d\mid H$ and $q\mid(H/d)^3$. Use the cube splitting with $h_0=H/d$. It gives $H=L_0 H'$ and $T_0\mid L_-(Z')$. Indeed $N/\gcd(N,H)$ divides $L_-(Z')$, and contains $T_0$ as a factor. If $3\mid T_0$, reserve also $9$ in $U$. To see this, write $Z'=(z',\omega')$. At three, $q$ has positive order and $N/n_0$ is divisible by $27$. Since $\operatorname{ord}_3 H<\operatorname{ord}_3 n_0$, we have $\omega'\equiv2z'\pmod {27}$, $3\nmid z'$ and $\Nm(Z')\equiv9z'^2\pmod {27}$. Its order is precisely two. Both reservations together still leave $n_0\mid U$ after removing the reserved factors, since $N/n_0$ is even whenever $N$ is even.

Assign a factor $n_0$ to slot $U$. Distribute the rest of $H^3$ among $(U,V,W)$, after removing the reservations and this assigned factor, by the gcd passes of Section~\ref{sectionlift}, separately for the four factors in
\[
                 H^3/n_0=d^2 b_1^2 b_2 (H')^3 .
\]
Explicitly, to distribute $x^a$ use one free variable $x_I$ for each triple of nonnegative integers $I$ with $|I|=a$. Set $x=\prod_I x_I$ and multiply slot factor $f_i$ by $\prod_I x_I^{I_i}$. Start from $(f_1,f_2,f_3)=(n_0,1,1)$, using the distributed variables in the formula for $n_0$ itself. The variable $b_3$ is free. This takes $6+6+3+10+1=26$ inputs. In case $\mathrm D$ start with $(1,1,1)$ and distribute $H^3$ by ten inputs, with the four marks $d,b_1,b_2,b_3$ separate.

Restore the reserved factors to $U$ and omit them from the norm available to the next two slots. As in Section~\ref{sectionlift}, extract $P_0,Q_0$ from $Z'$ for slots $V,W$ using Euclidean gcds. We obtain
\[
\begin{aligned}
 J&=P_0Q_0=(p,s_0),\quad Z'=JK,\qquad
 F_2=f_2\Nm(P_0),\quad F_3=f_3\Nm(Q_0),\\
 U&=f_1\Nm(K)r_1,\quad V=F_2 r,\quad W=F_3 s,\quad
 \operatorname{Re}(JK)=rsr_1 .
\end{aligned}
\]
In the forward formulas $P_0,Q_0$ have four free coordinates. The row $(\alpha,\beta)=(p,-2s_0)$ is primitive at recovery since $J$ divides $Z'$ and has odd norm. For $E=(\beta,-\alpha)$ we have $JE=(0,-\Nm(J))$. If $\alpha i+\beta i'=1$ and $K=(k_1,k_2)$, then
\[
 K=\lambda E+rsW_0,\qquad
 \lambda=i' k_1-i k_2,\qquad W_0=(i,i')r_1 .
\]
These choices are for recovery only. In all forward formulas use $Z=HJK$, and take the numerator
\begin{equation}\label{innerweak}
 R=(U+V-W,\ U+W-V,\ V+W-U,\ -U-V-W,\ 2x,\ 2y,\ 2z)
\end{equation}
in the original coordinate order. The identity $UVW=z\Nm(Z)$ gives $C_7(R)=0$.

\subsection{The first three placements}
Here $\Nm(J)$ is a unit modulo $T_0$. At a prime dividing $T_0$, primitivity and $L_-(Z')\equiv0$ give $\Nm(Z')\equiv9z'^2$ with $z'$ a unit. At three the whole factor nine was reserved. Use free pairs $W_1,W_2$ and a free $\lambda_0$, and set
\[
\begin{aligned}
 W_0&=\Nm(J)W_1+T_0 W_2,\quad r_1=\operatorname{Re}(JW_0),\\
 \lambda&=-rsL_-(JW_1)+T_0\lambda_0,\qquad K=\lambda E+rsW_0 .
\end{aligned}
\]
Then $T_0\mid L_-(JK)$ identically, so $n_0\mid L_-(Z)$ and $n_0\mid U$. Conversely choose $W_1$ to attain $W_0$ modulo $T_0$, then $W_2$ exactly. The congruence on $\lambda$ follows from $L_-(JE)=\Nm(J)$ and the unit property.

In $\mathrm T$ take $r,s$ free. In $\mathrm V,\mathrm I$ set $\gamma=-2,6$ respectively. For every prime dividing $n_0$, $z,\omega,a,b$ vanish modulo that prime. Primitivity forces $V,W$ and therefore $F_2,F_3$ to be units. Put $c_*=\gamma H r_1$, so $n_0\mid c_*^3$. Use three free integers $t,r_0,s_1$:
\[
 s=F_2 t+n_0 s_1,\qquad
 r=F_3t(1+c_*t+c_*^2t^2)+n_0 r_0 .
\]
Then $F_2 r-F_3 s\equiv c_*rs=\gamma z\pmod {n_0}$. In recovery first choose $t$ to attain $s$ modulo $n_0$. The required $r$ is unique modulo $n_0$ since $F_2-c_*s$ is a unit. The two shifts recover both values exactly. These congruences impose the three pair sums in \eqref{innerweak} modulo $n_0$.

\subsection{The placement with three crossings}
For $p\mid n_0$ we have $p\mid z$ and $p\nmid\omega$, since otherwise the whole vector in the table would vanish modulo $p$. Thus $V,W,H,F_2,F_3,r,s$ are units modulo $n_0$. From $z=Hrsr_1$ we get $d\mid r_1$ and $q\mid(r_1/d)^3$. Use the cube splitting with $h_0=r_1/d$. Set
\[
 K=\lambda E+L_0rsW_0,\qquad r_1=L_0\operatorname{Re}(JW_0).
\]
Here $W_0$ has two free coordinates, recovered as $(i,i')r_1/L_0$. For free $t,\lambda_0$ set
\[
 \lambda=F_2F_3t+n_0\lambda_0,\quad e_*=H\Nm(J)t,\quad
 A_\pm=H L_\pm(JW_0).
\]
Start with $(r',s')=(e_*,-e_*)$ and apply the following simultaneous update \emph{twice}:
\[
 (r',s')\ \longleftarrow\
     (e_*+L_0 A_- r's',\ -e_*+L_0 A_+ r's').
\]
Take $r=F_3r'+n_0r_0,\ s=F_2s'+n_0s_1$ with two free shifts. Each update increases divisibility of differences by one power of $L_0$, starting with a change divisible by $L_0$. The second iterate is therefore fixed modulo $L_0^3$ and hence modulo $n_0$. Substitution gives
\[
          V\equiv2z-\omega,\quad W\equiv2z+\omega\pmod {n_0}.
\]
These are polynomial congruences. In recovery choose $t$ to realize $\lambda$ modulo $n_0$. Since $F_2,F_3$ are units, the desired normalized pair $(r/F_3,s/F_2)$ is a fixed point modulo $n_0$. The same difference argument gives uniqueness modulo $n_0$.

Finally $(U+2z)VW\equiv9z^3\equiv0\pmod {n_0}$. In the polynomial ring $VW$ is coprime to every marked variable: setting any one to zero yields $-F_2^2 F_3^2 e_*^2$, a nonzero polynomial independent of the marks. Therefore $n_0\mid U+2z$ identically. All three pair sums in \eqref{innerweak} again vanish modulo $n_0$.

\subsection{Completion of the formulas}
In every case the single entry of $R$ is $6z$ modulo $n_0$ and is divisible by $d$. Use the weaker hypothesis of Section~\ref{divideboth}. With the same paired projection $X$ of $R$, put $A'=kX+dZ_0$ for a free integer $k$ and three free paired weights of $Z_0$. We have
\[
                  d^3 q F=3T_{A'}(R)
\]
for an integer polynomial vector $F$. For an explicit evaluation with no variable division replace every marked variable $x$ by $x+T$ in the numerator and in $d^3q$. The latter becomes monic in $T$. Ordinary monic long division uses only additions, subtractions and multiplications. Its quotient at $T=0$ is the required value even if several marks vanish.

At recovery $R=cY$, $c=2$ or $4$. Choose $kw\equiv-u\pmod d$ and realize $A'=cA$ as in Section~\ref{divideboth}. Then
\[
 F=\sigma M P,\qquad
 M=3c^4\nu(v/d)^3(Q/q)\le3\cdot4^4\cdot6^3\cdot54 K_0 .
\]
For each possible fixed $M$, take the residue charts of Section~\ref{divideboth} and a free scalar. In $\mathrm V,\mathrm I$ the factors $d^2 b_1^2 b_2$ in the distribution all go to $U$ because $V,W$ are units modulo $n_0$. Use only the four marks $d,b_1,b_2,b_3$ and multiply $f_1$ by $d^2 b_1^2 b_2$ in addition to $n_0$, before distributing $(H')^3$. The largest count is now in $\mathrm T$, with $26+4+4+1+2+4+1=42$. All divisions in recovery are exact or part of gcd and congruence calculations. Together with the earlier cases this proves Theorem~\ref{newlift}.

\subsection{An unbounded difference for the same center}\label{newexample}
Let $t$ be any positive even integer and put
\[
\begin{aligned}
 z&=t(1-4t^2),\qquad L=9(1-2t)^3(1+2t)^2,\quad U=t^3 L,\\
 Y_*&=(U/2-t,\ U/2+t,\ 1+t-U/2,\ -1-t-U/2,\ 3z,\ -z,\ z),\\
 A&=(0,1,1,-1,0,-1,0).
\end{aligned}
\]
Use placement $\mathrm V$ in the displayed order. The slots $U,1,1+2t$ give $UVW=9z^3$, and $V=1$ proves primitivity. The three pair sums, divided by $f=t^3/2$, are $L-8,L+8,-2L$ of gcd one since $L$ is odd. Write $D_1=B(A,Y_*)/f=8-L$, $H_1=B(Y_*,A)/f$. Substitution gives
\[
 H_1=(t^3 D_1/2-8t^3+2t+4)D_1-32
\]
after collecting terms in $D_1$. Thus $D_1$ is odd and coprime to $H_1$. By Lemma~\ref{swapcost} the move from $Y_*$ has $u=\nu=1$, so $P=D_1Y_*-H_1 A$ is primitive. For the reverse move,
\[
 v=1,\qquad Q=m=f,\qquad
 \mu=\frac{t^2}{2\gcd(t^2/2,3)},\qquad \nu=1 .
\]
Indeed $G(Y_*)=\gcd(f,3z)=t\gcd(t^2/2,3)$. The given center takes $P$ back to $Y_*$ up to sign. No four entries of $P$ sum to zero. One finite check is to substitute $t=2+2j$ in each of the $\binom74$ sums. In each polynomial the constant is nonzero and every coefficient has its sign or is zero. The accompanying symbolic script performs this check. Thus the example goes beyond the direct sections. It compares two multipliers on a specified move and does not minimize over centers.

\clearpage
\section{An injective family with a terminating inverse in every dimension}\label{tower}

Here we give a single formula starting at six slots. Its inverse decides membership in its image, including for targets outside the image. A second choice of constants in seven slots lets us study how the heights of the centers affect the minimum number of moves.

\begin{thm}\label{towerthm}
For each $n\ge6$ there is a map $F_n:\Z^{n-1}\to\cX_n(\Z)$ given by integer polynomials of degree at most $18$ with these properties.
\begin{enumerate}
\item It is injective. For fixed $n$, membership and parameter recovery take polynomial time in the bit length of the input. No factorization is needed.
\item Over $\Z_{17}$ it maps the entire parameter space bijectively onto the points of the cone congruent to $F_n(0)$ modulo $17$. Its integral image is Zariski dense in the affine cone but misses some integral points even in this residue class.
\item For $j\ge7$, output $j$ vanishes exactly when input $j-1$ vanishes. Deleting both then gives the same formula in one fewer slot.
\end{enumerate}
There is also a second map $F_7^*$ with properties 1 and 2 for which \emph{every} integral output needs exactly two admissible paired moves to reach the sections of Theorem~\ref{ringth}. Arbitrarily many moves in just one matching do not suffice.
\end{thm}

The input count is minimal for Zariski density, since the cone has dimension $n-1$. This does not measure the number of inputs needed for a cover. Neither map is asserted to give a cover of the whole cone. We use $S(X)=\sum X_i$ and the conventions of \eqref{sec} and \eqref{inv}. In counting moves we work up to nonzero rational scale, require $B(A,P)\ne0$ and allow all permutations of the sections. The integral inverse below recovers the original scale and order.

\subsection{The two choices of constants}

Write $F$ for either map. Choose constants as follows. The zero in the last column stands for the entire zero vector, possibly empty.
\[
\begin{array}{c|rr|rrrr|c}
 &q&M&u_0&v_0&b_0&c_0& (y_j^0)_{j=7}^n\\ \hline
 F_n &64&17&-2&-2&0&-1&0\\
 F_7^*&72&1031849&-1&3&1&0&(-3)
\end{array}
\]
Take $p_1,\ldots,p_{n-1}$ freely in $\Z$ and put
\begin{align*}
 (u,v,b,c)&=(u_0,v_0,b_0,c_0)+qM(p_1,p_2,p_3,p_4),\\
 t&=Mp_5,\qquad y_j=y_j^0+qMp_{j-1}\quad (7\le j\le n),\\
 x&=-4-\sum_{j=7}^n y_j,\qquad o=(x^3-8+\textstyle\sum_{j=7}^n y_j^3)/3 .
\end{align*}
To compute $o$ using integer coefficients start with $(x,o)=(-4,-24)$ and replace the pair by $(x-y_j,o+xy_j(y_j-x))$ at each step. Set $r=uv$, $i=ur$, $\ell=vr$, and take the following vectors, completing both centers with zeros:
\begin{align*}
 R&=(-4r,\ i+\ell-o,\ 2xr,\ i+o-\ell,\ \ell+o-i,\ -i-\ell-o,\ (2ry_j)_{j=7}^n),\\
 L&=(c,1,b,-1,-b,-c,0,\ldots),\qquad A=(1,-1,-1,1,t,-t,0,\ldots),\\
 W&=T_L(R)/q,\qquad F(p)=T_A(W).
\end{align*}
The following origin values omit the trailing zero block for $F_n$:
\[
\begin{array}{c|l|l}
 &W_0&P_0=F(0)\\ \hline
 F_n &(11,-12,-4,10,-3,-8)&(-6,1,41,-11,-15,-40)\\
 F_7^*&(-2,6,6,-7,-3,-3,-3)&(13,-1,-1,-2,-9,-9,-9)
\end{array}
\]
In particular, all constant coefficients in $T_L(R)$ are divisible by $q$ and all nonconstant ones by $qM$. The displayed quotient specifies integer coefficients. It can be evaluated with just additions and multiplications by recording a polynomial as a pair $(a,d)$ representing $a+qd$, with $a$ its constant term. Multiply pairs by the rule
\[
 (a,d)(a',d')=(aa',ad'+a'd+qdd').
\]
Use the second component of $T_L(R)$ plus $W_0$ for $W$. Each move increases a degree bound $e$ to at most $2e+2$, beginning at $3$. In particular the bound is independent of $n$.

Divide $R$ temporarily by $2r$. The entries in positions $2,4,5,6$ then have zero sum, and the three pair sums within the first three of these entries are $u,v,o/r$. Their four cubes sum to $-3o$, cancelling the cubes in the other slots. This also proves the polynomial identity without the temporary division. In seven slots $x+y_7=-4$ is twice the first entry on this scale, giving section $\mathrm M$. For six slots we obtain $\mathrm E$. Both centers have sum and cube sum zero, so \eqref{inv} applies.

Put $\delta=B(A,W)$, $D=B(L,R)$ and $h=B(R,L)$. At the origins $(\delta,D,h)$ equals $(5,8,832)$ or $(3,-12,-504)$, respectively. All three are units modulo 17 for all inputs. We have
\begin{equation}\label{tailratio}
 P=F(p)\equiv P_0\pmod M,\qquad S(P)=-12uv\delta D/q,\qquad
 -6P_j=S(P)y_j\quad(j\ge7).
\end{equation}
Here $S(P)$ is also a unit modulo 17. This proves the zero deletion assertion, including the converse, by the construction of $x,o$. In either chart $T_A(P)=\delta^3 W$ and $T_L(W)=D^3 R/q^2$. These two moves always have nonzero polar values.

\subsection{Unique lifting and the ordinary integer inverse}

Delete output 2 using the projection $\pi$. The normalized map
\[
 G(p)=\pi(F(p)-P_0)/M
\]
has integer coefficients and is linear modulo 17. Indeed every term of degree $e\ge1$ in $F$ has a coefficient divisible by $M^e$ by the pair rule. Let $J_5$ use the first five columns and rows of $G'(0)$, with output indices $1,3,4,5,6$ in that order. Here are data for checking the linear coefficients by applying the formula on each coordinate axis modulo the square of the axis variable:
\[
\begin{array}{c|r|r|l}
 &\det J_5&\det J_5\bmod17&\det G'(0)\\ \hline
 F_n &-362387865600&7&320^{n-6}\det J_5\\
 F_7^*&8572773500928&4&45163879907328
\end{array}
\]
For $F_n$ the lower left block is zero by \eqref{tailratio}, and the last diagonal block is $-qS(P_0)/6$ times the identity. For $F_7^*$ the full determinant is $2$ modulo 17. Thus $G$ is bijective on every level modulo $17^a$. At level one this follows by linear algebra. To pass to the next level the correction is unique because the same derivative is invertible everywhere modulo 17. The compatible limits give a bijection on $\Z_{17}^{n-1}$. Since $17$ divides $M$ just once, this specifies exactly the projected residue ball. Coordinate 2 is unique on the cone in the indicated residue class, by the unit derivative $3(P_0)_2^2$ of the cubic there. This proves the local assertion and injectivity on $\Z^{n-1}$. The nonzero minor also proves dominance on the affine cone, which is absolutely irreducible by smoothness of its projectivization. Integer tuples are Zariski dense in the source.

For a proposed integral target $P$, first check the cube sum and the congruence in \eqref{tailratio}. Recover the $y_j$ and then $p_{j-1}$ by that equation, rejecting nonintegral results. Only five parameters remain. Write $H=\max_i |P_i|$, $s=P_5+P_6$. For a genuine image point $s$ is a unit modulo 17 and $\delta\mid s$ since $A_5+A_6=0$. Also
\[
 P_1+P_2+P_3+P_4+t^2s=B(A,P)=\delta^2,\qquad
 t^2\le |s|+4H/|s|\le6H .
\]
From \eqref{tailratio}, $0<|uv|\le q|S(P)|/12$. Thus $|p_1|,|p_2|,|p_5|$ are bounded by
\[
 K=q|S(P)|+6H+10.
\]
There is no need to bound $p_3,p_4$ at this stage.

Keeping the tail fixed, lift the first five equations of $G$ until the modulus $a=17^k$ exceeds $2K$. One can double the precision at each step. With $I=(1,3,4,5,6)$, the matrix with columns
\[
 \frac{F_I(p+a e_j)-F_I(p)}{Ma}\pmod a,\qquad 1\le j\le5,
\]
equals the five-variable Jacobian of the normalized map modulo $a$. Solve against $(P_I-F_I(p))/(Ma)$ modulo $a$, and add $a$ times the correction to the first five entries of $p$. For the initial solve use $a=1$ in the differences and solve modulo $17$ by linearity. Uniqueness at each step follows from $\det J_5$. Centered representatives now give the only possible $p_1,p_2,p_5$ within the bound.

Reconstruct $R,A$ and form
\[
 W'=T_A(P),\qquad N=S(W')R-S(R)W'.
\]
For a true image point, $N=\delta^3 S(R)hL/q$ with the scalar nonzero. Consequently $b=N_3/N_2$ and $c=N_1/N_2$. Require every indicated quotient to exist integrally, recover $p_3,p_4$ and verify all coordinates of $F(p)=P$. This final equality is sufficient, and the argument proves the necessity of every check. For fixed $n$ the number of five-by-five solves is $O(1+\log\log(2+H))$. All operands have $O(1+\log(2+H))$ bits by the bounds and fixed degrees. This proves the stated time bound.

\paragraph{A sharp distinction between the two inverse questions.}
Take $P=(1+M)P_0$. It is on the cone, even congruent to $P_0$ modulo $M$, and has unique 17-adic parameters. For integer parameters the square $\delta^2$ would be
\[
 (1+M)(25-55t^2)\quad\text{or}\quad(1+M)(9-18t^2),
\]
respectively. Positivity forces $t=0$, but neither $18$ nor $1031850$ is a square. Thus local lifting cannot replace the final integer tests. This inverse uses arithmetic on residues and an input-dependent stopping precision, consistent with Theorem~\ref{noinvthm}.

\subsection{One congruence class excludes every single matching}\label{fiveprimes}

For the rest of the section let $P_*=F_7^*(0)$ and use
\[
 M=7\cdot13\cdot17\cdot23\cdot29=1031849.
\]
Consider \emph{any} integral point $P$ on the seven-slot cone with $P\equiv P_*\pmod M$. Put $m=S(P)/3$, an integer. We have $S(P)\ne0$, no two or four entries sum to zero, no entry equals $m$, and no two sum to $2m$. Indeed all these tests hold at $P_*$ with differences nonzero and of magnitude less than $M$, and $3$ is a unit modulo $M$.

Following the matching test in \cite[Proposition~B]{sup}, fix a matching, orient its three pairs $(a_i,b_i)$, and write $E$ for the matrix with columns $e_{a_i}-e_{b_i}$. Normalize each move by dividing by its nonzero first polar. Even after any number of moves in this matching the endpoint is $P+Ez$ for some rational $z$ and has sum $S(P)$. This excludes $\mathrm S$. To reach $\mathrm M$ choose a four-set $I$ and a slot $d$ outside it. The two linear constraints are
\[
 \sum_{i\in I}(P+Ez)_i=0,\qquad (P+Ez)_d=m.
\]
A zero row is inconsistent. For dependent nonzero rows the only crossing pair contains $d$, so consistency would force the two other slots outside $I$ to sum to $2m$. At rank two the cross product $v$ of the rows has a component $\pm1$. Set the corresponding coordinate of $z$ to zero and solve for the other two, obtaining $z_0$. On $z=z_0+av$ the remaining polynomial is
\[
 Q(a)=\frac{C_7(P+Ez)}3
 =\sum_i\big[(P_{a_i}+P_{b_i})z_i^2+(P_{a_i}^2-P_{b_i}^2)z_i\big].
\]
Its coefficients modulo $M$ depend only on $P_*$. A nonsquare discriminant modulo any divisor prime excludes rational roots. In particular such a test certifies that the leading term does not vanish.

Here is a finite certificate with a replication rule. For each of the $105$ matchings take the $35$ four-sets and all three possible $d$. At $P_*$ discard $3465$ inconsistent systems. Evaluate $Q$ at $0,1,-1$ for each remaining system, write $c'=Q(0)$, $b'=(Q(1)-Q(-1))/2$, $a'=Q(1)-b'-c'$, and keep $\Delta=(b')^2-4a'c'$. At each successive prime $p$ remove the entries with $\Delta^{(p-1)/2}\equiv-1\bmod p$. The counts \emph{remaining} are
\[
\begin{array}{c|rrrrrr}
 &\text{initial}&7&13&17&23&29\\\hline
 \text{with multiplicities}&7560&4320&1716&636&204&0\\
 \text{distinct at }P_*&204&118&53&23&7&0 .
\end{array}
\]
The counts can be checked by the short integer loop in the source archive. Thus no matching works. For $P$ in the image of $F_7^*$, the two moves already given reach $\mathrm M$, proving Theorem~\ref{towerthm}.

In particular, taking only $p_5$ variable gives the primitive family
\[
 P=(3-6t^2)W_0+19A,\qquad t=Mp_5.
\]
The sum of entries 3 and 4 is $-(3-6t^2)$, so any common divisor divides both $3-6t^2$ and $19$. The congruence $2t^2=1\bmod19$ is impossible. These points have unbounded height. To prove a statement about all possible first centers we use the entire six-parameter map.

\subsection{Unbounded necessary height at fixed costs}

\begin{thm}\label{menu}
Primitive integral values of $F_7^*$ are Zariski dense in the affine cone. In the displayed two moves every such value has costs $|\kappa_1|=1$, $|\kappa_2|=2$ in the notation of Section~\ref{shortmoves}. For any prescribed bound $B_0$, a Zariski dense set of these values admits no two-move route to $\mathrm M$ or $\mathrm S$ whose first center has primitive height at most $B_0$.

More generally, specify finitely many birational self-maps over $\Q$ of the projective seven-slot cubic. We may require that each map be defined at the resulting directions and that after applying any one of them, no number of admissible moves in a single matching reaches either section. The matching is free to depend on the map and target.
\end{thm}

Suppose $P=F_7^*(p)$ is primitive. So is $W$, since $P=T_A(W)$. The primitive return from the first intermediate direction therefore gives $T_A(W)=P$. For $f=\operatorname{cont}(R)$ one has
\[
 T_L(R/f)=(72/f^2)W.
\]
Hence $f^2\mid72$. The vector $R$ is congruent modulo $72$ to $(12,6,6,0,-24,18,18)$, forcing $6\mid f$. Thus $f=6$ and the second cost is exactly two. Signs of the primitive intermediates do not affect the absolute costs. To prove the density assertion we give the necessary specialization details.

\paragraph{The generic direction and a quartic.}
Let $X$ be the projective cubic, $k=\Q(X)$ and $K=\Q(p_1,\ldots,p_6)$, with $k$ embedded by the direction of $F_7^*$. We show that no nonsquare in $k$ becomes a square in $K$. Normalize the generic point $P$ of $X$ by $S(P)=-18$. Put
\begin{align*}
 m&=-6,\quad r'=P_2+P_4,\quad l=P_1+P_6,\quad g=P_7,\\
 J&=r'+2l-2m,\qquad T=m\big(m^2+2(m-g)^2\big),\\
 D_t&=B(A,P),\qquad h_t=B(P,A),\qquad Y=P-(h_t/D_t)A.
\end{align*}
Here $A=(1,-1,-1,1,t,-t,0)$. The second matching preserves $r'$, $l'=l-h_t(1-t)/D_t$ and $g$ at $Y$. The point $Z$ proportional to $R$ with the same sum as $Y$ satisfies
\begin{align*}
 Z_1&=m,\quad Z_7=g,\quad Z_3=2m-g,\quad Z_6=l'-m,\quad Z_5=m-r'-l',\\
 Z_2+Z_4&=r',\qquad (Z_2-Z_4)^2=(r'+2l'-2m)^2-4T/r'.
\end{align*}
Indeed $r'(Z_2+Z_5)(Z_4+Z_5)=T$ by the cube equation. Consequently
\[
 K=k(t,\sqrt{\mathcal H(t)}),\qquad
 \mathcal H(t)=\big(JD_t-2h_t(1-t)\big)^2-4TD_t^2/r'.
\]
For clarity, the square root in $K$ is $D_t(Z_2-Z_4)$. Conversely $Z$ is recovered from this root and $t$. Recover $L=(Z-Y)/(Z_2-Y_2)$ and then $b,c$. Rescale $Z$ to first entry $-2$, and on that scale read off $u,v,y_7$ from entries $2+4$, $2+5$ and $7$ respectively, where the plus signs indicate sums. All six parameters follow. The denominators are nonzero generically, as at the origin of the chart. Since $\operatorname{trdeg}_{k}K=1$, this also proves that $t$ is transcendental over $k$.

At $P_*$, $D_t=9-18t^2$, $h_t=171$, $r'=-3$, $J=17$, and
\[
 \mathcal H(t)=-81(572t^4+2584t^3-4600t^2+1596t-9).
\]
The quartic in parentheses has discriminant $93033315930501808128\ne0$. Thus $\mathcal H$ has four simple roots over an algebraic closure of $k$. If an element of $k^\times$ is $(a+b\sqrt{\mathcal H})^2$ for $a,b\in k(t)$, then $ab=0$. The case $a=0$ is impossible by the simple roots. In the other case the square root is constant in $t$, proving the assertion.

\paragraph{Primitivity and simultaneous specialization.}
The coordinate polynomials of $F_7^*$ are relatively prime over $\Q$. Here is a univariate check with the full degree retained. In the raw tuple $T_A(T_L(R))$ use
\[
 (u,v,b,c,t,y_7)=(-1,3,1,0,0,-3)+X'(1,2,4,5,6,-3).
\]
The coefficient of $(X')^{18}$ in the first entry is $-213681600$, and the Euclidean algorithm gives gcd one over $\Q[X']$. Any common polynomial factor would retain its entire degree on this line, since the first entry does. The affine parameter substitutions and constant scaling do not affect the conclusion.

We record the elementary argument used to specialize. Let $F$ be this tuple in the actual integer parameters, including its constant scaling. Given finitely many nonsquares in $K$, there is a Zariski dense set of integer inputs at which they are defined and remain nonsquares in $\Q$, and $F$ is primitive. To see this, clear denominators by squares and avoid their zero loci. A nonsquare constant times a square needs only a nonvanishing condition. In every remaining integer polynomial choose an irreducible factor of odd multiplicity over $\Q$. Call it $f_0$ and take a coordinate $F_i$ not divisible by $f_0$.

Restrict to an integer affine line on which $f_0$ has positive degree and simple roots, disjoint from the roots of $F_i$ and of the other distinct factors in this polynomial. Such a line exists: choose a direction nonvanishing on the leading forms. In coordinates along that direction, irreducibility in characteristic zero gives separability over the field of the transverse variables, and coprimality gives nonzero resultants. Choose integer transverse data avoiding their zeros. Infinitely many primes occur in nonzero values of the restricted $f_0$ after clearing fixed denominators. Indeed, for a nonconstant integer polynomial $f$ with $f(m_1)=a\ne0$ and a proposed finite list of product $N_1$, the integer polynomial $f(m_1+aN_1 z)/a$ is $1$ modulo $N_1$ and has arbitrarily large absolute values.

Choose a fresh prime outside all fixed denominators, contents, leading coefficients, discriminants and resultants used for this restriction. A simple root modulo that prime can be lifted to valuation exactly one by a choice modulo its square. The chosen coordinate is a unit there and the polynomial being tested has odd valuation. Do this separately for each nonsquare requiring a prime. Combine the input congruences by the Chinese remainder theorem.

Here are details ensuring that the remaining primes cause no loss of primitivity. Before choosing the fresh primes, fix an integer direction $d_0$ on which the leading degree-18 part of the first coordinate of $F$ is nonzero. Reserve all primes dividing this value and all primes at most $18$, prescribing zero input modulo each of them. The origin value is primitive. In the resulting full-rank lattice of congruences, of modulus $N_2$ including all the fresh prime squares, choose a base point $a_0$ so that
\[
                         F(a_0+N_2 d_0 z)
\]
has relatively prime coordinates over $\Q[z]$. Indeed the common zero locus in affine six-space has codimension at least two, so the closure of its projection along $d_0$ is proper. The full-rank lattice is Zariski dense. We may also avoid any prescribed proper closed subset at $a_0$. On this line the univariate polynomial ideal contains a nonzero integer after clearing denominators. Only primes dividing this integer need attention. At each not already prescribed, the first coordinate has unit leading coefficient and degree $18$ less than the prime. Choose a residue avoiding its roots. Combining these choices leaves infinitely many $z$, of which only finitely many can hit the excluded closed subset. This proves the specialization assertion.

\paragraph{Applying the specialization.}
On the affine normalization $S=-18$ of $X$ each of the $7560$ discriminants of Section~\ref{fiveprimes} is a nonsquare in $k$. Its value at $P_*$ is a nonsquare. A rational square root would be regular there by integral closedness of the smooth local ring and would specialize to a rational square root. Pullback by each fixed birational map preserves the nonsquare property, and the quartic argument preserves it again on passage to $K$. Apply the preceding simultaneous specialization to all these functions. Avoid the exceptional loci of the maps and the failures of the preliminary nonvanishing conditions after each map. These loci are proper by dominance. The proof in Section~\ref{fiveprimes} now excludes all endpoints in any one matching after each initial map. Dominance of $F_7^*$ gives the claimed density on the affine cone. Finally every fixed paired center induces a birational involution by \eqref{inv}, and bounded primitive height gives only finitely many choices. This proves Theorem~\ref{menu}. \hfill$\square$

\paragraph{Scope and reproduction.}
The obstruction concerns the first center of a two-move route. It gives no lower bound greater than two on the number of moves with unrestricted changes of matching. The upper bound of two is proved here only in the indicated image. The
\href{https://mandolin.github.io/mandolin-maths-base/multicubes/tower/?lang=en}{calculator}
and \href{https://mandolin.github.io/mandolin-maths-base/multicubes/tower/section21-v1.15.zip}{reproduction archive}
implement both maps, the inverse, the finite residue certificate and independent algebraic checks.

\clearpage
\section{Same local image, different integral directions}\label{ratiosec}

The two maps of Section~\ref{tower} share a restriction which is invisible over $\Z_{17}$. For $P$ in either ordinary integral image,
\begin{equation}\label{oldratio}
             -\frac{6(P_2+P_4)}{S(P)}=u\in\Z .
\end{equation}
Indeed, both centers have entries 2 and 4 adding to zero. In $R$ their sum is $2u^2v$, whereas $S(R)=-12uv$. Even allowing all permutations and rational scalings leaves the requirement that some pair must pass this divisibility test.

For $n=6$ start with $F_6$ and for $n=7$ start with $F_7^*$. Use exactly the same inputs, constants, $R,L,W$ and $t$ as before. Change only the last center in the forward computation, setting
\[
 A_6'=(1+t,-1-t,-1,1,0,0),\qquad
 A_7'=(1+t,-1-t,-1,1,0,t^2,-t^2),\qquad H_n=T_{A_n'}(W).
\]

\begin{thm}\label{altratio}
For $n=6,7$ the map $H_n$ is an injective integer polynomial map on $n-1$ unrestricted integers, of degree at most $18,20$ respectively, with polynomial-time membership and recovery. Its 17-adic image is the same residue ball as for the corresponding preceding map.

Fix any finite list of rational linear forms $\lambda$ on the coordinates, none a multiple of $S$, and any bound $B_0$. There is a Zariski dense set of primitive integral outputs $P$ of $H_n$ for which the reduced denominator of \emph{every} $\lambda(P)/S(P)$ exceeds $B_0$. In particular even after permutation and rational rescaling the maps of Section~\ref{tower} miss a Zariski dense set of primitive outputs of $H_n$.

All outputs of $H_7$ require exactly two paired moves to reach $\mathrm M$ or $\mathrm S$. For primitive outputs the indicated costs are $1,2$. In seven slots the simultaneous avoidance assertion of Theorem~\ref{menu} may be imposed on the same dense set as the denominator conditions.
\end{thm}

\subsection{The inverse after changing the center}

Both modified centers are paired and agree with the former ones at the origin. All unit checks and the formula for $S(P)$ in \eqref{tailratio} persist, with $\delta=B(A_n',W)$. We no longer use its tail formula for $P$. With the same deletion of output 2, the full normalized Jacobian determinants for $H_6,H_7$ are
\[
 9130160947200\equiv13\pmod{17},\qquad
 132618287038464\equiv16\pmod{17}.
\]
One can use the matrices of Section~\ref{tower} replacing just column 5 by $(-60,-15,3,6,16)^t$ and $(35,16,-24,-24,-24,-24)^t$ respectively. The local proof there applies verbatim to the full system, giving the same image ball and injectivity.

For an integral target first check the equation and congruence as before. Now $\delta\mid S(P)$ since $S(P)=\delta S(W)$, and
\[
 \delta^2=(1+t)^2(P_1+P_2)+(P_3+P_4)+
 \begin{cases}0& n=6,\\t^4(P_6+P_7)& n=7.\end{cases}
\]
The leading coefficient in $t$ is a unit modulo 17, being congruent to $-5$ or $-18$. The elementary polynomial root bound gives
\[
 |t|\le1+4\max_i|P_i|+S(P)^2 .
\]
Indeed every coefficient below the leading one, after subtracting $\delta^2$, has magnitude at most $4\max_i|P_i|+S(P)^2$ and the leading coefficient has magnitude at least one. As before $0<|uv|\le q|S(P)|/12$. Thus for the full five- or six-variable lift use the bound
\[
 K'=q|S(P)|+S(P)^2+4\max_i|P_i|+10.
\]
Recover $p_1,p_2,p_5$ once the modulus exceeds $2K'$. Compute $W'=T_{A_n'}(P)=\delta^3W$. In seven slots the remaining tail is now given by $y_7=-6W'_7/S(W')$, because $L_7=0$. This determines $p_6$. Recover $b,c$ from $S(W')R-S(R)W'$ and check the entire output exactly as before. The same bit complexity proof applies.

The old example $(1+M)P_0$ also misses the new integral image. In the preceding square equation $t$ is a multiple of $M$, and for this target positivity again forces $t=0$. All seven-slot values still satisfy the five-prime certificate. The two reverse moves go to the same $W$ and $R$ up to scale, and the content argument for the costs is unchanged.

\subsection{A rank test on a single line}

Use the raw tuple $U=T_{A_n'}(T_L(R))=q^2H_n$ in the variables $(u,v,b,c,t)$, appending $y_7$ in seven slots. On the line through the corresponding origin in these variables with direction $d$ below, let $U_i(X')$ be the coordinate polynomials, and $s(X')=\sum U_i(X')$. Put $e=18$ or $20$. The degrees of $U_1,s$ are $e,e-1$, both maximal: $S(W)=D S(R)/q$ has degree at most seven, and $\delta$ has degree at most ten or twelve.

The following table is computed modulo $101$. For $1\le i\le n-1$ reduce $U_i$ modulo $s$ by polynomial division and put the coefficients of powers $0,1,\ldots,n-2$ in row $i$ of a matrix $V$.
\[
\begin{array}{c|c|cc|cc}
 n&d &[X'^e]U_1 &[X'^{e-1}]s&\det V&\deg\gcd_i U_i\\\hline
 6 &(1,2,4,5,6)&5&81&34&0\\
 7 &(1,2,4,5,6,-3)&53&64&92&0
\end{array}
\]
These small checks are reproduced in \texttt{rank.py}. The unit leading coefficients make the division valid also over the localization at 101. The last column implies coprimality over $\Q$ because $U_1$ retains its full degree. As in Section~\ref{tower}, the tuple is therefore relatively prime as a multivariate tuple. The row span of the remainders of all coordinates has dimension exactly $n-1$, since the sum is zero and the minor is nonzero. Thus on this line $\lambda(U)/s$ is not a polynomial for any of the indicated forms. These statements persist on a nonempty Zariski open set of affine lines: use the same leading coefficients and the same minor, now in characteristic zero. Changing to the actual parameters and multiplying the tuple by a nonzero constant preserve the conclusion.

We give the simultaneous specialization argument explicitly. In the primitivity argument of Section~\ref{tower} take for $d_0$ the integer direction corresponding to the displayed line after clearing the fixed parameter denominators. Use $e$ in place of $18$ when reserving primes. The origin is primitive. Choose $a_0$ in the prescribed lattice as there, requiring the line through $a_0$ in direction $d_0$ to retain the degree and rank conditions. These are nonempty open conditions on $a_0$, since they hold at zero. Rescaling the line parameter by $N_2$ preserves the rank. Avoid any additional proper algebraic subset also at $a_0$. With no nonsquare conditions the same argument uses only the reserved primes and the univariate gcd. We obtain infinitely many integer line arguments giving primitive outputs in the required congruences.

On this line each ratio has the form $f(z)+r(z)/s_1(z)$ over $\Q$, where $0\ne r$, $\deg r<\deg s_1$. If its denominator at an integer $z$ is at most $B_0$, then $r(z)/s_1(z)$ has denominator bounded by $B_0$ times a fixed common denominator of the coefficients of $f$. It tends to zero and is nonzero for all sufficiently large $|z|$. This excludes all but finitely many $z$ for each form. Dominance follows from the Jacobian just computed, so this proves density, including for the forms $-6(P_i+P_j)$ for all pairs. These ratios are invariant under nonzero scale, proving the assertion about permutations and scalings.

\subsection{Imposing the height obstruction at the same time}

For $H_7$ we verify the nonsquare preservation needed to run the preceding argument with the finite list of birational maps. Use the fields and normalized generic $P$ of Section~\ref{tower}, now with the embedding given by $H_7$. Set
\[
 D_t=B(A_7',P),\quad h_t=B(P,A_7'),\quad Y=P-(h_t/D_t)A_7',\qquad m=-6.
\]
The three quantities preserved by $L$ now vary with $t$. Write
\[
 r_N=D_t(Y_2+Y_4),\quad l_N=D_t(Y_1+Y_6),\quad g_N=D_tY_7,\qquad
 Q_N=m^2 D_t^2+2(mD_t-g_N)^2.
\]
For the section endpoint $Z$ of sum $-18$, the same calculation with $r',l',g$ replaced by $r_N/D_t,l_N/D_t,g_N/D_t$ gives
\[
 \big(D_t r_N(Z_2-Z_4)\big)^2
 =r_N^2(r_N+2l_N-2mD_t)^2-4m Q_N D_t r_N .
\]
Once again the field of the six parameters is generated over the direction field by $t$ and this root: reconstruct $Z$ and $L$ exactly as before. All nonvanishing conditions hold at the common origin, and the dimension argument again gives transcendence of $t$.

The right side is a nonsquare even over the algebraic closure of the direction field with $t$ adjoined as an indeterminate. Indeed at $P_*$,
\[
 D_t=9+24t+12t^2-18t^4,\quad h_t=171+168t,\quad
 r_N=-3D_t+t h_t,\quad g_N=-9D_t+t^2h_t.
\]
Here $r_N$ has degree four and $\gcd(r_N,r_N' D_t Q_N)=1$ modulo 5 (prime denotes derivative). Its leading coefficient is $54$. Thus the same coprimality holds generically in characteristic zero by reduction modulo the degree-four polynomial. Each root of $r_N$ is simple in the displayed radicand. The argument of Section~\ref{tower} therefore preserves all the required nonsquares. Apply its simultaneous specialization with the additional line conditions just proved. This completes the proof of Theorem~\ref{altratio}. \hfill$\square$

\paragraph{Two reproducible inputs.}
Use $(0,0,-1,-1,2)$ for $H_6$ and $(0,0,-1,-1,1,0)$ for $H_7$. Both outputs are primitive. Over all pairs the least reduced denominators in \eqref{oldratio} with the indicated pair replaced by each pair in turn are $525383$ and $5519469090903767$ respectively. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/tower/?mode=h7\&lang=en}{calculator} and \href{https://mandolin.github.io/mandolin-maths-base/multicubes/tower/section22-v1.16.zip}{source archive} include the two new maps. These examples concern the specific preceding images, not all possible polynomial maps on the cone.

\clearpage
\section{From the four-cube formula to six entries}\label{fromfour}

The four-variable construction \cite[\S\S1--5]{wang} removes a variable factor from the cubic
\[
  Q_0(a,c,-b,-c)+P_0(c,c-a,-c,b-c),\qquad
  P_0=a^2+ab+b^2,\quad Q_0=P_0-3c(a+b-c).
\]
Its common zeros in $\PP^2$ over $\C$ consist of three conjugate pairs. In fact the sums of coordinates $1,3$ and $2,4$ are $(a-b)Q_0$ and $-(a-b)P_0$. Off $a=b$ one therefore has $P_0=0$ and $c=0$ or $c=a+b$. On $a=b$ the first two entries are $3(a^2-ac+c^2)(a,c-a)$. For the primitive triples recovered in that order, the content is exactly the product
\[
 \gcd(c,P_0)\,\gcd(a+b-c,P_0)\,\gcd(a-b,a^2-ac+c^2).
\]
The three coprime factors are encoded as norms $r^2+rs+s^2$. In Section~\ref{cancel} the large parts of the first polars play a similar role. One prescribes compatible residues before cancelling their cubes. Recovering the last vector in that argument requires an additional integral approximation step. Section~\ref{threeweights} below explains why reducing the number of pairs changes this step.

\subsection{An unrestricted formula and a decision procedure}

Use $A,B,H,F$ from Section~\ref{scale} on the indicated number of pairs. For $Q$ use any of the three orders of the eleven-input map in \cite[\S1]{wang}. Thus $C_4(Q)=0$, and these maps cover all such integral $Q$. Choose four more free integers $t,z_4,z_5,z_6$ and form
\begin{equation}\label{seed41}
 R=(Q,t,-t),\quad d=A(Q)+3t^3,\quad Z=(0,0,0,z_4,z_5,z_6),\quad X=R+3dZ.
\end{equation}
For an integral cubic $f$ let $f_i$ be the coefficient of $T^i$ in $f(R+TZ)$ and set $D(f)=f_1+3d f_2+9d^2 f_3$. The formula is
\begin{equation}\label{out41}
 U=1+D(H),\qquad V=D(F),\qquad P=L_{U,V}(X).
\end{equation}
These are sums and products only. In particular the same expressions are used at $d=0$. We allow output permutations separately.

\begin{thm}\label{bridge41}
Equations \eqref{seed41}--\eqref{out41} give three integral polynomial maps in fifteen unrestricted integers before output permutations.
\begin{enumerate}
\item All values are on $\cX_6$. There is a terminating test for membership, returning inputs on success.
\item For every prime $p>3$ and $e\ge1$ the union over orders attains every solution modulo $p^e$ nonzero modulo $p$.
\item Even allowing all orders, a Zariski dense set of primitive integral points in general position is missed. In fact the failure can be witnessed at a product of distinct primes.
\end{enumerate}
\end{thm}

\begin{proof}[Identities and recovery]
Since $F(R)=0$ and $H(R)=3d$, we have $H(X)=3dU$ and $F(X)=3dV$. Now \eqref{rotate} gives $C_6(P)=0$. Write $\alpha=U-V\omega$ and $N=\Nm(\alpha)$. Multiplication of each Eisenstein pair by $\alpha$ multiplies $A+\omega B$ by $N\alpha$. As $H-\omega F=(1-\omega)\overline{A+\omega B}$, we obtain
\begin{equation}\label{scale41}
                     A(P)=dN^2 .
\end{equation}
The zero target uses zero inputs. Otherwise enumerate the finitely many nonzero common divisors $\alpha$ of the three Eisenstein pairs of $P$, including associates. A search over norms up to the least nonzero pair norm suffices. For each choice, divide all three pairs by $\alpha$ to recover $X$ and use \eqref{scale41} for $d$, requiring integrality. The first three entries of $Q$ are fixed. Recover $Q_4$ and $t$ from
\[
 Q_4^3=-X_1^3-X_2^3-X_3^3,\qquad 3t^3=d-A(Q).
\]
Both signed roots must be integral. If $d\ne0$, recover $Z$ from \eqref{seed41} by exact division. For $d=0$ require $X=R$ and solve the two linear equations
\[
 \nabla H(R)\cdot Z=U-1,\qquad \nabla F(R)\cdot Z=V
\]
in the last three entries by integer row and column operations. This includes rank drops. Invert $Q$ by \cite[\S\S2--5]{wang} and replay the formula. Every genuine preimage supplies one of the candidates and every accepted candidate is checked exactly. This proves (1).
\end{proof}

\paragraph{A lifting fact for the four entries.}
For $p>3$ every solution $Q\bmod p^e$ of $C_4=0$ nonzero modulo $p$ is attained by the four-variable maps. First lift it to a point over $\Z_p$ by smoothness. In the same neighborhood one may assume $H(Q)\ne0$ in $\Q_p$. Indeed the smooth cubic is geometrically integral, $H$ is nonzero on it (try $(1,-1,0,0)$), and a nonempty open neighborhood at a smooth local point is Zariski dense by local coordinates. Approximate this point by integral inputs to \eqref{R}. At the local point \eqref{R} gives $H(Q)Q$. After dividing the integral output by the common power of $p$, it is congruent to a unit times $Q$ to any prescribed precision. Multiply by an integer inverse of that unit at that precision. Apply the exact four-variable cover to this integral point.

\begin{proof}[Proof of (2)]
Work over $\Z/p^e$ with the quadratic algebra generated by $\omega$. First suppose some ordering gives $A(P)$ a unit. Write $P_i^*$ for the three Eisenstein pairs. One pair is a unit, since otherwise $A+\omega B=\sum P_i^*\Nm(P_i^*)$ vanishes modulo $p$. Make it the first pair. For a second pair one of
\[
 P_1^*+P_2^*,\qquad P_2^*-\omega P_1^*,\qquad P_1^*-\omega P_2^*
\]
is a unit. Modulo $p$ the algebra is a field or a product of two fields. In each field at most one of the three distinct ratios $-1,\omega,\omega^2$ is forbidden. In the third case exchange the two pairs. Multiply all pairs by a unit $\beta$ taking the selected expression to $\omega$. Denote the resulting six coordinates by $Y$. Then $Y_3=-Y_1$ or $Y_3=-Y_2$, since the first coordinate of $-\omega(x+\omega y)$ is $y$. Complete $Y_1,Y_2,Y_3$ to a four-tuple $Q'$ by taking the opposite of the unpaired entry. Choose $t'\in\{0,1\}$ so $d'=A(Q')+3t'^3$ is a unit. Put
\[
 k=\frac{d'}{A(P)\Nm(\beta)^2},\qquad Q=kQ',\quad t=kt',\quad X=kY.
\]
Now $d=k^3d'=A(P)\Nm(k\beta)^2$ is a unit. The last three shifts of \eqref{seed41} realize $X$. The multiplier of \eqref{out41} is $(k\beta)^{-1}$, by applying $H-\omega F$ to $X=k\beta P$. This gives $P$. The four entries may be realized by the preceding lifting fact.

Suppose instead that $A(P)$ vanishes modulo $p$ in every order. Swapping the entries of an arbitrary pair gives $(x-y)(x^2-xy+y^2)=0$ modulo $p$. A zero entry would force all entries zero. There is a pair of unit norm. Otherwise after dividing by one entry, all others are roots of $T^2-T+1$, and a repeated entry has unit pair norm. Put a unit pair last.

For the next calculation work first over $\F_p$. Set $\alpha=P_3^*/(1-\omega)$ and $R=P/\alpha$ in pair notation. Then $R=(Q,1,-1)$, $H(R)=F(R)=0$, $Q\ne0$, $d=0$. At $d=0$, the last two columns of the two equations for $U-1,V$ form the matrix
\[
                      t^2\begin{pmatrix}12&-15\\3&3\end{pmatrix}.
\]
Its determinant is $81t^4$. With $z_4=0$ we can therefore prescribe $\alpha$ exactly.

Here is the differential check for lifting this solution. Use $Q$ on the smooth four-variable cone, hold $t=1,z_4=0$ fixed and vary $z_5,z_6$. On $d=0$ this map is an isomorphism on the indicated open sets onto $C_6=A=0$ with last pair a unit and first block nonzero. The inverse just given is regular there. The source section is smooth of dimension four, since the radial derivative of $A(Q)$ is $3A(Q)=-9$. In a transverse direction \eqref{scale41} gives differential $N^2\,\mathrm d d$ at $d=0$, nonzero since $\alpha$ is a unit. The full differential therefore has rank five on the smooth six-variable cone. Lift successively from $p^j$ to $p^{j+1}$ by solving the resulting linear equations in tangent coordinates. Finally use the four-variable lifting fact on the recovered $Q$. This proves (2).
\end{proof}

\begin{proof}[Proof of (3)]
For each ordered arrangement choose a different split prime $p>1000$. In the two factors of the Eisenstein algebra prescribe respectively
\[
 (z_1,z_2,z_3)=(1,0,1),\qquad (w_1,w_2,w_3)=(0,1,0)
\]
for the pairs of $P$. Every pair norm vanishes, hence $A=B=C_6=0$. Both blocks are nonzero, so an output in this order requires $\alpha$ a unit. Equation \eqref{scale41} forces $d=0$ modulo $p$. The last pair would be $\alpha t(1-\omega)$, with either two nonzero components or two zero components. Its prescribed components are $(1,0)$. Combine the prescriptions by the Chinese remainder theorem and apply Theorem~\ref{prim}, avoiding also the exceptional linear subspaces. This proves (3).
\end{proof}

Thus changing the order for each prime separately can be essential.

\paragraph{New primitive directions.}
In fact a Zariski dense set of primitive outputs of \eqref{out41} is missed, even up to permutation and rational scaling, by both $F_6$ and $H_6$ of Sections~\ref{tower} and \ref{ratiosec}. Take
\[
 Q=(3,4,5,-6),\qquad (t,z_4,z_5,z_6)=(-5,1,0,-1).
\]
Then $(d,U,V)=(119,2047,-1038)$, and the primitive output is
\begin{equation}\label{demo41}
 (1989,7150,-354103,359349,355141,-360358).
\end{equation}
Its first entry vanishes modulo $17$. The earlier two formulas are both constant modulo $17$, with value $(11,1,7,6,2,11)$ by substitution. A rational scale between two vectors each nonzero modulo $17$ must be a $17$-adic unit.

Here are details justifying density. Each order of the four-entry map is dominant on the affine four-variable cone. Indeed its rational values cover the rational points with the three orders together, by scaling, the rational points are dense by the cubic ratio formula, and permutations preserve dimension. With $Q$ varying on the cone the six-entry map is dominant by the construction in the unit case of (2), applied over $\C$ on a dense open set. Thus the particular parameter order giving \eqref{demo41} is dominant.

The six coordinate polynomials have no common geometric factor. In the two Eisenstein embeddings the output blocks are scalar multiples of the respective blocks of $X$. In either block the first entry is independent of $t,Z$ and nonzero as a polynomial. The third, when $Z=0$, is a nonzero constant times $t$. Hence no divisor kills an entire input block. A common factor must divide both $U,V$. One independent of the shifts is impossible since $U=1$ at $Z=0$. Over the function field in the other parameters, $d\ne0$, so use $X_4,X_5,X_6$ as independent variables. In the two embedding coordinates $z,w$ of the last pair, $H(X),F(X)$ are invertible linear combinations of
\[
                    z^2w+f(X_4),\qquad zw^2+g(X_4)
\]
with $f,g$ nonzero cubics. These have a finite common zero set over the algebraic closure of the field including $X_4$, and neither has a factor in $X_4$ alone.

Take a line through the example inputs in a general integral direction. It misses the common zero set over $\C$ by codimension at least two. The specialized coordinate polynomials therefore generate a nonzero integer in $\Z[T]$. For $T$ divisible by this integer and $17$, the outputs are primitive by reduction to the example at its prime divisors, and retain the example modulo $17$. Varying the direction gives density in parameter space and hence on the cone.

\section{A necessary surface in the six-variable construction}\label{geom41}

Over an algebraically closed field of characteristic zero set $z_i=x_i+\omega y_i$, $w_i=x_i+\omega^2y_i$. On the open set where neither block is zero, the common zero set of $H,F$ projects onto
\begin{equation}\label{Z41}
 Z_m\subset\PP^{m-1}\times\PP^{m-1},\qquad
 \sum z_i^2 w_i=\sum z_i w_i^2=0 .
\end{equation}
Indeed these forms are $A+\omega B$ and its conjugate. One may scale the two blocks independently. This is the base of the unnormalized rotation, distinct from the normalized plane cubic map of Section~\ref{fromfour}.

\begin{prop}\label{surf41}
For $m\ge2$, $Z_m$ is a smooth complete intersection of dimension $2m-4$, with canonical bundle $\mathcal O(3-m,3-m)$. In particular $Z_2$ consists of five points, $Z_3$ is a K3 surface, and $Z_4$ is a Fano fourfold.
\end{prop}
\begin{proof}
A linear relation between the two gradients would give for each $i$
\[
 2a z_iw_i+b w_i^2=0,\qquad a z_i^2+2b z_iw_i=0.
\]
An index with $z_iw_i\ne0$ gives $a=b=0$ by the determinant. Disjoint nonempty supports also force both zero. The two equations have bidegrees $(2,1),(1,2)$, so adjunction gives the stated bundle. The intersection number for $m=2$ is $2\cdot2+1$. For $m\ge3$ use the resolution
\[
 0\longrightarrow\mathcal O(-3,-3)\longrightarrow
 \mathcal O(-2,-1)\oplus\mathcal O(-1,-2)\longrightarrow
 \mathcal O\longrightarrow\mathcal O_{Z_m}\longrightarrow0 .
\]
Projective space cohomology and the K\"unneth formula \cite[Tags 01XS and 0BEC]{stacks} give $H^0(\mathcal O_{Z_m})=\C$, $H^1(\mathcal O_{Z_m})=0$ over $\C$. This gives connectedness and the assertions.
\end{proof}

We use the following elementary choice of primes twice. Finitely many algebraic numbers can be reduced simultaneously to $\F_p$ at arbitrarily large primes, keeping any specified nonzero members nonzero. Include their inverses and express everything in a primitive integral element of a number field, inverting a fixed integer. Its minimal polynomial has a root modulo infinitely many primes by the argument on p.~\pageref{primevalues}.

\begin{thm}\label{necessary41}
Consider any finite list of six-variable constructions of the following type, with arbitrary numbers of free inputs and arbitrary output orders. Use integral polynomials $X,U,V,d$ with
\[
       H(X)=dU,\qquad F(X)=dV,\qquad d\not\equiv0,
\]
and output $L_{U,V}(X)$ times a polynomial scale, allowing also a fixed nonzero denominator. If these maps cover all primitive solutions in general position, some geometric irreducible factor of some $d$ must have zero hypersurface mapping dominantly to $Z_3$ by $([z(X)],[w(X)])$. In particular, if every factor is unirational or of degree at most three, the maps miss a Zariski dense set of primitive solutions in general position.
\end{thm}

\begin{proof}
Fix one map and suppose no factor has the required property. Every factor on which the two blocks are generically nonzero gives a proper closed image after taking closure in $Z_3$. Choose a bihomogeneous polynomial $b$ over $\overline{\Q}$ vanishing on their union but nonzero somewhere on $Z_3$. We may take positive degree in each block to handle identically vanishing blocks too. This is possible by irreducibility, for example using the Segre embedding. Consequently
\[
              d\ \mid\ b(z(X),w(X))^r
\]
as polynomials over a number field for some $r\ge1$, by including all multiplicities. For a constant $d$ the divisibility is automatic. Choose an algebraic point of $Z_3$ with $b\ne0$, choosing a nonzero coordinate in each block, and a prime $p>1000$ as above at which the point, the polynomial divisibility and both roots of unity reduce, excluding fixed denominators. The two roots of $T^2+T+1$ are distinct. The two blocks determine a nonzero six-tuple modulo $p$ on $C_6=H=0$.

To hit this residue, the scalar and both components of $U-V\omega$ must be units modulo $p$. Thus $z(X),w(X)$ are separately proportional to the prescribed blocks, and $H(X)=F(X)=0$ modulo $p$. At least one of $U,V$ is nonzero, so $p\mid d$ on these inputs. This contradicts $b\ne0$. Use different primes for the finitely many maps and orders, then Theorem~\ref{prim} as before.

For completeness, a dominant rational map from a smooth projective surface in characteristic zero pulls a nonzero regular two-form on $Z_3$ back to a nonzero regular two-form. Indeed the rational map is defined at all codimension-one points by properness, the form extends across the remaining finite set by regularity, and the differential has rank two generically. This excludes $\PP^2$ and hence unirational sources, by restriction to a general plane through a point of rank two in a parametrizing space.

For an irreducible affine hypersurface of degree at most three, cut by an affine three-space through a smooth point of rank two, choosing its tangent intersection to have rank two and the cut transverse. The component through the point gives a dominant projective surface of degree at most three in $\PP^3$ after closure. If smooth it has no regular two-form by adjunction. At a singular point of multiplicity one less than the degree, projection gives a rational parametrization. At multiplicity equal to the degree it is a cone, dominated by the product of the normalization of a curve and $\PP^1$, again with no regular two-form. This exhausts the cases.
\end{proof}

\paragraph{The new formula passes this necessary test.}
In \eqref{seed41} the divisor in Theorem~\ref{necessary41} is $3d$. On the open set $z_3w_3\ne0$ of \eqref{Z41}, rescale the two blocks so the last pair is $(1,-1)$. The remaining four entries satisfy $C_4(Q)=0$, $A(Q)=-3$. The raw cubic of Section~\ref{fromfour} reaches a dense open set of four-variable directions by the ratio inversion in \cite[\S2]{wang}. To see directly that the affine four-variable polynomials suffice, the three orders together hit every rational four-tuple on the cubic by a common scalar input. Each order is dominant on the affine cone by density and permutation symmetry. Its image contains a dense open set invariant under nonzero scaling, by scalar multiplication in the last input. The scalings of the slice $A(Q)=-3$ fill $A(Q)\ne0$ on this cone over $\C$. Thus the image contains a dense open subset of the slice, which is irreducible by its identification with the indicated open set of $Z_3$. Its preimages with $t=1$ lie on $d=0$, so some component dominates $Z_3$. Part (3) of Theorem~\ref{bridge41} locates missed residues on the boundary of this normalization. The geometric condition is necessary and insufficient.

\paragraph{A quartic model and a shared discriminant.}
On $z_3\ne0$ eliminate $w_3$ from \eqref{Z41} using the first equation. The determinant of the binary form from the second is
\[
       z_1z_2(z_1^3+z_2^3+z_3^3)/z_3^3.
\]
Thus over $\Q(\omega)$ the generic double cover is obtained by adjoining a square root of $-z_1z_2z_3\sum z_i^3$. Writing that root as $z_2z_3 h$ gives a birational quartic model
\begin{equation}\label{quartic41}
                  z_2 z_3 h^2=-z_1(z_1^3+z_2^3+z_3^3).
\end{equation}
This is a description over a field. It does not assert a degree-four integral parametrization.

\section{Why three prescribed weights behave differently}\label{threeweights}

After arranging three pairs of a target $Y$ let $s_i,u_i$ be the sums and differences, and let $h_0=0$ for six entries or $h_0=Y_7$ for seven. Put
\[
  q(v)=\sum s_i v_i^2,\qquad \ell(v)=\sum s_i u_i v_i,\qquad
  J=q(u)=-\left(\sum s_i^3+4h_0^3\right)/3 .
\]
Assume $J\prod s_i\ne0$. The inverse tangent at this stage has scalar $3\ell(v)$ when $q(v)=0$. After prescribing $\ell(v)=c\ne0$, translation gives
\begin{equation}\label{binary41}
     v=(c/J)u+w,\qquad w\in\ker\ell,\qquad q(w)=-c^2/J .
\end{equation}
In Section~\ref{recovery} the restricted form is ternary, with real and finite-place conditions proved there. Here it is binary. Even the fresh-prime check changes. A single nonunit coefficient can leave just two units, as in $\langle1,1,p\rangle$ over $\Q_p$ for $p\equiv3\bmod4$, which is anisotropic by successive reduction. Theorem~\ref{boundary} concerns the earlier issue of an unprepared target, including eight and nine entries.

The negative determinant of the binary restriction has square class $-J\prod s_i$ by orthogonal decomposition. More concretely for $\ell(v)=q(v)=0$ and $\{i,j,k\}=\{1,2,3\}$,
\[
   s_i^2s_j^2(u_i v_j-u_j v_i)^2=-J s_1s_2s_3 v_k^2 .
\]
This follows by taking the two-coordinate Gram determinant. For six entries the class is $\prod s_i\sum s_i^3/3$, agreeing with the double cover of \eqref{quartic41} at $z_i=s_i$ over $\Q(\omega)$ because $-3$ is a square there. The seventh entry changes the cubic by $4h_0^3$. The comparison concerns discriminants with the indicated identification of variables. It does not identify the two inverse problems over $\Q$.

\begin{thm}\label{thin41}
Fix the three sums and differences as above and an integral $v_0$ with $q(v_0)=0$, $\ell(v_0)=c_0\ne0$. Let $S$ be any finite set of primes containing the divisors of $c_0$, and $M\ge2$ any integer. For arbitrarily large primes $p$ outside $S$, among the $p-1$ projective directions over $\F_p$ with $q=0,\ \ell\ne0$, at most $(p-1)/M$ come from integral vectors $v$ with $q(v)=0$ and $\ell(v)$ a nonzero integer supported on $S$. Every one of the directions lifts over $\Z_p$ with $\ell=c_0$. At all other places $v_0$ is available.
\end{thm}

\begin{proof}
Normalize by $\ell$ and translate as in \eqref{binary41}. With rational linear coordinates $x,y$ on the kernel the equation is $a x^2+b y^2=-1/J$, $ab\ne0$. Over $K=\Q(\sqrt{-b/a})$, allowing $K=\Q$, put
\[
 \lambda=x+\sqrt{-b/a}\,y,\qquad
 \mu=x-\sqrt{-b/a}\,y,\qquad \lambda\mu=-1/(aJ).
\]
For integral $v$ of the stated kind, $x,y$ are rational with denominators supported on a fixed finite set. Thus both $\lambda$ and its inverse belong to $\mathcal O_K[1/D]$ for a fixed positive integer $D$.

The units of this ring are finitely generated. Indeed the valuations at the finitely many prime ideals over $D$ give a subgroup of a finite-rank free abelian group with kernel the ordinary units. In the quadratic case the latter are finite in the imaginary case, and in the real case the logarithm of the absolute value in one embedding has discrete image and finite kernel. A bound on the absolute logarithm bounds both embeddings since the absolute norm is one, leaving only finitely many lattice points. The rational case is immediate.

Use the prime choice above with the generators, their $M$-th roots and a primitive $M$-th root of unity, preserving its order and excluding all bad primes and denominators. Over the resulting $\F_p$ the normalized conic is identified with $\F_p^\times$ by $\lambda$. Every global value under consideration reduces to an $M$-th power. This gives the claimed count. Scale any direction to $\ell=c_0$ modulo $p$. The gradients of $q,\ell$ are independent there, by evaluating on the vector and using nondegeneracy of $q$. Lift by Hensel's lemma.
\end{proof}

The conclusion includes any fixed bound on $|\ell|$ by enlarging $S$. At a marked prime any such direction can also be used for the skew prescription alone. If $r=(v_i^2)$ and $r^tb=1$, the skew matrix $s b^t-b s^t$ takes $r$ to $s$. The theorem fixes the terminal point and allows arbitrary compatible local marks. It does not rule out choosing the earlier centers and the final weight jointly.

\subsection{Two examples with the same pair sums}

Take the ordered primitive targets
\[
 Y_6=(11,-10,5,-2,4,-8),\qquad Y_7=(13,-12,4,-1,3,-7,-6).
\]
Both have $q=r^2+3s^2-4t^2$ in coordinates $v=(r,s,t)$. For each row of the following table, regard the three vectors as linear forms in $v$.
\[
\begin{array}{c|r|r|r|r|r}
 n&\ell&L&M& k&J\\\hline
6&(21,21,-48)&(-13,-9,28)&(-11,-15,28)&3&12\\
7&(25,15,-40)&(-13,9,28)&(1,3,-4)&-25&300
\end{array}
\]
Direct expansion gives $\ell^2-kLM=Jq$. Thus at $q=0,\ell=c>0$ it suffices to enumerate signed divisors of $c^2/k$ when integral. Each ordered factor pair determines at most one vector since the row matrices have determinants $96,-1440$. Sign reversal handles $c<0$.

For $1\le c\le12$, the six-entry vectors at $c=6$ are
\[
 (-2,0,-1),\quad(23,7,13),\quad(-1,-1,-1),\quad(22,8,13).
\]
At $c=12$ take their doubles. There are no others. For seven entries only $c=10$, $v=(2,0,1)$ occurs. Prescribe the direction $(1,-1,1)$ modulo $211$. It is absent from both lists. Yet this same vector divided by $-48$ or $-30$ respectively has $\ell=1$ over $\Z_{211}$ and $q=0$. Multiply by $6$ or $10$ there and use the displayed integral solutions elsewhere. The first positive costs for the marked direction are $48$ and $30$, by the same finite divisor test. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/bridge/?lang=en}{calculator} implements both tests and \eqref{out41}. A \href{https://mandolin.github.io/mandolin-maths-base/multicubes/bridge/section23-25-v1.17.zip}{source archive} includes the finite checks.

\clearpage
\section{A fixed order passes every modulus}\label{allmods42}

The obstruction in part (3) of Theorem~\ref{bridge41} used a different prime for each permutation. Here we give a second obstruction that no congruence detects, even when the order is fixed in the congruence tests. We work only with the maps of \eqref{seed41}--\eqref{out41}.

\begin{thm}\label{closure42}
The primitive point
\begin{equation}\label{small42}
                   P=(7,-3,-15,20,-13,-14)
\end{equation}
has the following properties.
\begin{enumerate}
\item For every $M\ge1$ one can attain $P$ modulo $M$ by the fifteen-input formula, with no permutation of the six outputs. Even the choice among the three four-variable orders can be fixed independently of $M$.
\item Over the integers none of the three maps attains $P$, even after arbitrary permutations of the outputs.
\end{enumerate}
A Zariski dense set of primitive integral points in general position has both properties. One four-variable order suffices for (1) throughout a Zariski dense subset.
\end{thm}

\subsection{A small global exclusion}

For an ordered solution $P$ take any matching into pairs $(a_i,b_i)$ and set $g=\gcd_i\Nm(a_i+\omega b_i)$, $K=\max_j|P_j|$. Suppose that for every matching $g\in\{1,3\}$, that every ordering has $|A(P)|>6K$, and that all entries are nonzero, distinct up to sign and no one is twice another. If $P$ were an output in some order, $N$ from \eqref{scale41} would divide $g$. It is $1$ or $3$. With $X$ in that order,
\[
 3d\mid X_5+X_6,\quad
 |X_5+X_6|\le 2\sqrt{\Nm(P_5+\omega P_6)/N}
       \le 2K\sqrt{3/N}<
  3|A(P)|/N^2=|3d|.
\]
Consequently $X_5+X_6=0$. A unit multiple of $(1-\omega)t$ gives opposite entries or one entry twice the other. An element of norm three is associated to $1-\omega$, whose square is $-3\omega$, so the product now gives a zero entry or equal entries. All cases are excluded.

For \eqref{small42}, direct computation gives $C_6(P)=0$, $K=20$. The following are the pairs $(g,\min |A|)$ for the fifteen matchings, always matching the first unused entry with each possible partner in slot order and continuing recursively. For each matching minimize over the eight orientations.
\[
\begin{array}{rrrrr}
(1,15701)&(1,14298)&(1,13178)&(1,1133)&(1,10028)\\
(1,8613)&(3,783)&(1,1208)&(1,913)&(3,10668)\\
(1,2198)&(1,12201)&(1,8943)&(1,1593)&(1,11891)
\end{array}
\]
Thus $783>120$ suffices for the whole test.

\subsection{Keeping the order at all primes}

Write $P=(a,b,c,d_0,e,f)$. In addition to $C_6(P)=0$ assume
\begin{equation}\label{gcd42}
 \begin{gathered}\gcd(a,b)=1,\quad
 \gcd\big(\Nm((a+c)+(b+d_0)\omega),\Nm((c+b)+(d_0+b-a)\omega)\big)=1,
 \\\gcd(A(P),\Nm(e+f\omega))=1 .\end{gathered}
\end{equation}
Require $A(P)$ prime to $6$, $3\nmid d_0$ and $3\mid e+f$. The three pairs in \eqref{gcd42} at \eqref{small42} are $(7,-3),(489,604),(-15701,183)$. The extra conditions hold.

At a prime $p\ne3$ with $A(P)$ a unit, use the unit argument of Theorem~\ref{bridge41} in the given order. The first or second expression there is a unit by \eqref{gcd42}. There is no need to change pairs. The first pair is nonzero modulo $p$ and remains so under unit multiplication. The same construction works at $2$, since $3$ is a unit. At any prime divisor of $A(P)$ the last pair has unit norm and the first pair is nonzero modulo $p$. These are exactly the conditions used after the ordering step in the second local construction there. In both cases one obtains local inputs with $Q$ a nonzero four-cube point. One can work over $\Z_p$ by the same formulas and successive lifts.

At $3$ take $q\in\Z_3$ with $q^3=-a^3-b^3-c^3$ and $q\equiv d_0\bmod3$. Indeed $9\mid e^3+f^3$ since $3\mid e+f$. Substitute $q=d_0+3u$ and divide the equation by nine. Its reduction in $u$ is linear with unit coefficient $d_0^2$. Set
\[
 Q'=(a,b,c,q),\quad R'=(Q',e,-e),\quad d'=A(R'),\quad k=d'/A(P).
\]
Then $R'\equiv P\bmod3$, $k\equiv1\bmod3$. Use $Q=kQ'$, $t=ke$, $R=kR'$, $X=kP$, $d=k^3d'$. The difference $X-R$ is zero in the first three entries and divisible by $3d$ over $\Z_3$. The formula has $U=1/k$ and $V=0$, giving exactly $P$.

It remains to make one integral choice of the four-entry seed at several primes. At the primes of $M$ we have actual nonzero local points $Q_p$. Perturb on the cubic over $\Q_p$ without changing the required precision so $H(Q_p)\ne0$. This uses smoothness in characteristic zero, also at $3$. In \eqref{R} simultaneously approximate these inputs by an integral tuple, working at each $p$ to precision $v_p(M)+v_p(H(Q_p))$. Divide the integral output by $\prod_{p\mid M}p^{v_p(H(Q_p))}$, then multiply by one integer undoing the resulting local units modulo each $p^{v_p(M)}$. This is an integral four-entry solution realizing all the required residues. Use the three orders of Section~\ref{fromfour} and combine $t$ and the three shifts by the Chinese remainder theorem. Applying this to factorial moduli and taking a subsequence fixes one of the three seed orders. This proves (1).

\subsection{Density and a short finite certificate}

We justify the simultaneous coprimality conditions. Use $P$ from \eqref{small42},
\[
 \begin{gathered} E=(35,-35,8,-8,0,0),\quad B(P,E)=0,\quad B(E,P)=5220,\\
 b_*=B(E,P)H(E)^2=795929800568580 .\end{gathered}
\]
Use the unrestricted rotation $R$ of \eqref{R} and secant of \eqref{sec}. Put
\[
       Y_W(T)=T_{R(E+TW)}(P),\qquad V_W(T)=Y_W(b_*T)/b_* .
\]
Since $Y_W(0)=b_*P$, the second expression has integral polynomial coordinates for integral $W$, with $V_W(0)=P$. As $W$ varies the leading vector $T_{R(W)}(P)$ is dominant on the cone. Indeed $R$ is dominant by \eqref{R} and scaling. Projectively, $A\mapsto T_A(P)$ is the usual involution with center $P$ on a dense open set by \eqref{inv}, and the composite is homogeneous of positive degree. Therefore for general $W$ every ordered $A(V_W)$ has degree $24$ while the coordinates have degree at most eight.

Use the three lists in \eqref{gcd42} and the fifteen lists of three norms, as homogeneous forms in the entries of $Y_W(T)$. For general $W$ each list has no common projective root in the homogenized line variable. Here is a certificate, using $W=(1,2,3,4,5,6)$ modulo $101$. These operations are on polynomials in $T$ over $\F_{101}$. In each successive list take the monic gcd by ordinary Euclidean remainders.
\[
\begin{array}{l|l}
\text{leading vector at degree eight}&(26,14,28,47,54,23)\\
\text{degrees in the first three lists}&(8,8),\ (16,16),\ (24,16)\\
\text{degrees in each remaining list}&(16,16,16)\\
\text{monic gcd in all eighteen lists}&1
\end{array}
\]
The full degrees exclude roots at infinity. Having a common projective root is closed in the coefficients by properness, so this check suffices. The change from $Y_W$ to $V_W$ preserves the assertion over $\Q$.

Fix an integral $W$ in this open set. Each list evaluated on $V_W$ generates an ideal containing a nonzero integer in $\Z[T]$. Use $T$ a multiple of $6$ and of every prime dividing any of those integers. A common prime of any specialized list would then also divide the corresponding list at $P$. Taking $T$ also divisible by nine keeps the exact bound of one for the common valuation at three. Thus \eqref{gcd42} and all the norm gcd restrictions hold, and the small-prime conditions persist. For large $T$ the degree comparison gives $|A|>6K$ in every order. Equalities of entries, opposite entries, zeros and doubles exclude at most finitely many $T$, by the value at zero. The first gcd in \eqref{gcd42} gives primitivity. The resulting points are Zariski dense, since an entire curve is in their closure for each such $W$, and the family is dominant. Irreducibility and finiteness give the last assertion about the seed order.\qed

\paragraph{An explicit comparison.}
For $M=(2\cdot3\cdot7\cdot2243)^2=8874770436$ take the four-entry order $\operatorname{rot}^1$ of Section~\ref{fromfour}. The inputs include $t,z_4,z_5,z_6$ in the last four positions.
\[
\begin{aligned}
 &(624141115,-3644248653,-358723614,1,0,-2819696903,-2518839553,\\
 &\hspace{7mm}1,0,887127976,2232237337,3944342417,2218692609,-4142127330,1892959083).
\end{aligned}
\]
The output agrees with \eqref{small42} modulo $M$ in all six entries. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/bridge/}{interactive comparison} also tries exact recovery. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/bridge/section23-26-v1.18.zip}{reproduction package} includes both the specialization and the modular inputs. Theorem~\ref{closure42} concerns this family. For exact coverage of the six-entry cone, see Section~\ref{full48}.

\clearpage
\section{How many maps are needed in Section~\ref{cancel}?}\label{one43}

Count output permutations for free. A fixed principal map in Theorem~\ref{eight} fixes $k,M,b$ and varies only $u,g$ in \eqref{final}. These maps share a template. We distinguish a fixed map, a finite union of maps, and a single rational polynomial tuple taking integral values at all integer inputs.

\begin{thm}\label{lower43}
For every fixed $n\ge8$, a cover using the maps of Theorem~\ref{eight} requires at least
\[
 L(n)=\sum_{j=0}^{\lfloor n/9\rfloor}
               \left(1+\left\lfloor\frac{n-9j}{2}\right\rfloor\right)-1
\]
distinct principal maps of positive length, even if all permutations, all zero-step maps and the two exceptional types are free. In particular $L(8)=4$, $L(9)=5$, $L(10)=6$ and $L(12)=8$. This lower bound concerns this particular list of maps. It does not exclude a different single integral polynomial parametrization.
\end{thm}
\begin{proof}
Let $W$ be the subspace of opposite adjacent pairs on the first eight slots, with zeros elsewhere. Each center and the terminal tangent belong to $W$ modulo three as polynomial tuples, by the factor three in \eqref{tanmap}. If $A,Z$ reduce into $W$, both $B(A,Z)$ and $B(Z,A)$ vanish modulo three. Thus $T_A(Z)$ is divisible by three coefficientwise, and the quotient reduces into $W$. The drop in \eqref{drop} merely shifts coefficients and preserves both properties. By quadratic homogeneity in $Z$, the raw $F$ is divisible coefficientwise by $3^{2^k-1}$, with quotient in $W$ modulo three.

For $k\ge1$, write $F=3F'$. The difference after a shift by $Mu$ is then divisible coefficientwise by $3M$. Thus every output of a fixed map satisfies
\[
               g F(b+Mu)/M\equiv g F(b)/M\pmod3 .
\]
A primitive output is nonzero modulo three. Up to permutation it has a single possible type $(h,d)$, where $h$ counts nonzero residues and $d$ is the absolute difference of the counts of $1$ and $-1$. Multiplication by a unit cannot change the type.

Cubes modulo nine show that the possibilities are $d=9j$, $h=d,d+2,\ldots$ up to $n$, omitting $h=0$. This gives $L(n)$. It remains to realize each type while excluding \emph{every} zero-step map. Use the specified residues modulo three, which give cube sum zero modulo nine. For each selection of four disjoint pairs, give it its own prime $p\equiv79\bmod168$. In the first two selected pairs prescribe $(-1,-6),(9,-8)$ modulo $p^2$. Put $p$ in every other slot. The cube sum vanishes modulo $p^2$. For the four pair sums the form modulo $p^2$ is
\[
          -7v_1^2+v_2^2+2p(v_3^2+v_4^2).
\]
As in Theorem~\ref{boundary}, $7$ and $-1$ are nonsquares modulo $p$. Reduction modulo $p$ forces the first two weights to be multiples of $p$. Dividing by $p$ forces the other two. Thus no nonzero rational weight is possible for this selection.

Combine by the Chinese remainder theorem. The combined class is primitive relative to its modulus $N$ and the cube sum is zero modulo $3N$. Theorem~\ref{allprim} gives primitive lifts in general position. A nonzero zero-step output would require $v\ne0$ and $B(V(v),P)=0$ in some order, since both terms of the tangent satisfy that linear equation, even when its first scalar vanishes. This contradicts the imposed local condition. The lifts also exclude the exceptional maps. Consequently each type requires a different positive-length map.
\end{proof}

\paragraph{Four explicit witnesses for eight variables.}
For $n=8$ it suffices to use the fifteen four-element sets containing slots 1 and 2. Every matching contains two pairs whose union is one of them. Put $-1,-6$ in the first two slots, $9,-8$ in the other two in increasing order and $p$ elsewhere. All three splittings have the required nonsquare by Theorem~\ref{boundary}. Use distinct primes in the indicated progression avoiding the value of $H$ from Section~\ref{scale} on the four entries extended by zeros. The possible values are
\[
               5766,\quad 558,\quad 2094,\quad -1629,\quad -93 .
\]
For $i=1,2,3,4$ take $i$ adjacent pairs $(1,-1)$ and zeros elsewhere at three. Here $H=9i$. Combine this prescription modulo $3^{1+\operatorname{ord}_3(9i)}$ and the others modulo $p^2$. Apply \eqref{R} to the resulting vector and remove content. The result has the desired type because at three the output agrees with $9i$ times the prescribed vector at the chosen precision. At the other primes it is a unit multiple of the prescribed tuple modulo $p^2$. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/weights/branch-check.py}{short verification script} computes all four witnesses and checks all 105 matchings for each.

\begin{prop}\label{common43}
Up to output permutations, a modification of Theorem~\ref{eight} with one extra raw scalar permits one fixed length and one fixed modulus. The remaining residue choices can be combined into one integer-valued polynomial tuple over $\Q$ on unrestricted integer inputs. We do not obtain a single tuple over $\Z$ this way.
\end{prop}
\begin{proof}
Use $k=k_0$ and $c_*=\prod_{p\le200}p^H$ as in Section~\ref{recovery}. Take
\[
                   M_*=3^{2^k}c_*^{4\cdot2^k-3}.
\]
It is below $2^{B_0}$ by the bounds there. For primitive targets of support at least three every multiplier in \eqref{newM} from that proof divides $M_*$, because $c$ and each $f_i$ divide $c_*$. Include the missing factor on the raw side as follows. Use an extra variable $a$ and the single raw tuple $J(a,t)=aF(t)$. Thus $J=M_*P$ for a suitable integral input.

Here are details for support two. Ignore trailing zeros. Repeat the center $6(1,0,-1,0)$, attained in \eqref{ctrnew} with $v=(1,1,0,0)$ and $X=(1,0,-1,0)$, taking $d_i=1$ and all $z_{ji}=0$. Start with $P=(1,-1,0,0)$ for odd $k$, and $(1,0,0,-1)$ for even $k$. The first secant sends these to $36(0,-1,1,0)$ and $36(0,0,1,-1)$ respectively. The next restores the starting direction. Thus $D_i=36^{2^{i-1}}$, and the terminal point is $36^{2^k-1}$ times $(0,-1,1,0)$ or $(1,0,0,-1)$ respectively. Take terminal weights $(1,-1,0,0)$ or $(1,1,0,0)$ respectively. We have $q(v)=0$ and $|c|=2\cdot36^{2(2^k-1)}$. These values and $D_i$ divide $c_*$ by the definition of $H$. Equation~\eqref{newM} with $f_i=D_i$ applies using $R=Y$ and zero $\xi_i,\eta_i$. This proves the same assertion for support two. Zero is immediate.

Use centered classes $b$ for the enlarged input with $J(b)=0\bmod M_*$. Each fixed class gives an integer polynomial by \eqref{final}. The extra raw scalar matters when replacing all divisors by a common multiple. Multiplying the \emph{output} by the missing factor after the original division would change the target.

For the last assertion, for each $p^e\Vert M_*$ list the admissible input residues for $J$ modulo $p^e$. With sufficiently many independent selectors $z$, the values $z^{\varphi(p^e)}$ modulo $p^e$ give independent bits, zero on multiples of $p$ and one on units. Indeed $\varphi(p^e)\ge e$. Assign each bit string a listed residue, using every residue. Ordinary multilinear interpolation on the Boolean cube and substitution of these powers give an integral polynomial tuple selecting the residues modulo $p^e$. Combine these tuples with constant Chinese remainder coefficients to obtain $b(z)$. All admissible classes modulo $M_*$ occur and no other class occurs. Hence
\[
                  \frac{g\,J(b(z)+M_*u)}{M_*}
\]
always takes integer values, and adjusting $u$ permits every original raw witness. Divisibility of values alone does not imply divisibility of coefficients, as illustrated by $(z^2-z)/2$. For Pythagorean triples one integer-valued polynomial triple suffices, whereas a single triple with integer coefficients cannot cover them all \cite{fv43}.
\end{proof}

\subsection{A strict merger and a remaining obstruction}\label{merge43}

There is substantial redundancy even over $\Z$. Write $a=2^k-1$, $c=3^a$, $\widehat F=F/c$. For a fixed $M$ put $\gamma=\gcd(M,c)$ and $m=M/\gamma$. Then
\[
 M\mid F(b)\quad\Longleftrightarrow\quad m\mid\widehat F(b).
\]
Group all centered labels $b$ above the same class $r$ modulo $m$. For an admissible class the union of exactly $\gamma^N$ such labels, with $N=k(n+9)+k(k-1)/2+2n+4$, equals the image of the \emph{single integral polynomial tuple}
\begin{equation}\label{compressed43}
 g\,\frac{c}{\gamma}\left(\frac{\widehat F(r)}m+\Delta_m\widehat F(r;u)\right).
\end{equation}
Indeed both descriptions take exactly the same raw inputs, all $t\equiv r\bmod m$, and give the same values $gF(t)/M$. The smaller step in the raw inputs is essential. This operation changes the maps being counted in Theorem~\ref{lower43}.

For an implementation of $\widehat F$, carry each pair as $(x,3s-x)$, storing $x,s$, and each single entry as $3z$, storing $z$. In $G(X,v)$ the stored sums and singles are $\beta$ times the original sums and singles. For pairs $(x,3s-x)$ and $(y,3t-y)$ the contribution to $B(A,Z)/3$ is
\[
 (2xs-3s^2)y+(3s-x)^2t ,
\]
and singles $3z,3w$ contribute $9z^2w$. Apply both divided polars in each secant and drop as before in the stored coordinates. This computes $\widehat F$ without dividing any variable quantity. The drop is legitimate also for stored sums and singles by the polynomial identity of Section~\ref{dropwhy}. The factor $c$ follows by the recurrence $a\mapsto2a+1$.

For $n=8$, $k=1$, $M=6$ and $m=2$, one map now collects $3^{37}$ old labels. Take the parity string in the order of the Section~\ref{recipe} verifier, grouping $d$, the center, $v^0$, $R^0$, $l$, $\xi,\eta$:
\[
 \mathtt{1\ \ 00100111011000\ \ 0011\ \ 01110100\ \ 01100001\ \ 01}.
\]
The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/secants/?demo=merge}{worked example} gives primitive outputs of types $(2,0),(4,0),(6,0),(8,0)$. They differ from the four witnesses in Section~\ref{one43}. The original type argument no longer applies.

\begin{prop}\label{parity43}
No single map \eqref{compressed43} covers the cone, even up to permutation. In any cover from these maps at least $\lceil\lfloor n/2\rfloor/3\rceil$ positive-length maps are needed. If positive lengths are all at least two, at least $\lfloor n/2\rfloor$ are needed. These conclusions also hold with an extra raw scalar as in Proposition~\ref{common43}.
\end{prop}
\begin{proof}
Use the number of odd coordinates of a primitive output. Each even count from $2$ to $2\lfloor n/2\rfloor$ occurs on lifts excluded from all zero-step maps: prescribe that many ones and the rest zeros modulo two and use the same odd-prime construction as in Theorem~\ref{lower43}, now without the prescription at three. We prove that a positive-length map gives at most three such counts, and at most one when $k\ge2$.

Here are the needed parity facts for $F$. At every integer input $F$ is even for $k\ge1$. Its Jacobian is zero modulo two if $k\ge2$ or any $d_i$ is even. If all $d_i$ are odd, every tangent and center reduces to a paired vector: $B(X,V(v))\equiv B(V(v),X)=0\bmod 2$ at integer values. Thus the innermost secant vanishes modulo two. Any further secant is quadratic in the vanishing point, so its first derivatives vanish as well. The denominators $d_i^3$ are units here.

For a zero $d_i$ modulo two take the first such index. Work over $\F_2$, keeping $t=d_i$ and all later $d_j$ indeterminate and specializing the other inputs to their residues. Put $W=V(w_i)$, $U=V(v)$ in the terminal tangent. The center $A_i$ is proportional to $W$ at these residues. At $t=0$ we have $U_0=bW$, $X_0=hW$ for scalars $b,h$, where subscripts denote coefficients in $t$. If $U_0=0$, $X$ is divisible by $t^2$, so $G$ is divisible by $t^3$. Otherwise $B(U,X)=0$ gives $B(W,X_1)=B(W,X_2)=0$ since $B(U_1,X_0)=0$ by pairing. Also $B(X_0,U_j)=0$ for every $j$. In characteristic two the constant and linear terms of $G$ vanish, and its quadratic term is
\[
               B(X_1,U_0)X_0-B(X_1,X_0)U_0=0 .
\]
Thus again $t^3\mid G$. For derivatives with respect to any specialized input the constant term in $t$ vanishes: before specialization $G|_{t=0}$ contains the factor $B(A_i,W)=9\beta_i^3$ with $\beta_i$ even at the chosen residues. This gives order at least one for these derivatives.

Intervening secants preserve these lower bounds and dropping in another indeterminate preserves them coefficientwise. Just before dropping at $i$, quadratic homogeneity gives order at least six for the value and at least four for the indicated derivatives. After dropping three powers the value and every first derivative vanish at $t=0$, including the derivative in $t$ and those in later $d_j$. Earlier drops are divisions by units at our input. This proves the parity facts, including at simultaneous zeros.

The same facts hold for $\widehat F$ since $c$ is odd. A primitive output requires $m$ even. Its reduction modulo two, ignoring scalar factors which must be odd, is
\[
          \widehat F(r)/m + (D\widehat F)(r) u .
\]
Hence the parity vector is fixed when the Jacobian vanishes. For $k=1$ with odd $d_1$, write $A,Z$ for the center and terminal tangent. If their reductions are dependent, differentiating the secant, whose two polars vanish modulo two, shows the Jacobian has rank at most one. Thus at most two parity vectors occur. If they are independent, two coordinates give an invertible minor modulo two. At every input in the class, the output lies in the rational span of $A,Z$ and is integral. Solving in this minor shows its two coefficients have odd denominators. The reduction therefore lies in the same fixed binary plane, with just three nonzero vectors. An additional raw scalar can be absorbed into the numerator. More explicitly, for an admissible scalar class $a_0\bmod m$ put $e=\gcd(a_0,m)$. Then $(a_0+mu)\widehat F(r+mx)/m$ is an integral scalar times $\widehat F(r+mx)/(m/e)$, a restriction of the residue map with step $m/e$. This proves the bounds.
\end{proof}

\paragraph{Other mergers.}
A further sufficient test is available. If $s\mid m$ and $m\mid s^2$, collect the admissible classes congruent to $r$ modulo $s$. The condition on a displacement $sz$ is just
\[
               (D\widehat F)(r)\,sz=0\bmod m
\]
provided $r$ itself is admissible. Take a lattice basis for all such displacements. Substituting their free integral combinations gives one integral polynomial after division by $m$, since all terms of order at least two vanish coefficientwise modulo $m$. This also merges the classes exactly. Proposition~\ref{parity43} concerns the step in \eqref{compressed43}. It does not give a general lower bound after arbitrary lattice substitutions or changes of construction.

\clearpage
\section{Recovering unbounded weights by lattice reduction}\label{gap43}

For $n=6,7$ take $m=3$. For $n\ge8$ take $m=4$. Keep the first $m$ adjacent pairs, with any remaining entries single. Write $V(v)=(v_1,-v_1,\ldots,v_m,-v_m,0,\ldots,0)$ and $r(v)=(v_1^2,\ldots,v_m^2)$. We use the one fixed map from Section~\ref{recipe}, with the corresponding number of pairs:
\begin{equation}\label{wmap43}
\begin{gathered}
 s=Kr(v),\qquad
 X=(x_1,s_1-x_1,\ldots,x_m,s_m-x_m,\text{single entries}),\\
 P=\Psi=3\beta X-C_n(X)V(v),\qquad \beta=B(X,V(v)).
\end{gathered}
\end{equation}
Here $K$ is skew-symmetric. All $n+\binom m2$ integers are free. One more input $g$ can multiply the result. The proof of \eqref{tanmap} applies, including when $\beta=0$.

\begin{thm}\label{recover43}
For each fixed $n\ge6$, a deterministic procedure, polynomial in the bit length of the target and requiring no integer factorization, recovers exact inputs of \eqref{wmap43} on a Zariski dense set of primitive integral points of the affine cubic cone. It also succeeds on their integer multiples with the extra scalar. In these examples the least possible length of a nonzero integer relation on the chosen pair sums can be arbitrarily large, even after deletion of any prescribed proper algebraic subset. The procedure can certify uniqueness of the shortest relation up to sign.

The test is sufficient. It does not decide whether some other relation or matching works. In particular it does not establish an independent full cover for $n=6,7$.
\end{thm}

\subsection{Reading the inputs from a square relation}

For a nonzero target remove its positive content and write $P$ for the result. Zero uses zero inputs. If $s(P)\ne0$ form the rank $m-1$ lattice
\[
 \Lambda_P=\{y\in\Z^m:s(P)^ty=0\}.
\]
An integral basis follows by ordinary integer row reduction. Use LLL with parameter $3/4$ and write $b_1,\ldots,b_{m-1}$ for the reduced basis and $b_i^*$ for its orthogonalization. If $b_1$ or $-b_1$ is a vector of squares, take all at most $2^m$ choices of signs of the roots $v$. These are primitive vectors, since $\Lambda_P$ is saturated and $b_1$ is a basis vector. At each choice put $U=V(v)$. Test
\begin{equation}\label{replay43}
 B(P,U)=9\beta^3,\qquad P+tU\equiv0\pmod{3|\beta|},
 \qquad \beta\in\Z\setminus\{0\}.
\end{equation}
The cube test determines $\beta$. Since $U$ is primitive, taking a scalar product against an integral row sending $U$ to one determines the only candidate $t$ modulo $3|\beta|$.

These conditions are necessary for that choice with $\beta\ne0$. Indeed $B(U,X)=0$ gives $B(P,U)=9\beta^3$ and we may take $t=C_n(X)$. Conversely set $X=(P+tU)/(3\beta)$. Then $B(U,P)=s(P)^tr(v)=0$. Expansion gives
\[
 B(U,X)=0,\quad B(X,U)=\beta,\qquad
 C_n(X)=\frac{3t B(P,U)}{27\beta^3}=t .
\]
Taking $w^tr(v)=1$ over the integers gives $K=s(X)w^t-ws(X)^t$. This proves exact recovery, with no final cancellation on the forward side. When $n\ge8$, the same result is a Section~\ref{recipe} certificate with $k=0,\ M=1,\ R^0=X$, placing the entries of $w$ in the odd paired slots of $l$ and zeros elsewhere.

For the certificate of minimality use
\begin{equation}\label{short43}
            \|b_i^*\|^2>\|b_1\|^2\qquad(2\le i\le m-1).
\end{equation}
A vector outside the first line has length at least that of the orthogonalization at its last nonzero coefficient. The inequalities are exact rational tests. All of this is polynomial in input bit length for fixed $n$ by \cite[Proposition~1.26]{lll43}. We do not require \eqref{short43} to accept a successful replay.

\subsection{Why the test succeeds on a dense set}

Choose positive, pairwise coprime integers $v_i$ with $v_1=0\bmod 6$ and $v_i=1\bmod 6$ for $i>1$. These tuples remain Zariski dense when all entries are required to exceed any fixed bound. One can choose successively, avoiding the prime divisors of earlier entries by congruences, with infinitely many choices at each stage. Write $r=r(v)$.

Choose $s\in\Z^m$ with
\begin{equation}\label{choices43}
 r^ts=0,\quad s\equiv(1,1,-1,0,\ldots,0)\pmod 6,\quad
 \gcd(s_1v_1,\ldots,s_mv_m)=1 .
\end{equation}
These choices are dense on the hyperplane over $\Q$. Here are details. At each prime $p>3$ dividing $\prod v_i$, take two entries $i,j$ with $v_i v_j$ a unit and prescribe $s_i=r_j,\ s_j=-r_i$, the rest zero modulo $p$. Together with the residues at $2,3$ this gives a class in the kernel lattice, nonzero at each specified prime, since $r$ is primitive. Take primitive lattice vectors in this class. In basis coordinates of this rank at least two lattice, choose the first coordinates in their progressions, with the first nonzero. Choose the last coordinate avoiding all unspecified primes dividing the gcd of the earlier ones. Infinitely many choices remain. Primitivity in the lattice gives primitivity in $\Z^m$, proving the claim.

We can in addition require
\[
 s^ty\ne0\quad
 (y\in\Z^m\setminus\Q r,\quad \|y\|\le4\|r\|),
\]
since this removes only finitely many proper hyperplanes for fixed $v$. Choose the first entries $x_i$ so that $\beta=2$. This is the affine equation
\[
  2\sum_i s_i v_i x_i=2+\sum_i v_i s_i^2 .
\]
The right side is even by $r^ts=0$ modulo two. By \eqref{choices43} the integral choices fill a translate of a full lattice in this affine hyperplane. Choose the single entries in $6\Z$. We have $C_n(X)\equiv\sum_i s_i\equiv1\bmod 6$. Thus $P=6X-C_n(X)U$ is primitive. Indeed its pair sums have gcd six, while reduction at two and three leaves a nonzero vector.

Now $\Lambda_P=s^\perp\cap\Z^m$ contains $r$. By \cite[Proposition 1.11]{lll43}, $\|b_1\|\le2\|r\|$, hence $b_1=\pm r$. In fact $b_2$ has length greater than $4\|r\|$ and its projection onto the first line has length at most $\|r\|/2$. If there is a third reduced vector, $\|b_3^*\|^2\ge\|b_2^*\|^2/2$ by the reduction conditions. This proves \eqref{short43}. The signs giving the chosen $v$ pass \eqref{replay43} with $\beta=2$.

To check density on the cone, work over the algebraic closure in the incidence space
\[
 v_1\cdots v_m\ne0,\qquad s(X)\ne0,\qquad
 B(U,X)=0,\qquad B(X,U)=2.
\]
It is irreducible. Over $v$ the sums run through a punctured hyperplane. Over $(v,s)$ the first entries run through an affine hyperplane, with free single entries. Both descriptions trivialize on the usual coordinate opens. The choices just made are dense by the successive density statements in these coordinates. The map $6X-C_n(X)U$ is dominant. For general $P$ on the cone, the nonsingular quadratic cone $s(P)^t r(v)=0$ is irreducible and spans its space. Avoid the coordinate hyperplanes and the proper hyperplane $B(P,U)=0$, then scale $v$ to $B(P,U)=72$. Take $X=P/6$. This gives the required preimage. Thus the integral primitive images are dense, also with the prescribed lower bound on $\|r\|$. This proves Theorem~\ref{recover43}.

\paragraph{Reproducible tests.}
The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/weights/}{calculator} accepts coordinates only for recovery. For example take the first $m$ entries of $v=(6j,1,6j+1,12j+1)$ for $j\ge1$, let $T=600v_1(1+v_m^2)^2$, and set $s_1=1,\ s_3=-T-1,\ s_4=T^2$ when present, choosing $s_2$ from $r^ts=0$. Then $s_2\equiv1\bmod v_1$, so \eqref{choices43} holds. With $y'_i=y_i-r_i y_2$, the relation reads $y'_1-(T+1)y'_3+T^2y'_4=0$ with the last term omitted in three pairs. For $\|y\|\le4\|r\|$, each $|y'_i|\le8(1+v_m^2)^2$. Reducing first modulo $T$ and then dividing by $T$ forces all $y'_i=0$. The fixed second weight in this example is optional in the theorem. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/weights/section27-29-v1.19.zip}{test package} includes exact checks and examples where the shortcut misses.

\clearpage
\section{The size of an inverse certificate}\label{height43}

The shortcut in Theorem~\ref{recover43} has no guarantee on an arbitrary input. We give a different bound for all targets. All implied constants below may depend on $n$, including the constants from Section~\ref{cancel}.

\begin{thm}\label{heightbound43}
Fix $n\ge8$ and write $U_0=2+\max_i|P_i|$ for an integral zero. Some certificate for Theorem~\ref{eight} has all its integers bounded in absolute value by $U_0^{O_n(1)}$. In particular, certificates of bit length $O_n(\log U_0)$ suffice.

There is a factorization-free recovery procedure that, after preprocessing depending only on $n$, reduces the general case in polynomial bit time to finding an integer zero of a \emph{single} soluble quadratic polynomial in three variables with nonsingular quadratic part. A search over two integer coordinates, solving in the third, suffices in $U_0^{O_n(1)}$ bit operations overall. This last estimate is polynomial in coordinate height. It can be exponential in input bit length.
\end{thm}

\subsection{Choosing centers of controlled size}

Say that data are bounded if their heights are $U_0^{O_n(1)}$. A fixed number of polynomial operations, fixed-size determinants, gcds, reduced residue representatives and fixed-size Chinese remainder calculations preserve this bound. Normalize and order the target as in Section~\ref{newint}. The cases of support at most two are immediate. Use the full length $k_0$.

\paragraph{Fixed local data.}
At primes at most 200 the input precisions of Section~\ref{newloc} depend only on $n$. Only finitely many balls have to be distinguished, including the normalized initial target. Indeed the finitely many valuations to be preserved there are bounded, and preserving the final sums modulo eight or modulo an odd prime after normalization takes a bounded additional precision. They give a finite lookup by congruence testing. Alternatively one can use the finite precision test of Section~\ref{fixedlocal} with the valuation bounds of Section~\ref{newloc}.

For the real place normalize the initial point to maximum absolute value one. For every such real zero there is a list of center inputs with strict inequalities for the nonzero $D_i$, general position after each move and the signs at the end, as in Section~\ref{newloc}. This also holds at limits of support two. For any nonzero real zero at least two coordinates are active. Each initial test $f(T_A(P))$ for a coordinate, sum or difference is a nonzero quadratic in $A$. If $f(P)=0$ use the two nonzero linear factors. Otherwise use an active square outside those slots, or the nonzero coefficient from the other active slot when both are inside. Projective dominance gives the move into general position. The rest of the real argument is unchanged.

The normalized real locus is compact. By continuity, a finite list of rational product boxes in target and input space suffices. Their target boxes cover that locus, and each product satisfies the strict conditions throughout. One can find such a list by finite subdivision: enclose the compact locus in a cube, discard boxes separated from the equations by interval bounds and certify the strict conditions by interval bounds on the others, trying rational input boxes. Compactness and strictness ensure eventual success as the mesh shrinks. Clear denominators in the chosen input directions by the weighted scaling $[T]$ of Section~\ref{recipe}. The conditions are unchanged under independent positive weighted scalings of the center tuples. Thus at each step we have a fixed integral direction $\theta$ with a fixed positive tolerance in the scaled coordinates, valid for all earlier choices inside their boxes.

\paragraph{Avoidance without factoring.}
Suppose $N$ is a positive integer, all its prime divisors exceed $d$, and an integer polynomial $f$ of total degree at most $d$ is nonzero as a polynomial at each of those primes. We need a tuple $x$ with $\gcd(f(x),N)=1$. Specialize one variable at a time. For each $j=0,\ldots,d$, take the gcd $h$ of the current remaining modulus $R$ and the coefficients after substituting $j$. Then
\[
       R/\gcd(R,h^b),\qquad b=\lceil\log_2(R+1)\rceil ,
\]
is precisely the product of the full prime powers of $R$ at which the substitution leaves a nonzero polynomial. Assign $j$ on this factor, remove it from $R$ and continue. Each prime accepts some $j$ by the root bound. Combine by the Chinese remainder theorem and proceed to the next variable. Use modular powering. For fixed degrees and dimension this takes polynomial bit time. The same gcd operation removes from any modulus the full parts supported on divisors of a given integer.

At step $i$ form a modulus $N_0$ with the prescribed small-prime powers and the full large-prime parts of earlier $D_j$. Impose the corresponding residues from Section~\ref{newint}. All these data are bounded inductively. In the center inputs let $f$ be $D$ times the eight tests at the last step, and just $D$ otherwise. Its weighted degree is at most 180. Its value at $\theta$ is nonzero by the real conditions. Remove all primes of $N_0$ from $|f(\theta)|$ by the gcd operation, obtaining $N_1$. At every prime of $N_1$ the polynomial $f$ is nonzero by the fresh-prime check in Section~\ref{newint}. Use the preceding procedure to choose a translate $u$ satisfying the prescribed residues modulo $N_0$ and $f(u)$ a unit modulo $N_1$.

On $u+[T]\theta$ form the univariate resultants in $T$ of the pairs in Section~\ref{newavoid} used at this step. Their product is a nonzero polynomial in the translate by the codimension argument in Section~\ref{newint}. For each pair the first polynomial has nonzero leading coefficient at $\theta$ (put $D$ or a final test first). Thus a resultant with the actual generic degrees detects every common finite root, also upon specialization. Vary $u$ in its class modulo $N_0N_1$ on a grid from zero to a fixed upper bound for the degree of the product in each variable. A nonzero value occurs, with bounded size.

From the absolute product of the resulting nonzero resultants remove all primes of $N_0N_1$, giving $N_2$. The leading coefficient of $f(u+[T]\theta)$ is $f(\theta)$, a unit at each prime of $N_2$. Choose $T$ making this polynomial a unit modulo $N_2$ by the same procedure and prescribe $T=0\bmod N_0N_1$. Primes of $N_1$ were covered at $u$, and no remaining fresh prime can divide both members of a pair. Choose a positive representative large enough that $[1/T]u+\theta$ is in its real box. A fixed multiple of $1+\|u\|_\infty$ suffices as a threshold. Adding at most one full modulus above this threshold preserves bounded size. This proves the induction with polynomial bit cost for fixed $n$. In particular there is no increasing-height search over center tuples in this reduction.

\subsection{The remaining three integer coordinates}

Use the original $c_*$ of Section~\ref{recovery}. At each $d_i$, the congruence for the weight vector is prescribed by the unit $\ell(w_i)$: take the residue of $c_*\ell(w_i)^{-1} w_i$. Combining them gives $v=v_*+|E|z$ with bounded $v_*$. The resulting single linear equation $\ell(v)=c_*$ is integrally soluble by Section~\ref{recovery}. Integral row reduction gives all its solutions as
\[
                        v=v_0+L y,\qquad y\in\Z^3 ,
\]
with bounded data. This follows directly from successive two-entry Euclidean reductions in fixed dimension. The three columns span $\ker\ell$ over $\Q$.

The integral polynomial $Q(y)=q(v_0+Ly)$ has bounded coefficients. Its quadratic part is nonsingular since $\prod s_i\ne0$ and $J\ne0$. Section~\ref{recovery} supplies integral solubility including the specified congruences. The polynomial height bound for soluble quadratic equations with nonsingular quadratic part \cite{diet43} applies in three variables. It gives an integral zero of bounded height. By permuting variables or adding one coordinate direction to another we can make the last square coefficient nonzero. Enumerate the first two coordinates in increasing maximum absolute value and solve the last equation by an exact square test and divisibility. The existence bound proves the stated running time without needing the implicit constant as a stopping rule. All roots obtained within this search have bounded size by the elementary root bound.

Divide the resulting $v$ by its content, which is prime to $E$ since $\ell(v)=c_*$. The construction of Sections~\ref{newint} and~\ref{recovery} now uses only bounded data and polynomial bit time for a bounded solution. Restoring the positive content costs at most $U_0$. This completes the proof.

\paragraph{Scope.}
The large tables and the ternary search here are theoretical. The online shortcut of Section~\ref{gap43} implements a different algorithm. Neither the size of a certificate nor the time to verify it gives a polynomial bit-time procedure for finding one on every target. In three pairs the same linear elimination would leave only two variables, outside the cited small-solution theorem. Section~\ref{threeweights} gives a separate obstruction in that setting.

\section{Six cubes and one ternary sextic}\label{six44}

Theorem~\ref{closure42} leaves a specific gap between congruences and integral values. We give a formula that attains its counterexample, and reduce the general six-variable problem to producing one scalar divisor with prescribed residues. Use the polynomial
\begin{equation}\label{f44}
 n_0=x^2+3y^2,\qquad f(a,x,y)=8a^2(2+6a^2+xn_0)+3y^2 n_0^2 .
\end{equation}
The following input would suffice. We state the exact output needed so that the remaining construction can be studied independently.

\begin{thm}\label{scalar44}
Suppose given a finite list of integer polynomial tuples $(m,a,x,y,c)$ on free integers such that $f(a,x,y)=mc$ identically. Suppose that for every $m_*>1$ and every residue triple $(a_*,x_*,y_*)$ satisfying
\[
       \gcd(a_*,m_*)=1,\qquad f(a_*,x_*,y_*)=0\bmod m_*,
\]
some tuple attains $m=m_*$ and the prescribed residues modulo $m_*$. Then the formulas below give a polynomial cover of $\cX_6(\Z)$ using at most six copies of this list per map. Given a target, the reduction to scalar tasks uses no integer factorization. The only final fixed divisors needed in absolute value are
\[
                      1,\ 3,\ 9,\ 4096,\ 12288,\ 36864 .
\]
\end{thm}
Apply \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=3}{Corollary~1.2}]{gre} to $mc=f(a,x,y)$, or use \eqref{div} with a single polynomial and $m_*>1$. Either gives the prescribed coordinates themselves, without the unit restriction. Only residues are needed here. The three-parameter list below handles some requests. The final six-variable construction in Sections~\ref{norm46} and~\ref{full48} uses split primes instead.

\subsection{The six choices of coordinates}

Write $\mathcal O=\Z[\omega]$, $\omega^2+\omega+1=0$, $\iota=1+2\omega$, so $\iota^2=-3$. Each pair of integer entries is one element of $\mathcal O$. Use the norm $N$, and set
\[
 W(X)=\sum_{i=1}^3 X_i N(X_i)=A(X)+\omega B(X),\qquad
 R(X)=(1-\omega)\overline{W(X)}X .
\]
Here multiplication of a triple by an element of $\mathcal O$ acts on all three entries. This is \eqref{R}. In particular $C_6(R(X))=0$ and $R(\gamma X)=N(\gamma)^2 R(X)$.

Choose $i<j$ from the three positions and let $k$ be the remaining position. Write $(r,s)=(4a^2,-yn_0)$ or its interchange. This gives six choices $\nu$ in total. Form
\begin{equation}\label{seed44}
  Z_i=4a+r+s\iota,\quad Z_j=4a-r-s\iota,\quad Z_k=4a(x+y\iota).
\end{equation}
Then in both orders
\begin{equation}\label{W44}
                        W(Z)=8a f(a,x,y).
\end{equation}
Indeed the first two terms give $8a(16a^2+3r^2+3s^2+2rs\iota)$, and the last gives $64a^3 n_0(x+y\iota)$. The imaginary parts cancel.

\begin{lem}\label{residue44}
Let $J\in\mathcal O^3$ generate the unit ideal. Let $D>0$ divide $W(J)$ in $\mathcal O$, and put $m=D/3$ if $3\parallel D$, and $m=D$ otherwise. For every prime power $p^e\parallel m$ there is a choice $\nu$ with $S=J_i+J_j$ a unit modulo $p$ and a triple of residues with $a$ a unit such that
\[
  f(a,x,y)=0\bmod p^e,\qquad S Z_\nu(a,x,y)=8aJ\bmod p^e.
\]
The same assertion holds locally with $J$ generating the unit ideal over $\mathcal O\otimes\Z_p$.
\end{lem}
\begin{proof}
We first find $S$ a unit with $J_i\ne J_j\bmod p$. At $p>3$ use the two embeddings over $\overline{\F}_p$, writing the columns of $J$ as $z,w$. Neither is identically zero. The two equations are $\sum z_i^2 w_i=\sum z_i w_i^2=0$. For each column at least one of the three pair sums is nonzero. If the sets of nonzero pair sums were disjoint, one column, say $z$, would have just one, so would be $(t,t,-t)$ after permutation, $t\ne0$. Then $w_1+w_2=0$, the first equation gives $w_3=0$ and the second gives $2tw_1^2=0$, impossible. Hence there is a unit sum. If its two terms coincide, they are both a unit $b$. The remaining term $c$ satisfies $cN(c)=-2bN(b)$, so is a scalar multiple $\lambda b$ with $\lambda^3=-2$. Then $b+c$ is a unit and $b\ne c$ since $p>3$.

At two the residue algebra is $\F_4$, and $W$ reduces to the sum of the entries. They cannot all be equal, and unequal entries have unit sum. At three reduce first modulo $1-\omega$. The three residues sum to zero and are not all zero. If distinct, take the zero and a nonzero one. Otherwise all three equal the same nonzero element, and every pair sum is a unit. If all three entries also equal $b$ modulo $3\mathcal O$, write them as $b+3e_i$. Then
\[
   W(J)/3\equiv bN(b)+\sum_i(2N(b)e_i+b^2\bar e_i)
                   \equiv bN(b)\ne0\pmod{1-\omega}.
\]
This contradicts $9\mid W(J)$, guaranteed when three is used.

In the local ring write $J_j/S=u+v\omega$ and $J_k/S=l+t\omega$. Put
\[
 (a',b')=(1-2u+v,-v),\qquad (x,y)=(2l-t,t).
\]
Thus $(J_i-J_j)/S=a'+b'\iota$ and $2J_k/S=x+y\iota$. Some entry of $(a',b')$ is a unit, also at two since $a'+b'=1-2u$. Put that entry first in $(a,b)$ and remember whether we interchanged them. Expansion gives
\[
 8W(J/S)=E+I\iota,\quad
 E=2+6a^2+6b^2+xn_0,\qquad I=4ab+yn_0 .
\]
Both $E,I$ vanish modulo $p^e$: conversion from the basis $1,\omega$ loses at most one factor of two, already allowed by the eight. Since
\[
  f=8a^2 E+3(yn_0-4ab)I,
\]
we obtain both claims, the second by replacing $4ab$ with $-yn_0$ in $8aJ/S$.
\end{proof}

\subsection{Assembly and recovery}

Use one scalar tuple for each $\nu$, with $(m_\nu,a_\nu,x_\nu,y_\nu,c_\nu)=(1,1,0,0,64)$ also allowed. Discard any scalar family with identically zero modulus. Set $Y_\nu=\rho_\nu Z_\nu$, where $\rho_\nu$ is a free Eisenstein integer. Then
\[
   W(Y_\nu)=m_\nu B_\nu,\qquad B_\nu=8a_\nu c_\nu N(\rho_\nu)\rho_\nu .
\]
Allow an extra index $0$ with $m_0$ free and $Y_0=\rho_0 Z_{(1,2,0)}(7,-32,2)$, using the unswapped order. Here $f(7,-32,2)=0$ and $B_0=0$. Let $m=\prod_\nu m_\nu$ include this index, $m^{(\nu)}=\prod_{\mu\ne\nu}m_\mu$, and take a free triple $T$ over $\mathcal O$. Output the six coordinates of
\begin{equation}\label{assemble44}
 X=\sum_\nu m^{(\nu)} Y_\nu +mT,\qquad
 \mathcal P=(1-\omega)\overline{W_m} X,\qquad m W_m=W(X).
\end{equation}
For $W_m$ take the diagonal terms $(m^{(\nu)})^2 B_\nu$. In every other term of the expansion of $\sum X_i X_i\bar X_i$ use the factor $\prod_\nu m_\nu^{2-e_\nu}$, with $e_\nu$ the number of occurrences of $Y_\nu$ in that term, counting conjugates. Occurrences of $T$ have no index. This gives the required polynomial, including when several $m_\nu$ vanish. As $m\mathcal P=R(X)$ identically, cancellation in the polynomial ring proves $C_6(\mathcal P)=0$.

\begin{proof}[Proof of Theorem~\ref{scalar44}]
Restore content and order at the end. For a primitive target $P$ choose an order with $H(P)=3A(P)\ne0$ as in Section~\ref{scale}. Let $\delta$ be a greatest common divisor in $\mathcal O$ of the three entries, and $J=P/\delta$. By the rotation identity
\[
  (1-\omega)\overline{W(J)}=d_0\delta,\qquad d_0=H(P)/N(\delta)^2 .
\]
The integer coordinates of $\delta$ have gcd one by primitivity, so $d_0$ is integral. With $D=\gcd(A(J),B(J))>0$, one has $|d_0|/D\in\{1,3\}$, since multiplication by $1-\omega$ has determinant three. Choose $m$ as in Lemma~\ref{residue44}.

Distribute $m$ among the six choices by the lemma with pairwise coprime positive values $m_\nu$, taking $m_0=1,\rho_0=0$. For each choice in turn remove from a copy of the remaining modulus all prime powers supported on $N(S)$ by repeatedly dividing by a gcd. On the surviving part compute $a$ by the displayed ratio formulas, using the inverse of $S$ there, and likewise remove all prime powers supported on $a$. Assign the rest to this choice and divide it out of the remaining modulus. This exhausts $m$. Each nontrivial scalar task now has a unit $a$. Use the supplied list at its prescribed residues.

Put $b=1$ for odd $m$ and $b=8$ for even $m$. At every active index choose
\[
      \rho_\nu\equiv S\big((8/b)a_\nu m^{(\nu)}\big)^{-1}\pmod{m_\nu}.
\]
The ratio construction gives $m^{(\nu)}Y_\nu=bJ\bmod m_\nu$. For $b=1$ this uses that eight is invertible. At unused indices choose zero multipliers. Complete $X=bJ$ by $T$. Then $\mathcal P=b^4(d_0/m)P$. The absolute multiplier is in the six-element list. Apply the fixed residue substitution of \eqref{final}, restoring sign, order and content. This also allows the zero point.
\end{proof}

\subsection{An unconditional family and its local image}\label{local44}

For $1\le |c|\le64$ and a fixed representative $b$ with $c\mid f(b)$ use the scalar block
\begin{equation}\label{smallblock44}
      (a,x,y)=b+cq,\qquad m=f(b)/c+\Delta_c f(b;q).
\end{equation}
Here $q$ consists of three free integers and $c$ is a signed label. The six blocks, seven Eisenstein multipliers, $m_0$ and $T$ use $39$ integers. We do not claim that \eqref{smallblock44} satisfies the hypothesis of Theorem~\ref{scalar44}.

\begin{prop}\label{actual44}
An instance of this family with a final fixed division by three attains the counterexample of Theorem~\ref{closure42} in its given order. Moreover, one fixed $39$-input map, using just $(c,b)=(64,(1,0,0))$ everywhere and no final division, has the following property. For any modulus prime to six it attains every residue on $C_6=0$ primitive at the primes of that modulus, with a primitive integral output. The output can also avoid any prescribed proper algebraic subset of the cone.
\end{prop}

\begin{proof}
Use the order $Q=(-15,-14,-3,-13,7,20)$ of \eqref{small42}. Use these three active blocks, where $h=1$ means interchange in \eqref{seed44}.
\[
\begin{array}{c|r|r|r|r}
 (i,j,h)&(a,x,y)& f & c & (m_\nu,\rho_\nu)\\\hline
 (1,3,0)&(1,1,-1)&144&48&(3,1)\\
 (1,2,1)&(2,-4,-1)&-517&-47&(11,-1+4\omega)\\
 (2,3,1)&(-2,-10,-1)&-301&-7&(43,14+3\omega)
\end{array}
\]
The other moduli are one with zero multipliers. With $T$ given in integer coordinates by $(-16,-14,-48,-18,31,27)$ one obtains $X=Q$, $m=1419$, $W_m=-1+\omega$ and $\mathcal P=-3Q$. The signed fixed divisor $-3$ and the inverse permutation give the assertion. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/six-seven/}{calculation page} includes the free inputs.

For the fixed map take $p>3$. Lift a primitive residue to a $p$-adic solution $P$ with $H(P)\ne0$ by smoothness and local density as in Section~\ref{fromfour}. Factor out the local common divisor $\delta$ in the unramified quadratic ring or separately in the two split factors. The same formula gives $d_0\in\Z_p$, since $\delta$ has at least one unit integer coordinate. We want $X=J$ and $m=d_0$. If $d_0$ is a unit, take the six moduli one, $m_0=d_0$ and use $T$ alone.

Otherwise take the active chart of Lemma~\ref{residue44} modulo $p^e$ with $e=\operatorname{ord}_p d_0$. At its residue the hypersurface $f=0$ is smooth. Indeed $W=0$ has rank two by the gradient calculation for \eqref{Z41}, since neither column vanishes. Restricting to $S=1$ preserves that rank, as simultaneous multiplication by $1+\varepsilon u$ for $\varepsilon^2=0$ varies $S$ freely within $W=0$. In these four coordinates $I=0$ eliminates $b$ by the unit $4a$, and $f=8a^2E$ on this locus. This proves smoothness. Hence one digit at precision $p^e$ makes $f$ of exact order $e$. The three inputs in \eqref{smallblock44} allow arbitrary local values of $(a,x,y)$ because $64$ is a unit. Take all other six-chart moduli one, set $m_0=d_0/m_\nu$ a unit, and use the same multiplier and shift calculation with $b=1$. Thus the output equals $P$ locally.

For primitivity we give the details on this fixed map. It is dominant since at unit moduli one can obtain $R(T)$, which is dominant. Its six coordinate polynomials have no common geometric irreducible factor. After inverting $m$ one can use $X$ as the six shift variables. In split coordinates the two blocks of $R(X)$ are scalar multiples of $z$ and $w$, and their scalar factors, up to nonzero constants, are $\sum z_iw_i^2$ and $\sum z_i^2w_i$. They are coprime, as each is primitive and linear in one block and the bidegrees differ. Neither coordinate triple has a common factor. For a divisor of $m$ just one block modulus vanishes generically, since the inputs are independent. There $X$ specializes to a multiple of that seed with both embedding columns nonzero: the sum of its two distinguished entries is $8a$, and $a$ does not divide $f$. The constant seed also has nonzero sum. In $W_m$ the linear term in the shift is the differential of $W$ at this specialized $X$, of rank two by the same gradient calculation. Hence this divisor cannot kill every output coordinate.

Choose integral inputs satisfying the local conditions and giving $(1,-1,0,0,0,0)$ modulo six, using moduli one, multipliers zero and $T=(1,0,0)$ there. By dominance one may avoid the prescribed algebraic subset. Through this input take a general integral line passing at parameter one through the same simple example modulo all primes dividing the starting output's content. These primes are prime to the original modulus. The line misses the common zero set in characteristic zero by codimension at least two. Thus its coordinate polynomials generate an ideal containing a nonzero integer. Take the line parameter one at those content primes, zero at the remaining prime divisors of that integer, and zero modulo the original modulus. Avoid finitely many exceptional parameters. The outputs are primitive as required.
\end{proof}

Thus a Zariski dense set of these primitive outputs escapes the fifteen-input maps in every order, by the split-prime prescriptions of Theorem~\ref{bridge41}(3). The primes assigned to the given order all divide $m$: both output columns are nonzero there, so $\alpha=(1-\omega)\overline{W_m}$ is a unit and $H(\mathcal P)=m N(\alpha)^2$ by \eqref{rotate}. Arbitrarily many such primes can be prescribed.

\begin{prop}\label{not39}
For primitive outputs of this fixed map $H$ is odd and all pair sums are multiples of three. Thus it misses $(1,-1,1,-1,0,0)$ in this order.
\end{prop}
\begin{proof}
The six moduli are odd by expansion at $(1,0,0)$. Even $m_0$ would make $X$ even by the constant seed. Thus $m$ is odd, and $N(\alpha)$ too by primitivity and inertness. The example has $H=18$. The pair sums follow from $1-\omega\mid\alpha$.
\end{proof}

\section{Seven cubes with an unbounded tangent multiplier}\label{seven44}

We now cancel a tangent multiplier by moving the weights themselves. The following formula uses eleven free integers. We give its precise sufficient condition, then an infinite progression on which the multiplier in every direct paired tangent must grow.

\subsection{A formula and an inverse on a specified set}

Use the adjacent pairs and last singleton. For triples use the usual dot and cross products, and write $v^{[2]}=(v_1^2,v_2^2,v_3^2)$. Take
\[
 v_0=(1,7,5),\qquad K_0=(0,2,1),\qquad u_0=(0,-10,-7),
 \qquad s_0=K_0\times v_0^{[2]}=(1,1,-2).
\]
The inputs are $d\in\Z$, three triples $b,c,e$ and $r\in\Z$. Set
\[
     v=v_0+db,\qquad K=K_0+dc,\qquad s=K\times v^{[2]},
     \qquad u=u_0+de,\qquad z=dr .
\]
Define the polynomials $L,T$ by dropping the constant coefficient in $d$ and lowering each other exponent by one:
\[
 dL=\sum s_i u_i v_i,\qquad
 dT=\sum s_i^3+3\sum s_i u_i^2+4z^3.
\]
Both constant coefficients are zero. Take the ordered outputs
\begin{equation}\label{eleven44}
       Y_{2i-1}=6L(s_i+u_i)-Tv_i,\qquad
       Y_{2i}=6L(s_i-u_i)+Tv_i,\qquad Y_7=12Lz .
\end{equation}
For each residue vector $b_*$ of the eleven inputs modulo twelve with $Y(b_*)=0\bmod12$, use $Y(b_*+12t)/12$ by the fixed division rule of \eqref{final}. Coordinate order and an optional overall multiplier may be included.

\begin{thm}\label{hit744}
Every map so obtained is an unrestricted integer polynomial map into $\cX_7$. Let $P$ be a target with pair sums $S_i$, differences $U_i$ and last coordinate $p$. Suppose a primitive integer triple $v$ gives
\[
 \sum S_i v_i^2=0,\qquad d=\sum S_i U_i v_i\ne0 .
\]
The following congruences suffice for exact recovery of $P$ whenever they hold for some $\lambda\in\Z$:
\begin{equation}\label{mark744}
 v\equiv v_0,\quad S\equiv s_0,\quad U-\lambda v\equiv u_0,\quad p\equiv0\pmod{d}.
\end{equation}
No upper bound on $|d|$ is required.
\end{thm}
\begin{proof}
Let $X=(s_1+u_1,s_1-u_1,\ldots,s_3-u_3,2z)$ and $V=(v_1,-v_1,\ldots,v_3,-v_3,0)$. Then $B(V,X)=0$, $C_7(V)=0$, $B(X,V)=4dL$, $C_7(X)=2dT$. The tangent in \eqref{tanmap} equals $2dY$, proving the polynomial identity, also at zero.

For recovery take the specified $v,d$, set $u=U-\lambda v$, $z=p$, and choose $w$ with $w\cdot v^{[2]}=1$. Put
\[
 c=w\times\big((S-K_0\times v^{[2]})/d\big).
\]
The numerator is perpendicular to $v^{[2]}$, so $K\times v^{[2]}=S$. The other inputs follow by the differences in \eqref{mark744}, using $\lambda=U_1$ if desired. At these inputs $X=2P-\lambda V$, $L=1$ and $T=-6\lambda$. Therefore $Y=12P$ and the fixed residue substitution recovers $P$.
\end{proof}

\subsection{A lower bound over all 105 matchings}

In the following theorem the minimum is taken before any secant. For each matching of three pairs and one singleton let $s_i,u_i$ denote the resulting sums and differences. For an integral nonzero weight vector $v$ write $q(v)=\sum s_i v_i^2$ and $\ell(v)=\sum s_i u_i v_i$.

\begin{thm}\label{all744}
There is an arithmetic progression of positive odd integers $l$ such that the following primitive solutions, with $d=6l$, have
\[
 \min_{\text{all matchings},\ v\in\Z^3\setminus\{0\},\ q(v)=0}|\ell(v)|=d .
\]
Exactly one matching admits a nonzero rational isotropic vector. The same fixed eleven-input map, including its fixed residue label, attains all points of the progression. The reduced direct-tangent test in Proposition~\ref{satth} also has unbounded minimum along this progression.
\end{thm}

Here are the points, defined for all positive odd $l$. Use
\[
 \begin{aligned}
 a&=1+25d,& c&=-2-49d,& h&=1+2d,\\
 k&=-2450d^3-16748d^2+2547d/2+32,\\
 S&=(1,a,c),& U&=(d+k,5ch+7k,-7ah+5k).
 \end{aligned}
\]
Take the three pairs $((S_i+U_i)/2,(S_i-U_i)/2)$ and singleton $36d$. As $d\equiv6\bmod12$, $k$ is odd and the entries are integral. For instance $l=1$ gives
\[
       (-562224,562225,-3945137,3945288,-2818156,2817860,216).
\]
This example illustrates the formula. The assertion on all matchings uses the progression below.

\begin{proof}
Primitivity follows from $S_1=1$. For the displayed matching, expansion gives $q(v_0)=0$, $\ell(v_0)=d$ and
\[
    J=q(U)=-28200d^3+4177d^2+171d+2
           =-\big(1+a^3+c^3+4(36d)^3\big)/3 .
\]
This proves the cubic equation. With $\lambda=k$ the data meet \eqref{mark744}. In fact the eleven inputs before fixed division are
\[
         (d,0,0,0,-1,0,0,1,-265-490d,-189-350d,36).
\]
Their residues modulo twelve are constant for odd $l$. For large $l$ the entries have distinct nonzero absolute values and no four sum to zero. Indeed the leading coefficients of the first six entries, up to a common factor, are $\pm1,\pm7,\pm5$. Cancellation among four entries requires two complete pairs, and none of $1+a,1+c,a+c$ vanishes.

To prove the minimum in this matching write $\langle x,y\rangle=\sum S_i x_i y_i$. The form has signature $(2,1)$. If $q(w)=0$ and $w$ is not proportional to $v_0$, then $b=\langle w,v_0\rangle\ne0$, since this form has no totally isotropic plane. Project $U$ onto the plane of the two null vectors. Its component there is $(d/b)w+(\ell(w)/b)v_0$ and the perpendicular component has nonnegative norm. Thus
\[
     J\ge 2d\ell(w)/b,\qquad
     |\ell(w)|\ge |b||J|/(2d)>d
\]
for integral $w$, as $J<-2d^2$ for $d\ge6$. The integral multiples of $v_0$ give the claimed minimum.

Use $l$ odd and $l\equiv t\bmod p^2$ in each column:
\[
\begin{array}{c|rrrrrrrrrrrr}
 p&5&7&11&13&17&19&23&29&31&37&41&43\\
 t&1&1&1&1&3&1&3&1&1&1&3&5\\
 \#&21&4&6&4&9&8&19&4&1&2&6&1\\ \hline
 p&47&53&59&61&67&71&73&79&83&89&101&103\\
 t&17&7&29&17&9&35&17&11&45&11&103&13\\
 \#&2&2&2&2&1&1&3&2&1&1&1&1
\end{array}
\]
The Chinese remainder theorem gives a progression. The entries of $P(l)$ have only powers of two in their fixed denominators, hence retain the values at $t$ modulo $p^2$. The last row in each group counts newly excluded matchings from left to right, continuing through the second group. For reproducibility the entire test is as follows.
\begin{enumerate}
\item Omit in turn one of the seven indices. Pair the least remaining index with each of the others, then repeat on the remaining four and two. Keep all $7\cdot5\cdot3=105$ matchings.
\item For each column compute $P(t)$. For each surviving matching compute its three pair sums modulo $p^2$. Remove it if exactly one sum vanishes modulo $p$, this sum is nonzero modulo $p^2$, and the negative product of the other two has power $(p-1)/2$ equal to $-1\bmod p$.
\end{enumerate}
The counts total $104$. Each removal is valid: a primitive local zero would have the two weights on the unit coefficients divisible by $p$ by binary anisotropy. The remaining term then forces the third weight divisible by $p$ as well. The displayed matching survives. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/six-seven/section30-31-v1.20.zip}{reproduction files} implement both this test and a separate enumeration with a table of squares.

Finally take any primitive weight in the surviving matching. The gcd of the minors of $P,V$ divides all pair sums in that matching, by primitivity of the weight vector. Thus $e=1$ in Proposition~\ref{satth}. For any matching $\tau$ its factor $g_\tau$ divides all corresponding pair sums and the single entry of $P$, since $P=X+\lambda V$ there. Hence $g_\tau$ divides the total $12d$. Also $4P(d)$ is an integer polynomial vector. Therefore $g_\tau$ divides $48(P_i(0)+P_j(0))$ on every pair of $\tau$. The entries of $2P(0)$ are
\[
                (33,-31,215,-213,151,-155,0).
\]
No pair sum vanishes. The lcm over all matchings is bounded independently of $l$. This proves the last assertion.
\end{proof}

The theorem separates the new formula from every bounded test of the indicated direct type. It does not exclude a short inverse with other centers. Neither this section nor Section~\ref{six44} gives an independent general polynomial cover in six or seven variables.

\section{Moving the single entry in seven variables}\label{moving45}

We ask whether finitely many choices of the four initial data in Section~\ref{seven44} could suffice. In this section a \emph{mark} is the integer $z_0$ in $z=z_0+dr$. We will even allow the other three initial triples to vary arbitrarily. We first construct a polynomial choice of all four initial data.

\subsection{A family with twelve free integers}

In addition to the eleven inputs of Section~\ref{seven44}, take a free integer $t$. Set
\[
 \begin{aligned}
 j&=1+4t,& A&=2t+4t^2,& j^2&=1+4A,\\
 v_0&=(1,2,j),& K_0&=(0,1,A),&
 u_0&=(0,-jA,-2A^2),\qquad z_0=-A.
 \end{aligned}
\]
Use $v=v_0+db,\ K=K_0+dc,\ s=K\times v^{[2]},\ u=u_0+de,\ z=z_0+dr$. As before form $L,T$ by deleting one power of $d$ in
\begin{equation}\label{drop45}
 dL=\sum s_i u_i v_i,\qquad dT=\sum s_i^3+3\sum s_i u_i^2+4z^3 .
\end{equation}
Use $Y$ from \eqref{eleven44}, with the fixed residue substitution modulo twelve and division by twelve. Thus the twelve inputs in order before the substitution are $(t,d,b,c,e,r)$, with the triples written out.

\begin{prop}\label{movingmap45}
These are unrestricted polynomial maps into $\cX_7$. For the inverse test of Theorem~\ref{hit744}, replace the three starting triples by the ones above and the last congruence by $p\equiv-A\bmod d$. Here $s_0=(1,A,-1)$.
\end{prop}
\begin{proof}
At $d=0$ we have $K_0\times v_0^{[2]}=s_0$,
$\sum s_{0i}u_{0i}v_{0i}=0$ and $\sum s_{0i}u_{0i}^2=A^3$. Thus the two constant terms vanish identically in $t$. The proof of Theorem~\ref{hit744} applies verbatim with $r=(p+A)/d$ in recovery.
\end{proof}

\subsection{How large must the mark be?}

For the lower bound, allow arbitrary integral $v,s,u,z,d',L,T,r$ with $v\ne0$, $q_s(v)=0$, \eqref{drop45} with $d'$ in place of $d$, and $z=z_0+d'r$. Allow permutation and require $Y=MP$ with any nonzero integer $M$. In the recipe above, $v=0$ gives $s=0$ and $Y=0$, so it cannot represent the primitive targets below. We permit arbitrary fixed final divisors and any polynomial choices of the starting triples in that recipe. The result only concerns this direct operation. It places no restriction on formulas using different intermediates or an additional secant.

\begin{thm}\label{bound45}
There is an explicit sequence of primitive $P$ and positive integers $A,d$ with $A\to\infty$, $d>A^2$, for which one fixed map of Proposition~\ref{movingmap45} gives $Y=12P$ with $z_0=-A$. In every representation allowed above,
\[
                   |z_0|\ge A \qquad\text{or}\qquad |M|>6d/A .
\]
Hence no finite set of fixed marks with bounded final divisors suffices, even allowing all permutations. For $M=12$ the minimum possible absolute mark on this sequence is exactly $A$.
\end{thm}

\begin{proof}
Take $t\ge1$, $t\equiv1\bmod12$ and $d=2l$ with $l$ positive and $l\equiv1\bmod6$. We will specify further congruences below. Write
\[
 \begin{aligned}
 a&=A+j^2d,\qquad c_*=-1-4d,\qquad h=A+d,\\
 k&=-\frac{1+a^3+c_*^3-4A^3-3ac_*h^2+3d^2}{6d},\\
 S&=(1,a,c_*),\qquad U=(d+k,jc_*h+2k,-2ah+jk).
 \end{aligned}
\]
Take three pairs $((S_i+U_i)/2,(S_i-U_i)/2)$ and a last entry $-A$. The numerator defining $k$ has zero constant term in $d$. These rational expressions for $P$ have only the fixed denominator twelve. Before the fixed division, take the inputs
\[
 (t,d,0,0,0,-1,0,0,1,-j(1+4A+4d),-2(A(1+j^2)+j^2d),0).
\]
They give $s=S$, $v=v_0$, $u=U-kv_0$, $L=1$ and $T=-6k$, so $Y=12P$. The inputs are constant modulo twelve. At $t=l=1$ the output after division is
\[
                  (-11282,11283,-22719,22775,-56870,56861,-6).
\]
Thus the whole family has a single valid residue label and is integral. Primitivity follows from $S_1=1$.

For these pairs, $q_S(v_0)=0$, $\ell(v_0)=d$ and
\[
 J=q_S(U)=-(1+a^3+c_*^3-4A^3)/3<-2d^2 .
\]
Indeed $a\ge4Ad$ and $a\ge25d$, so $4A^3\le a^3/16$ and $|c_*|\le a/5$. The signature is $(2,1)$. The projection argument of Theorem~\ref{all744} shows that among nonzero integral null vectors the minimum of $|\ell|$ is $d$.

Use $t\equiv1\bmod p^2$ and $l\equiv b\bmod p^2$ for the following columns. The bottom row counts the newly excluded matchings in the order indicated.
\[
\begin{array}{c|rrrrrrrrrrrrr}
 p&5&7&11&13&17&19&23&29&31&37&41&43&47\\
 b&9&11&7&3&9&23&3&31&45&65&19&77&5\\
 \#&21&16&11&9&23&8&4&2&2&3&2&2&1
\end{array}
\]
Use exactly the two steps in Theorem~\ref{all744}, evaluating $P$ at $t=1,l=b$ in each column. The odd $b$ need not equal one modulo six. At $t=1$ the formula gives $k=-400l^3-12872l^2-7929l-1366$, so the test entries are integral. Alternatively use the inverse of twelve modulo $p^2$. The counts sum to $104$, leaving just the displayed matching. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/six-seven/section30-32-v1.21.zip}{reproduction files} include both enumerations.

Let $D=6\prod p^2$ and let $l_0$ be the least positive solution of the conditions on $l$ including $l\equiv1\bmod6$. Choose $t=1+2Dn$ for $n=0,1,\ldots$ and $l=l_0+DA^2$. These choices give $d>A^2$ as required.

For any allowed representation, the pair sums satisfy $12Ls_i=M S_i$ in its matching. Since $P$ has no vanishing triple of pair sums (such a matching would admit every weight, and the unique surviving one has $S_1=1$), $L\ne0$. Then $q_S(v)=0$ forces the unique matching. Reorder and orient its pairs as displayed, transporting $v$ with them. We have $b'=M/(12L)\in\Z\setminus\{0\}$ by $S_1=1$, and
\[
 s=b'S,\qquad z=-b'A,\qquad u=b'U+(T/(6L))v,\qquad
                  d'L=(b')^2\ell(v).
\]
If $|z_0|<A$, then $r\ne0$ and $|d'|\le |z-z_0|<2|b'|A$. Hence
\[
                 |M|=12|b'L|>6(b')^2d/A\ge6d/A .
\]
This proves the dichotomy. Since $A\ge6$ and $d>A^2$, $M=12$ forces $|z_0|\ge A$.
\end{proof}

The new formula varies one initial value along a polynomial curve. We have not proved that the permitted marks and weights cover all targets, even after including the earlier families.

\clearpage
\section{Six cubes from prime values on one surface}\label{norm46}

Section~\ref{six44} asked for exact moduli with prescribed residues. Restricting the cofactor in \eqref{smallblock44} does lose some scalar requests. At $b=(7,-32,2)$ one has
\[
 f(b)=0,\qquad \nabla f(b)=(-3646944,-382368,13027392).
\]
All three derivatives are divisible by $96$. For $96\mid m$ the Taylor expansion gives $96m\mid f(b+mu)$ for every integral $u$. For instance take $m=96\cdot 2^j$, $j\ge0$, so the first coordinate is a unit. No nonzero cofactor of absolute value at most $64$ works for these requests. This does not exclude other recoveries of a six-tuple.

We replace the scalar request by a sufficient condition involving only large primes. The polynomial used below is homogeneous of degree six and monic in $T$:
\begin{equation}\label{G46}
 G(a,x,h,T)=T^2(T^2+3x^2)^2+72a^2 h(6h^3+18a^2h+3x^3+xT^2).
\end{equation}
Thus $G(a,x,1,3y)=27f(a,x,y)$. The surface $G(a,x,1,T)=0$ is integral over $\Q$. Indeed at $a=2,x=0$ the polynomial becomes $T^6+22464$, Eisenstein at $13$ \cite[p.~66]{ant}, and any monic factorization would specialize with degrees unchanged.

\begin{thm}\label{prime46}
Suppose there is a finite list of integer polynomial tuples $(q,a_0,x_0,h_0,t_0,Q)$ in free integers, with
\[
                   G(a_0,x_0,h_0,t_0)=qQ
\]
identically, satisfying the following on some fixed nonempty open of the surface. For each sufficiently large prime $p$ and each point $(a,x,t)$ of this open over $\F_p$, one tuple attains
\[
       q=p,\qquad [a_0:x_0:h_0:t_0]=[a:x:1:t]\quad\text{over }\F_p.
\]
Then $\cX_6(\Z)$ has a polynomial cover. Each map needs at most six applications of the list. Only one auxiliary prime per nontrivial coprime block is used in recovery.
\end{thm}

\paragraph{Relation to prime generation.}
The hypothesis with $h_0=1$ follows from \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=31}{Definition~10.1}, \href{https://hexagonmath.org/pdf/2610.00569v3\#page=32}{Theorem~10.2 and Lemma~10.3}]{gre}. Apply prime generation to the integral affine surface $G(a,x,1,T)=0$. The lemma permits a smaller open set in this model and supplies the quotient $Q$ over $\Z$. Section~\ref{full48} constructs the more restricted family needed at split primes.

We allow ramification at the prescribed modulus and use homogeneous coordinates to avoid a variable inverse in the forward map. Ideals enter only in recovery.

\subsection{One numerical correction, including singular roots}

Take a block $m_*>1$ and $(a,x,y)$ as in Theorem~\ref{scalar44}. We first choose lifts such that the part of $G(a,x,1,3y)$ supported on primes dividing $m_*$ is exactly
\begin{equation}\label{pad46}
                 D_*=m_* c,\qquad c\mid 2^6 3^4 .
\end{equation}
Here $c>0$ has support in $m_*$. For this use
\[
 f(u^3a,u^2x,u^2y)=u^6\big(u^6 f(a,x,y)+16a^2(1-u^6)\big).
\]
At each $p^e\parallel m_*$ choose a local $u\equiv1\bmod p^e$. With $u=1+p^e$, except for $u=5$ when $p=2,e=1$, the valuation of $16a^2(1-u^6)$ is
\[
 e+\begin{cases}
 0 &p>3,\\
 1 &p=3,\\
 5 &p=2,\ e\ge2,\\
 6 &p=2,\ e=1 .
 \end{cases}
\]
This follows by factoring $u^6-1$ or by binomial expansion. Make this change only when the valuation of $f$ is strictly larger than the indicated value, including $f=0$. Otherwise use $u=1$. Impose these choices modulo $p^{e+7}$ simultaneously. The factor $27$ in \eqref{G46} accounts for the remaining three powers of three in \eqref{pad46}.

Shrink the open to the nonvanishing of a polynomial $b(a,x,T)$ coprime to $G(a,x,1,T)$ over $\Q$. Keep $y$ and the new $a,x$ modulo $m_* D_*$, and choose lifts of $a,x$ so that
\[
 g(T)=G(a,x,1,T)\text{ is irreducible},\qquad
       \operatorname{Res}_T(g,b(a,x,T))\ne0.
\]
Indeed take a fresh prime $\ell\nmid6m_*$ dividing a value of $1+3a^2$ by the elementary argument in Section~\ref{geom41}. Choose $a\bmod\ell^2$ with valuation exactly one for that expression, and $x=0\bmod\ell$. The constant coefficient $216a^2(2+6a^2+x^3)$ has valuation one. Every lower coefficient vanishes modulo $\ell$. The congruences for Eisenstein's criterion leave a full lattice coset, which avoids the zero set of the nonzero resultant at some point. None of the prescribed valuations changes.

In the order $\mathcal A=\Z[\theta]=\Z[T]/(g)$ use $I=(D_*,\theta-3y)$. Evaluation modulo $D_*$ gives index $D_*$. This ideal is invertible even if $g'(3y)$ is a nonunit. Indeed over $\Z_p$ at $p\mid D_*$ we have $g(3y)$ equal to a unit times $D_*$, and $g(3y)-g(\theta)$ is divisible by $\theta-3y$. Thus $I$ is locally generated by $\theta-3y$, a nonzerodivisor. It is the unit ideal elsewhere.

\phantomsection\label{correctionref}Apply \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=34}{Lemma~11.1}]{gre} to the invertible ideal $I$ in this single order. Lemma~\ref{split48} below proves the variant with an extra splitting condition. There is a degree-one prime ideal $\mathfrak q=(q,\theta-t_*)$ with $I\mathfrak q=(\alpha)$, where the rational prime $q$ may avoid any prescribed finite set. Exclude small primes and divisors of $D_*$, the discriminant and the resultant. It follows that
\[
 |\operatorname{Nm}(\alpha)|=qD_*,\qquad
 \mathcal A/(\alpha)\simeq\Z/D_*\Z\times\F_q ,
\]
and $(a,x,t_*)$ modulo $q$ lies in the required open. This use of the prime is numerical. In particular the forward map will never have to recognize a prime.

\subsection{A determinant and five identities for complementary minors}

Start with one of the hypothesized tuples. With a free integer $k$ and a free triple $u$ put
\[
 (a,x,h)=k(a_0,x_0,h_0)+qu,\qquad t=kt_0,\qquad
 g(T)=G(a,x,h,T)=\sum_{i=0}^6g_iT^i .
\]
Define $z$ by $g(t)=qz$, using $k^6Q$ plus the polynomial difference of $G$ at $(ka_0,kx_0,kh_0,t)$ in the direction $(u,0)$ with step $q$, divided formally by the step. This is the rule of \eqref{smallblock44}. In the free algebra with basis $1,\theta,\ldots,\theta^5$ and $g(\theta)=0$, take six more free integers $b_0,c_1,\ldots,c_5$ and put
\[
          \alpha=b_0q+\sum_{i=1}^5 c_i(\theta^i-t^i).
\]
Let $B$ denote multiplication by $\alpha$ on columns and $C$ multiplication by $\theta$. Index rows and columns from zero. Replace just row zero of $B$ by the row
\[
           v_0=b_0,\qquad v_{j+1}=t v_j-z B_{5j}\quad(0\le j<5).
\]
Write $D$ for this new determinant. Then $\det B=qD$. Indeed the evaluation at $t$ of column $j$ of $B$ equals $qv_j$ by reduction of the next power using $g$. Adding $t^i$ times row $i$ to row zero for $i=1,\ldots,5$ proves the assertion. For this evaluation kernel and the adjugate below, compare \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=36}{proof of Theorem~11.2} and \href{https://hexagonmath.org/pdf/2610.00569v3\#page=23}{p.~23}]{gre}.

For a free row $w$ of length six put $r=w\operatorname{adj} B$, $R=r_0$, $L=r_1$ and $r_6=-\sum_{i=0}^5g_i r_i$. For $1\le i\le5$ form
\[
 \Delta_i=\sum_{0\le j<l\le5}(-1)^{i+j+l}
       (w_j(wC)_l-w_l(wC)_j)\det B_{\widehat{0,i},\widehat{j,l}}.
\]
Hats mean delete the specified rows and columns. Since $C$ commutes with $B$ and its adjugate, $rC=(r_1,\ldots,r_6)=(wC)\operatorname{adj}B$. Apply the two-row minor expansion to $r,rC$ at columns $0,i$. Jacobi's complementary minor identity \cite[Theorem~2.5.2]{prasolov} gives
\[
                  Rr_{i+1}-Lr_i=(\det B)\Delta_i.
\]
This identity for minors of an adjugate follows first by inversion of a generic matrix, then by polynomial specialization, so it holds at singular matrices. Define
\[
 E_1=0,\quad E_{i+1}=LE_i+R^{i-1}\Delta_i,\qquad
 E=-\sum_{i=1}^6 g_i R^{6-i}E_i .
\]
Inductively $R^{i-1}r_i-L^i=(\det B)E_i$ for $1\le i\le6$. Using the definition of $r_6$ yields
\begin{equation}\label{proj46}
               G(aR,xR,hR,L)=qDE .
\end{equation}
This procedure never divides by $q,D$ or $R$.

\subsection{From the row to the six coordinates}

Set $(A,X,H)=(aR,xR,hR)$ temporarily. As in \eqref{seed44} take one of the six choices, with $(r',s')=(36A^2 H,-L(L^2+3X^2))$ or its interchange. Form
\[
 Y_i=36AH^2+r'+s'\iota,\quad Y_j=36AH^2-r'-s'\iota,\quad
 Y_k=12AH(3X+L\iota).
\]
Homogenizing \eqref{W44}, or expanding, gives
\[
 W(Y)=216AH^2G(A,X,H,L)=M_\nu B_\nu,\qquad
 M_\nu=\epsilon D,\quad B_\nu=\epsilon\,216AH^2 q E,\quad\epsilon=\pm1.
\]
The two signs are fixed choices. An unused block has $M_\nu=1$, $Y=B_\nu=0$. Use \eqref{assemble44} with these moduli, replacing $Y$ by $\rho_\nu Y$ and $B_\nu$ by $\rho_\nu N(\rho_\nu)B_\nu$ for free Eisenstein integers $\rho_\nu$. As before discard maps with identically zero modulus. Every resulting map has zero sum of cubes, including at zero values of the moduli.

\begin{proof}[Completion of the proof of Theorem~\ref{prime46}]
Recover a primitive $P$, $J$, $d_0$, $m$ and the pairwise coprime blocks $m_\nu$ as in the proof of Theorem~\ref{scalar44}. In particular $R(J)=d_0P$ in the rotation notation, and $|d_0|/m\in\{1,3,9\}$. In each active block perform the numerical construction with $m_*=m_\nu$. Invoke the hypothesis at its corrective prime. Choose $k h_0\equiv1\bmod q$, and use $u$ to recover exactly the chosen $a,x,h=1$. Thus $t\equiv t_*\bmod q$. Every numerical generator $\alpha$ above is of the required form, since its evaluation at $t$ is zero modulo $q$. Choose the sign so $M_\nu=D_*=m_\nu c_\nu$.

The cokernel of $B$ is cyclic of order $qD_*$. By \cite[Theorem~2.3]{smith} its Smith form has five ones and last entry $qD_*$. Modulo $D_*$ the rows of $\operatorname{adj} B$ span the full left kernel of $B$, as is seen on this diagonal form and by invertible row and column changes. The evaluation row at $3y$ belongs to that kernel since $\alpha\in I$. Choose $w$ to give that row modulo $D_*$. Thus $R\equiv1$ and $L\equiv3y$ there. Modulo $m_\nu$ the seed $Y$ is $9Z_\nu$ and
\[
                  S_\nu Y\equiv72a_\nu J\pmod{m_\nu},
                  \qquad S_\nu=J_i+J_j .
\]
For inactive blocks put $c_\nu=1$. Write $c_*=\prod c_\nu$, $M=\prod M_\nu=c_*m$ and $M^{(\nu)}=\prod_{\mu\ne\nu}M_\mu$. The supports in \eqref{pad46} are disjoint, so $c_*\mid2^6 3^4$. At each active block take
\[
           \rho_\nu\equiv c_* S_\nu(a_\nu M^{(\nu)})^{-1}\pmod{M_\nu}.
\]
The inverse exists because the extra factors of each block are supported on its original primes. Multiplication by $c_*$ upgrades the preceding congruence to modulus $M_\nu$. Consequently the free shift in \eqref{assemble44} can make its assembled triple exactly $72c_*J$, also if there are no active blocks. The output equals
\[
                      72^4 c_*^3(d_0/m)P .
\]
There are only finitely many possible nonzero factors here. The fixed substitution of \eqref{final} and restoration of sign, order and content complete the proof.
\end{proof}

\subsection{An explicit family for which the correction matters}

\begin{prop}\label{demo46}
A single map with $27$ free integers realizes corrected moduli $5\cdot38089^e$ for every $e\ge0$. None is a signed norm in the fixed order used for these evaluations.
\end{prop}
\begin{proof}
Use just the first two positions without interchange, positive sign, and the three inputs $u_1,u_2,u_3$ in
\[
 (a_0,x_0,h_0,t_0)=(2+5u_1,5u_2,1,1+5u_3),\qquad q=G(a_0,x_0,1,t_0)/5,\quad Q=5 .
\]
The division is by the fixed constant five, with constant term $4493$ after division. The remaining inputs are $k,u,b_0,(c_i),w$, two coordinates of $\rho$ and six of the shift. At zero initial inputs, $k=1,u=0$, use $g=T^6+22464$ and $\alpha=(1-\theta)(5-\theta)^e$. Its representative of degree at most five vanishes at $1$ modulo $4493$ because $g(1)=5\cdot4493$, and its norm is $4493\cdot5\cdot38089^e$. Modulo $13$, $g$ reduces to $T^6$, so every norm reduces to a sixth power, in $\{0,1,-1\}$. Our corrected moduli reduce to $\pm5$.

With $w$ the last standard row, $R$ is a unit modulo these moduli. Indeed at $5$ the only common root of $\alpha$ and $g$ is $1$, and at $41,929$ for $e>0$ it is $5$, since $38089=41\cdot929$. Each is simple in $g$. Thus $B$ has rank five there, its right kernel is generated by the coefficients of the monic $g(T)/(T-\text{root})$, and its left kernel by evaluation. The last row of its adjugate has nonzero first entry. In particular the homogeneous coordinates retain information at these primes.

For $e=0$, take $\rho=-1+\omega$ and the shift $(43,-44,-14,15,14,14)$. The seed, assembled triple and output, written in integer coordinates, are respectively
\[
 (215,-2,-71,2,24,48),\quad(2,-1,-1,0,-2,-2),\quad(16,-1,-7,-2,-10,-14).
\]
\end{proof}
The obstruction concerns the norm in this particular order. It gives no lower bound on the number of maps needed for six cubes. The three initial inputs above do not establish the prime-generation hypothesis.

\clearpage
\section{Seven cubes with an odd single entry}\label{gram46}

The next formula replaces the prescribed starting triples in Sections~\ref{seven44} and~\ref{moving45} by a scalar divisibility. It recovers a specific set of targets when the scalar data are supplied. A fixed choice of cofactor gives an unconditional map and a separation result over all coordinate orders.

\subsection{A scalar construction and the scope of its inverse}

Use $q_s(u)=\sum s_i u_i^2$ and write $\odot$ for componentwise multiplication. For $B=(v,K,h,z)$ consisting of two triples and two integers, put
\[
 s=K\times v^{[2]},\qquad w=s\odot v,\qquad
 \Phi(B)=\sum s_i^3+4z^3-3s_1s_2s_3h^2 .
\]
Start with polynomial data $(B,d,Q)$ satisfying $\Phi(B)=dQ$. With three free triples $E,R,T$ set
\[
 \tau=v\cdot E,\quad j=hE+v\times R,\quad u_0=w\times j,\quad u=u_0+dT,\quad L=\tau(w\cdot T),
\]
\[
 G_1=\tau^3 Q+6\tau\sum s_i u_{0i}T_i+3d\tau q_s(T).
\]
Take the two signs in the displayed order in each pair,
\begin{equation}\label{output46}
    Y_{2i-1},Y_{2i}=6L(\tau s_i\pm u_i)\mp G_1v_i,\qquad
    Y_7=12L\tau z .
\end{equation}

\begin{prop}\label{grammap46}
The seven entries of \eqref{output46} have zero sum of cubes, including when $d=0$. Let a target $P$ have sums $S$, differences $U$ and singleton $p$. Suppose there is a primitive $v$ such that
\[
 q_S(v)=0,\qquad w=S\odot v\text{ is primitive},\qquad d=w\cdot U\ne0 .
\]
Then integral data for the scalar equation and the free triples can be recovered with $Y=12P$.
\end{prop}
\begin{proof}
By expansion,
\[
 q_s(w\times j)=q_s(v)(s_2s_3j_1^2+s_3s_1j_2^2+s_1s_2j_3^2)
                    -s_1s_2s_3(v\cdot j)^2.
\]
Here $q_s(v)=0$ and $v\cdot j=\tau h$. Hence
\[
 \sum \tau s_i u_i v_i=dL,\qquad
 \sum (\tau s_i)^3+3\tau q_s(u)+4(\tau z)^3=dG_1 .
\]
Expansion of \eqref{output46} gives $2(6L)^3dG_1-12(6L)^2G_1dL=0$.

For recovery choose $a\cdot v^{[2]}=v\cdot E=w\cdot T=1$. Take
\[
 K=a\times S,\quad u_0=U-dT,\quad j=u_0\times T,\quad
 h=v\cdot j,\quad R=(j-hE)\times E,\quad z=p .
\]
The vector triple product gives $s=S$, $w\times j=u_0$ and $hE+v\times R=j$. The target identity $\sum S_i^3+3q_S(U)+4p^3=0$ now gives $d\mid\Phi(B)$. With the numerical quotient $Q=\Phi(B)/d$ we get $L=\tau=1$ and $G_1=0$. This gives $Y=12P$.
\end{proof}

Recovering the numerical quotient does not produce a polynomial list for all such data. Also, the hypothesis on $v$ restricts the targets. We next give a specific polynomial choice and divide by twelve using a fixed residue vector.

\subsection{A fixed map with seventeen inputs}

Take $B_*=(1,2,1,0,5,1,3,3)$, so $\Phi(B_*)=120$. For eight integers $x$ take
\[
 B=B_*+6x,\qquad Q=6,\qquad d=20+\Delta_6\Phi(B_*;x).
\]
Thus $6d=\Phi(B)$. Write $e_1=(1,0,0)$ and $0_j$ for the zero vector of length $j$. Use
\[
 (x,E,R,T)=(0_8,e_1,0_3,e_1)+12b,\qquad b\in\Z^{17},
 \qquad P(b)=Y/12 .
\]
At $b=0$ one gets $(5,-4,-18,19,-11,6,3)$ after division, so the fixed substitution gives integer coefficients. At $b_8=r$ with all other entries zero the formula simplifies to
\begin{equation}\label{curve46}
 \begin{aligned}
 z&=3+72r,\quad d=(12+4z^3)/6,\quad k=-1-d/2,\\
 S&=(1,1,-5),\qquad U=(d+k,-15+2k,-6+k).
 \end{aligned}
\end{equation}
The pairs are $(S_i+U_i)/2,(S_i-U_i)/2$, followed by $z$. Indeed $\tau=L=1$, $u_0=(0,-15,-6)$ and $G_1=6+3d$. The first pair sums to one, proving primitivity.

\begin{thm}\label{odd46}
Infinitely many primitive points of \eqref{curve46} are missed by all the eleven- and twelve-input maps of Sections~\ref{seven44} and~\ref{moving45} with their prescribed final division by twelve. This holds for every residue label, coordinate order and overall integral multiplier.
\end{thm}
\begin{proof}
First consider the old maps at a primitive output. Its multiplier must be $\pm1$, and we absorb the sign into the target. In their own pairing $v\ne0$ since $v=0$ gives zero. Writing $d',L',T'$ for their scalar data, the output has sums $S=L's$, differences $U=L'u-(T'/6)v$ and singleton $L'z$. Thus $q_S(v)=0$ and
\[
                 \sum S_iU_i v_i=(L')^3d' .
\]
The left side is even because $U_i\equiv S_i\bmod2$ and $q_S(v)=0$. If $L'$ is odd then $d'$ is even. Both old starting singletons, zero and $-2t-4t^2$, are even, hence so is $z$ in this case. In either case the output singleton must be even.

Take $r=8$. The point is
\[
 (32350757,-32350756,-64701522,64701523,-32350763,32350758,579).
\]
There are $7\cdot15=105$ matchings. The singleton test removes $60$, leaving $45$ to test for $q_S(v)=0$ with nonzero integral $v$. At an odd prime $p$, discard a matching if exactly one sum has valuation one and the other two are units with negative product a nonsquare modulo $p$. Indeed, for a primitive vector the two unit positions must vanish modulo $p$, then reduction modulo $p^2$ forces the third to vanish as well. A nonzero integral vector could always be made primitive.

Here are the successively removed counts. For each even singleton, take the smallest unused index and pair it with each remaining index in turn, repeating until no indices remain. Use sums reduced modulo $p^2$ and the test $(-S_i S_j)^{(p-1)/2}=-1\bmod p$ at the unit positions.
\[
\begin{array}{c|rrrrrrrrrrr}
p&3&5&17&19&23&29&41&61&79&179&541\\ \hline
\text{removed}&2&16&5&2&2&2&3&1&1&1&3\\
\end{array}
\]
\[
\begin{array}{c|rrrrr}
p&2861&8443&743689&1903003&4043917\\ \hline
\text{removed}&1&1&1&1&2
\end{array}
\]
The only matching left is $(1,3),(4,7),(5,6)$ in one-based indices. Its sums are $(10,2,20)$ modulo $25$. The middle weight must vanish modulo five. Divide the equation by five and reduce modulo five. The remaining two coefficients are $2,4$ and $-2\cdot4\equiv2$ is a nonsquare. This rules out the last matching. All tests are unchanged by an overall sign.

Take $r\equiv8\bmod 3\prod p^2$, over the displayed primes. Formula \eqref{curve46} preserves every tested residue modulo $p^2$ and all parities, as is seen by expanding in $r$. The singleton is unbounded. The same one map attains all these points.
\end{proof}
\subsection{Density of the primitive points missed in every order}

\begin{thm}\label{dense46}
For the same fixed seventeen-input map, the primitive outputs missed by the two families of Theorem~\ref{odd46} in all coordinate orders are Zariski dense in $\cX_7$.
\end{thm}
\begin{proof}
Keep the notation of Proposition~\ref{grammap46}. In the variables $(v,K,h,z,E,R,T)$ before the fixed substitutions choose the residue class
\begin{equation}\label{grid46}
 (v,K,h,z,E,R,T)\equiv((1,2,1),(0,5,1),3,579,e_1,0_3,e_1)
                        \pmod{M},\qquad M=144\prod p^2 ,
\end{equation}
with the primes of Theorem~\ref{odd46}. This is contained in the single map above. The resulting $b$ agrees with its witness modulo every $p^2$ and modulo two. Since $P(b)$ has integer coefficients, all the exclusion tests are then unchanged.

Impose two further conditions on this class,
\begin{equation}\label{slice46}
                       v\cdot E=1,\qquad w\cdot T=1.
\end{equation}
Here $\tau=L=1$, the output pair sums are exactly $s$, and $\sum s_iv_iT_i=1$ forces primitivity. We show first that the integral choices are dense on this slice over $\C$, then that the slice maps dominantly to the cubic.

For the first assertion take nonzero, pairwise coprime $v_i$ in the indicated classes. Such triples are dense. Choose $v_1$, then $v_2$ avoiding the primes of $v_1$ and finally $v_3$ avoiding the primes of $v_1v_2$ by the Chinese remainder theorem. There are infinitely many choices at each step, with no conflict at primes of $M$.

For each such $v$ we can choose a dense set of $K$ making $w$ primitive. Choose $K_2,K_3$ in their classes, each prime to the corresponding $v_2,v_3$ away from $M$, with
\[
                  w_1=v_1(K_2v_3^2-K_3v_2^2)\ne0 .
\]
For each prime $l\mid w_1$ outside $M$, if $l\mid v_2$ then $w_3$ is a unit at $l$, and if $l\mid v_3$ then $w_2$ is a unit there. Otherwise avoid the one residue of $K_1$ making $w_2=v_2(K_3v_1^2-K_1v_3^2)$ vanish modulo $l$. At primes of $M$ we have $w_1\equiv1$. Thus infinitely many $K_1$ work for each such $K_2,K_3$.

For these $v,K$, both equations of \eqref{slice46} have integral solutions in the classes of $e_1$ modulo $M$. Indeed the right sides after subtracting $e_1$ and dividing by $M$ are integers, and the coefficient rows are primitive. Each solution set is a translate of a lattice of rank two, dense in its affine plane. Choose $h,z,R$ freely in their classes. These successive choices prove density on the slice, since over $v,w\ne0$ the two planes are locally solved for one coordinate each on the opens $v_iw_j\ne0$.

For dominance take a general complex target with $S_1S_2S_3\ne0$ and $U\ne0$. Choose $v$ on the smooth conic $q_S(v)=0$ with $d=(S\odot v)\cdot U\ne0$, possible since the conic spans the plane. Solve $K\times v^{[2]}=S$ and $v\cdot E=1$. Set $z=p$ equal to the target singleton, and choose $h$ over $\C$ so that
\[
                  3S_1S_2S_3h^2=\sum S_i^3+4z^3-6d .
\]
Take $R=0$, $u_0=w\times(hE)$ and $T=(U-u_0)/d$. Then $w\cdot T=1$, $\Phi=6d$ and $u=U$. The target equation gives $G_1=0$, so the fixed map recovers the target over $\C$. The affine substitutions defining the fixed residue label are invertible over $\C$. The cubic is irreducible, since its projectivization is smooth of positive dimension in $\PP^6$. This proves dominance and the theorem.
\end{proof}

The obstruction concerns the two specified families. It does not exclude other tangent constructions. In particular the new map does not give all seven-variable solutions. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/norm/section33-34-v1.22.zip}{reproduction files} contain the formulas, two enumerations of the matchings, and arithmetic checks for both sections.

\clearpage
\section{Removing the primitive-row hypothesis in seven variables}\label{rows47}

In Proposition~\ref{grammap46} the row $s\odot v$ was required to be primitive. We now give a polynomial construction of the row after removal of its content. The resulting formula has two scalar conditions. We solve both on a curve where every possible pairing forces unbounded row content.

\subsection{Splitting the common factor}

\begin{lem}\label{split47}
Take free triples $r,f,b,K$ and a free scalar $\lambda$. With $(i,j,k)$ running over the cyclic orders of $(1,2,3)$ put
\begin{equation}\label{factor47}
 \begin{aligned}
 D_i&=r_jr_k f_i,&v_i&=D_i b_i,&g&=\lambda\prod r_i\prod f_i,\\
 \sigma_i&=K_j r_j f_k b_k^2-K_k r_k f_j b_j^2,&
 s_i&=\lambda r_i^2 f_j f_k \sigma_i,&W_i&=r_i b_i\sigma_i .
 \end{aligned}
\end{equation}
Then, writing $F=\lambda\sigma_1\sigma_2\sigma_3$, we have
\[
 q_s(v)=0,\qquad s\odot v=gW,\quad s_1s_2s_3=g^2 F,\quad
                 q_s(W\times J)=-F(v\cdot J)^2 .
\]
For any given $s$ and primitive $v$ with $q_s(v)=0$ and $s\odot v\ne0$, the recipe realizes these $s,v$ with $g=\gcd_i(s_iv_i)>0$ and $W$ primitive.
\end{lem}
\begin{proof}
With $c_i=D_i b_i^2$ one has $(K\times c)_i=r_i\sigma_i$. Thus $q_s(v)=g(K\times c)\cdot c=0$. The two factor identities are immediate. Apply the Gram identity of Section~\ref{gram46} and cancel $g^2$ in the polynomial ring. This proves the last identity even on specialization to $g=0$.

For given data set $g=\gcd_i(s_iv_i)$ and take
\[
 D_i=\gcd(g,v_i),\quad r_i=\gcd(D_j,D_k),\quad
 f_i=D_i/(r_j r_k),\ b_i=v_i/D_i,\ 
 \lambda=g/\operatorname{lcm}_i D_i.
\]
The $D_i$ have no common prime since $v$ is primitive. At each prime at most two have positive exponent. The smaller of these two exponents goes into their pair gcd. This proves integrality and $\operatorname{lcm}(D_1,D_2,D_3)=\prod r_i\prod f_i$. The vector $c$ is primitive because $c_i$ divides $v_i^2$ when $v_i\ne0$, and both vanish together. The integers $\kappa_i=s_i/(g/D_i)$ satisfy $\kappa\cdot c=0$. Choose $a\cdot c=1$ and $K=a\times\kappa$. Then $K\times c=\kappa$, giving precisely the required $s$ and $W$ in \eqref{factor47}.
\end{proof}

\subsection{The two scalar identities}

Use the triples $E,R,T$, the scalars $h,z$ and the data of Lemma~\ref{split47}. This time put
\[
 \tau=v\cdot E,\qquad J=hE+v\times R,\qquad u_0=W\times J .
\]
For the forward construction suppose polynomial data are given with
\begin{equation}\label{two47}
 \begin{aligned}
             \sum s_i^3+4z^3-3Fh^2&=dQ,\\
       \tau^2Q+6\sum s_i u_{0i}T_i+3d q_s(T)&=gH .
 \end{aligned}
\end{equation}
Use \eqref{output46} with
\[
             u=u_0+dT,\qquad L=\tau(W\cdot T),\qquad G_1=\tau H .
\]

\begin{prop}\label{sat47}
These outputs have zero sum of cubes. For any integral target with sums $S$, differences $U$ and singleton $p$, the existence of a primitive $v$ with
\[
                 q_S(v)=0,\qquad (S\odot v)\cdot U\ne0
\]
suffices for integral data giving $Y=12P$. No condition on the content of $S\odot v$ is needed.
\end{prop}
\begin{proof}
The two quantities expanded in the proof of Proposition~\ref{grammap46} are now $gdL$ and $gdG_1$, by Lemma~\ref{split47} and \eqref{two47}. The cancellation is unchanged. For recovery use the lemma with $s=S$ and take $d=W\cdot U$. Choose $v\cdot E=W\cdot T=1$ and set
\[
 J=(U-dT)\times T,\quad h=v\cdot J,\quad R=(J-hE)\times E,\quad z=p .
\]
Then $W\times J=U-dT$. Expanding $\sum S_i^3+3q_S(U)+4p^3=0$ shows that the first equation in \eqref{two47} holds with
$Q=-6\sum S_i u_{0i}T_i-3d q_S(T)$, and the second holds with $H=0$. Hence $L=1,G_1=0$ and $Y=12P$.
\end{proof}
The recovery gives integral data. To obtain unrestricted polynomial maps by this route one still has to generate data satisfying both identities, and a separate step is needed for targets without any isotropic pairing, as in Theorem~\ref{boundary}.

\subsection{A curve with an unavoidable power of 79}

For $t\in\Z$ put $a=1296t^5$, $b=7776t^6$, $c=36t^2$ and
\begin{equation}\label{curve47}
          P(t)=(-c-a,-c+a,38+b,-37-b,36-b,-35+b,-20).
\end{equation}
This is a single unrestricted integer polynomial map. In the following theorem the minimum is taken over all matchings and all nonzero integral isotropic weights in each matching. Use $v_{79}$ for the valuation at $79$.

\begin{thm}\label{rowbound47}
Every $P(t)$ is a primitive zero of the cubic. For every $j\ge1$ there are infinitely many positive $t$ with $v_{79}(t)=j$ for which
\[
 \min_{q_S(v)=0,\ v\ne0} v_{79}\big(\gcd_i(S_iv_i)\big)=j .
\]
If \eqref{output46} with the original data of Section~\ref{gram46} gives $Y=mP(t)$ in any order, with $m\ne0$, then $79^j\mid m$. This holds for arbitrary data satisfying the scalar identity of that section, even if its cofactor is allowed to vary. By contrast \eqref{two47} realizes the whole curve with $Y=12P(t)$.
\end{thm}
\begin{proof}
Put $g=6t$. Use $r=(g,1,1)$, $b=f=(1,1,1)$ in the triple notation of \eqref{factor47}, $K=(0,-1,1)$ and $\lambda=1$. Then
\[
 v=(1,g,g),\quad s=(-2g^2,1,1),\quad W=(-2g,1,1),\quad F=-2 .
\]
Take $E=e_1,T=e_2,R=0$, $h=-71$, $z=-20$. These give $u_0=(0,-71,71)$ and the following solution of \eqref{two47}:
\[
 d=146+31104t^6,\qquad Q=-12,\qquad H=2g^5 .
\]
Indeed the two left sides are $-1752-8g^6$ and $-12-426+3d=2g^6$. Thus $L=\tau=1$ and $Y=12P(t)$. The second pair sums to one.

Require $t\equiv t_p\bmod p^2$ at the following primes. As in Theorem~\ref{odd46}, remove a matching if one pair sum has valuation exactly one and the other two are units whose negative product is a nonsquare modulo $p$. In the indicated order the numbers removed are
\[
\begin{array}{c|rrrrrrrr}
 p&5&7&11&13&17&19&23&29\\ \hline
 t_p&0&0&5&6&4&13&13&10\\
 \text{removed}&40&10&4&6&6&8&5&3
\end{array}
\]
\[
\begin{array}{c|rrrrrrrr}
 p&31&37&41&43&47&53&59&71\\ \hline
 t_p&15&6&32&14&13&8&36&4\\
 \text{removed}&4&2&2&5&2&2&2&1
\end{array}
\]
To reproduce the table, for each singleton recursively pair the least unused index with each other unused index. At each row reduce the three sums of $P(t_p)$ modulo $p^2$, discard by the stated rule, and retain the rest for the next row. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/rows/section35-v1.23.zip}{verification files} also enumerate by permutations. The $102$ removals leave just the matchings with singleton $7$, pair $(1,2)$ and any pairing of $3,4,5,6$.

Now impose $v_{79}(t)=j$, for instance $t\equiv79^j\bmod79^{j+1}$, independently by the Chinese remainder theorem. For the remaining three matchings the first sum is $-2g^2$. The other two reduce modulo $79$ to
\[
                     (1,1),\qquad (74,-72),\qquad (3,-1).
\]
Their negative products have square classes $-1,37,3$, respectively. Each has $39$th power $-1\bmod79$. Thus the last two weights in a zero of $q_S$ must both be divisible by $79^j$. Indeed, reducing modulo $79$ forces both to vanish there. Divide by $79^2$ and repeat as long as the first coefficient still has positive valuation. Hence every entry of $S\odot v$ is divisible by $79^j$. The original matching and $v=(1,g,g)$ give row content $|g|$, proving sharpness of the valuation.

Finally, for the original formula of Section~\ref{gram46}, $12L\tau s=mS$ in the order used. For our points all coordinates are nonzero, so $L\tau\ne0$ and $v\ne0$. Then $q_S(v)=0$. In a surviving matching at least one $S_i$ is a unit at $79$, so $m/(12L\tau)$ is integral at $79$. It follows that $s\odot v$ is divisible by $79^j$, whence so is $L=\tau((s\odot v)\cdot T)$. This proves $79^j\mid m$.
\end{proof}
Only the row content for this construction is bounded below. Formula \eqref{curve47} needs no large fixed denominator and applies also at $t=0$.

\section{An explicit cover for six cubes}\label{full48}

\begin{thm}\label{six48}
There is a computably indexed finite family of maps
$\Z^{937}\longrightarrow\Z^6$ with coefficients in $\Z$ whose union of images is exactly $\cX_6(\Z)$. The maps are specified by the formulas below, Section~\ref{norm46} and \eqref{assemble44}. Every ordered target has a terminating inverse by enumeration.
\end{thm}

For the sextic we require the correcting prime to split in $\Q(\omega)$. Lemma~\ref{split48} adds this condition to the ideal correction on page~\pageref{correctionref} by a ray class argument. Over that field the surface has a chart by sextic twists of elliptic curves with a common point at infinity. The twists supply the torsion action. This gives the required polynomials without invoking general prime generation or \eqref{div}. For ray class fields and density we use \cite[Theorems~26.6--26.9]{cft48}, and for elliptic curves we use \cite[Chs.~III, V, VII]{ec48}.

\subsection{Restriction to split primes}

Write $k=\Q(\omega)$, $\mathcal O=\Z[\omega]$, $\iota=1+2\omega$ as in Section~\ref{six44}. Denote the surface $G(a,x,1,T)=0$ of \eqref{G46} by $V$.
\begin{lem}\label{split48}
In Theorem~\ref{prime46} it suffices to attain the indicated residues for all sufficiently large primes $p\equiv1\bmod 3$ on a fixed nonempty open of $V$.
\end{lem}
\begin{proof}
In the numerical lifts preceding \eqref{proj46} we may also require $g(0)<0$. First choose nonzero $a$ in its progression for which the resultant, viewed as a polynomial in $x$, is not identically zero. Then take $x$ sufficiently negative in its progression. Thus $F=\Q[\theta]$ has a real place. The Eisenstein and valuation conditions persist.

Here are details of the extra splitting in the ideal correction. Let $A=\Z[\theta]$ and let $I$ be the invertible ideal of index $D_*$ used there. Take $C>0$ with $C\mathcal O_F\subset A$. Choose $a_1\in I\setminus\{0\}$ generating $I$ locally at all primes above $C$ in $A$, by invertibility and the Chinese remainder theorem. Then $\mathfrak b=a_1^{-1}I\mathcal O_F$ is a unit locally there. The ordinary ray class field of $F$ of modulus $C\mathcal O_F$ with no infinite part splits at the real places, whereas $F(\omega)/F$ is quadratic and ramified there. Their intersection is $F$. Choose a prime $\mathfrak p$ in the inverse ray class of $\mathfrak b$, splitting in $F(\omega)$, avoiding the same finite exclusions as in Section~\ref{norm46} and primes above $3C$. We can take absolute residue degree one by Chebotarev in the compositum. Indeed primes of higher absolute degree have density zero. Its norm $p$ is $1\bmod 3$.

Now $\mathfrak b\mathfrak p=(v)$ with $v\equiv1\bmod C\mathcal O_F$ locally at $C$. There $v$ is a unit of the localized order, since both $v$ and its inverse are congruent to $1$. Away from $C$ the two orders agree. Hence $I(\mathfrak p\cap A)=(a_1v)$ in $A$. This gives precisely the numerical correction used in that proof, with $q=p$ in its notation.
\end{proof}

\subsection{A chart over the Eisenstein field}

Put $c=-b(1+b^3)$, $B=-bc^2$. Consider the cubic
\[
  F_b=Y^2Z-X^3-BZ^3=0,\qquad O=[0:1:0].
\]
For $B\ne0$ this gives an elliptic curve $E_b$ in characteristic zero. Define
\[
\begin{aligned}
 z&=(cZ,bX,X),\\
 w&=(-X^2(b^2cZ+Y),\ c^3 Z^3+X^3,\ c^2YZ^2-b^2X^3),\\
 s&=z_1+z_2,\quad r=w_1+w_2,\\
 A&=z_1 w_1-z_2 w_2,\qquad U=z_3r+w_3s,\\
 H&=sr,\qquad V_0=-\iota(z_3r-w_3s).
\end{aligned}                                                    \tag{*}\label{chart48}
\]
\begin{lem}\label{geometry48}
In $\mathcal O[b,X,Y,Z]/(F_b)$ one has $G(A,U,H,V_0)=0$. There is a nonempty principal open of $V$ over $\Q$ on which, at every sufficiently large split prime and either choice of $\omega$ in $\F_p$, each point is the image $[A:U:H:V_0]=[a:x:1:T]$ of a point on some $E_b$ with $BZ Y\ne0$.
\end{lem}
\begin{proof}
Replacing $X^3$ by $Y^2Z-BZ^3$ gives $\sum z_i^2w_i=\sum z_iw_i^2=0$. To see the projection, rescale each column separately so that its first two entries sum to two. They then have the form
\[
 (1+a+\iota d,1-a-\iota d,x+\iota y),\qquad
 (1+a-\iota d,1-a+\iota d,x-\iota y).
\]
The ratios in \eqref{chart48} are $A/H=a$, $U/H=x$, $V_0/H=3y$. The two equations are $E\pm\iota I=0$ with $E=2+6a^2+6d^2+x n_0$, $I=4ad+yn_0$, $n_0=x^2+3y^2$. As in Lemma~\ref{residue44}, $G(a,x,1,3y)=27(8a^2E+3(yn_0-4ad)I)$. This generic calculation proves the polynomial identity. Indeed the smooth generic cubic is geometrically integral, the quotient has no coefficient torsion by the monic relation in $X$, and $H$ is nonzero generically (also seen at $b=1,(X,Y,Z)=(5,11,1)$).

Conversely set $y=T/3$, $d=-yn_0/(4a)$, with $a\ne0$. The two displayed columns satisfy both equations. Call them $z,w$ temporarily. On rescaling to $z_1=w_2=1$, put
\[
 t=z_3,\quad b=z_2/z_3,\quad l=w_3,\qquad v=(1+t^3)l+b^2t^3.
\]
The first equation gives $w_1=-t^2(b^2+l)$, and the second gives
\[
 t^3(b^2+l)^2+b+l^2=0,\qquad v^2=-b+ct^3.
\]
Thus $(X,Y,Z)=(ct,cv,1)$ lies on $E_b$. Formula \eqref{chart48} returns these rescaled columns multiplied by $c$ and $c^3(1+t^3)$ respectively. Require all denominators and $c,v,1+t^3$ nonzero. Multiply the resulting nonvanishing conditions by their conjugates and clear denominators to obtain one rational principal open. At $(7,-32,6)$ on $V$, modulo $97$ with $\iota=26,71$, the values of $(b,c,v,1+t^3)$ are respectively $(28,5,44,64)$ and $(53,28,37,31)$. Thus the open is nonempty.
\end{proof}

\subsection{Moving an elliptic point while controlling a principal ideal}

\phantomsection\label{movingref}Keep the split prime $p$ of Lemma~\ref{split48}. A second prime $q$ will disappear from the polynomial tuple. Bars indicate residue data at $p$. For the simultaneous choice of a class and a reduction order, followed by a multiplier, compare \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=52}{Lemma~19.1} and \href{https://hexagonmath.org/pdf/2610.00569v3\#page=55}{(20.1)}]{gre}. Here we control the order of the entire reduced group.

\begin{lem}\label{move48}
Let $p>7$ split in $k$, fix a residue map $\mathcal O\to\F_p$, and take $\bar b$ and $\bar P=(\bar X,\bar Y)$ on $E_{\bar b}$ with $\bar B\bar Y\ne0$. There exist an integer lift $b$, a positive nonsquare integer $D\equiv1\bmod 8$, and the order
\[
 K=k(\sqrt D),\qquad S=\mathcal O[\theta],\qquad \theta=(1+\sqrt D)/2
\]
with the following data.
\begin{enumerate}
\item Two absolute degree-one primes $\mathfrak P,\mathfrak Q$ of $\mathcal O_K$ over $p$ and a distinct rational prime $q$ prime to $6BD$, with $p\nmid D$, the first inducing the prescribed residue map. Their product is $(\alpha)$ with $\alpha\in S$.
\item A triple in $S^3$ satisfying $F_b=0$, with gradient entries generating $S$, reducing projectively to $\bar P$ at $\mathfrak P$ and to $O$ at $\mathfrak Q$.
\end{enumerate}
\end{lem}
\begin{proof}
Let $n=2\operatorname{ord}(\bar P)$. Choose $b$ in its residue class, divisible by $8\cdot3\cdot5\cdot7$, and choose distinct fresh rational primes $r,s$ outside $6np$ at which $v_r(b)=1$ and $v_s(b+1)=1$. This can be done by simultaneous congruences modulo $r^2,s^2$ and the earlier moduli. Since $B=-b^3(1+b^3)^2$, the corresponding valuations of $B$ are $3$ and $2$.

Let $E_*: y^2=x^3+1$, $L_0=k(E_*[n])$ and $R^6=B$. The extension $L_0/k$ is unramified above $r,s$ by good reduction and the prime-to-characteristic torsion theorem. Thus the valuations force $[L_0(R):L_0]$ divisible by both $2$ and $3$. Set $L=L_0(R)$. It is Galois over $k$ and contains $E_b[n]$ via $(x,y)\mapsto(R^2 x,R^3 y)$. Take $\sigma$ over $L_0$ sending $R$ to $-\omega^2 R$. Its action on $E_b[n]$ is $(x,y)\mapsto(\omega x,-y)$, fixing only $O$, since $(0,0)$ is not on the curve. This step does not require $p\nmid n$.

Choose $x_0\in\Z$ lifting $\bar X$ so that $D=x_0^3+B$ is positive, prime to $6B$, congruent to $1\bmod 8$, and a unit square over $\Q_\ell$ for every rational $\ell$ below a ramified prime of $L/k$. Indeed use $x_0=1\bmod\ell$ at $\ell\mid6B$, with modulus $8$ at two. At $p$ the given point works. At any other required $\ell$ one has $\ell\ge11$ and good reduction. The Hasse bound \cite[V.1]{ec48} gives more than four points, so some affine point has nonzero ordinate. Lift its abscissa. Finally impose valuation exactly one on $D$ at one new rational prime unramified in $L$, away from all the foregoing primes. Infinitely many primes divide values of $x^3+B$ (see p.~\pageref{primevalues}), and roots away from $3B$ are simple. One can therefore prescribe this valuation modulo the square of the new prime. Take a sufficiently large positive representative in the resulting progression.

It follows that $K/k$ is quadratic, disjoint from $L$ by the last ramification condition, and locally split at every prime ramified in $L/k$. The relative discriminant of the basis $1,\theta$ is $D$, so $D\mathcal O_K\subset S$ by the trace pairing. Choose $\mathfrak P$ above the indicated prime at $p$ so that $\sqrt D$ reduces to $\bar Y$.

Let $H_K$ be the ray class field of $K$ of modulus $D\mathcal O_K$. We claim $H_K\cap KL=K$. By disjointness any such intersection is $KL'$ for an intermediate $L'/k$ of $L/k$, and $L'/k$ is abelian since the intersection is abelian over $K$. At every possible ramification prime of $L'/k$, $K/k$ is locally split and $D$ is a unit. There $H_K/K$ is unramified, forcing $L'/k$ unramified. The imaginary quadratic field $k$ has class number one, so $L'=k$ by class field theory.

Chebotarev over $K$ now gives an absolute degree-one prime $\mathfrak Q$ with inverse ray class to $\mathfrak P$ and Frobenius on $L$ conjugate to $\sigma$. Exclude primes over $6BnpD$ and all ramification in the compositum. Hence
\[
 \mathfrak P\mathfrak Q=(\alpha),\qquad
 \alpha\equiv1\bmod D\mathcal O_K,\qquad
 \alpha\in S,\qquad |N_{K/\Q}(\alpha)|=pq .
\]
Good reduction identifies the $n$-torsion at $\mathfrak Q$. The absence of a nontrivial fixed point implies $\gcd(n,\# E_b(\F_q))=1$, since a shared prime divisor would give a rational point of that prime order. Take a positive $u$ congruent to $1$ modulo $n$ and $0$ modulo $\#E_b(\F_q)$. Then
\[
 P'=[u](x_0,\sqrt D)
\]
reduces to the two required points. In particular it is finite over $K$. Quadratic conjugation on $\Q(\sqrt D)$ sends it to its negative. Thus write $P'=[X_*:Y_*\sqrt D:Z_*]$ with relatively prime rational integers $X_*,Y_*,Z_*$.

We verify smoothness of this very triple over the order, including at primes where the order may be nonmaximal. At $\ell\mid D$ the curve has good odd reduction. The starting point reduces to a nonzero point of order two and $u$ is odd. Hence $P'$ is finite there and $y(P')/\sqrt D$ is integral there as well. For the latter assertion work on the smooth model over $\Z_\ell$ near the starting reduction. Multiplication by $u$ maps the affine divisor $y=0$ to itself, acting as the identity on the two-torsion scheme. On the neighbourhood where the image is affine, $[u]^*y$ therefore belongs to $(y)$. Evaluation proves the asserted integrality. Both rational numbers $X_*/Z_*,Y_*/Z_*$ are $\ell$-integral, so $\ell\nmid Z_*$ by primitivity. The reduction is smooth.

At $\ell\nmid D$ the triple is primitive locally and good reduction suffices unless $\ell\mid6B$. At those bad primes the starting reduction is smooth by $x_0\equiv1$ and $D$ a unit (use the $X$-derivative at two). Multiples still reduce to smooth points, even in this possibly nonminimal model. Indeed specialize a secant or tangent after choosing primitive line coordinates over the local valuation ring. No special fibre contains a line, since $y^2-x^3-B$ remains irreducible over an algebraic closure of the residue field by the odd degree in $x$. The nonzero binary cubic on the line retains the three intersections with multiplicities by reduction of its three primitive linear factors. Two smooth intersections counted with multiplicity leave no room for a singular third, which would contribute at least two. Reflection preserves smoothness. Induction gives the assertion, including vertical lines. Consequently no maximal ideal of $S$ contains all three partial derivatives of $F_b$ at the chosen triple.
\end{proof}

\subsection{A fixed algebra and its multiplication matrix}

All choices now become unrestricted inputs. A parameter in $\mathcal O$ always means two independent rational integers in the basis $1,\omega$. Begin with $b\in\Z$ and $\pi,t_0,\delta,\eta\in\mathcal O$. Take
\[
 \mathcal T=\mathcal O[t]/(t^2-t+t_0-t_0^2+\pi\delta).
\]
Use the formal evaluation $\chi$ at $t=t_0$, $(X,Y,Z)=(0,\eta,0)$ on polynomial representatives. For $i=1,2$ put $L_1=Y^2$, $L_2=Z^2$, and let $\ell_i$ be a linear form in $X,Y,Z$ with three free coefficients in $\mathcal T$, each represented in $1,t$. Take $d_i,e'_i\in\mathcal O$ free and set
\[
 F_i=L_i+\ell_i-\chi(L_i+\ell_i)+\pi d_i+(t-t_0)e'_i,\qquad
 \mathcal U=\mathcal T[X,Y,Z]/(F_b,F_1,F_2).
\]
Use weights $3,2,2$ on $X,Y,Z$ with any monomial tie break. The leading monomials $X^3,Y^2,Z^2$ are pairwise coprime with unit coefficients. Monic division therefore gives the free $\mathcal O$-basis
\[
 e_i=t^jX^lY^mZ^v,\quad i=j+2l+6m+12v,\quad
 0\le j,m,v\le1,\quad 0\le l\le2 .
\]
In detail, two competing reductions of a common multiple can both replace the two disjoint leading factors, in either order. Induction on the monomial order proves uniqueness. Reduce $t^2$ in the coefficient ring. On the basis use $\chi$ linearly. Modulo $\pi$ it is a ring map, even though before reduction it need not be multiplicative.

For $d_\beta,b_1,\ldots,b_{23}\in\mathcal O$ free take
\[
 \beta=\pi d_\beta+\sum_{i=1}^{23} b_i(e_i-\chi(e_i)).
\]
Let $M$ be multiplication by $\beta$ on columns over $\mathcal O$. In the polynomial ring we have $\chi M=\pi v$, using the row of basis evaluations. To compute $v$ with no division, for a monomial $m$ write
$\chi(\operatorname{red} m)=\chi(m)+\pi D(m)$, where on the right $\chi(m)$ means literal substitution. Start with $D=0$ on the basis. In a step $m=m'u$, $u\mapsto\sum a_i m_i$, use
\[
 D(m)=\chi(m')\epsilon(u)+\sum a_iD(m'm_i),\qquad
 (\epsilon(t^2),\epsilon(X^3),\epsilon(Y^2),\epsilon(Z^2))
 =(-\delta,0,-d_1,-d_2).
\]
Hence $v_j=d_\beta\chi(e_j)+\sum_{i>0} b_i D(e_ie_j)$. Replace the first row of $M$ by $v$ to obtain $M'$. Since $\chi(1)=1$, row addition gives
\[
 \det M=\pi\det M',\qquad q_0=N(\det M'),\qquad
 \det B_{48}=N(\pi)q_0 ,
\]
where $B_{48}$ is the integer matrix of the same multiplication in the interleaved basis $e_i,\omega e_i$. \phantomsection\label{detref}For the evaluation kernel and determinant division above and the direct factor in the next lemma, compare \cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=48}{Theorem~16.2} and \href{https://hexagonmath.org/pdf/2610.00569v3\#page=49}{proof of Lemma~17.1}]{gre}.

\begin{lem}\label{factor48}
For the numerical data of Lemma~\ref{move48} there are choices with $N(\pi)=q$, $q_0=p$, and a direct factor $S$ of $\mathcal U$ on which $(X,Y,Z)$ is the specified triple and $\beta=\alpha$.
\end{lem}
\begin{proof}
Choose a generator $\pi$ of $\mathfrak Q\cap\mathcal O$ and lift the residues of $\theta$ and the second coordinate of the triple there to $t_0,\eta\in\mathcal O$. The constant $(1-D)/4$ of the equation for $\theta$ is congruent to $t_0-t_0^2$ modulo $\pi$. This gives $\delta$ and identifies $\mathcal T=S$.

Complete the gradient of $F_b$ at the triple to a three by three matrix of determinant one over $S$. Indeed put a nonzero entry $a$ first by a signed permutation. In the remaining entries $b',c'$ choose $b'+sc'$ a unit modulo $a$ by avoiding zeros at the finitely many maximal ideals over $a$, using the Chinese remainder theorem. Then the first two entries generate $S$ and ordinary determinant-one column operations give $(1,0,0)$. Prescribe the two completing rows as gradients of $F_1,F_2$ by their linear coefficients. The constant required to make each vanish at the triple agrees with $-\chi(L_i+\ell_i)$ modulo $\mathfrak Q\cap S=(\pi,\theta-t_0)$. Every element of this kernel is $\pi d+(\theta-t_0)e$ with $d,e\in\mathcal O$ by expansion in $1,\theta$. Thus our allowed constants suffice.

Evaluation at the triple gives $\mathcal U\to S$ with kernel $J$ generated by the three coordinate differences. Taylor expansion modulo $J^2$ and the invertible gradient matrix give $J=J^2$. A finitely generated idempotent ideal is generated by an idempotent. Indeed write its generator column as $v=Av$ with entries of $A$ in $J$. Then $\det(1-A)=1-e$ annihilates $J$ with $e\in J$, so $e^2=e$ and $J=e\mathcal U$. This proves $\mathcal U\simeq S\times\mathcal U'$.

Take $\beta=(\alpha,1)$ in this product. Modulo $\pi$ its evaluation by $\chi$ is the reduction of $\alpha$ at $\mathfrak Q$, hence zero. Its basis expansion has exactly the allowed form. The integer determinant of multiplication is $pq$ by the norm of $\alpha$. Since $N(\pi)=q$, this gives $q_0=p$.
\end{proof}

\subsection{The polynomial quotient, including singular matrices}

Use a free integer row $r$ of length $48$. Regard elements of $\mathcal U$ as integer columns. For $f,h\in\mathcal U$ write $M_f$ for multiplication by $f$ over $\Z$ and put
\[
 \lambda(f)=r\operatorname{adj}(B_{48}) f,\qquad
 J(f,h)=\det\begin{pmatrix}
 B_{48}&h&1\\
 r&0&0\\
 rM_f&0&0
 \end{pmatrix},
\]
where $1$ in the last column is the vector of the unit. A block determinant expansion, using commutation of the multiplication matrices, gives
\[
 \lambda(f)\lambda(h)-\lambda(1)\lambda(fh)=(\det B_{48})J(f,h).
\]
One may first invert over the fraction field of the parameter ring, since the determinant is not identically zero (take $\pi=d_\beta=1$, $b_i=0$ for $i>0$). The identity specializes at every matrix.

For each degree-six monomial of $G$ take its ordered factors $f_1,\ldots,f_6$ from $A,U,H,V_0$ in \eqref{chart48} in $\mathcal U$. Define
\[
 D_1=0,\qquad
 D_{j+1}=D_j\lambda(f_{j+1})+\lambda(1)^{j-1}J(f_1\cdots f_j,f_{j+1}).
\]
Thus $\prod_{i=1}^j\lambda(f_i)-\lambda(1)^{j-1}\lambda(\prod_{i=1}^j f_i)=(\det B_{48})D_j$ by induction. With coefficients $c_m$ of $G$ set
\[
 (a_0,x_0,h_0,t'_0)=(\lambda(A),\lambda(U),\lambda(H),\lambda(V_0)),\qquad
 Q_0=N(\pi)\sum_m c_m D_6(m).
\]
Lemma~\ref{geometry48} gives the identity
\begin{equation}\label{tuple48}
                   G(a_0,x_0,h_0,t'_0)=q_0 Q_0 .
\end{equation}

At the choices of Lemma~\ref{factor48}, the determinant $pq$ has valuation one at $p$. Thus the rows of the adjugate span the one-dimensional left kernel modulo $p$. Evaluation through $S$ at $\mathfrak P$ lies in this kernel since $\beta$ vanishes there. Choose $r$ so that $\lambda$ is this evaluation modulo $p$. By Lemmas~\ref{geometry48} and~\ref{move48} the tuple attains the required projective point. Homogeneous rescaling of $(X,Y,Z)$ has no effect on it because all four forms have degree four. This proves the split-prime assertion.

\begin{proof}[Proof of Theorem~\ref{six48}]
Use \eqref{tuple48} for $(q,a_0,x_0,h_0,t_0,Q)$ of Section~\ref{norm46}. Lemma~\ref{split48} proves sufficiency. The number of free integers per copy is
\[
 1+8+2(3\cdot4+4)+24\cdot2+48=137.
\]
Each active slot adds $16$ integers for the sextic determinant and two for $\rho_\nu$. Use the six slots of Section~\ref{norm46} with fixed labels $0,+1,-1$ (unused, positive, negative). Omit position zero of Section~\ref{six44}, equivalently take $m_0=1,\rho_0=0$. All unused inputs are ignored. The modulus polynomial at each active slot is nonzero by the example below, regardless of its ordering or sign. With the six shift integers the raw map $P_0$ uses $936$ integers.

For completeness an explicit finite index set is as follows. Take all slot labels, all permutations $\tau$ of the six coordinates, and
\[
 d=2^i3^j,\quad 0\le i\le30,\quad 0\le j\le22,\qquad
 b_0\in\{0,\ldots,d-1\}^{936},\quad P_0(b_0)\equiv0\bmod d.
\]
The congruence concerns only a fixed label. Each resulting polynomial is
\[
 (u,g)\longmapsto g\,\tau\left(
 \frac{P_0(b_0)}{d}+\frac{P_0(b_0+du)-P_0(b_0)}{d}\right).
\]
The second quotient denotes formal expansion, with the step removed in every nonconstant term. No test is made on $(u,g)\in\Z^{937}$. The bounds cover $72^4c_*^3|d_0/m|$ of Section~\ref{norm46} since $c_*\mid2^63^4$ and $|d_0/m|\in\{1,3,9\}$. That proof supplies a raw multiple of every primitive point. Use the residues of its inputs as label and restore sign, order and content by $g,\tau$. The zero solution is included. Enumeration of labels and inputs by increasing height terminates for every target. No feasible running time is asserted.
\end{proof}

\subsection{A numerical check with nontrivial final division}

Set $b=1$, $\pi=3-\omega$, $t_0=\eta=1$, $\delta=0$, so $t^2=t$ and $B=-4$. Specify the other relations by linear interpolation in $t$:
\[
\begin{array}{c|cc|c}
t& F_1& F_2& (X,Y,Z)\\ \hline
0&Y^2+17X-27Y+91& Z^2-Z &(5,11,1)\\
1&Y^2+X-2Y+1& Z^2+Y-1 &(0,1,0).
\end{array}
\]
Both gradient determinants at the listed points are one. Set $\beta$ equal to $2-\omega$ and $3-\omega$ on their respective direct factors, and one on the complement. Take $r$ to extract the coefficient of $\omega$ after evaluation at the first point. The resulting $q_0$ is $7$ and the four coordinates are $13(-135,-783,-324,1485)$. In the first slot with positive sign use
\[
 \begin{gathered}
 (k,u_1,u_2,u_3,b_0)=(-3,-752,-4362,-1805,8274),\\
 (c_i)=(-1,0,0,0,0),\quad w=(0,0,0,0,0,1).\end{gathered}
\]
Take $\rho=1$, the other slots unused, and shift $(1,0,0)$ over $\mathcal O$. This gives $M=3024$. Use the residues of these raw inputs modulo $7776$, the identity order and scale one. The resulting primitive output is
\[
 (3934205,-3937679,396153,424665,283110,19008).
\]
For efficient evaluation, if $\det(zI-B_{48})=\sum_{a=0}^{48} c_a z^{48-a}$ and $w_i=rB_{48}^i$, then
\[
 \lambda(f)=-\sum_{i=0}^{47} c_{47-i} w_i f,\qquad
 J(f,h)=\sum_{i+j\le46} c_{46-i-j}\big((w_i h)(w_j f)-(w_i1)(w_j(fh))\big).
\]
These are constant terms from the resolvent at infinity. For $J$ replace the top left block by $zI-B_{48}$, use its Schur complement and expand $(zI-B_{48})^{-1}$. At zero the two minus signs cancel and the size is even.

The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/six-full/}{calculator} and \href{https://mandolin.github.io/mandolin-maths-base/multicubes/six-full/section36-v1.24.zip}{source files} implement the formulas, including the construction of the example's idempotents. These checks do not certify surjectivity. For seven variables see Section~\ref{all51}.

\section{Seven cubes with bounded row content}\label{bounded49}

Here we transfer the split-prime and determinant argument of Section~\ref{full48} to a cubic order. For a pairing of six coordinates write $S,U$ for the triples of sums and differences and $z$ for the singleton. The weight $v$ below need not be bounded. We bound only the content of its associated row, evaluated at the primitive target.

\begin{thm}\label{thm49}
Fix any positive integer $B_0$. There is an explicit finite family of integer polynomial maps on $176$ unrestricted integers, with values in $\cX_7(\Z)$, attaining all multiples of every primitive target for which some pairing and some primitive integral $v$ satisfy
\[
 q_S(v)=0,\quad w=S\odot v,\quad d=w\cdot U\ne0,\qquad
                  1\le g=\gcd(w_1,w_2,w_3)\le B_0 .
\]
In particular the entire locus of Proposition~\ref{grammap46} is covered with $B_0=1$.
\end{thm}
This is a sufficient coverage statement. The maps can also produce points outside the stated locus. The proof does not give a uniform fixed $B_0$ for all targets. Theorem~\ref{rowbound47} excludes such a bound on the witnesses, and Theorem~\ref{boundary} gives an obstruction to the isotropic pairing itself.

\subsection{One homogeneous scalar and the target data}

Use the following polynomials, with $K,v$ triples:
\[
 s=K\times v^{[2]},\quad w=s\odot v,\quad A=s_1s_2s_3,\quad C=\sum s_i^3,
 \qquad
 \Psi(v,K,r,h,l)=l^3+2Cr^3-6Ah^2r .
\]
We first describe the recovery data. Take $s=S$ by $K=a\times S$, $a\cdot v^{[2]}=1$, and put $W=w/g$. Choose $E,T$ with $v\cdot E=W\cdot T=1$. Set
\[
 J_*=(U-(d/g)T)\times T,\qquad h_*=v\cdot J_*,\qquad
 R_*=(J_*-h_*E)\times E.
\]
Then $w\times J_*=gU-dT$. The requested value of $(r,h,l)$ is $(g,h_*,2gz)$. At this datum the Gram identity of Section~\ref{gram46} gives
\[
 \Psi=2g^3(C+4z^3)+6g\,q_S(gU-dT)\equiv0\bmod d,
\]
since $C+4z^3+3q_S(U)=0$. We will obtain this exact datum from polynomial tuples satisfying $\Psi=\delta Q$, with $\delta=D/c=d$ numerically and $c$ a positive divisor of $144g^{12}$. This one scalar uses the extra scale $r$, avoiding the two simultaneous requests in \eqref{two47} at the cost of a final multiplier depending on $g$.

\subsection{Control at singular residues}

Let $p^e\parallel |d|$, $m=v_p(g)$ and $H_p=v_p(12)+6m$. Some partial derivative of $\Psi$ in $(K,v,h)$ at the requested datum has valuation at most $H_p$. To see this, the image of the differential of $(K,v)\mapsto s$ over $\Z_p$ contains $2g\Z_p^3$. In fact variations of $K$ give the entire hyperplane perpendicular to the primitive $v^{[2]}$ by the vector triple product. The normal component of a variation of $v$ is determined by
\[
 v^{[2]}\cdot\delta s=-2w\cdot\delta v,
\]
whose image is $2g\Z_p$.

Choose $i$ with $a=v_p(s_i)\le m$. Before applying this differential the derivative in $s_i$ is $6g(g^2s_i^2-s_js_k h_*^2)$. If the valuations of the two terms inside the parentheses differ, this derivative has valuation at most $v_p(6)+3m+2a$. Realizing $2g$ times the $i$-th basis direction gives the assertion. In the equality case $v_p(s_js_k h_*^2)=2m+2a$, and the derivative $-12gAh_*$ in $h$ has valuation at most $v_p(12)+3m+3a$. This also proves the bound.

Keep $l=2gz$ and $r=g$. If the valuation of $\Psi$ is greater than $e+2H_p$, change one of the indicated coordinates by $p^b$ with $b=\max(e,H_p+1)$. The linear term has valuation at most $b+H_p\le e+2H_p$ and higher terms have valuation at least $2b>b+H_p$. Otherwise make no change. Impose the resulting choices modulo $p^{e+2H_p+1}$ at all these primes. The part of $\Psi$ supported on $d$ is now precisely
\[
                   D_* = c|d|,\qquad c\mid 144 g^{12}.
\]
Indeed $\prod_{p\mid d}p^{2H_p}$ divides $12^2g^{12}$. The new data still agree with the original ones modulo $|d|$.

Write $f(T)=T^3+2Cr^3-6Ah^2r$ using these lifts. We may require irreducibility and $ACh\ne0$. At a fresh prime $p_0\nmid 6\cdot 7gd$ take $v=(1,0,2)$, $K=(0,-1,-a)$, giving $s=(-4,a,1)$, $C=a^3-63$. Choose $p_0$ dividing such a value and prescribe valuation exactly one by a simple-root lift. Use $h=0\bmod p_0$ and keep $v,K$ as chosen modulo $p_0^2$. This gives Eisenstein's criterion. Nonvanishing can be imposed on the remaining lattice coset. The cubic has a real place.

Apply the order argument of Section~\ref{norm46} and Lemma~\ref{split48} to $\Z[\theta]$ for $f$ and $(D_*,\theta-2gz)$. Local principality follows from the exact valuations just proved, including at two and three. If $|d|=1$ the ideal is the unit ideal. We obtain a split rational prime $p>7$ away from $6AChrD_*$ and the discriminant, a root $t_*$ modulo $p$, and a generator $\alpha$ of the product of the two ideals. Its absolute norm is $pD_*$ and the quotient is cyclic of that order.

\subsection{An explicit prime generator for the cubic}

For the moment $v,K$ denote freely chosen lifts of their current residues at $p$. Write $B=432 A^3 C$. On
\[
 Y^2Z=X^3+BZ^3
\]
the three forms $l=6AX$, $r=36 A^2 Z$, $h=Y$ satisfy $\Psi=0$ by direct substitution. For the desired projective point $[t_*:r:h]$ use the affine elliptic point
\[
     (\bar X,\bar Y)=(6At_*/r,\,36A^2h/r)\pmod p .
\]
Its ordinate and $\bar B$ are nonzero. Lemma~\ref{move48} applies with the following change to the choice of the twist. In its proof let $n$ again be twice the order of this residue point. Choose $v,K$ so that $B$ is divisible by $8\cdot3\cdot5\cdot7$ (for example take $K$ a multiple of $35$) and has valuation one at a fresh prime outside $6\cdot7np$. The same specialization $s=(-4,a,1)$ used above gives that valuation since the new prime can be chosen away from $63$ and hence from $a$. Use a new prime here, independently of the cubic lift. The conditions are simultaneous by the Chinese remainder theorem. Valuation one forces degree six over the good torsion field in Lemma~\ref{move48}. All subsequent steps of its proof depend only on $B$, the imposed small-prime conditions and the residue point.

Thus use the algebra, determinants and projection of Section~\ref{full48} with $B$ as here, replacing the single input $b$ by the six inputs $v,K$. Use the three displayed forms in place of \eqref{chart48}. Apply the product recursion through $D_3$ to the monomials $l^3,r^3,h^2r$ with coefficients $1,2C,-6A$, respectively, including the factor $N(\pi)$ as in \eqref{tuple48}. This gives $142$ free inputs and a polynomial identity
\[
             \Psi(v_0,K_0,r_0,h_0,l_0)=q_0 Q_0.
\]
Here $v_0,K_0$ are the actual six inputs. At the numerical choices $q_0=p$, the two triples have their prescribed residues and $[l_0:r_0:h_0]=[t_*:r:h]$ modulo $p$.

\subsection{The cubic determinant and the shift back}

Use nine more free integers $k$ and $u\in\Z^8$, forming
\[
 (v,K,r,h)=(v_0,K_0,kr_0,kh_0)+q_0u,\qquad t=kl_0 .
\]
Compute $z_1$ with $f(t)=q_0z_1$ by $k^3Q_0$ plus the formal difference in direction $(u,0)$ with step $q_0$, as in Section~\ref{norm46}. In $f$ use the new $v,K,r,h$. With three more integers take
\[
       \alpha=q_0 b_0+c_1(\theta-t)+c_2(\theta^2-t^2).
\]
Use the determinant and projection of Section~\ref{norm46} in degree three. Explicitly, let $B_3$ be multiplication by $\alpha$ modulo $f$ in $1,\theta,\theta^2$. Replace its first row by $v'_0=b_0$, $v'_{j+1}=tv'_j-z_1(B_3)_{2j}$ for $j=0,1$, giving determinant $D'$. For a free three-entry row $w'$ take $R,L$ the first two entries of $w'\operatorname{adj}B_3$. Use the same formula for $\Delta_i$ there with $B_3$, row $w'$, multiplication by $\theta$, and $0\le j<l\le2$. Now
\[
       \det B_3=q_0D',\qquad
       \Psi(v,K,rR,hR,L)=q_0D' E',\qquad E'=-(L\Delta_1+R\Delta_2).
\]
Indeed the recurrence is unchanged and $f$ has no quadratic or linear term. For a fixed sign $\epsilon$ take $D=\epsilon D'$.
For recovery, choose $k$ to undo the projective scale at $p$ and $u$ to give precisely the lifted $(v,K,r,h)$. The numerical $\alpha$ then has the required representation because $t\equiv t_*\bmod p$. Choose the sign for $D=cd$. The cyclic quotient argument following \eqref{proj46} makes $R,L$ equal to $1,2gz$ modulo $D_*$ respectively.

\paragraph{Which shift is needed.}
The numerical lifts agree with the original data only modulo $|d|$. Therefore the shift must use $\delta=D/c$. Retain fixed residues of the preceding inputs modulo $c$ for which $D\equiv0\bmod c$. This makes $\delta$ an integer polynomial by the rule of \eqref{final}. Add $\delta$ times nine free integers to all nine entries of $(v,K,rR,hR,L)$, writing $(v,K,r,h,l)$ again for the result. Thus
\[
                \Psi=\delta Q,\qquad
 Q=c\epsilon q_0 E'+\text{formal difference quotient at step }\delta .
\]
At the requested input $\delta=d$, so these shifts recover all the original data exactly.

\subsection{Assembly and finite labels}

Use three final free triples $E,R_*,T$. Recompute $s,w$ after the shift, and set
\[
\begin{aligned}
 \tau&=v\cdot E,\quad J=hE+v\times R_*,\quad u_0=w\times J,\quad u=u_0+\delta T,\\
 L_*&=2r\tau(w\cdot T),\\
 G_*&=\tau^3 Q+12r\tau\sum s_i u_{0i}T_i+6r\tau\delta q_s(T),\\
 Y_{2i-1},Y_{2i}&=6L_*(\tau r s_i\pm u_i)\mp G_* v_i,\qquad
 Y_7=6L_*\tau l .
\end{aligned}
\]
\begin{proof}[Proof of Theorem~\ref{thm49}]
Write $a_i=\tau r s_i$ and $z_0=\tau l/2$ for the calculation only. By the Gram identity,
\[
 \sum a_i v_i^2=0,\quad
 2\sum a_i u_i v_i=\delta L_*,\quad
 2\left(\sum a_i^3+3\sum a_i u_i^2+4z_0^3\right)=\delta G_*.
\]
Expanding the sum of cubes as in Proposition~\ref{grammap46} gives zero, including when $\delta=0$. For recovery take $E,R_*,T$ from the beginning of the section. Then $\tau=1$, $u=gU$, $r=g$, $l=2gz$, $L_*=2g^2$. The last identity forces $G_*=0$ because $d\ne0$. Consequently $Y=24g^3P$.

There are $142+9+3+3+9+9=175$ inputs before the final free scale. For each $1\le g\le B_0$, $c\mid144g^{12}$ positive and sign $\epsilon$, put $m=24g^3$. Take residues $b$ of all $175$ inputs modulo $cm$, retaining precisely those with $D(b)\equiv0\bmod c$ and $Y(b)\equiv0\bmod m$. Use inputs $b+cmu$ for free integral $u$. Then $D/c$ is integral polynomially and differs from its value at $b$ by a polynomial multiple of $m$. Hence $Y/m$ is also an integer polynomial. Apply any fixed permutation and a free integer scale. Every required numerical choice has a retained residue label, proving the claim.
\end{proof}

\paragraph{An obstruction for the whole family.}
Every nonzero output in this section admits some isotropic pairing, even if all values of $B_0$ are allowed. Indeed its three pair sums before the last scale and permutation are $12L_*\tau r s_i$. The displayed weight $v$ is isotropic for these sums, and $v=0$ would give zero output. The statement survives scaling and permutation. Theorem~\ref{boundary} therefore gives infinitely many primitive targets outside the union of all these families. This conclusion uses no bound on row content.

\paragraph{A compiled example.}
Take the six initial $v_0,K_0$ inputs zero, $\pi=d_\beta=1$, all other prime-generator inputs zero, so $q_0=1$. Set $k=0$ and the eight lift inputs equal to $(-1,0,1,-2,-1,2,1,-2)$. Thus $s=(-1,4,1)$, $f(T)=T^3+224$. Use $\alpha=\theta$, $w'=(0,0,1)$, $\epsilon=-1$, $g=1$, $c=4$. This gives $D=224$, $\delta=56$, $R=1$, $L=0$. Shift only the last coordinate by $-4\delta$. Then $Q=-200700$. Take $E=T=(0,0,1)$ and $R_*=(-1,1,-2)$. The residues of the stated inputs modulo $96$, with their integer quotients, give
\[
                  Y/24=(-8349,8348,3,1,8377,-8376,-112).
\]
This example checks the two fixed divisions and does not require a nontrivial prime in the forward evaluation. See the \href{https://mandolin.github.io/mandolin-maths-base/multicubes/bounded-row/}{calculator} and the \href{https://mandolin.github.io/mandolin-maths-base/multicubes/bounded-row/section37-v1.25.zip}{reference implementation and tests}.

\section{Seven cubes beyond isotropic pairings}\label{marked50}

The pairing in Section~\ref{bounded49} is necessary for every nonzero output of its formulas. Here we impose the pairing on an intermediate point. We remove a cube of unbounded size in the polynomial ring and obtain infinitely many primitive points for which all $105$ pairings fail. This particular construction leaves general coverage open. Section~\ref{all51} changes the pairing and the row data.

\subsection{A center and the covering statement}

For $X$ in seven coordinates let $S(X),U(X)$ be its triples of successive pair sums and differences, with $X_7$ left over. As before, $B(X,Y)=\sum X_i^2Y_i$ and $T_A(Y)=B(A,Y)Y-B(Y,A)A$. Choose triples $a,K^0$ and four entries $X_1,X_3,X_5,X_7$ freely. Complete $X$ by $S(X)=K^0\times a^{[2]}$. Set
\[
 V=(a_1,-a_1,a_2,-a_2,a_3,-a_3,0),\quad
 \mu=3B(X,V),\quad A=\mu X-C_7(X)V,\quad K_A=\mu K^0.
\]
Then $C_7(A)=0$ by $B(V,X)=0$ and $S(A)=K_A\times a^{[2]}$. We keep the weight $a$ as part of the center data.

\begin{thm}\label{sec50}
Fix positive integers $G_0,F_0$. The following finite family of integer polynomial maps in $189$ unrestricted integers takes values in $\cX_7(\Z)$. Its images contain every permutation and multiple of each integral $P$ with the following data:
\begin{enumerate}
\item There is $Y\in\cX_7(\Z)$ with $S=S(Y)$ and $U=U(Y)$, and a primitive integral triple $v$ with
\[
 S\cdot v^{[2]}=0,\quad w=S\odot v,\quad d=w\cdot U\ne0,\qquad
 1\le g=\gcd(w_1,w_2,w_3)\le G_0 .
\]
\item For a center as above, a nonzero integer $e$ prime to $d$, and units $\alpha,\gamma$ modulo $|e|$ one has
\[
 v\equiv\alpha a,\qquad Y\equiv\gamma A\pmod{|e|},\qquad
 T_A(Y)=f e^3P,\quad 1\le f\le F_0.
\]
For $|e|=1$ omit both congruences.
\end{enumerate}
There is no prescribed bound on $d$ or $e$.
\end{thm}

In particular consider $Y=T_A(P)$ and write $B(A,P)=ke$ with $k>0$. Then \eqref{inv} gives $f=k^3$, and $Y\equiv-B(P,A)A\bmod |e|$. This applies if $B(P,A)$ is prime to $e$ and the remaining pairing, bound and congruence conditions hold. We have no proof that all $P$ admit such data with uniform bounds.

\subsection{The maps}

Use the first $142+9+3+3=157$ integers of Section~\ref{bounded49}, stopping immediately before the nine shifts. With its sign $\epsilon$ and divisor $c\mid144g^{12}$, this gives
\[
 \delta=D/c,\quad x_0=(v_\diamond,K_\diamond,r_\diamond,h_\diamond,l_\diamond),
 \qquad \Psi(x_0)=\delta Q_0,\quad Q_0=c\epsilon q_0E'.
\]
Here $x_0$ is the tuple denoted by $(v,K,rR,hR,L)$ before the shift. For $x=(v,K,r,h,l)$ put
\[
 [e]x=(ev,eK,er,eh,e^4l).
\]
Since $s=K\times v^{[2]}$ has weight three, $\Psi([e]x)=e^{12}\Psi(x)$. Besides the ten center inputs, take three integers $e,\lambda,\kappa$, nine integers in $(b_v,b_K,b_r,b_h,b_l)$, and three triples $E,R_*,T_0$. Form
\[
\begin{aligned}
 \sigma&=\delta^3\lambda^2\kappa,\\
 b&=(\lambda a+e b_v,\ \kappa K_A+e b_K,\ b_r,\ e b_h,\ 2 b_r\sigma A_7+e b_l),\\
 x&=[e]x_0+\delta b=(v,K,r,h,l),\\
 Q&=e^{12}Q_0+\left.\frac{\Psi([e]x_0+H b)-\Psi([e]x_0)}{H}\right|_{H=\delta},\\
 \tau&=v\cdot E,\qquad T=\tau b_r\sigma U(A)+eT_0.
\end{aligned}
\]
Remove $H$ formally. Thus $\Psi(x)=\delta Q$. Use the assembly of Section~\ref{bounded49} with these $x,\delta,Q,E,R_*,T$ and call its seven outputs $Z$. The next output is
\[
                      F=\operatorname{drop}_{e,3}T_A(Z).
\]
This deletes three initial zero coefficients in powers of $e$. Equivalently replace $e$ by $X$ throughout the construction after the first $157$ inputs, work modulo $X^3(X-e)$, and take the coefficient of $X^3$ in the remainder. This works even at $e=0$.

\begin{proof}[Proof of Theorem~\ref{sec50}]
First fix the prefix residues modulo $c$ so that $c\mid D$. All operations before the drop have integral coefficients in the rescaled prefix and the other variables. At $e=0$ we have
\[
 v=\delta\lambda a,\quad s=\sigma S(A),\quad r=\delta b_r,\quad
 h=0,\quad l=2r\sigma A_7 .
\]
Write $\rho=w\cdot R_*$ with $w=s\odot v$ here, and $\xi=\tau r\sigma$. Since $w\cdot v=0$, the vector triple product gives $u_0=\rho v$ and $u=\rho v+\xi U(A)$. The three identities of the preceding assembly now give $G_*=6\rho L_*$. Indeed the terms independent of $\rho$ in the last identity vanish by $C_7(A)=0$, the quadratic term vanishes by isotropy and the cross term is $6\rho\delta L_*$. Cancel the polynomial $\delta$. Hence
\[
                         Z|_{e=0}=12L_*\xi A.
\]
The scalar is nonzero as a polynomial. In fact $\delta$ is not identically zero, since $D$ can attain a unit before imposing a residue class and the affine substitution has full rank. Also $B(A,V)$ is nonzero for the example below. The other relevant factors have free inputs. Section~\ref{dropwhy} therefore proves divisibility by $e^3$ over the integers, with no exception at special inputs. The resulting $F$ satisfies the cubic identity.

For $1\le g\le G_0$, $1\le f\le F_0$, sign $\epsilon$ and positive $c\mid144g^{12}$ put $m=(24g^3)^2 f$. Use as fixed labels the vectors $b'$ of residues of all $188$ inputs modulo $cm$ with
\[
                     D(b')\equiv0\bmod c,\qquad F(b')\equiv0\bmod m .
\]
Take $F(b'+cmu)/m$ with a permutation and one additional free integer scale. The quotient has integer coefficients since the rescaled prefix and all other inputs change by multiples of $m$. Thus each choice of bounds gives a finite family.

For recovery use $S,U,v,w,g,d$ of the statement. Choose $K$ with $K\times v^{[2]}=S$ and
\[
                   K\equiv\gamma\alpha^{-2}K_A\pmod{|e|}.
\]
Indeed $v^{[2]}$ is primitive, so an integral solution exists. Modulo $|e|$ the displayed class solves the equation and the kernel consists of multiples of $v^{[2]}$, by crossing with a dual vector. Adjust the integral solution accordingly. Choose $v\cdot E=1$, and with $W=w/g$ take
\[
                   W\cdot T=1,\qquad T\equiv gd^{-1}U\pmod{|e|}.
\]
This is possible since $W$ is primitive and the prescribed residue has dot product one. As in Section~\ref{bounded49} set
\[
 J_*=(U-(d/g)T)\times T,\quad h=v\cdot J_*,\quad R_*=(J_*-hE)\times E .
\]
Then $h\equiv0\bmod |e|$ since $g\mid d$ is prime to $e$. The requested $x=(v,K,g,h,2gY_7)$ satisfies $d\mid\Psi(x)$.

We need $\delta=d$ and $[e]x_0\equiv x\bmod |d|$. In the lifting argument of Section~\ref{bounded49}, use $[e]^{-1}x$ locally at each $p\mid d$. This scaling is by units. A partial derivative of weight $j$ is multiplied by $e^{j-12}$ on passage to this inverse image. Thus the same derivative bound $v_p(12)+6v_p(g)$ holds in the same variables, and the valuation of $\Psi$ is unchanged. Take integral lifts to the precision specified there, fixing the lifted $r\ne0$ and $l$ by the Chinese remainder theorem. The perturbation, the auxiliary Eisenstein condition at a new prime away from $r$, and the order argument with ideal $(c|d|,\theta-l)$ now apply verbatim. In particular only the original valuation bound is used for $c\mid144g^{12}$. The prime construction uses the lifted $r,h,l$ and yields $R\equiv1,L\equiv l\bmod c|d|$. Choose the sign as before. For $|d|=1$ no residues are required.

Now $b=(x-[e]x_0)/d$ is integral. Choose $\lambda\equiv\alpha/d$ and $\kappa\equiv\gamma/(\alpha^2d)$ modulo $|e|$, so $\sigma\equiv\gamma$ and $b_r\equiv g/d$. These congruences give exactly the displayed form for every component of $b$, including the last one. Since $\tau=1$, the prescribed $T$ has the required residue as well. This supplies all the shifts and $T_0$. The assembly gives $Z=24g^3Y$, whence $F=mP$ by homogeneity in $Z$. The retained residue of this input and the last scale complete the recovery.
\end{proof}

\subsection{A curve missed by all the preceding bounded-row maps}

\begin{prop}\label{curve50}
One fixed pair of bounds in Theorem~\ref{sec50} suffices for infinitely many primitive targets admitting no isotropic pairing. Both $|e|$ and $|d|$ tend to infinity in the exhibited data.
\end{prop}
\begin{proof}
Write $p=6-(1+t^2)^3$, $b=1+3p$ and take
\[
\begin{aligned}
 Y(t)&=(5+3p,7-3p,6-bt,6+bt,-7-6t^2-3p,-5-6t^2+3p,12),\\
 A_0&=Y(0)=(20,-8,6,6,-22,10,12),\qquad v=(1,t,1).
\end{aligned}
\]
Here $S=12(1,1,-1-t^2)$, $U=12p(1,0,0)-2b v$, so $S\cdot v^{[2]}=0$, $q_S(U)=-576p$, $C_3(S)+4\cdot12^3=1728p$. Thus $Y(t)$ lies on the cubic and $g=12$, $d=144p$. Put
\[
           P(t)=T_{A_0}(Y(t))/(24t^3).
\]
For direct verification, the rows below are the coefficients in descending powers from $t^{11}$ to $1$ of the indicated coordinates, with $P_4(t)=-P_3(-t)$:
\[
\setlength{\arraycolsep}{2.55pt}
\begin{array}{c|rrrrrrrrrrrr}
1&-90&0&-558&0&-1458&0&-1452&0&60&0&1152&0\\
2&36&0&234&0&648&0&480&0&-618&0&-1152&0\\
3&-27&18&-162&108&-405&-168&-486&-1086&-279&-1440&0&2048\\
5&99&0&612&0&1593&0&1578&0&-75&0&-384&0\\
6&-45&0&-288&0&-783&0&-678&0&417&0&1920&0\\
7&-54&0&-324&0&-810&0&-972&0&-558&0&0&0
\end{array}
\]
For $\gcd(t,30)=1$ use $e=t$, $a=(1,0,1)$, $K^0=(0,12,12)$ and $X=A_0$. Then $\mu=2160$, so $A=2160A_0$. The congruences hold with $\alpha=1$ and $\gamma=2160^{-1}$ modulo $|t|$. Also $\gcd(t,144p)=1$ since $p\equiv5\bmod t$. Therefore $G_0=12$ and $F_0=24\cdot2160^2$ suffice.

For odd $t$ the point is primitive. Write
\[
 H=3t^4+9t^2-64,\quad J=3t^8+18t^6+45t^4+54t^2+31 .
\]
Direct expansion gives $B(A_0,P)=96tH^2$, $P_7=-18t^3J$ and $3J=(H+146)H+5341$. The third entry is odd and is $2048$ modulo both $3$ and $t$. Any common prime must divide both $H,J$, hence $5341=7^2\cdot109$. Modulo $7$ the two possible values of $t^2$ are $5,6$, both nonsquares. Modulo $109$ the quadratic in $t^2$ has nonsquare discriminant $849$.

Here is a small certificate for a progression. Start with all $7\cdot15=105$ choices of singleton and unordered matching of the other six positions. For each triple $(\ell,r,n)$ below impose $t\equiv r\bmod\ell^2$ and remove every remaining matching in which exactly one pair sum of $P(r)$ is divisible by $\ell$, that sum is nonzero modulo $\ell^2$, and the negative product of the other two is a nonsquare modulo $\ell$. A primitive isotropic weight is impossible: reduction forces the two unit positions to have weights divisible by $\ell$, and reduction modulo $\ell^2$ then forces the third weight to be divisible too. The last column of each triple counts new removals in reading order, left to right.
\[
\begin{array}{rrrr}
(5,4,21)&(7,3,12)&(11,3,14)&(13,7,8)\\
(17,2,6)&(19,5,9)&(23,5,5)&(29,5,4)\\
(31,2,5)&(37,4,4)&(41,14,4)&(43,35,4)\\
(47,2,1)&(53,20,1)&(59,10,4)&(61,29,2)\\
(71,9,1)&&&
\end{array}
\]
To reproduce the counts, at each step substitute $r$ into the coefficient rows modulo $\ell^2$. For every remaining matching with sums $a,b,c$ try all three choices of $c$, deleting the matching once if $\ell\mid c$, $\ell^2\nmid c$ and $(-ab)^{(\ell-1)/2}=-1\bmod\ell$. The counts total $105$. Add $t\equiv1\bmod6$ and apply the Chinese remainder theorem. The progression is prime to $30$ and $P_7(t)$ is unbounded on it. This proves the claim.
\end{proof}

\paragraph{A numerical example with all inputs.}
The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/marked/}{calculator}
and \href{https://mandolin.github.io/mandolin-maths-base/multicubes/marked/section38-v1.26.zip}{source package}
also give a separate $20$-prime certificate for $P(13)$. For a short numerical evaluation at $t=13$ we use a larger fixed label, avoiding the auxiliary prime search. Set $\pi=d_\beta=b_0=1$ and all remaining prefix inputs zero, taking $c=\epsilon=1$. Then $\delta=1$, $x_0=0$. Keep the center above, take $e=t$, $\lambda=1$, $\kappa=2160^{-1}\bmod t$, $K=(1,0,0)\times S$, $E=(1,0,0)$, $R_*=0$, and set the shifts so that $x=(v,K,12,0,288)$ and $T=12U$. The congruences give integral shift inputs directly. Now $Z=24\cdot12^3dY(t)$ and the label uses $f=24(2160d)^2$. Reducing the inputs modulo $m$ and using their integer quotients produces $P(13)$ exactly. This shortcut depends on $d$ and is separate from the uniform bound in Proposition~\ref{curve50}.

\section{An explicit cover for seven cubes}\label{all51}

The change of differences in Section~\ref{seven} produces a rational intermediate point. Its denominator can itself force large row content. We factor this content before using the cubic determinant. A second determinant handles a common divisor of two polars. A computation in five coordinates over residue rings handles another square factor. It requires no global parametrization theorem in five variables.

\begin{thm}\label{seven51}
The formulas in this section give a finite explicitly indexed family of integer polynomial maps $\Z^{411}\to\Z^7$ whose images together are $\cX_7(\Z)$. No restriction on the $411$ inputs is required once the index is fixed. Enumeration gives a terminating inverse without a time bound.
\end{thm}

The proof uses the Ch\^atelet surface argument of Section~\ref{seven} and the local tests of Theorem~\ref{oneJ}. We adapt the determinants of Sections~\ref{full48}--\ref{bounded49} to handle row content and the common divisor of two polars separately. This argument requires neither a cover of $C_n(X)=MN$ nor \eqref{div}. Congruences in the construction are polynomial identities. In recovery they are numerical.

\subsection{Two pairings and a modified cubic determinant}\label{det51}

Use two pairings
\[
 {\cal O}:12,34,56\mid7,\qquad {\cal B}:12,34,67\mid5 .
\]
A subscript indicates the pairing in the notations $S,U,V,q$ of Section~\ref{moves}. Thus $V_{\cal O}(a)$ has opposite entries of weights $a$ and zero last entry. The letters $i,j,m$ below denote scalars. Set
\[
 e=ij^2,\quad g=ijm,\qquad x=(b,K,r,h,l),\qquad b=(b_1,b_2,b_3).
\]
Use three entries each for $b,K$. Define
\begin{equation}\label{weights51}
\begin{aligned}
 n&=(b_1^2,b_2^2,i b_3^2),& (a_1,a_2,a_3)&=K\times n,\\
 v&=(m b_1,m b_2,ij b_3),& s&=(e a_1,e a_2,m^2 a_3),\\
 W&=(j a_1 b_1,j a_2 b_2,m a_3 b_3),&
 F&=j^2a_1a_2a_3,\qquad C=\sum s_\nu^3,\\
 \Psi(x)&=l^3+2Cr^3-6Fh^2r .
\end{aligned}
\end{equation}
In particular $q_s(v)=0$, $s\odot v=gW$, $\prod s_\nu=g^2 F$ and
$q_s(W\times J)=-F(v\cdot J)^2$ by the Gram identity. Write $[t]x$ for scaling the first eight entries by $t$ and the last by $t^4$. Then $\Psi([t]x)=t^{12}\Psi(x)$, with $i,j,m$ held fixed.

Use exactly the $157$ inputs before the shifts in Section~\ref{bounded49}. Replace the coefficients $A,C$ throughout by $F,C$ of \eqref{weights51}, using the current $b,K$ at each stage in place of the two triples there. In particular the initial twist is $432F^3C$ and the three forms are $6FX,36F^2Z,Y$ in order $l,r,h$. With fixed sign and fixed positive correction $c_0$ this gives
\[
               \delta=D/c_0,\qquad \Psi(x_0)=\delta Q_0.
\]
Here $D$ is the signed determinant of Section~\ref{bounded49}. The correction is handled by fixed residues as specified below.

\begin{lem}\label{scalar51}
Suppose $i,j,m$ have prescribed nonzero integer values, $d\ne0$ is prime to $g$, and integral data $x$ satisfy $d\mid\Psi(x)$, $v$ primitive, $r=R>0$, $\gcd(W)=R$. For any $M$ prime to $d$ we can obtain $\delta=d$ and $[M]x_0\equiv x\bmod |d|$, with $c_0\mid 144 R^{12}$ supported on $d$. For $i=j=m=1$ there is also this variant. Given residues $x$ solving $\Psi=0$ modulo $d$ with $3,r,l$ units there, take $c_0=1$, $M=1$ and attain any specified integral lifts after the nine shifts.
\end{lem}
\begin{proof}
At $p\mid d$ the changes to $s,v$ are invertible on the paired data. Indeed $L=\operatorname{diag}(e,e,m^2)$ gives $Lv^{[2]}=em^2 n$. Variation of $K$ therefore gives the entire hyperplane normal to $v^{[2]}$, and the normal component from varying $b$ has image $2R\Z_p$. The coefficient $F$ is the product of the $s_\nu$ divided by the unit $g^2$. Thus the derivative bound of Section~\ref{bounded49} applies with $h/g$ in place of $h$ and $R$ in place of the content there. Inverse scaling by $[M]$ preserves the derivative valuations. In the variant the derivative $3l^2$ is a unit.

Take integral lifts to the required local precisions with lifted $r\ne0$. Use the perturbation of Section~\ref{bounded49}, or change $l$ by a multiple of $p^{\operatorname{ord}_p d}$ in the variant to obtain the exact valuation. To verify both fresh-prime steps take $b=(1,0,z)$, $K=(0,-1,-t)$, giving
\[
     (a_1,a_2,a_3)=(-i z^2,t,1),\qquad C=e^3t^3+m^6-e^3 i^3 z^6 .
\]
Fix $z\ne0$ with nonzero constant term in this cubic. There are fresh primes at simple roots in $t$ with $F$ a unit, by the argument on p.~\pageref{primevalues}, excluding primes of the coefficients, $z$ and the discriminant. Prescribe valuation one of $C$ and $h=0$ modulo such a prime away from $6r$ for the Eisenstein lift. The resulting cubic order has a real place. The ideal correction of Section~\ref{bounded49} now applies, excluding primes of $ijm$ as well. For the elliptic step use a new such prime away from the torsion order, giving valuation one of $432F^3 C$, and take $K$ divisible by $35$ at five and seven. This gives all the twist conditions of Section~\ref{bounded49}. The projection, cyclic quotient and sign argument is unchanged. For unit modulus the same construction works with the unit ideal. The final nine shifts in the variant are by $d$.
\end{proof}

\subsection{Four moduli and the auxiliary data}\label{inputs51}

Start with the ten parameters of the center $A$ of Section~\ref{marked50} in pairing $\mathcal B$, with weight $a_A$. Add four integers $G,i,j,m$. The modulus $G$ is for the initial secant in recovery. We describe three auxiliary points $Y_G,Y_H,Y_m$ in the original order.

\paragraph{The initial center.}
Set $Y_G=A$, $v_G=a_A$. For $S_{\cal O}(A)=(a,b',c)$ and $U_{\cal O}(A)=(u,v',t)$ put $\alpha_G=(b'v',-au,0)$. Thus $B(A,V_{\cal O}(\alpha_G))=0$.

\paragraph{A line modulo the common divisor.}
Use an independent ordinary $157$-input determinant with $i=j=m=1$, correction one and its own fixed sign. Call its signed determinant $H$. Add its nine shifts to get ordinary data $(a_L,K_L,r_L,h_L,l_L)$ satisfying $\Psi_L=H Q_L$. With two free triples $E_L,R_L$ set
\[
\begin{aligned}
 s_L&=K_L\times a_L^{[2]},&\tau_L&=a_L\cdot E_L,\\
 u_L&=(s_L\odot a_L)\times(h_L E_L+a_L\times R_L),&
 V_L&=V_{\cal O}(a_L).
\end{aligned}
\]
Form $L$ in pairing $\mathcal O$ with pair entries $\tau_L r_L s_{L,\nu}\pm u_{L,\nu}$ and singleton $\tau_L l_L$. Direct expansion gives
\[
 C_7(L)=\tau_L^3 H Q_L,\qquad B(L,V_L)=B(V_L,L)=0.
\]
With a free triple $v_H$ set
\[
 \Theta=B(V_{\cal B}(v_H),V_L)=-(v_H)_3^2(a_L)_3,\qquad
 Y_H=\Theta L-B(V_{\cal B}(v_H),L)V_L,\quad\alpha_H=a_L .
\]
Consequently $q_{S_{\cal B}(Y_H)}(v_H)=0$, $C_7(Y_H)=\Theta^3\tau_L^3 H Q_L$ and both polars with $V_L$ vanish identically. This part uses $175$ integers.

\paragraph{A five-coordinate point.}
On positions $1,2,3,4,5$ use the tangent \eqref{tanmap} with pairs $13,24$ and single position $5$. Its six inputs are the two weights, one skew entry, the two first entries and the singleton of $X$. Complete $Y_m$ by a free opposite pair on $6,7$. Then $C_7(Y_m)=0$ and $S_{{\cal B},3}(Y_m)=0$.

\subsection{Interpolation and assembly}\label{assembly51}

Take the modified determinant of Section~\ref{det51} on $157$ further inputs. Put
\[
        {\cal N}=\{e,m,H,G\},\qquad M=emHG,\quad
        M_N=\prod_{N'\ne N}N',\qquad p_N=\delta M_N .
\]
These are indexed factors, kept separate even when their values agree. Use three free triples $E,R_*,T_*$. Define four tuples $x_N=(b_N,K_N,r_N,h_N,l_N)$ as follows, using independent free $r_N,h_N$ throughout. In the definitions of $n_N,s_N$ use \eqref{weights51} on $x_N$.

\begin{itemize}
\item At $e$ take $b_e,K_e$ free and put $l_e=-2r_e s_{e,3}$.
\item At $m$ take $b_m$ free and, writing $S=S_{\cal B}(Y_m)$, use free $\kappa_m,\rho_m$ to put
\[
 K_m=\kappa_m(-S_2,S_1,0)+\rho_m n_m,\qquad \sigma_m=e\kappa_m n_{m,3}.
\]
\item For $N=G,H$ take free $\lambda_N,\kappa_N,\rho_N$ and a free triple $J_N$. Write $S=S_{\cal B}(Y_N)$ and set
\[
\begin{aligned}
 b_N&=\lambda_N(ijv_{N,1},ijv_{N,2},m v_{N,3}),\qquad
 S'=(m^2 S_1,m^2 S_2,e S_3),\\
 K_N&=\kappa_N(J_N\times S')+\rho_N n_N,\qquad
 \sigma_N=em^2\kappa_N(n_N\cdot J_N).
\end{aligned}
\]
Here $n_N\cdot S'=0$ by the isotropic weight at $Y_N$.
\end{itemize}
For $N=m,H,G$ take $l_N=2r_N\sigma_N(Y_N)_5$. In these three cases $s_N\equiv \sigma_N S_{\cal B}(Y_N)\bmod N$, with literal equality for $G,H$.

For any tuple $x$ write
\[
 \tau=v\cdot E,\qquad u_0=W\times(hE+v\times R_*).
\]
Append the subscript $N$ for evaluation at $x_N$. For $N=m,H,G$ take
$T_N=\tau_N r_N\sigma_N U_{\cal B}(Y_N)-u_{0,N}$. At $e$ take two additional free entries for the first two components of $T_e$ and put $T_{e,3}=\tau_e r_e s_{e,3}-u_{0,e,3}$. Now use nine free shifts $b_*$ and form
\begin{equation}\label{combine51}
 x=[M]x_0+\sum_{N\in{\cal N}}[p_N]x_N+\delta M b_*,
 \qquad T=M T_*+\sum_{N\in{\cal N}}\delta^4 M_N^5 T_N .
\end{equation}
The last tuple shift is ordinary multiplication. With $\tau,u_0,s,v,W$ recomputed at $x$, put
\begin{equation}\label{inner51}
\begin{aligned}
 u&=u_0+\delta T,\qquad \mathcal L=2r\tau(W\cdot T),\qquad t_\nu=\tau r s_\nu,\\
 N_0&=\tau^3 l^3+2\sum_\nu(t_\nu^3+3t_\nu u_\nu^2),\qquad
 \mathcal D=N_0/(\delta g),\\
 Z_{\nu,\pm}&=6\mathcal L(t_\nu\pm u_\nu)\mp\mathcal D v_\nu,\qquad
 Z_5=6\mathcal L\tau l .
\end{aligned}
\end{equation}
The pairs in $Z$ are in order $\mathcal B$. With a free triple $\alpha_*$ and three free integers $k_e,k_G,k_H$ write
\begin{equation}\label{final51}
\begin{aligned}
 \alpha&=eGH\alpha_*+GH k_e(Z_1,Z_3,Z_5)+eH k_G\alpha_G+eG k_H\alpha_H,\\
 V&=V_{\cal O}(\alpha),\qquad R_1=T_V(Z)/(He^3),\qquad
 R_2=T_A(R_1)/G^3 .
\end{aligned}
\end{equation}
All quotients are polynomial operations justified next. There are
$10+4+175+7+157+9+9+(10+7+8+8)+6=410$ inputs before an overall scale.

\subsection{Why the displayed operations are integer polynomials}\label{div51}

First fix residues of $i,j,m$ and the $157$ modified determinant inputs modulo $c_0$ with $\gcd(ijm,c_0)=1$ and $D\equiv0\bmod c_0$. Make the affine substitution by these residues plus $c_0$ times independent integers. Then $\delta$ has integer coefficients. The factors $i,j,m,G,H$ are primitive polynomials, pairwise relatively prime. Indeed the first three are primitive affine polynomials, $G$ is independent and $H$ involves only the ordinary determinant inputs. It takes a unit value by setting $\pi=d_\beta=b_0=1$ and the remaining inputs zero. Also $\delta$ is relatively prime to all five over $\Q$: before the invertible affine change the same specialization makes $D$ a constant unit independently of $i,j,m$. Divisibility by these primitive factors descends from $\Q$ to $\Z$ by Gauss's lemma. Indeed, after clearing a least common denominator of a quotient, reduction modulo any prime dividing that denominator would give a product of two nonzero polynomials equal to zero.

The Gram identity gives
\[
 N_0=\tau^3\Psi(x)+12r\tau\delta\sum s_\nu u_{0,\nu}T_\nu
                  +6r\tau\delta^2 q_s(T).
\]
Here $\Psi(x)$ is $M^{12}\delta Q_0$ plus an integral polynomial multiple of $\delta$ by \eqref{combine51}. Thus $N_0/\delta$ is an integer polynomial even without a primitivity assertion about $\delta$.

Modulo $N$ the tuple $x$ equals $[p_N]x_N$ and $u\equiv p_N^5(u_{0,N}+T_N)$. At $N=m,H,G$ this implies
\begin{equation}\label{mod51}
 (t,u,\tau l)\equiv p_N^5\tau_N r_N\sigma_N
          (S_{\cal B}(Y_N),U_{\cal B}(Y_N),2(Y_N)_5)\pmod N .
\end{equation}
Thus $N_0=0\bmod N$ by the cube sum. At $e$, the first two $t_\nu$ vanish, $u_3=t_3$ and $\tau l=-2t_3$ modulo $e$, so $N_0=0\bmod e$ too. The primitive polynomials $e,m,H,G$ are pairwise coprime and are coprime to $\delta$ over $\Q$. The same cancellation therefore gives
\[
 emHG\mid N_0/\delta,\qquad jHG\mid\mathcal D
 \qquad\text{in the integer polynomial ring},
\]
since $e=ij^2$, $g=ijm$ and $emHG/g=jHG$. Also $2\sum t_\nu u_\nu v_\nu=\delta g\mathcal L$ and $\sum t_\nu v_\nu^2=0$. Expansion in \eqref{inner51} gives $C_7(Z)=0$.

Modulo $H$ the vector $Z$ is a scalar multiple of $Y_H$ by \eqref{mod51}, and $V$ is a multiple of $V_L$. This gives $H\mid T_V(Z)$. Modulo $e$, the first two sums of $Z$ vanish and $Z_5=-(Z_6+Z_7)$. Since $u_3\equiv t_3\bmod e$ and $v_3=ijb_3$, both terms of
\[
 Z_7=6\mathcal L(t_3-u_3)+\mathcal Dv_3
\]
are divisible by $e$, including its repeated factor. Now $V\equiv GH k_e Z\bmod e$. The calculation of Section~\ref{dropwhy}, with $V$ and $Z$ interchanged, gives $e^3\mid T_V(Z)$. It applies to the whole product $e$: the scalar $GHk_e$ is prime to $e$ so both cancellations modulo $e$ are valid even with the repeated factor. This proves integrality of $R_1$.

Modulo $G$ we have $Z$ proportional to $A$ and $V$ proportional to $V_{\cal O}(\alpha_G)$. Since $B(A,V)=0\bmod G$, $R_1$ is proportional to $A$ at $G=0$, working in the fraction field of the other inputs. The scalar is nonzero generically. In fact $B(V_{\cal O}(\alpha_G),A)=ab'(au^2+b'v'^2)$ is generically nonzero by dominance of the center chart. In \eqref{mod51} the scalar is generically nonzero, and so is $\mathcal L$, since $\delta W\cdot T=W\cdot u$ and the latter at $G=0$ is a nonzero rational multiple of $B(A,V_{\cal B}(a_A))$ by \eqref{mod51}. This last polar is $9 B(X,V_{\cal B}(a_A))^3$ for the center chart. Section~\ref{dropwhy} gives the final division. Cancelling in the polynomial ring proves $C_7(R_2)=0$ identically. In particular zeros among numerical denominators do not require exceptional maps.

\subsection{Preparing the point and bounding the small parts}\label{prepare51}

Let $P_0$ be a primitive target with at least three nonzero entries. Reorder so that the first two pair sums have opposite signs. Also require all three sums nonzero and at least one of the first two differences nonzero. With all entries nonzero, when each sign occurs at least twice, pair within each sign, leaving one singleton. At least one sign has two distinct values since the ratio of the two multiplicities, summing to seven, cannot be a rational cube. With all entries nonzero but only one entry of a sign, pair it with a smaller entry in absolute value. For support three or four pair three nonzero entries of mixed signs with zeros. For support five pair two opposite-sign entries with zeros and use two entries of the same sign among the remaining three. For support six pair a minority-sign entry with the zero, then choose two same-sign pairs, at least one of the majority sign. In all cases a nonzero entry remains beyond position four. We choose the initial center $A$ so that, writing
\[
 D_0=B(A,P_0),\quad P=T_A(P_0),\quad
 S_{\cal O}(P)=(a,b',c),\quad U_{\cal O}(P)=(u,v',t_0),\quad z=P_7,
\]
we have $D_0\ne0$ and
\[
 k=au^2+b'v'^2+ct_0^2=-(a^3+b'^3+c^3+4z^3)/3,\quad
 d_0=c+2z,\quad K_0=k-ct_0^2,\quad K_1=k-cd_0^2 .
\]
We require $ab'<0$, $k/c<0$, and nonvanishing over $\Q$ of
\[
 ab'ckzuv't_0 K_0K_1(t_0-d_0)(a+b')(a-b')
          \big(K_1-ab'(a+b')\big).
\]
These are genuine open conditions. For example the sums and the singleton are independent over the algebraic closure and the differences then vary on a quadric.

Call primes at most $200$ small. We require the following additional conditions.
\begin{enumerate}
\item At small primes there are bounded valuations of $D_0,ab'cK_0$ and a primitive local isotropic weight for $\mathcal B$ at $P$ with $B(P,V_{\cal B})$ of bounded valuation.
\item Write $D_0=f_0G$, $f_0>0$ the small part. At each prime of $G$ the values
\[
 B(P_0,A),\quad B(A,V_{\cal B}(a_A)),\quad
 ab'cK_0(d_0-t_0)
\]
are units.
\item At every other large prime, at most one of $a,b',c,k$ vanishes and $u,v'$ do not both vanish modulo the prime.
\end{enumerate}

\paragraph{Real and small-prime choices.}
For the real choice first vary the desired image near $V_{\cal O}(x,y,w)$ with all three weights nonzero and $B(V_{\cal O}(x,y,w),P_0)\ne0$. Its inverse center direction is obtained by the involution with center $P_0$. At this limit the first two sums of the inverse center are nonzero multiples of the two corresponding sums of $P_0$ by the same scalar. Hence they have opposite signs. Locally on the cubic we may prescribe the second and third sums and the singleton as small quantities with the differences held fixed: the derivative in the first sum is nonzero. The first-order relation on sums is $x^2 a+y^2 b'+w^2 c=0$. Choose $b'<0,c>0$ to first order with $a>0$, then choose the singleton with large enough positive first-order coefficient to make $k<0$. A generic small perturbation avoids the exceptional divisors of the involution. The inverse center has an indefinite nonsingular form for $\mathcal B$ and admits a real isotropic weight with nonzero polar by Lemma~\ref{tangent}. Thus it occurs in the real chart up to scale.

At each small prime use the proof of Theorem~\ref{oneJ} with pairing $\mathcal B$. It gives a center from this chart with $D_0\ne0$ and a primitive local isotropic weight with nonzero polar on the image. We give explicit, deliberately generous bounds, so that even the range of labels needs no new finite search. Set
\[
 h_p=\begin{cases}80&p=2,3,\\1&p\ge5,\end{cases}
 \quad n_p=1+12\operatorname{ord}_p(3)+120h_p+\operatorname{ord}_p(120!),
 \qquad B_*=\prod_{p\le200}p^{n_p}.
\]
We can perturb the ten center parameters by multiples of $p^{h_p}$ while preserving the required local properties. At $p\ge5$ the two polar values and a derivative of the quadratic are units. At two and three, in the notation of \eqref{tiny} we have $a\le7$, $d\le4$ and the unscaled image polar has valuation at most $7$. For the actual chart center this bounds the valuation of $D_0$ by $18$ and that of the image polar by $35$, since scaling the center by $p^a$ scales the image by $p^{2a}$. Some quadratic derivative has valuation at most $36$ since the polar is the inner product of the row with the differences. Thus the one-coordinate Hensel step of Section~\ref{fixedlocal} works at precision $80$ and preserves these valuations.

We claim that, as a polynomial in the center parameters, $F_0=ab'cK_0$ has a coefficient of valuation at most $12\operatorname{ord}_p(3)$. For this claim alone we can evaluate over the valuation ring of a finite extension. At $p\ne3$ work on the smooth projective Fermat cubic over the algebraic closure of the residue field. At three use instead the following smooth cubic on the hyperplane of sum zero:
\[
 X_7=-\sum_{j=1}^6 X_j,\qquad
 F_3(X)=\bigg(\sum_{j=1}^6 X_j^3-\Big(\sum_{j=1}^6 X_j\Big)^3\bigg)/3=0 .
\]
The division precedes reduction. At three, first work over the ring of integers $\mathcal O$ of a finite unramified extension of $\Q_3$ with the required residue field. Its maximal ideal is $3\mathcal O$. For an integral zero, $(\sum X_i)^3$ vanishes in the residue field, so $\sum X_i\in3\mathcal O$. Replacing the last entry by the negative sum of the others preserves its cube modulo $9\mathcal O$. Thus the reduction lies on $F_3=0$. A singular projective point would have all $X_j^2=X_7^2$, hence up to scale seven signs with sum $\pm3$ over the integers. But on these signs $F_3=\pm1\bmod3$. This proves smoothness. In both cases the variety is geometrically integral and smooth points lift locally to exact zeros. At three lift $F_3$ with sum exactly zero and perform the secant reduction over $\mathcal O$ before any further extension used to lift a weight.

On this variety the secant involution with center $P_0$ is dominant. Indeed $B(P_0,A)$ is not identically zero. At three the squares of the entries of $P_0$ cannot all be equal modulo three by the same sign test. The secant preserves the variety by lifting, and \eqref{inv} holds on reduction. Moreover $T_A(P_0)=-T_{P_0}(A)$. Thus at a generic $A$ the three required sums and $K_0$ on its image are nonzero. In characteristic two $K_0=a^3+b'^3$, nonzero generically. In other characteristics $K_0$ uses only the first four slots and is not a multiple of the cubic, also after eliminating the singleton at three (the term in the third difference squared has nonzero coefficient in $F_3$).

At such a generic $A$ there is a weight for $\mathcal B$ with nonzero polar. For odd characteristic the ternary quadratic is nonsingular and the polar linear form nonzero. In characteristic two, writing $s$ for the three sums at $A$, the isotropic plane has normal $(\sqrt{s_j})$ and the polar has coefficients $(s_j^2)$, generically independent of this normal. All these open conditions therefore hold at some point over a finite field extension. Lift $A$ as above and lift the weight by solving for the square of one nonzero entry, taking a further finite extension if necessary. Realize $X=A$ in the chart by the unit weight entry. The resulting center is $3$ times a unit times $A$. Its image scales quadratically and $F_0$ has degree six in the image. This proves the coefficient claim.

Finally $F_0$ has total degree at most $120$ in the ten parameters. Translating by the given parameters preserves coefficient content, and dilation by $p^{h_p}$ adds at most $120h_p$ to its valuation. Some value on the ordinary integer grid of total index at most $120$ has valuation below $n_p$. Indeed the coefficients in the multivariate binomial basis are integral combinations of these values by finite differences, and the denominators of the basis polynomials divide $120!$. This proves the required simultaneous valuation bounds. Take sufficiently small neighborhoods of the choices.

\paragraph{Avoidance at large primes.}
Here are the details to justify using Lemma~\ref{line}. Work first with $A$ on the whole cubic. The polynomial $D_0$ is prime to $B(P_0,A)$ as in Section~\ref{newavoid}. On $D_0=0$ away from this other polar we have $P$ proportional to $A$. The linear tests in (2) then cost codimension at least two with $D_0$, by integrality of a hyperplane section and the rank of $D_0$. The test $K_0(A)$ involves only the first four entries. Over each such choice the equations for the other three have relatively prime leading forms, a nonzero quadratic and the irreducible diagonal cubic. This gives codimension at least two as well.

For (3), off $D_0 B(P_0,A)=0$ the projective change of center to image is an isomorphism onto its open image by \eqref{inv}. Two distinct sums of $P$, a sum and $k$, or $u,v'$ vanish together in codimension at least two on the cone. For the middle assertion use the projection to the three sums and singleton: off the all-zero sums the difference quadric has dimension two, and when all sums vanish the singleton also vanishes. The same codimension bound holds on the exceptional sets. At $D_0=0$ use the preceding linear tests, including individual differences if needed. At $B(P_0,A)=0$ the image is proportional to $P_0$, where all three sums are nonzero and at least one of the first two differences is nonzero by our initial ordering.

Pull these assertions back by the center chart. On $B(X,V_{\cal B}(a_A))\ne0$ the fiber calculation of Section~\ref{newavoid} works with three weights. The weight equation has nonzero gradient, the skew choice has affine kernel dimension one and translation along the weight is free. This also proves projective dominance in characteristic $p\ge5$. On the complementary locus the polar has just one divisorial component. For weights with nonzero entries the sums fill a plane and, away from zero sums, the equation is one nonzero linear equation in the differences. Zero sums cost two conditions and no weight hyperplane is a component. Generically the singleton is free and the center is a nonzero multiple of the paired weight. There $D_0$ is generically nonzero since the first two sums of $P_0$ are nonzero. At weight three zero the three original sums of $P$ are generically nonzero multiples of the corresponding ones of $P_0$. To retain a given nonzero initial difference put its weight zero and use the other of the first two weights. This excludes every extra common divisor. The polar with $a_A$ is a constant times the cube of the chart polar.

Thus the coprime-pair avoidance applies, using the weighted input degrees of Section~\ref{recipe} (weight three on the specified point coordinates and one on weights and skew entries). At any finitely many large primes needing individual choices require $D_0,a,b',c,k,u,v'$ all nonzero. Each polynomial is nonzero over the residue field by primitivity of $P_0$, dominance and the involution, and the sum of degrees is at most $180$. Use an integral weighted direction in the real open set, a generic translate in the prescribed small-prime cosets and the resultant argument of Section~\ref{newint}. This proves (1)--(3) simultaneously. In particular $f_0\mid B_*$.

\subsection{The rational change of differences with local control}\label{move51}

We seek rational $t,U_1,U_2$ satisfying
\begin{equation}\label{norm51}
 a U_1^2+b'U_2^2=k-ct^2,\qquad
                  (t-d_0)/2\ \text{represented by }aX^2+b'Y^2 .
\end{equation}
Both values must be nonzero. Choose $t\ne t_0$. The new rational point $P'$ keeps $a,b',c,z$ and has differences $U_1,U_2,t$. Write
\[
 P'=P-\frac{h'}{D'}V_{\cal O}(\alpha),\qquad
 D'=\sum S_{{\cal O},\nu}(P)\alpha_\nu^2,\qquad
 h'=\sum S_{{\cal O},\nu}(P)U_{{\cal O},\nu}(P)\alpha_\nu ,
\]
where $\alpha$ is the primitive integral direction of the difference of the two difference triples. The relation follows by subtraction of their two quadratic equations when $D'\ne0$. We impose nonvanishing locally. Write
\begin{equation}\label{arith51}
 \gcd(D',h')=f_1 H,\quad e=D'/(f_1H),\quad w=h'/(f_1H),\qquad
 Y=eP-w V_{\cal O}(\alpha)=eP'.
\end{equation}
Here $f_1>0$ is the small part of the gcd and $H>0$ is its remaining part. Thus
\[
             \gcd(e,w)=1,\qquad T_{V_{\cal O}(\alpha)}(Y)= f_1 H e^3 P.
\]
For odd primes the denominator of $(U_1,U_2,t)$ has precisely the prime part of $|e|$, since $\alpha$ is primitive.

\paragraph{The first finite set.}
Take a finite set $S$ containing infinity, all small primes, primes of $G$, and every prime at which a nonzero factor in the open conditions of Section~\ref{prepare51} is a nonunit. At infinity the first two coefficients have opposite signs.

At small primes and at primes of $G$ choose $P'$ very close to $P$. Indeed the direction $\alpha^0=(b'v',-au,0)$ has $h'=0$ and $D'=ab'K_0$. Normalize it to a primitive local vector. Perturb it to make $h'\alpha_3\ne0$ with $h'/D'$ arbitrarily small, using the displayed reflection to produce $P'$. The valuation of $D'$ after normalization is below $n_p$ at a small prime and zero at a prime of $G$. The second representation in \eqref{norm51} follows by openness of the nonsingular isotropic conic of pairing $\mathcal B$ at $P$. At primes of $G$ use $P\equiv-B(P_0,A)A\bmod G$ and the weight $a_A$ with unit polar. Its quadratic gradient has a unit component, giving a lift. At small primes preserve a primitive weight with polar valuation below $n_p$. We thus have $e$ a unit at all these primes and $f_1\mid B_*$. At primes of $G$ we can and do require $\alpha$ congruent to a unit multiple of $\alpha_G$ and $P'\equiv P$ modulo the full prime power in $G$.

At every other prime in $S$ we require the two right sides to be units, $U_1,U_2,t$ integral, the second representation smooth and
\begin{equation}\label{distance51}
                 k-auU_1-b'v'U_2-ct_0t\ne0\bmod p .
\end{equation}
The last requirement implies that $D'$ is a unit by doubling the expression to get the quadratic value of the difference vector. When $a,b'$ are units, choose $t$ avoiding the at most three forbidden roots, using (3). The first conic has at least $p-1$ affine points and the line excluded by \eqref{distance51} removes at most two since $u,v'$ do not both vanish. The second conic has smooth points as well.

If $p\mid a$, the other three coefficients $b',c,k$ are units. Use \eqref{ell} with these coefficients: take $t=d_0+2b's^2$, $b'U_2^2=k-ct^2$, $sU_2\ne0$. In the square-free case at least $p+1-2\sqrt p-8$ points remain. In the degenerate case use the conic in the proof of Lemma~\ref{alllocal}. If $v'$ is a unit one sign of $U_2$ works in \eqref{distance51}. Otherwise $ct_0^2=k\bmod p$ and it suffices to avoid $t=t_0$, costing at most four further points. The case $p\mid b'$ is symmetric. All choices lift at smooth points.

\paragraph{Choosing $t$ first.}
Apply Lemma~\ref{norm} with $-b'/a$ and the two polynomials $(k-ct^2)/a,(t-d_0)/(2a)$. Its proof gives approximation of the specified parameters at the finite places in $S$: the chosen local norms give a point of the Brauer--Manin set and finitely many open conditions can be retained. The quadratic is irreducible by $k/c<0$. Outside $S$ use the unit case of Lemma~\ref{alllocal}. If $-b'/a$ is a rational square use ordinary weak approximation instead, since every nonzero value is represented. At the selected $t$, the first conic still admits all the requested local choices by smoothness. This includes the near-identity choices, where $K_0\ne0$ ensures smoothness in the first two differences. We will choose a rational point of that conic by weak approximation only after adding the following finite list of primes.

\paragraph{Additional local choices after $t$ is fixed.}
Outside $S$ call a prime split when $-b'/a$ is a square modulo $p$ and inert otherwise. All coefficients used below are units unless otherwise indicated.
\begin{enumerate}
\item At a denominator prime of $t$, work with $U_1/t,U_2/t$. Their conic reduces to the binary form of value $-c$. Choose an affine point off the line
\[
                   au(U_1/t)+b'v'(U_2/t)+ct_0=0\bmod p .
\]
Lift it. The primitive direction then has $h'$ a unit. At an inert prime the denominator exponent is even, by the second norm in \eqref{norm51}.
\item For integral $t$ with $t\equiv t_0\bmod p$ choose $U_1,U_2\equiv-u,-v'$ respectively. Now \eqref{distance51} holds by $2K_0\ne0\bmod p$.
\item If $t$ is integral and $p\mid k-ct^2$, then $k-ct_0t$ is a unit. At an inert prime take an integral solution reducing to $(0,0)$, as forced by the norm valuation. At a split prime factor the binary form into two independent linear forms over $\Z_p$. Give one factor a freely chosen unit value and the other the required quotient. This avoids the line in \eqref{distance51} since its constant term is a unit.
\item If $t$ is integral and $p\mid t-d_0$, the first value is $K_1\bmod p$. In the split case choose a smooth integral solution satisfying \eqref{distance51} as before. In the inert case the valuation of $t-d_0$ is even. We make a further choice for the five-coordinate point.
\end{enumerate}
The three integral cases are disjoint by the exclusions in $S$. In the last inert case, on the smooth conic $aU_1^2+b'U_2^2=K_1$ over $\F_p$, put $y=U_1+U_2$. We require
\[
                     y^2-(a+b')^2\quad\text{a nonzero square}.
\]
The map to $y$ has degree two, branched at $y^2=K_1(a+b')/(ab')$ by completing the square. The two values $\pm(a+b')$ are distinct and avoid the branch locus. Adjoining the displayed square root gives a geometrically connected double cover of the conic with four simple branch points and no ramification at infinity. Its smooth model has genus one \cite[Tag 0C1B]{stacks}. Remove the points over infinity, over the two specified values and on the line excluded by \eqref{distance51}, at most twelve in all. The bound in \cite[Theorem~3.12]{stoll54} suffices. Lift the chosen conic point. The crossing sums for $13,24$ at $P'$ are $(a+b'\pm y)/2$. Both are units and their negative product is a square. The corresponding differences cannot both vanish since $a\ne b'\bmod p$. Thus there are two unit weights with an isotropic relation and unit polar, choosing signs and lifting. The same holds after scaling by a unit.

The first conic has a rational point by \eqref{norm51}. Choose one respecting all these open conditions by weak approximation on the conic. Any new denominator primes of $U_1,U_2$ are split: at an inert prime an integral right side forces integrality. At a new denominator prime the primitive difference direction reduces to a nonzero isotropic vector on the first two slots, with third entry zero. It cannot be orthogonal to $(u,v')$ since $K_0$ is a unit. Hence $h'$ is a unit there too.

\paragraph{Consequences for the moduli.}
Let $j$ contain precisely half the exponents of inert primes of $e$ outside $S$, and set $i=e/j^2$. Let $m$ contain half the exponents of inert numerator primes of $t-d_0$ outside $S$. We take $j,m$ positive with no other prime factors. Then
\[
 S_{\cal B}(Y)=(ea,eb',m^2 c'),\quad
 c'=e(d_0-t)/(2m^2)\in\Z .
\]
The four factors $e,m,H,G$ are pairwise coprime and supported outside the small primes. Indeed all denominator primes have $h'$ a unit, and the primes of $m$ have $D'$ a unit. At a prime of $H$ we are outside $S$ and the four additional cases. Here $t$ is integral, $t-t_0,t-d_0,k-ct^2$ are units and $\alpha_3$ is a unit. The last assertion follows since the differences are integral and the third difference changes by a unit.

\subsection{One primitive weight and its row}\label{weightchoice51}

Consider the conic
\[
                         a b_1^2+b'b_2^2+i c'b_3^2=0.
\]
It is nonsingular and has rational points. Indeed \eqref{norm51} gives an isotropic weight for $S_{\cal B}(Y)$, and \eqref{weights51} changes the form by the factor $em^2$. We choose a primitive integral representative $b$ by weak approximation. With $v,W$ of \eqref{weights51} at $(a_1,a_2,a_3)=(a,b',c')$, write $U=U_{\cal B}(Y)$ and $d=W\cdot U$. We require
\[
 v\ \text{primitive},\qquad R=\gcd(W)>0,\quad R\mid B_*,\quad
                  d\ne0,\quad \gcd(d,M)=1.
\]
All local choices below are projective, so passage to a primitive integral representative preserves them.

At small primes take the weight from Section~\ref{move51}. The change of variables and the scale $e$ are by units there. Thus $d$ has valuation below $n_p$. At primes of $G$ lift the specified weight congruent up to a unit to $a_A$ modulo the full prime power, using the unit polar. At primes of $H$ the coefficients are units, and $U_1,U_2$ of \eqref{norm51} do not both vanish. On the smooth conic avoid $b_3=0$ and the line $d=0$ modulo the prime. Both line exclusions together cost at most four points. In particular $v_3$ is a unit there.

At a prime of $i$ the first two coefficients are split units. Use a nonzero vector on one of their two isotropic lines, with $b_3=0$ initially. The first two entries of $U$ are not both zero modulo this prime, by the denominator choices. Thus one line gives $d$ a unit. At a prime of $j$, $c'$ is a unit and $U_3\equiv m^2 c'\bmod p$ since $Y_7=e z$. Take $b_3=1$ and represent the nonzero value $-ic'$ by the first two slots, giving $d$ a unit. At a prime of $m$, $c'$ is again a unit. Choose a conic point off $b_3=0$ and $d=0$ as at $H$, using $K_1$ a unit. All these choices are smooth and give $v$ primitive locally.

Elsewhere only primes of $ab'c'$ need attention. At such primes in $S$ use the smooth second representation in Section~\ref{move51}. Outside $S$ these are split numerator primes of $t-d_0$ with $a,b'$ units. The binary split zero again gives $W$ primitive locally. This proves the assertions and also primitivity of $n$, since at primes of $i$ one of $b_1,b_2$ is a unit. We can therefore realize $(a,b',c')=K\times n$ over $\Z$.

\subsection{Recovering every input and removing the bounded scale}\label{recover51}

\begin{proof}[Completion of the proof of Theorem~\ref{seven51}]
First produce the required $H$ and its line. Work modulo $H$ with $a_L=\alpha$ and $s_L=S_{\cal O}(P)$. They satisfy $q_{s_L}(a_L)=0$ and $(s_L\odot a_L)\cdot U_{\cal O}(P)=0$ by \eqref{arith51}. The weight and the row are primitive modulo $H$, since the coefficients and $\alpha_3$ are units there. Take $K_L$ giving $s_L$ by the cross product, $r_L=1$, $l_L=2z$, and choose $E_L$ dual to $a_L$. Choose $J$ with $(s_L\odot a_L)\times J=U_{\cal O}(P)$, then $h_L=a_L\cdot J$ and $R_L=(J-h_LE_L)\times E_L$. Thus $L\equiv2P\bmod H$ and $\Psi_L\equiv0\bmod H$. These linear choices over a residue ring use the vector triple product with a dual vector. Since $2z$ is a unit there, the variant of Lemma~\ref{scalar51} supplies precisely $H$ with the needed data. Choose $v_H=v$. As $\Theta$ is a unit modulo $H$, the relation $B(V_{\cal B}(v),Y)=0$ gives
\[
             Y_H\equiv (2\Theta/e)Y\bmod H .
\]
At $G$ we already have $Y$ and $v$ unit multiples of $Y_G,v_G$ respectively. At $m$ the first five coordinates of $Y$ have zero cube sum modulo $m$, since the other two are opposite. Use the two lifted crossing weights in Section~\ref{move51}, combined modulo $m$, and take the first five target entries as the tangent input modulo $m$. A skew entry realizing their two pair sums exists since the weights are units. The result equals a unit multiple of the five entries by \eqref{tanmap}. Use the free opposite pair to attain that same multiple of $Y$ modulo $m$. All requirements at modulus one are vacuous.

Now choose $v\cdot E=1$, $W\cdot T=R$ and put
\[
 J=(U-(d/R)T)\times T,\quad h=v\cdot J,\quad
 R_*=(J-hE)\times E,\qquad r=R,\quad l=2R Y_5 .
\]
Then $u_0=RU-dT$, and taking $\delta=d$ gives $u=RU$, $N_0=0$ by the target cubic. In particular $d\mid\Psi(x)$. Apply Lemma~\ref{scalar51} at $M$ to get $x_0$ and $\delta$. Its correction $c_0$ is prime to $g$.

We detail the interpolation because it must recover integral values, including their scale. At each $N$ in \eqref{combine51} the desired local tuple is $x_N=[p_N]^{-1}x\bmod |N|$. Both $p_N$ and $r_N$ are units. At $e$ the required last component holds since $Y_7=e z$ and $Y_5+Y_6=ec$. The desired third difference also equals the third sum modulo $e$. At $H,G$ the formula for $b_N$ realizes the required triple by adjusting $\lambda_N$. Take $J_N$ dual to $n_N$, which is primitive modulo $N$. Since $s_N=p_N^{-3}S_{\cal B}(Y)$, the relation to $Y_N$ determines a unit $\sigma_N$, and hence $\kappa_N$. The prescribed $K_N$ is recovered by $\rho_N$ since the kernel of crossing with $n_N$ consists of its multiples. The last component follows from the same scalar. At $m$, $n_{m,3}$ is a unit, so the first two components of $K_m\times n_m$ prescribe the third one and $\rho_m$ again gives any required lift. The same reasoning recovers $l_m$. At $m$ the scalar can be chosen using the known unit relating $Y_m$ to $Y$.

These congruences give exactly the required $T$ modulo each factor because $u=RU$ and $u_0$ scales with weight five. At $e$ the first two entries of $T_e$ can be set freely. Thus $T_*$ completes $T$. The remaining differences for $x$ are divisible by $M$ and also by $d$, by Lemma~\ref{scalar51}. Hence $b_*$ recovers $x$ exactly. We have
\[
          \mathcal L=2R^2,\qquad \mathcal D=0,\qquad Z=24R^3Y.
\]
Modulo $H,G$ the vector $\alpha$ is a unit multiple of $\alpha_H,\alpha_G$ respectively. Modulo $e$, $(Z_1,Z_3,Z_5)\equiv-24R^3w\alpha$ with a unit multiplier. The three free scalars of \eqref{final51} and the triple $\alpha_*$ thus realize the exact $\alpha$ of \eqref{arith51}. Equations \eqref{inv} and \eqref{arith51} give
\begin{equation}\label{multiple51}
          R_1=(24R^3)^2 f_1 P,\qquad
          R_2=(24R^3)^4 f_1^2 f_0^3 P_0.
\end{equation}

For explicit finite labels allow both signs at each determinant, $c_0\mid144 B_*^{12}$ positive, and the first residues in Section~\ref{div51}. For uniform indexing one may fix all $410$ residues modulo $c_0$ there. In the resulting $410$ variables take the fixed divisor $L_* =24^4 B_*^{17}$ or any positive divisor thereof. Retain all residues modulo the chosen divisor on which the seven entries of $R_2$ vanish modulo that divisor. Apply the fixed substitution and division of \eqref{final}, then a permutation and one free integer multiplier. Formula \eqref{multiple51} proves recovery by using the actual multiplier as divisor. All homogeneous identities hold at zero inputs as well. Include also the zero map and the maps placing one free opposite pair in arbitrary positions, ignoring any unused inputs. This handles the remaining supports.
\end{proof}

\subsection{Evaluation at zero factors and a reproducible example}\label{evaluate51}
Here are details of the implementation. Evaluating the formulas need not expand the full polynomials. The first quotient uses the formal difference of $\Psi$ at $[M]x_0$ with step $\delta$, together with $M^{12}Q_0$. For the remaining quotients hold $x_0,\delta,Q_0$ fixed after the determinant, and replace $G,i,j,m$ by $G+t,i+t,j+t,m+t$. Denote the shifted expressions by the same letters in this paragraph. Compute modulo the monic polynomial
\[
                          tG^3 e^3 g
\]
of degree sixteen. All divisions by $g,e^3,G^3$ are monic long divisions, which use only ring operations. Each such division discards its factor from the precision modulus. This works even for coinciding factors.

For the factor $H$, keep the ordinary determinant data fixed and store pairs $(x,y)$ representing $x+Hy$, with multiplication $(x,y)(z,w)=(xz,xw+yz+Hyw)$. Use $(0,1)$ for the occurrences of $H$ in the interpolation and the final weight, leaving $Q_L$ and all line data in the first component. On setting the interpolation occurrence to zero the first component of $\mathcal D$ is $H$ times
\[
        8\delta^{14}i^{14}j^{29}m^{14}G^{15}
        (\tau_H r_H \sigma_H\Theta\tau_L)^3 Q_L
\]
by \eqref{mod51} with $p_H=\delta emG$ and the identity for $C_7(Y_H)$. Move this contribution to the second component before forming $Z$. The first component of $Z$ is now proportional to $Y_H$. Both polars with $V_L$ vanish, so the second component of the first secant gives its quotient by $H$.

For precision, shifting while freezing the first determinant data replaces $\Psi(x)$ in the numerator calculation by
\[
             \Psi(x)+ M^{12}(\delta Q_0-\Psi(x_0)).
\]
This changes no reduction used at a marked factor. The calculation for $g$ holds also with the formal interpolation variable in place of $H$ before the pair reduction. The cubic error $C_7(Z)$ is a multiple of $M^{12}$ by the expansion in Section~\ref{div51}. This suffices in the argument for $Z_7$ and for the first cubic drop, which only uses the cubic identity through order two. The next error is still a multiple of $G^{12}$, since $C_7(T_V(Z))=B(V,Z)^3 C_7(Z)$ and $He^3$ is prime to $G$ polynomially. All generic nonvanishing tests in Section~\ref{div51} hold with the data frozen as formal variables. Hence the indicated exact divisions are valid before specializing. After the last one the precision is $t$, so we read the constant coefficient. This algorithm uses integer polynomial operations and agrees with the formulas where the numerical denominators are nonzero. It therefore agrees identically.

\paragraph{Replay.}
Number the $410$ entries from one as in the accompanying file \texttt{full7.py}. Use signs $+1$, $c_0=1$ and the identity permutation. Start with zeros. In positions $1$ through $10$ put
\[
                   (-1,-1,1,1,-1,-1,-1,1,0,-1).
\]
In positions $11,12,13,14,21,61,166,203,243,348$ put ones. In positions $354$ through $371$ put
\[
                  (1,0,0,-1,0,-1,1,1,1,-1,1,0,0,0,1,1,0,0).
\]
Put $-1$ in positions $405,406,407$. Call the resulting raw tuple $a$. Then $\delta=H=e=m=G=1$ and $Z=(-48,0,0,48,0,-24,24)$. Choose $L=24^4=331776$, $b$ the least nonnegative residues of $a$ modulo $L$ and the free inputs $(a-b)/L$, followed by multiplier $1$. The output is
\[
               (-9196,11642,-1682,-10724,-3757,7885,852).
\]
The accompanying program also accepts $L=1$ for exploring the undivided output. The tests check forward arithmetic. They do not certify the global recovery proof or give a fast general inverse.

\paragraph{An example beyond all pairings.}
Keep the preceding ones but change the three specified blocks in order to
\[
 \begin{gathered}
 (-2,2,3,-1,1,-1,-1,-3,-3,3),\\
 (-2,3,3,-1,0,0,-1,1,0,3,3,-2,1,2,1,0,-2,3),\qquad (2,-3,-1).
 \end{gathered}
\]
With $L=2^3\,3^{25}\,29^2$ the result is
\[
                  (-6823,-901097,598227,-947427,-365542,1143630,-428888).
\]
The local test of Proposition~\ref{curve50} rules out all $105$ pairings of this primitive vector. Take the primes
\[
 5,7,11,13,17,19,31,41,59,97,131,173,269,293,347,757,9343,10639.
\]
The numbers of newly excluded pairings in this order are
\[
                28,25,10,7,2,7,2,3,4,4,1,2,4,1,1,1,2,1.
\]
Thus the new formulas do reach points outside Section~\ref{bounded49}, even with $e=m=G=H=1$. The proof of coverage uses unrestricted values of these factors.

\paragraph{An exhaustive inverse.}
The file \texttt{inverse51.py} handles zero and one opposite pair separately. For other inputs first remove the positive content of the target. Enumerate raw tuples of length $410$ by increasing sum of absolute values. Skip $D=0$ since the recovery proof uses $\delta\ne0$. For each tuple try both signs of each determinant and all $c_0$ dividing both $D$ and $144B_*^{12}$ with $\gcd(c_0,g)=1$. Use $L=\gcd(R_2)$ for a nonzero result. If $L\mid24^4B_*^{17}$ and $R_2/L$ agrees with the primitive target up to sign and permutation, recover residues and free inputs by ordinary Euclidean division by $c_0 L$. Reinsert the scale and replay. Only the fixed primes at most $200$ need be tested for these divisors. Equation~\eqref{multiple51} proves termination. The optional short starting list in the program includes the two displayed examples. Replaying them does not measure the cost of finding general witnesses.

\paragraph{How to check the recovered label.}
For the nontrivial family, let $b$ be the first residue vector modulo $c_0$ and $b'$ the second one modulo a chosen positive divisor $L$ of $L_*$. In this notation the $410$ raw entries have the single expression
\[
 b+c_0(b'+Lw),\qquad w\in\Z^{410}.
\]
First check the sign choices, the fixed bounds on $c_0,L$ and the residue conditions in Sections~\ref{div51} and~\ref{recover51}. The second test is on the polynomial tuple after the first substitution. The free entries are the coordinates of $w$ and a scalar $g_*$, giving $411$ integers in all. Evaluate $R_2$ at the raw entries, divide by the fixed $L$, apply the label's permutation and multiply by $g_*$. This separates checks on a finite label from the unrestricted evaluation of the map. For the zero and opposite-pair families the unused inputs are ignored.

\clearpage
\section{Five cubes}\label{fivecover}
Write $C=C_5$. We use the secant $T_A(X)=B(A,X)X-B(X,A)A$ of
\eqref{sec}, where $B(A,X)=\sum A_i^2X_i$. If $C(A)=0$, then
\begin{equation}\label{fiveinv}
 C(T_A X)=B(A,X)^3 C(X),\qquad T_A(T_A X)=B(A,X)^3X .
\end{equation}
These follow by expansion. Scaling either argument scales the output by
the square of the scale factor. The order of the five coordinates below is fixed.

\begin{thm}[Five cubes]\label{fiveexact}
There is one explicitly given $F\in\Z[t_1,\ldots,t_9]^5$ with $C(F)=0$
such that for every primitive integral zero $P$ there are $\mathbf t\in\Z^9$
and $d\in\Z\setminus\{0\}$ with $F(\mathbf t)=dP$.

There are also finitely many tuples $\Phi_\lambda$ of integer polynomials
in unrestricted integer parameters with
\begin{equation}\label{fiveunion}
 C(\Phi_\lambda)=0\quad\text{identically},\qquad
 \cX_5(\Z)=\bigcup_{\lambda\in\Lambda_5}
                 \Phi_\lambda(\Z^{r_\lambda}).
\end{equation}
One can require every map in this union to have Zariski dense image on the cone.
\end{thm}

\noindent The second assertion uses \eqref{div} from \cite[Theorem~6.1]{gre}.
This gives an affirmative answer to \cite[Problem~1, equation~(12)]{survey}
using that theorem. The nine inputs in the first assertion concern directions.
We give a composition rule for the second assertion without enumerating
the divisibility tuples or bounding $|\Lambda_5|$ or the $r_\lambda$ numerically.

\paragraph{Plan of the proof.}
We give $F$ first. To prove coverage, move an arbitrary target to an open
set by one of 97 secants. Two further secants suffice to arrange a norm
condition for a fixed pairing. The first prepares one pair sum while
retaining enough freedom for the second. The second preserves that sum up
to scale and treats the other pair. A ray class argument controls prime
divisors introduced by each move. In the forward formula the norm expression
comes first and the three secants occur in reverse order. The last step
recovers the original integer scale using four simultaneous divisibilities.

\subsection{An integer formula for directions}\label{fiveforward}
Take the nine inputs in the order
\[
  \mathbf t=(t,H,R,B,G,T,U,a_2,a_1).
\]
Use a formal symbol $J$ with $J^2=-R$. In particular products of pairs
are $(a,b)(c,f)=(ac-Rbf,af+bc)$. Define
\begin{align*}
 d_0&=-(R^3+H^6), & m_0&=T^2+R U^2, & L&=24RG,\\
 k&=B^2+RG^2, & a_0&=-12RGk, & f_0&=16m_0-3d_0+12Bk .
\end{align*}
Put $P_0=a_0+J f_0$ and $P_1=B+JG$. Compute
\begin{align*}
 n&=P_0^3+d_0(L^3/4)P_1^3+d_0^2(L^3/16)-3d_0(L^2/4)P_0P_1,\\
 Y_0+JX_0&=-3n(T-JU),\qquad e_0=4m_0^2L^3,\\
 Z_0&=-3m_0L\bigl(a_0^2+R f_0^2+B d_0(L^2/2)\bigr).
\end{align*}
Here $L^3/4=3456(RG)^3$, $L^3/16=864(RG)^3$, $L^2/4=144(RG)^2$ and
$L^2/2=288(RG)^2$. Set
\begin{equation}\label{fiveN}
 N=\bigl(H(Re_0+X_0),\,H(Re_0-X_0),\,H^3e_0+Y_0,\,H^3e_0-Y_0,\,2H Z_0\bigr).
\end{equation}
For the last secant let
\begin{equation}\label{fiveA}
 A(t)=
 \begin{pmatrix}
 -1&17&-75&96&-93&36&-4\\
 9&-29&53&-106&110&-48&8\\
 -6&31&-47&44&21&-20&4\\
 -8&19&-18&47&-52&12&0\\
 0&10&-27&45&-82&44&-8
 \end{pmatrix}
 (1,t,t^2,t^3,t^4,t^5,t^6)^{\mathsf t}.
\end{equation}
The formula is
\begin{equation}\label{fiveF}
\begin{aligned}
 W&=(N_1,N_3,N_2,N_4,N_5),\\
 H_2&=(H,a_2,-H,0,-a_2),\qquad H_1=(H,-H,a_1,-a_1,0),\\
 F(\mathbf t)&=T_{A(t)}\bigl(T_{H_1}(T_{H_2}(W))\bigr).
\end{aligned}
\end{equation}
Every input is allowed. The bounds $0\le t\le96$ and the nonvanishing
conditions used below apply only when recovering parameters.

\subsection{Reaching the open set}\label{fiveprep}
\begin{lem}\label{fiveopen}
For any nonzero rational zero $P$, some $t\in\{0,\ldots,96\}$ has
$B(A(t),P)\ne0$ and the following property. Write a primitive representative
of $T_{A(t)}P$ as $(x,y,w,l,z)$ and put
\[
 u=x+y,\quad v=w+l,\quad p=x-y,\quad q=w-l,\quad s=u+v,\quad K=up^2+vq^2 .
\]
Then $uvsK(y+w)\ne0$.
\end{lem}
\begin{proof}
Write $A=A(t)$ and $Y=T_A P$. Cubing the five rows of \eqref{fiveA}
and adding gives $C(A)=0$. For clarity, if the entries of the matrix are
$c_{ih}$ with $0\le h\le6$, the 19 checks are
$\sum_i\sum_{h+j+k=m}c_{ih}c_{ij}c_{ik}=0$ for $0\le m\le18$.
Here are small rank certificates. Use the coefficient columns of
$A_1^2,\ldots,A_5^2,A_1L(A),\ldots,A_5L(A)$ in ascending powers of $t$.
The column numbers start at one.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}\toprule
$L(X)$ & Column omitted & Powers retained & Determinant modulo $101$\\\midrule
$X_1+X_2$ & 7 & $0,\ldots,8$ & 66\\
$X_3+X_4$ & 9 & $0,\ldots,8$ & 27\\
$X_2+X_3$ & 8 & $0,\ldots,8$ & 58\\
$X_1+X_2+X_3+X_4$ & none & $0,\ldots,9$ & 42\\\bottomrule
\end{tabular}
\end{center}
In particular the $A_i^2$ are independent and so are the $A_i$. Thus
$B(A,P)$ is a nonzero polynomial. In each of the first three rows the only
relation up to scale is $A_i^2-A_j^2=(A_i-A_j)L(A)$. If $L(Y)$ vanished
identically, $(L(P)P_i,-P_i^2)_{i=1}^5$, written in the two column blocks,
would give a relation. When $L(P)=0$ this forces $P=0$. Otherwise $P$ would
be proportional to the difference of the two coordinate vectors, which
itself gives $L(P)=0$. The last row has no relation.

Write temporarily $u=Y_1+Y_2$, $v=Y_3+Y_4$, $z=Y_5$. We claim that
$u^3+v^3+4z^3$ does not vanish identically. Otherwise the triple
$[u:v:z]$ is constant. To see this, remove the common factor and write
the remaining polynomials as $f,g,h$. They are pairwise coprime. If any
is zero or any two are proportional, constancy follows at once. In the
other case differentiation of $f^3+g^3+4h^3=0$ gives
$h^2\mid f'g-fg'$ and the two cyclic divisibilities. All three right
sides are nonzero, and adding the degree inequalities gives
$2m\le2m-3$ for $m=\deg f+\deg g+\deg h$.

Constancy gives two independent linear relations in $u,v,z$. Some nonzero
combination $L_*$ of the corresponding forms on five coordinates also
kills $P$. Then $L_*(Y)=0$ implies $B(P,A)L_*(A)=0$ identically,
contradicting independence of the $A_i$. This proves the claim.
The product of the six polynomials to be avoided has degree at most
$12+4\cdot12+36=96$. It cannot vanish at all 97 choices. Finally
$u^3+v^3+4z^3=-3K$ on the cone. The conditions survive rescaling.
\end{proof}

\subsection{A norm condition for a prescribed pair of sums}\label{fivechart}
For a point in paired order let the sums be $U',V'$ and the last entry $Z'$.
Assume
\begin{equation}\label{fivegood}
 U'V'(U'+V')\bigl((U')^3+(V')^3+4(Z')^3\bigr)\ne0 .
\end{equation}
Scaling by $2/V'$ gives $(r+x,r-x,1+y,1-y,2z)$, where $r=U'/V'$,
$z=Z'/V'$. In this subsection $x,y,z$ are normalized coordinates.
With $c=-4/3$ and $d=-(r^3+1)/4$, the equation becomes
\begin{equation}\label{fiveconic}
 y^2+rx^2=c(z^3-d).
\end{equation}
Use the finite separable algebras $L_r=\Q[j]$, $j^2=-r$, and
$K_r=\Q[\theta]$, $\theta^3=d$, defined by these monic relations, including
when they split. A bar negates $j$ and fixes $\theta$. The norm to $L_r$
on their tensor product is
\[
 \Nm_\theta(A+B\theta+D\theta^2)=A^3+dB^3+d^2D^3-3dABD.
\]

\begin{lem}\label{fivechartlem}
The tuple \eqref{fiveN} satisfies $C(N)=0$ identically. A sufficient
condition to attain a nonzero multiple of the prescribed normalized point
is that
\begin{equation}\label{fivenorm}
 \beta=c(z-\theta)=w_0\bar w_0,\qquad w_0\in K_r\otimes_\Q L_r .
\end{equation}
When this holds, the integer $H$ can be any nonzero multiple of a suitable
positive integer.
\end{lem}
\begin{proof}
First take five rational parameters $r,b,g,t',h$. Write
\begin{equation}\label{fiverat}
\begin{aligned}
 \lambda&=t'+jh,\qquad m=(t')^2+rh^2,\qquad a=-(b^2+rg^2)/2,\\
 f&=(-cm-d-2ab)/(2rg),\qquad w=(a+jf)+(b+jg)\theta+\theta^2,\\
 z&=(a^2+2bd+rf^2)/(cm),\qquad y+jx=\Nm_\theta(w)(t'-jh)/(cm^2).
\end{aligned}
\end{equation}
Work on the open set where $rgm\ne0$ and $r\ne-1$.
The coefficients of $\theta^2,\theta,1$ give $w\bar w=cm(z-\theta)$.
Taking $\Nm_\theta$ proves \eqref{fiveconic}, and $w/\lambda$ gives
\eqref{fivenorm}.

Conversely, suppose \eqref{fivenorm} holds. Since $z^3\ne d$, $w_0$ is a unit.
Multiply it by $(1+jS)/(1-jS)$ with $S=S_0+S_1\theta+S_2\theta^2$.
We can choose rational $S_i$ so that the resulting
$W=W_0+W_1\theta+W_2\theta^2$ satisfies
\[
 W_2\bar W_2\ne0,\qquad W_1\bar W_2-\bar W_1 W_2\ne0 .
\]
Indeed, over an algebraic closure, on one $j$ component the three values
$v_i$ at the distinct roots $\theta_i$ vary independently on a dense open set.
Evaluation of $S$ is an invertible linear change and each multiplier is a
nonconstant fractional linear function. On the other component the values
are $c(z-\theta_i)/v_i$. The interpolation rows for $W_1,W_2$ are
$(1/(3\theta_i))_i$ and $(1/(3\theta_i^2))_i$. Their entries and every
two-column minor are nonzero. Thus neither factor of $W_2\bar W_2$
vanishes identically, and the coefficient of $v_i/v_k$ in the difference
above is nonzero for $i\ne k$. These open conditions and the denominator
conditions admit a rational triple since $\Q$ is infinite.

Take $w=W/W_2$ and $m=1/(W_2\bar W_2)$. The coefficient of $\theta$ is
$b+jg$ with $g\ne0$. The identity $w\bar w=cm(z-\theta)$ forces the
formulas for $a,f,z$. To obtain the prescribed $y+jx$ take
\[
 \lambda=\Nm_\theta(w)/(cm(y+jx)).
\]
Its norm is $m$ by \eqref{fiveconic}, so its components supply $t',h$.

Finally set
\[
 r=R/H^2,\quad b=B/H^2,\quad g=G/H,\quad
 t'=T/H^3,\quad h=U/H^2,\quad j=J/H,\quad \theta=\Theta/H^2 .
\]
Then $\Theta^3=d_0/4$, $a=a_0/(LH^4)$, $f=f_0/(LH^3)$, and $n$ in
Section~\ref{fiveforward} is the norm of $P_0+LP_1\Theta+L\Theta^2$.
The tuple \eqref{fiveN} is exactly $H^3e_0$ times the normalized point.
A common multiple of the rational denominators suffices for $H$. The
identity on this open set is a polynomial identity, hence holds everywhere.
\end{proof}

\subsection{The local tests}\label{fivelocal}
At a rational prime $\ell$ interchange the two pairs if necessary to make
$v_\ell(r)\ge0$. This replaces $(r,z)$ by $(1/r,z/r)$. The new generators
are identified with $j/r,\theta/r$ in the old algebras. Since $r=j\bar j$,
condition \eqref{fivenorm} is unchanged.

\begin{lem}\label{fivetest}
Under \eqref{fivegood} and \eqref{fiveconic}, condition \eqref{fivenorm}
holds if and only if the following tests pass. Use the local order just
specified. Test only $\ell\ge5$ with $v_\ell(r)$ positive and odd and
$v_\ell(z)\ge0$. For each irreducible factor of $4X^3+1$ over $\F_\ell$
let $\tau$ be the class of $X$ in its residue field. Require
\begin{equation}\label{fivesquare}
 c(z-\tau)\ \text{to be a square in that field whenever }z-\tau\ne0
 \ \text{there}.
\end{equation}
\end{lem}
\begin{proof}
Over each number field factor of $K_r$ the quadratic algebra splits or
gives a cyclic extension. In the latter case use the Hasse norm theorem
\cite[Theorem~3.1]{cftfive}. The total norm satisfies
\begin{equation}\label{fivetotal}
 \Nm_{K_r/\Q}(\beta)=c^3(z^3-d)=c^2(y^2+rx^2),
\end{equation}
already a norm from $L_r$. By transitivity, if all components except a
single degree-one component pass, that last component passes as well.
This handles the real place since complex components present no obstruction.

If $K_r$ locally is a cubic field, \eqref{fivetotal} suffices. Indeed, a
nonsplit quadratic field stays nonsplit over an extension of odd degree.
The norm from the cubic field induces a map between the quotients by the
respective quadratic norm groups. Both quotients have order two by local
reciprocity \cite[Theorem~1.1]{cftfive}. Restricting from the base
and taking the norm back gives cubing, so this map is an isomorphism.
A split quadratic algebra always gives all norms.

For $\ell=3$, if $v_3(r)>0$ or $r\equiv1\bmod 3$, respectively, then
$d\equiv2$ or $4\bmod9$, neither a cube. If $r\equiv-1\bmod3$ then
$-r$ is a square. For $\ell=2$ and $v_2(r)>0$ we have $v_2(d)=-2$.
For odd $r$ put $k=v_2(r+1)$, so $v_2(d)=k-2$. When $k=1$ the cubic
is irreducible, and when $k\ge3$ we have $-r\equiv1\bmod8$. For $k=2$
the cubic has separable reduction and the quadratic extension is
unramified, since $-r\equiv5\bmod8$ and $(1+j)/2$ has irreducible
quadratic reduction. For $\ell\ge5$ dividing $r^3+1$, $-r$ reduces to
a cube root of unity, hence is a square by lifting.

In the remaining cases, including $k=2$ at 2, $d$ is a unit, the cubic
has separable reduction and $v_\ell(c)$ is even. If $v_\ell(r)$ is even,
the quadratic algebra is split or unramified. In the unramified quadratic
case the norms are exactly the elements of even valuation, by local
reciprocity. After unramified base change the algebra either stays
unramified or splits. If $v_\ell(z)<0$, equation \eqref{fiveconic} gives
even $v_\ell(z)$ in the nonsplit case. Otherwise at most one component
of $z-\theta$ is a nonunit and it has degree one, so \eqref{fivetotal}
finishes the argument.

For odd $v_\ell(r)>0$ we now have $\ell\ge5$. If $v_\ell(z)<0$, the ratio
\[
 \frac{\beta}{c(z^3-d)}=\frac{1-\theta/z}{z^2(1-d/z^3)}
\]
is a square by lifting, and \eqref{fiveconic} applies. Otherwise
$d\equiv-1/4\bmod\ell$. Over every unramified factor the quadratic
extension is ramified. A unit is a norm exactly when its residue is a
square. Necessity follows by reduction and sufficiency by lifting a square
root. This gives \eqref{fivesquare} on the unit components. The possible
remaining factor is again of degree one, and \eqref{fivetotal} applies.
\end{proof}

\subsection{Selecting the new prime divisors}\label{fiverayprimes}
We need to prescribe a finite set of local conditions on a secant center
and also control primes outside this set. Both moves will use the same lemma.

\begin{lem}\label{fiveray}
Let $G(a,b)=Aa^2+Bab+Cb^2$ be integral, $A\ne0$,
$\Delta=B^2-4AC\ne0$. Let $\tau_i$ be the three roots of $4X^3+1$,
$\sigma\in\Q$, and $\alpha_i=c(\sigma-\tau_i)$. Assume
\begin{equation}\label{fivecls}
 \prod_i\alpha_i=c^3(\sigma^3+1/4)\ \in\ \Delta(\Q^\times)^2 .
\end{equation}
Take a finite set $S$ of rational primes containing those dividing
$6A\Delta$, the denominator of $\sigma$, and the numerator and denominator
of $\prod_i\alpha_i$. At each $\ell\in S$ prescribe a nonempty open subset
of $\Z_\ell^2$.
There are integer pairs $(a,b)$ in these open sets with infinitely many
distinct ratios $[a:b]$, $G(a,b)\ne0$, such that every prime $\ell$
outside $S$ dividing $G(a,b)$ occurs just once and
\begin{equation}\label{fivenewprime}
 c(\sigma-X)\ \text{is an invertible square in }\
 \F_\ell[X]/(4X^3+1).
\end{equation}
In particular $a,b$ have no common prime factor outside $S$.
\end{lem}
\begin{proof}
Let $E=\Q(\sqrt\Delta)$, allowing $E=\Q$. Choose $\rho_i^2=\alpha_i$
and let $M$ be generated over $\Q$ by the $\tau_i,\rho_i$. This is a
Galois extension. By \eqref{fivecls} the product of the $\rho_i$ generates
$E$ over $\Q$. Thus $\operatorname{Gal}(M/E)$ acts by signed permutations
with product of the three signs positive. Its permutation image contains
a three-cycle, since the cubic is irreducible over $\Q$ and has no root
in $E$.

Call a signed permutation admissible if the product of the signs along
each cycle is positive. Every fiber over every abelian quotient of
$\operatorname{Gal}(M/E)$ contains an admissible element. Indeed the kernel
of the permutation action is a subspace of
\[
 V=\{(\epsilon_1,\epsilon_2,\epsilon_3)\in\F_2^3:
                          \epsilon_1+\epsilon_2+\epsilon_3=0\}.
\]
A three-cycle permutes the three nonzero vectors transitively, so the
kernel is zero or $V$. In the latter case $1-\gamma$ is invertible on
$V$ for a three-cycle $\gamma$. Taking commutators with a lift shows that
$V$ lies in the commutator subgroup. All signs can therefore be made
positive without changing the abelian image. If the kernel is trivial,
any lift of a transposition has order two. Its two interchanged signs
multiply to $+1$ and the fixed sign is then positive. The identity and
the three-cycles also satisfy the claim.

Let $R/E$ be a ray class field with any fixed modulus. Given a ray class,
take the corresponding automorphism of $R$ by reciprocity
\cite[Chapter V, Theorem~3.6]{cftfive}. Its restriction to $M\cap R$
can be matched by an admissible element since the intersection is abelian
over $E$. These restrictions give an element of $\operatorname{Gal}(MR/E)$.
Admissibility is invariant under conjugacy. The Chebotarev density theorem
\cite[Chapter V, Theorem~3.23]{cftfive} gives a positive density of prime
ideals with this conjugacy class. We may exclude any finite set, including
ramified primes and primes of bad reduction, and require absolute residue
degree one. Indeed the sum of inverse norms for higher degrees is bounded
by $[E:\Q]\sum_p p^{-2}$. At such an ideal of norm $\ell$, a cycle of
length $k$ on the $\tau_i$ fixes the corresponding $\rho_i$ after $k$
iterations of Frobenius. Its reduction is therefore in $\F_{\ell^k}$.
This gives \eqref{fivenewprime} in every factor.

Choose small congruence boxes in the prescribed open sets and one integer
pair $(a_*,b_*)$ in them with $G(a_*,b_*)\ne0$. The Chinese remainder
theorem gives a full lattice coset, so the nonvanishing can be imposed.
Suppose first that $\Delta$ is nonsquare. Write
\[
 W=2Aa+(B+\sqrt\Delta)b,\quad
 \Lambda=2A\Z+(B+\sqrt\Delta)\Z,\quad
 \Nm_{E/\Q}(W)=4A G(a,b).
\]
The lattice $\Lambda\subset\mathcal O_E$ has discriminant $16A^2\Delta$,
so its index is supported in $S$. Choose $m$ supported in $S$, divisible
by all primes there to sufficiently high powers, so that
$W-W_*\in m\mathcal O_E$ enforces both membership in $\Lambda$ and the
chosen boxes for the two coefficients. Factor $(W_*)=I J$ with $I$
supported above $S$ and $J$ prime to $S$. Take a degree-one prime ideal
$\mathfrak l$ in the ray class of $J$ modulo $m\mathcal O_E$ as above.
Then $\mathfrak l J^{-1}=(\eta)$ with $\eta\equiv1$ locally modulo $m$ at
all places over $S$. The element $W=\eta W_*$ is integral since
$(W)=I\mathfrak l$. Its difference from $W_*$ belongs to
$m\mathcal O_E$. The norm has precisely one new prime factor, to exponent one.

For square $\Delta$ use the lattice in $\Z^2$ with coordinates
$2Aa+(B\pm\sqrt\Delta)b$. Its index is $|4A\sqrt\Delta|$, and the product
of the coordinates is $4AG(a,b)$. Use the same modulus in both coordinates
and the argument over $\Q$ separately, with distinct new primes.
In either case the new primes can avoid all earlier choices. This yields
infinitely many square classes of values, hence infinitely many ratios.
\end{proof}

\subsection{The first move prepares a pair sum}\label{fivefirst}
Start with the primitive vector of Lemma~\ref{fiveopen}, using its notation.
For the center $(a,-a,b,-b,0)$ the move is
\begin{equation}\label{fivemove}
 D=ua^2+vb^2,\quad J=upa+vqb,\quad
 Y=D(x,y,w,l,z)-J(a,-a,b,-b,0).
\end{equation}
We use $J$ here for a scalar. The crossing of the pairs gives
\begin{align*}
 G=Y_1+Y_3&=u(y+w)a^2-(up+vq)ab+v(x+l)b^2,\\
 Y_2+Y_4&=sD-G,\qquad Y_5=zD,\\
 \Delta_G&=s(K-uvs)=-s(s^3+4z^3)/3=s^4c\bigl((z/s)^3+1/4\bigr).
\end{align*}
The discriminant follows by substituting $3K=-u^3-v^3-4z^3$.
It is nonzero since $-1/4$ is not a rational cube. The leading coefficient
is nonzero by Lemma~\ref{fiveopen}. We may apply Lemma~\ref{fiveray} with
$\sigma=z/s$, since the ratio in \eqref{fivecls} to $\Delta_G$ is
$c^2/s^4$. Include in $S$ all primes dividing $6uvsK$ as well.

\begin{lem}\label{fiveprepare}
We can take $aD\ne0$ so that for a primitive representative $Q$ of $Y$,
writing
\[
 B=Q_1+Q_3,\quad A=Q_2+Q_4,\quad v'=Q_2+Q_5,\qquad
 K'=B(Q_1-Q_3)^2+v'(Q_2-Q_5)^2 ,
\]
we have $BAv'K'\ne0$ and the following two properties at all $\ell\ge5$.
\begin{enumerate}
\item If $\ell\mid B$, then $A$ is a unit and, for odd $v_\ell(B)$,
\eqref{fivesquare} holds for $z=Q_5/A$.
\item If $\ell\nmid B$, the three quantities
\[
 A,\qquad Q_1-Q_3,\qquad (Q_2+Q_5)(Q_5+Q_4)
\]
do not all vanish modulo $\ell$.
\end{enumerate}
\end{lem}
\begin{proof}
We first check primes outside $S$ for pairs supplied by Lemma~\ref{fiveray}.
At such a prime $a,b$ cannot both vanish. If $D=0$ modulo $\ell$, both
are units and $J$ is a unit since
\[
 D(vq,-up)=uvK
\]
is a unit. Also $a+b$ is a unit since $s$ is. Reduction of $Y$ therefore
gives units for both crossed sums. If $G=0$ modulo $\ell$, then $D$ is a
unit, as is $sD-G$. We have $Q_5/A\equiv z/s$ and \eqref{fivenewprime}
gives the required squares. If $DG$ is a unit, $B$ is a unit. Were both
$A$ and $Q_1-Q_3$ zero modulo $\ell$, we would have
\[
 Y_1=Y_3=sD/2,\quad Y_2=-Y_4,\quad Y_5=zD\pmod\ell.
\]
The cubic would give $s^3+4z^3\equiv0$, contrary to $\Delta_G$ being a
unit. In all three cases at least one coordinate of $Y$ is a unit, so
passing to $Q$ has no effect on the tests.

We now construct open sets at $\ell\in S$, $\ell\ge5$, in which $B$ is a
unit and the second property holds. Local representatives with integral
coordinates and one unit coordinate differ from the primitive representative
only by a local unit. At the axes $(1,0),(0,1)$, division of $Y$ by $u,v$,
respectively, just swaps the first or the second pair. Each division is
by a fixed nonzero rational number. Integrality and the required residues
persist in a sufficiently small neighborhood.

\paragraph{When $s$ is a unit.}
The two axis values of $B$ are $y+w$ and $x+l$, whose sum is $s$.
Choose a unit value. If the second property fails, the reduced vector at
this axis must be $(t,r,t,-r,\pm r)$ with $t\ne0$. The cubic implies
$r\notin\{0,t,-t\}$ since $\ell\ge5$. Before the swap the first four coordinates
are $(r,t,t,-r)$ or $(t,r,-r,t)$. Thus $u,v$ are units and substitution
gives $2tu\,a^2$ and $2tv\,b^2$ for the two crossed sums, in one order or
the other. Taking $a,b$ both units suffices.

\paragraph{When $s$ vanishes modulo $\ell$.}
A unit axis value of $B$ also makes $A$ a unit. If neither works, then
\[
 x+l=y+w=0,\quad p=q,\quad z=0\pmod\ell ,
\]
the last equality following from $C=0$. Put $g=\gcd(u,v)>0$,
$U=u/g,\ V=v/g$. If $U+V$ is a unit, then $\ell$ divides $u,v$ and
primitivity gives $p=q\ne0$ modulo $\ell$. Now
$G/g\equiv-p(U+V)ab$ modulo $\ell$. At $a=b=1$ both crossed sums of
$Y/g$ are units.

If $U+V\equiv0\bmod\ell$, both $U,V$ are units. Lift a root
$\delta^2=-V/U$ with $\delta\equiv1\bmod\ell$. In $\Z_\ell$ let
\[
 k=K/u=p^2-\delta^2q^2,\qquad
 p'+\delta q'=\lambda,\qquad p'-\delta q'=k/\lambda ,
\]
where $\lambda$ is any unit different from $p+\delta q$.
Then $k\ne0$ but $k\equiv0\bmod\ell$, and $p',q'$ both reduce to
$\lambda/2$. The two differences have the same weighted quadratic value
$K$ as before. Take $(a,b)=(p-p',q-q')$. Expanding the equality gives
$D=2J$. If $D=0$, then $J=0$ also. This is impossible for a nonzero center
over $\Q_\ell$ because $D(vq,-up)=uvK\ne0$. Thus the differences of $Y/D$
are exactly $p',q'$, and its crossed sums $(s\pm(p'+q'))/2$ are units.
Continuity gives the required open set, even if $D$ is a nonunit.

At 2 and 3 take the whole space. The local choices can now be imposed
simultaneously by Lemma~\ref{fiveray}. It remains to exclude finitely many
ratios. To check nonvanishing of the polynomials for $B,A,v',K'$ before
primitive rescaling, look at the two geometric roots of $D=0$.
After removing the factor $-J\ne0$ the vector there is $(a,-a,b,-b,0)$.
The first three quantities become $a+b,-a-b,-a$, all nonzero since
$uvs\ne0$. The fourth becomes $-b(a^2+ab-b^2)$. The two nonzero slopes
are opposite, so this cannot vanish at both. Thus each polynomial is
nonzero. Excluding their roots and those of $aD$ proves the lemma.
\end{proof}

\subsection{The second move and reversal}\label{fivesecond}
Work temporarily in the order
\[
 (x,y,w,l,z)=(Q_1,Q_3,Q_2,Q_5,Q_4).
\]
Recompute $u=x+y=B$, $v=w+l=v'$, $p=x-y$, $q=w-l$, $K=up^2+vq^2=K'$.
Apply \eqref{fivemove} in this order with a new center $(a,-a,b,-b,0)$.
Pair the output as $12\mid35$ in this temporary order, leaving entry 4
alone. In the original order the pairing is $13\mid24$ with singleton 5.
The sums and singleton are
\begin{equation}\label{fivesecondG}
\begin{aligned}
 U'&=Y_1+Y_2=uD,\\
 V'&=Y_3+Y_5=G(a,b)=u(w+z)a^2-upab+v(l+z)b^2,\\
 Z'&=Y_4=D(v+z)-G(a,b).
\end{aligned}
\end{equation}
Here $u(w+z)=BA\ne0$. Substituting the cubic again gives
\[
 \Delta_G=u^2p^2-4uv(w+z)(l+z)
 =-u\{u^3+4(v+z)^3\}/3
 =u^4c(\sigma^3+1/4),\quad \sigma=(v+z)/u .
\]
Thus $\Delta_G\ne0$ and \eqref{fivecls} holds. Choose a fresh $S$ as in
Lemma~\ref{fiveray}, enlarged by the primes dividing $6ABuvK$.

For $\ell\in S$, $\ell\ge5$ and $\ell\mid B$, use the axis $(1,0)$.
After division by $B$ it swaps $Q_1,Q_3$, giving the triple of sums and
singleton $(B,A,Q_5)$. Take an open neighborhood preserving these residues
after division modulo $\ell^{1+v_\ell(B)}$. This preserves the valuation
of the first sum, the unit second sum and the residue of the singleton
divided by it. Lemma~\ref{fiveprepare}(1) therefore gives the required test.
When $\ell\nmid B$, the coefficients of $G$ are
$BA,-B(Q_1-Q_3),(Q_2+Q_5)(Q_5+Q_4)$. By Lemma~\ref{fiveprepare}(2) both
$G$ and $D$ are nonzero polynomials modulo $\ell$. Their roots exclude at
most four of the $\ell+1$ projective points. We can make both sums units.
Again no restriction is required at 2 or 3.

Apply Lemma~\ref{fiveray}. For $\ell\notin S$ dividing $D$, the entries
$a,b,J$ are units as in the first move. Now $V'=-Jb$ modulo $\ell$ and
$Z'/V'\equiv-1$. The identity
\[
 c(-1-X)=\bigl((2+4X-4X^2)/3\bigr)^2
       \quad\text{in }\F_\ell[X]/(4X^3+1)
\]
gives \eqref{fivesquare}. For $\ell\notin S$ dividing $G$, $D$ is a unit
by the preceding case and $Z'/U'\equiv \sigma$. Interchange the pairs
and use \eqref{fivenewprime}. All other primes outside $S$ see two unit
sums. This checks both possible orders in Lemma~\ref{fivetest}.

Exclude the roots of $aDG$. At a geometric root of $D$, we have
$U'=0$, $V'=-Jb\ne0$ and $Z'=-V'$. Hence neither $U'+V'$ nor
$(U')^3+(V')^3+4(Z')^3$ vanishes identically. Excluding their roots
still leaves an allowed ratio. We have obtained \eqref{fivegood}.
Lemmas~\ref{fivetest} and~\ref{fivechartlem} now give the norm formula
in the desired direction.

\paragraph{Reversal.}
Write $[a^{(i)}:b^{(i)}]$ for the centers of the two moves, both with
$a^{(i)}\ne0$. Enlarge the multiple $H$ in Lemma~\ref{fivechartlem}
so that $a_i=Hb^{(i)}/a^{(i)}$ are integers for $i=1,2$.
The swap in \eqref{fiveF} restores the original coordinate order.
The centers $H_2,H_1$ in that formula are proportional to the second
and first centers, respectively, in the original coordinate order. Formula \eqref{fiveinv} reverses each move since
the corresponding $D$ is nonzero. It also reverses the preparatory move
by Lemma~\ref{fiveopen}. This gives a nonzero rational multiple of the
original primitive target. It is an integer multiple by primitivity and
integrality of $F$. Conversely \eqref{fiveN}, \eqref{fiveA} and
\eqref{fiveinv} give $C(F)=0$ for all inputs. This proves the first
assertion of Theorem~\ref{fiveexact}.

\subsection{Exact integer values and a dense family through each point}\label{fivefinal}
We now prove the second assertion of Theorem~\ref{fiveexact}. Formula
\eqref{fiveF} by itself specifies only directions. The passage to exact
values needs the simultaneous part of \eqref{div}.

\paragraph{Four divisibilities.}
Fix once and for all any finite list supplied by
\cite[\href{https://hexagonmath.org/pdf/2610.00569v3\#page=15}{Theorem~6.1}]{gre}
for $F_1,\ldots,F_4$, with exponent one. Write a member as
$(D,\mathbf T,Q_1,\ldots,Q_4)$ in variables $\mathbf z$, where
$F_i(\mathbf T)=D Q_i$. Discard those with $D$ identically zero. In the
unique factorization domain $\Z[\mathbf z]$,
\[
 F_5(\mathbf T)^3=-D^3\sum_{i=1}^4 Q_i^3
 \quad\Longrightarrow\quad D\mid F_5(\mathbf T).
\]
Indeed each irreducible factor of $D$, including each constant prime,
occurs with at least its multiplicity in $F_5(\mathbf T)$ if the latter
is nonzero. Thus a fifth integer polynomial $Q_5$ is determined by the
identity $D Q_5=F_5(\mathbf T)$. It can be formed by exact polynomial
division when preparing a map. We have $D^3 C(Q)=0$, hence $C(Q)=0$ as
a polynomial identity. This cancellation also proves the assertion at
inputs where $D(\mathbf z)=0$.

Given $X\ne0$, write $X=oP$ with $P$ primitive and $o\in\Z$. Choose
$F(\mathbf t)=dP$ by the first assertion. The projection property in
\eqref{div} gives $D(\mathbf z)=d$ and $\mathbf T(\mathbf z)=\mathbf t$
simultaneously. Since $d\ne0$, the five values of $Q$ are forced to equal
the five coordinates of $P$. The maps $oQ(\mathbf z)$ alone therefore
give \eqref{fiveunion}, including zero at $o=0$. This part also follows
from Proposition~\ref{upgrade} after adjoining a free scale to $F$.

\paragraph{A refinement with dense image.}
In the free rank-two algebra with $\varepsilon^2=D\varepsilon$,
let $[\varepsilon]$ denote the coefficient of $\varepsilon$ in the basis
$1,\varepsilon$. Add nine independent integer parameters $\mathbf y$ and set
\begin{equation}\label{fivelift}
 \boxed{\displaystyle
 \Phi_\lambda(\mathbf z,\mathbf y,o)=
 o\left(Q(\mathbf z)+[\varepsilon]F\bigl(\mathbf T(\mathbf z)+
                                      \varepsilon\mathbf y\bigr)\right).}
\end{equation}
The rule $(a,b)(c,f)=(ac,af+bc+Dbf)$ evaluates this expression using
only additions and multiplications, including at $D=0$. Evaluation of
the algebra at $\varepsilon=0,D$ gives
\[
 D\Phi_\lambda=o F(\mathbf T+D\mathbf y).
\]
Cancellation again proves the cubic identity. Taking $\mathbf y=0$
retains every previous value. In fact it would now suffice to have
$\mathbf T(\mathbf z)\equiv\mathbf t\bmod d$ at $D(\mathbf z)=d$,
since one could recover $\mathbf y=(\mathbf t-\mathbf T(\mathbf z))/d$.

For each retained map, specialize $\mathbf z$ at an integer point with
$D(\mathbf z)\ne0$ and take $o=1$. As $\mathbf y$ varies over $\Q^9$,
the image is a nonzero scalar multiple of the image of $F$. Here is a
certificate that $F$ is dominant. At
\[
 \mathbf t_0=(1,1,-1,1,1,-1,0,0,2)
\]
the rows of derivatives of $(F_1,F_2,F_3,F_4)$ with respect to $t,H,R,B$,
in that order, give the matrix
\[
 \begin{pmatrix}
 71&2&74&55\\43&14&7&80\\67&30&0&76\\11&96&13&82
 \end{pmatrix}\pmod {101},\qquad \det\equiv 4\pmod {101}.
\]
Each row can be computed by perturbing one input by $\varepsilon$ using
$\varepsilon^2=0$. Thus the first four coordinates are algebraically
independent in characteristic zero. The cone is geometrically irreducible
of dimension four, since the projective hypersurface is smooth and two
positive-degree hypersurfaces in $\PP^4$ intersect. Hence $F$, and then
each $\Phi_\lambda$, has dense image. Integer inputs are Zariski dense
in affine space. This completes the proof of Theorem~\ref{fiveexact}.

\subsection{Computing a specialization without the inner list}\label{fivespec}
The pairs $(d,\mathbf r)$ below can range over an infinite set. The finite
indices in \eqref{fiveunion} label the maps \eqref{fivelift} before specialization.

\begin{cor}\label{fivecomputed}
For each $d>0$ and $\mathbf r\in\{0,\ldots,d-1\}^9$ with
$d\mid F_i(\mathbf r)$ for $1\le i\le4$, prepare the five integer constants
$q_i=F_i(\mathbf r)/d$. Put
\begin{equation}\label{fiveevaluate}
 \Psi_{d,\mathbf r}(\mathbf y,o)=
 o\left(\mathbf q+[\varepsilon]F(\mathbf r+\varepsilon\mathbf y)\right),
 \qquad \varepsilon^2=d\varepsilon .
\end{equation}
Each of these ten-input polynomial maps is a specialization of a member
of the same finite family \eqref{fivelift}. Given any integer solution,
one can compute such a specialization and inputs attaining it.
\end{cor}
\begin{proof}
The fifth divisibility follows by cubing as above. Apply \eqref{div} at
$(d,\mathbf r)$. For the resulting index and value of $\mathbf z$ we
have $D=d$, $\mathbf T=\mathbf r$ and $Q=\mathbf q$. This proves equality
as polynomials in the remaining variables. No search for $\mathbf z$ is
needed to evaluate \eqref{fiveevaluate}.

For a nonzero target $X$, enumerate integer $\mathbf t$ in order of
increasing maximum absolute coordinate until $F(\mathbf t)$ is a nonzero
rational multiple of $X$. The first assertion of Theorem~\ref{fiveexact}
guarantees termination. Put $d=\gcd_i|F_i(\mathbf t)|$ and choose the
signed integer $o$ for which $X=o F(\mathbf t)/d$. Divide the components
of $\mathbf t$ with remainder to get $\mathbf t=\mathbf r+d\mathbf y$.
Then $d\Psi_{d,\mathbf r}(\mathbf y,o)=o F(\mathbf t)$ as required.
For $X=0$ use $d=1,\mathbf r=0,o=0$. All divisions here prepare the fixed
data or recover inputs. The forward computation uses the pair rule of
Section~\ref{fivefinal}.
\end{proof}

\paragraph{An exact example.}
Direct substitution gives
\[
 F(\mathbf t_0)=d_* P,\qquad d_*=2^{95}3^{20}7^3,\qquad P=(1,1,5,-7,6).
\]
Here $R/H^2=-1$, outside the open set used in the proof of recovery.
Reduce the entries of $\mathbf t_0$ modulo $d_*$, replacing both $-1$'s
by $d_*-1$. This gives $\mathbf r$ and
$\mathbf y=(0,0,-1,0,0,-1,0,0,0)$. As a check on the large constants,
$\mathbf q\equiv(53,3,66,1,43)\bmod101$. The result of
\eqref{fiveevaluate} is exactly $P$ at $o=1$ and $(-3,-3,-15,21,-18)$
at $o=-3$. In particular the scalar $d_*$ is absent from both outputs.

\clearpage
\phantomsection\label{localcert}
\addcontentsline{toc}{section}{Local certificate}
\section*{Local certificate for Theorem~\ref{oneJ}}
\noindent Each row begins with a prime $p$ and a length $r$. Each subsequent string is a separate input. Subtract $3$ from each digit, retaining leading zeros. Read the entries as
\[
 (v_1,v_2,v_3,K_{12},K_{13},K_{23},x_1,x_2,x_3)
\]
followed, for $r=10$, by the extra singleton. Here $x_i$ is the first entry of pair $i$ in the tangent input. Thus the first string gives $(0,-2,3,3,1,-1,0,3,-1)$. The $189$ strings below suffice to repeat the finite tests in Section~\ref{productsec}.
\par\medskip
\begingroup
\fontsize{9.1}{11.4}\selectfont
\begin{verbatim}
 p   r   Encoded center inputs
 2   9   316642362  013625205  220566266  506534665  252132132  000126201
 2   9   003163053  026405124  065345154  022056205  012563532  361230612
 2   9   044363644  420432312  312504210  465031241  235464456  122110131
 2   9   365126065  543051335  536261041  343061143  141234402  163042036
 2   9   615006125  356566034  100312402  013046211  203231430  010260232
 2   9   350400301  443440113  412660560  116140316  501624645  053660346
 2   9   455620646  005062605  341442443
 2  10   3666002205  6123061260  6645220041  1243660646
 3   9   665142666  553255020  220566266  542441035  165425314  222526326
 3   9   445265301  564320461  556521212  414110362  426442032  255445261
 3   9   625064456  112634056  122110131  121324414  121062655  154141306
 3   9   251562612  615635650  514540226  142463021  542452310  054532135
 3   9   351261523  512034062  622125622  311121300  540254556  431525005
 3   9   541440302  052414414  621524305  156536526  544326545  236242300
 3   9   145120053  425163655  562226603  211023214  214203411  423154520
 3   9   252614640  520233641  122520554  520152065  435325255  431641034
 3   9   420432312  223506160  215521111  213263412  255322233  545355460
 3  10   5213213206  2162506445
 5   9   665142666  065345154  252132132  506534665  013625205  206313042
 5   9   542441035  543051335  165425314  365126065  003163053  235464456
 5   9   036543513
 7   9   252132132  003163053  065345154  220566266  206313042  543051335
 7   9   600656153  165425314  316642362  553255020
11   9   665142666  252132132  065345154  003163053  506534665  013625205
11   9   220566266  206313042  543051335
13   9   665142666  506534665  252132132  065345154  220566266  600656153
13   9   003163053  543051335  365126065  536261041  206313042
17   9   665142666  252132132  506534665  065345154  003163053  365126065
17   9   013625205  220566266  206313042  543051335
19   9   665142666  252132132  065345154  003163053  013625205  365126065
19   9   220566266  542441035  506534665  536261041
23   9   665142666  252132132  065345154  506534665  003163053  013625205
23   9   206313042  543051335  365126065
29   9   665142666  252132132  506534665  003163053  013625205  365126065
29   9   220566266  065345154  206313042
31   9   665142666  252132132  065345154  506534665  003163053  013625205
31   9   365126065  220566266  206313042
\end{verbatim}
\endgroup
\noindent For each representative in Section~\ref{productsec}, use the row group for $p$ and the indicated length. Accept the representative as soon as one center passes the tests preceding and including \eqref{tiny} at $2,3$, or the unit tests at $p\ge5$. All $49\,272\,716$ representatives are covered. No assertion about a typical input or an average running time is needed.

\clearpage
\phantomsection\label{status}
\addcontentsline{toc}{section}{Verification and acknowledgements}
\section*{Verification and acknowledgements}
The version 3 formula reductions were developed with substantial assistance from OpenAI ChatGPT. The explicit five-variable recovery also uses the secant and local norm arguments of Section~\ref{fivecover} and builds on ideal and polynomial-parametrization techniques of Grechuk \cite{gre}. The version 2 existence argument and the separate explicit construction should not be conflated. Computational replays of the formulas are not a formal verification of the recovery theorems.

\paragraph{What must be checked.}
For each family there are two distinct claims. First, the displayed expressions after the fixed substitutions are integer polynomials and satisfy the cubic identity on every input. Second, each integral target occurs with its prescribed coordinates and scale. The latter claim uses the recovery arguments. Tests of individual parameter tuples alone establish neither claim in general.

\paragraph{Five cubes.}
The certificates in Sections~\ref{fiveprep} and~\ref{fivefinal} use only coefficient convolution, determinants and evaluations in two-component algebras. The proof of Theorem~\ref{fiveexact} is independent of the finite calculation for Theorem~\ref{oneJ}. It uses the simultaneous divisibility theorem in the version specified in Section~\ref{scale}. No quantitative height estimate for that theorem is assumed.

\paragraph{Computational scope.}
Corollary~\ref{fivecomputed} computes a specialization directly. The values of $D,\mathbf T,Q$ suffice, even if the index $\lambda$ and the corresponding $\mathbf z$ in \eqref{fivelift} are unknown. The proof of finiteness uses \eqref{div}, independently of this computation. We have not tabulated the full list of inner polynomials. No practical time bound for the search is claimed.

\paragraph{Finite calculation.}
The proof of Theorem~\ref{oneJ} uses the finite check reproduced on page~\pageref{localcert}. In particular this check supplies local data used by Theorem~\ref{seven51}. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/product/section17-v1.11.zip}{verification archive} contains the unencoded inputs and a C++17 verifier. Compile \texttt{verify.cpp} and pass \texttt{centers.txt} on standard input. The verifier recomputes the centers from the signed entries. The tests and the compressed data above also specify the calculation independently of that program.

\paragraph{Zero-sum code.}
The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/six-full/section36-v1.24.zip}{six-variable archive} contains \texttt{full6.py}, \texttt{check\_geometry.py} and \texttt{check.py}. The \href{https://mandolin.github.io/mandolin-maths-base/multicubes/seven-full/section39-v1.27.zip}{seven-variable archive} contains \texttt{check51.py}, \texttt{bridge.py} and \texttt{inverse51.py}. The version numbers in these links identify the accompanying website releases. The examples illustrate evaluation, recovery of particular points and consistency between implementations. The time needed to replay a supplied witness gives no general bound on the time needed to find one.

\paragraph{Earlier versions.}
This revision extends \href{https://hexagonmath.org/2612.02838v1}{Hexagon 2612.02838v1} to five terms. The numbering of Sections~1--39 and Theorems~\ref{maincover}, \ref{eight}, \ref{six48} and~\ref{seven51} is unchanged. The earlier \href{https://mandolin.github.io/mandolin-maths-base/multicubes/multicubes-v1.27-en.pdf}{website preprint (v1.27)} also discussed ordered products. The \href{https://hexagonmath.org/2612.02842v1}{companion paper on ordered factors} uses the local calculation in Theorem~\ref{oneJ} for $n\ge6$. The zero-sum proofs here do not require a cover of the product equation.

\paragraph{AI assistance and status.}
OpenAI ChatGPT and Codex were used extensively in developing the constructions and proofs, searching the literature, writing and testing programs, and drafting and revising the manuscript. The complete arguments await independent review. No formal verification of this manuscript is claimed.

\clearpage
\phantomsection\label{bib}
\addcontentsline{toc}{section}{References}
\begingroup
\fontsize{10.35}{12.55}\selectfont
\clearpage
\section{Explicit five-cube atlas and reduced exact formulas}\label{vthree}
This section records reductions of the explicit formula families, not lower bounds on parameter counts. The older formulas and proofs are retained as reference implementations. All input counts include any scale variable. In the converse proofs, modular inverses and exact divisions are performed to find a witness; they are not operations of the forward polynomial maps.

\subsection{Five cubes: 75 fixed maps, including the exceptional lines}
The construction supplement in the source archive (\texttt{anc/five/README.md}) records the arithmetic of the 111-map exact atlas: 96 generic maps and 15 paired-opposite maps. The generic labels are a two-adic anchor, the sign of its local scalar, a three-adic anchor, and one of three orders. The restriction and specialization below give 60 generic maps in 490 integers, plus the same 15 two-integer lines. This construction uses the seven-modulus recovery, distinct from invoking Grechuk's simultaneous divisibility theorem for exact coverage in Section~\ref{fivecover}.

\paragraph{Composition and recovery.}
Write \(\mathcal D(n,H,S,Z,Q)=4Z^3-S^6+H^6-nQ\). A fixed polynomial composition on \(\mathcal D=0\) has neutral element \((1,0,0,0,0)\). Given \((n,H,S,Z,Q)\) and \((m,G,U,V,R)\), use
\[
 (nm,\ mH+nG,\ mS+nU,\ m^2Z+n^2V,\ Q').
\]
In the new fourth, third, and second entries compute \(4(m^2Z+n^2V)^3-(mS+nU)^6+(mH+nG)^6\). Replace the pure terms by \(m^6nQ+n^6mR\) and remove \(nm\) term by term to obtain \(Q'\); all mixed terms contain \(nm\). This proves the composition identity, including at zero factors. The modulus-and-residue generator has 1296 leaves; feed leaf \(j\) its neutral vector plus \(e_j\) times the displacement to the shared inputs. Here \(e_j\) is a product of eleven factors \(c_i\) or \(1-c_i\) selected by the bits of \(j\). Boolean choices in recovery isolate any desired leaf. Forward choices are arbitrary integers. Fixing the top row and adding the eleven controllers yields \(364-33+11=342\) free inputs.

The common back end has 149 integers. Two elliptic slots, a first-order slot, a local five-cube slot, two split slots and the modulus-and-residue slot give seven indexed factors. The fixed slots at \(128\) and \(9\) complete the interpolation. Seven polynomial quotients are formed by dropping the specified coefficients; after multiplication by the corresponding factor powers they equal the same unreduced secant vector. In the fraction field they are collinear. Their linear combination therefore gives zero cube sum as a polynomial identity, also at vanishing factors. The fixed denominator is removed coefficientwise. The construction notes give the full arithmetic and the recovery argument: the seven unbounded factors have pairwise coprime witness values with the needed local residues, so the linear coefficients may be chosen by B\'ezout, recovering the original primitive target with the fixed low-place divisors removed.

For the general branch use one of the three orders putting the original fourth and fifth coordinates in positions two and three and selecting a first coordinate from the first three. If no choice is distinct from both those entries, the original vector has at most two distinct values. No such nonzero solution exists: the ratios of multiplicities \(4,3/2,2/3,1/4\) are not rational cubes. A solution with opposite entries lies on one of the fifteen lines by Fermat's theorem for exponent three. The zero solution is included. The formula proof is separate from the numerical replays and makes no claim of a general fast inverse.

Use precisely
\[
  (a_2,\epsilon_2)=(0,-1),(1,1),(2,1),(2,-1),(3,-1)
\]
with the zero-based ordering of the four two-adic anchors. Keep all four three-adic anchors and all three orders. Here the required signed branch is the one admitting the root $S\equiv\epsilon_2\pmod4$ with $v_2(Y+SX)=1$; it can be tested by $Y+\epsilon_2X\equiv2\pmod4$. In the finite search take each primitive target modulo 8, normalized by setting its first odd coordinate to one, with cube sum zero modulo 8. For the chosen anchor $A$, apply the three indicated secants at $A,(a,-a,b,-b,0),(c,d,-c,0,-d)$, using each local projective pair in the latter two steps. Require the three first polars and the intermediate normalizing factor to be units, $UV=-1\pmod8$, and the signed branch test. Normalization by that odd factor does not change either the square-class test or the value $2\pmod4$. The companion table \texttt{local-75.json} supplies a witness for each of the 960 normalized classes. At three the unchanged test covers all 25 classes. The remaining recovery works with these local choices independently and the same open conditions at all other places. Consequently the new atlas preserves the full target set, though it need not preserve the separate image of each retired chart.

The last scale input multiplies a linear combination with seven free B\'ezout coefficients. Absorb it by multiplying those coefficients by the scale in the witness, and fix the former scale input to one. This removes one integer without changing the image of a retained chart. The paired-opposite maps require just their two original inputs. The verified counts are upper bounds.

\subsection{A fixed top row replaces the free rows in six and seven variables}
\begin{lem}\label{toppair}
In a monic one-generator algebra $R[T]/(f)$, taking the coefficient of $T^{\deg f-1}$ gives a perfect multiplication pairing. In the algebra of Section~\ref{full48}, first take the coefficient of $X^2YZ$, then of $t$, then of $\omega$; the resulting integral linear functional $\rho$ also gives a perfect multiplication pairing, including after reduction modulo a prime.
\end{lem}
\begin{proof}
In the first case order the power basis by exponent and pair the columns with complementary powers. The pairing matrix is triangular with diagonal one. For the second case, first work over $\mathcal T$. Use the indicated monomial order on the standard monomials; pair columns with their complements in $X^2YZ$. A monomial strictly below a given one, multiplied by its complement, is below $X^2YZ$ and reduction only decreases monomials. The diagonal again consists of ones. Apply the one-generator result to $t$ over $\mathcal O$ and to $\omega$ over $\Z$; composition of the perfect pairings gives the claim.
\end{proof}

Let $M$ be an integer multiplication matrix and $A=\operatorname{adj}(M)$. At a prime where $M$ has corank one, $A\not\equiv0$. The row $\rho A$ is then nonzero: if it were zero, commutation of $A$ with each multiplication operator would give $\rho(yAx)=0$ for all $x,y$, contradicting the perfect pairing. It spans the left kernel modulo that prime.

For the 48-dimensional prime provider of Section~\ref{full48}, at its witness prime the determinant has valuation one (the auxiliary prime is different). Hence use $r=\rho$ with no free row. The evaluation row of the chosen point is a nonzero kernel row, and only its projective class is requested; its remaining scalar is absorbed by the existing variable $k$ in the next lift.

For the degree-six determinant of Section~\ref{norm46}, or either degree-three determinant of Section~\ref{all51}, keep one scalar $s$ and set $w=s\rho$, with $\rho$ the top coefficient row for this monogenic algebra. Let $D_*$ denote the signed or unsigned numerical working modulus up to sign. At its witness the cokernel is cyclic, and the determinant has absolute value $q|D_*|$ with $q$ coprime to $D_*$. Smith form shows that the left kernel over $\Z/|D_*|\Z$ is free of rank one and is generated by evaluation: it belongs to the kernel and its first coordinate is one. At each $p\mid D_*$, the fixed top row of the adjugate is nonzero by Lemma~\ref{toppair}. Thus its multiple relative to evaluation is a unit modulo every such $p$, and hence modulo $|D_*|$. Choose $s$ to make that multiple one. This recovers the original congruences for $R,L$, including prime powers. At modulus one the condition is vacuous. The polynomial formulas themselves are unchanged after this substitution, even at singular numerical matrices.

In six variables the cost is $937-6(48+5)=619$. In seven variables the ordinary and modified providers each save $48+2$, giving $411-2(48+2)=311$. Use the same finite divisor bounds and signs as in Sections~\ref{full48} and~\ref{all51}, but form residue labels in the reduced raw coordinates. In particular one should not reuse the old residue tuple after deleting entries without checking the new label. The corresponding ordered numerical examples, with fixed divisors $7776$ and $24^4$, replay exactly. These substitutions inherit the recovery theorems and do not replace them with finite testing.

\subsection{Eight and more variables: one shared coefficient per previous center}
Keep all notation of Section~\ref{recipe}. Put $E^{(i)}=\prod_{h\ne i}d_h$ using the full list of the $k$ factors. Replace the $k(k-1)/2$ free integers $z_{ji}$ by $\max(k-1,0)$ free integers $\zeta_i$, and use
\[
 t_j=E_j t^0_j+\sum_{i<j}[\zeta_i E^{(i)}] I(A_i),\qquad A_j=\Psi(t_j).
\]
On setting $d_i=0$ only the $i$th term survives in each later center. That term gives the direction $L(A_i)$; the scalar is generically nonzero. Earlier centers are still free in the fraction field via $t_i^0$ since $E_i$ is a unit there. Thus the same cancellation by $d_i^3$ applies. Alternatively this is the literal substitution $z_{ji}=\zeta_i\prod_{h\ge j}d_h$ in the old polynomial, with identical raw chain and therefore identical quotient on the dense locus of nonzero $d_i$, hence identically. For recovery take $\zeta_i E^{(i)}\equiv1\pmod{|d_i|}$ using pairwise coprimality. For each later center its tuple minus this sum is divisible by $E_j$ coordinatewise, as before. The proof now needs only one modular inverse per previous center for this interpolation, not one per ordered pair.

In the terminal projection restrict $l$ to positions $1,3,5,7$. In the inverse $r(v)^tR=0$, and the first entries of the four pairs already give the four squares of the primitive weights. Therefore $r(v)^tl=1$ remains attainable by B\'ezout. This is a fixed linear substitution and preserves forward soundness. Altogether the count becomes
\[
 k(n+9)+\max(k-1,0)+n+9,
\]
in place of $k(n+9)+k(k-1)/2+2n+5$. The divisors, signed-scale recovery, and remaining residue conditions are unchanged. The count concerns the number of free inputs per chart, not the number of admissible charts. At $n=8$ and the stated bound $k=39$ this changes 1425 to 718.

\paragraph{The separate direct construction.}
In Sections~\ref{direct} and~\ref{short}, replace $K R_V$ by
\[
        p(q^t R_V)-q(p^t R_V),\qquad p,q\in\Z^n.
\]
Its orthogonality to $R_V$ is an identity. The old recovery already chose the rank-at-most-two matrix $Y'w^t-w(Y')^t$; take $p=Y',q=w$. The proof and all multiplier bounds are therefore preserved. This replaces $n(n-1)/2$ terminal inputs by $2n$ for those separate formulas: 69 to 44 at $n=10$, and 163 to 130 at $n=11$, leaving the distinct four-pair construction above available.

\endgroup

\begin{thebibliography}{99}\raggedright
\setlength{\itemsep}{5pt plus .5pt minus .5pt}\setlength{\parsep}{0pt}
\bibitem{cx1} J.-L. Colliot-Th\'el\`ene and F. Xu,
\href{https://doi.org/10.1112/S0010437X0800376X}{Brauer--Manin obstruction for integral points of homogeneous spaces and representation by integral quadratic forms}.
\emph{Compos. Math.} \textbf{145} (2009), 309--363.
\href{https://arxiv.org/pdf/0712.1957\#page=26}{Preprint, Theorem~6.3}.

\bibitem{cx2} J.-L. Colliot-Th\'el\`ene and F. Xu, Strong approximation for the total space of certain quadric fibrations.
\href{https://arxiv.org/abs/1112.2991v1}{arXiv:1112.2991v1} (2011),
\href{https://arxiv.org/pdf/1112.2991\#page=7}{Proposition~3.2} and \href{https://arxiv.org/pdf/1112.2991\#page=8}{Proposition~4.1}.

\bibitem{ct1} J.-L. Colliot-Th\'el\`ene, J.-J. Sansuc and P. Swinnerton-Dyer,
\href{https://doi.org/10.1515/crll.1987.373.37}{Intersections of two quadrics and Ch\^atelet surfaces. I}.
\emph{J. Reine Angew. Math.} \textbf{373} (1987), 37--107.

\bibitem{ct2} J.-L. Colliot-Th\'el\`ene, J.-J. Sansuc and P. Swinnerton-Dyer,
\href{https://doi.org/10.1515/crll.1987.374.72}{Intersections of two quadrics and Ch\^atelet surfaces. II}.
\emph{J. Reine Angew. Math.} \textbf{374} (1987), 72--168.

\bibitem{meyer} H. Davenport,
\href{https://doi.org/10.1112/S0025579300001741}{Indefinite quadratic forms in many variables}.
\emph{Mathematika} \textbf{3} (1956), 81--101. The opening paragraph states Meyer's theorem over $\Q$.

\bibitem{elk} N. D. Elkies,
\href{https://people.math.harvard.edu/~elkies/4cubes.html}{Complete cubic parametrization of the Fermat cubic surface $w^3+x^3+y^3+z^3=0$}.
Author's webpage, theorem and inverse ratios.

\bibitem{survey} B. Grechuk, A systematic approach to Diophantine equations: open problems.
\href{https://arxiv.org/abs/2404.08518v12}{arXiv:2404.08518v12} (2026).
\href{https://arxiv.org/pdf/2404.08518v12\#page=4}{Equation~(12)} and
\href{https://arxiv.org/pdf/2404.08518v12\#page=16}{\S8.11}.

\bibitem{gre} B. Grechuk, Polynomial parametrizations for two classes of Diophantine equations.
\href{https://hexagonmath.org/2610.00569v3}{Hexagon 2610.00569v3}, 14 December 2026.
Numbering follows this version.

\bibitem{kol} J. Koll\'ar,
\href{https://arxiv.org/abs/math/0005146v1}{Unirationality of cubic hypersurfaces}.
arXiv:math/0005146v1 (2000), pp.~2--4, 7--8.

\bibitem{weil} S. Kopparty,
\href{https://www.math.toronto.edu/swastik/courses/finitefields-F23/polycharsum.pdf\#page=5}{Elementary bounds on character sums with polynomial arguments}.
\emph{Topics in Finite Fields}, University of Toronto, 17 October 2023, Theorem~4.

\bibitem{man} L. Manivel,
\href{https://doi.org/10.4171/RMI/1448}{A four-dimensional cousin of the Segre cubic}.
\emph{Rev. Mat. Iberoam.} \textbf{40} (2024), 1089--1114.
\href{https://ems.press/content/serial-article-files/47544?nt=1\#page=5}{The Segre cubic, p.~1093}.

\bibitem{mass} A. Massarenti, Rational points on even dimensional Fermat cubics.
\href{https://arxiv.org/abs/2406.07223v2}{arXiv:2406.07223v2} (2024), Theorem~1.1.

\bibitem{nr} M. Nakahara and S. Roven, Weak approximation on Ch\^atelet surfaces.
\href{https://arxiv.org/abs/2206.10556v1}{arXiv:2206.10556v1} (2022), introduction and
\href{https://arxiv.org/pdf/2206.10556\#page=3}{Proposition~3.1 with generators}.

\bibitem{sch} R. Schulze-Pillot, \emph{Lecture Notes on Quadratic Forms and their Arithmetic}.
\href{https://www.math.uni-sb.de/ag/schulze/rsp_lecturenotes_quadraticforms.pdf\#page=80}{\S6.1, Theorem~6.1} (local-to-global isotropy).

\bibitem{vas} L. Vaserstein,
\href{https://doi.org/10.4007/annals.2010.171.979}{Polynomial parametrization for the solutions of Diophantine equations and arithmetic groups}.
\emph{Ann. of Math.} \textbf{171} (2010), 979--1009.
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v171-n2-p07-p.pdf\#page=9}{Example~11}.

\bibitem{cass} J. W. S. Cassels,
\href{https://doi.org/10.1017/S0305004100031625}{Bounds for the least solutions of homogeneous quadratic equations}.
\emph{Proc. Cambridge Philos. Soc.} \textbf{51} (1955), 262--264.
\newpage
\noindent\hspace*{-\leftmargin}{\Large\bfseries References (continued)}\par\vspace{3pt}

\bibitem{wang} Wang Mite, A complete integer polynomial parametrization of the four-cube equation.
Preprint v1.2, \href{https://hexagonmath.org/2612.00824v1}{Hexagon 2612.00824v1} (2026).
\href{https://hexagonmath.org/pdf/2612.00824v1\#page=1}{Formula},
\href{https://hexagonmath.org/pdf/2612.00824v1\#page=2}{ratio recovery} and
\href{https://hexagonmath.org/pdf/2612.00824v1\#page=3}{common factor}.

\bibitem{sup} Wang Mite, \href{https://mandolin.github.io/mandolin-maths-base/multicubes/multicubes-v1.14-supplement-en.pdf}{Paired moves in six and seven slots}.
Supplement to v1.14, 15 December 2026, Proposition~B and the example in Part~C.

\bibitem{fv43} S. Frisch and L. Vaserstein,
\href{https://doi.org/10.1016/j.jpaa.2007.05.019}{Parametrization of Pythagorean triples by a single triple of polynomials}.
\emph{J. Pure Appl. Algebra} \textbf{212} (2008), 271--274.
\href{https://arxiv.org/abs/0706.0290v2}{Preprint}.

\bibitem{lll43} A. K. Lenstra, H. W. Lenstra, Jr. and L. Lov\'asz,
\href{https://pub.math.leidenuniv.nl/~lenstrahw/PUBLICATIONS/1982f/art.pdf}{Factoring polynomials with rational coefficients}.
\emph{Math. Ann.} \textbf{261} (1982), 515--534.
\href{https://pub.math.leidenuniv.nl/~lenstrahw/PUBLICATIONS/1982f/art.pdf\#page=4}{Proposition~1.11} and
\href{https://pub.math.leidenuniv.nl/~lenstrahw/PUBLICATIONS/1982f/art.pdf\#page=8}{Proposition~1.26}.

\bibitem{diet43} R. Dietmann,
\href{https://doi.org/10.1112/S0024611502013898}{Small solutions of quadratic Diophantine equations}.
\emph{Proc. London Math. Soc.} (3) \textbf{86} (2003), 545--582.

\bibitem{stacks} The Stacks Project Authors, \emph{The Stacks Project}.
\href{https://stacks.math.columbia.edu/tag/00SB}{00SB} (complete intersections),
\href{https://stacks.math.columbia.edu/tag/031S}{031S} (normality),
\href{https://stacks.math.columbia.edu/tag/0AVB}{0AVB} (reflexive modules),
\href{https://stacks.math.columbia.edu/tag/01XS}{01XS} (projective space),
\href{https://stacks.math.columbia.edu/tag/0BEC}{0BEC} (K\"unneth formula) and
\href{https://stacks.math.columbia.edu/tag/0C1B}{0C1B} (Riemann--Hurwitz).

\bibitem{cft48} A. V. Sutherland, MIT lecture notes. \emph{Introduction to Arithmetic Geometry} (18.782, 2013),
\href{https://math.mit.edu/classes/18.782/2013fa/LectureNotes3.pdf}{Theorem~3.1} (quadratic reciprocity).
\emph{Number Theory I} (18.785),
\href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes9.pdf\#page=5}{Lemmas~9.15--9.16} (lifting, 2021),
\href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes18.pdf}{Theorem~18.1} (primes in progressions, 2021) and
\href{https://math.mit.edu/classes/18.785/2016fa/LectureNotes26.pdf\#page=5}{Theorems~26.6--26.9} (class fields and density, 2016).

\bibitem{ec48} J. H. Silverman, \href{https://doi.org/10.1007/978-0-387-09494-6}{\emph{The Arithmetic of Elliptic Curves}}, 2nd ed., Graduate Texts in Mathematics 106, Springer, 2009. Chapters III, V and VII.

\bibitem{stoll54} M. Stoll, \emph{Arithmetic of Hyperelliptic Curves}. University of Bayreuth, 2019,
\href{https://www.mathe2.uni-bayreuth.de/stoll/teaching/ArithHypKurven-SS2019/Skript-ArithHypCurves-pub-screen.pdf\#page=15}{Theorem~3.12, p.~15}.

\bibitem{flt} D. A. Salamon, \href{https://people.math.ethz.ch/~salamon/PREPRINTS/FERMAT.pdf\#page=7}{Euler's proof of Fermat's Last Theorem for the exponent three}.
ETH Z\"urich, 16 March 2025, Theorem~4.

\bibitem{schur} I. Schur, \"Uber die Existenz unendlich vieler Primzahlen in einigen speziellen arithmetischen Progressionen.
\emph{Sitzungsber. Berl. Math. Ges.} \textbf{11} (1912), 40--50. Reprinted in \href{https://link.springer.com/book/9783662487563}{\emph{Gesammelte Abhandlungen} II} (1973), 1--11.

\bibitem{prasolov} V. V. Prasolov, \emph{Problems and Theorems in Linear Algebra}.
Translations of Mathematical Monographs 134, AMS, 1994.
\href{https://publish.illinois.edu/ymb/files/2018/09/prasolov_linear_algebra_determinants.pdf\#page=12}{Theorem~2.5.2} (complementary minors).

\bibitem{ant} J. S. Milne, \emph{Algebraic Number Theory}, v3.08. \href{https://www.jmilne.org/math/CourseNotes/ANT.pdf\#page=68}{Eisenstein extensions, p.~66}, and \href{https://www.jmilne.org/math/CourseNotes/ANT.pdf\#page=74}{Theorem~4.9} (unramified extensions of $\Q$).

\bibitem{smith} R. P. Stanley, Smith normal form in combinatorics.
\href{https://arxiv.org/abs/1602.00166v2}{arXiv:1602.00166v2} (2016), \href{https://arxiv.org/pdf/1602.00166\#page=3}{Theorems~2.3--2.4}.

\bibitem{lin} X. Lin, Prime divisors of sequences of integers.
\href{https://arxiv.org/abs/1706.09102v2}{arXiv:1706.09102v2} (2017), Theorem~1.1 (a modern statement of Schur's theorem).

\bibitem{cftfive} J. S. Milne, \emph{Class Field Theory}, v4.03 (2020).
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf\#page=29}{Local reciprocity, Theorem~1.1},
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf\#page=167}{ray class fields, V, Theorem~3.6},
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf\#page=173}{Chebotarev density, V, Theorem~3.23} and
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf\#page=243}{Hasse norm theorem, Theorem~3.1}.
\end{thebibliography}
\end{document}